\documentclass[aps,superscriptaddress,onecolumn,10pt,prx,nofootinbib]{revtex4-2}

\usepackage{silence}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage{enumitem,booktabs,tabularx,xcolor,needspace}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,backgrounds,calc,decorations.pathreplacing,patterns}

\usepackage[a4paper,margin=24mm]{geometry}

\definecolor{navy}{HTML}{19384A}
\definecolor{sea}{HTML}{00615F}
\definecolor{sand}{HTML}{F4F6F7}
\definecolor{coral}{HTML}{B84A39}
\definecolor{gold}{HTML}{B07D2B}
\definecolor{slate}{HTML}{4A5D6A}

\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{
  pdftitle={Strong and weak unitary designs from local random circuits on graphs},
  pdfsubject={Random quantum circuits, Haar moments, operator spreading, and unitary designs}
}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\EE}{\mathbb E}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\Ltest}{\mathcal L}

\newcommand{\bu}{\mathsf b}
\newcommand{\reg}{\mathcal H}
\newcommand{\Q}{\mathcal Q}
\newcommand{\K}{\mathcal K}
\newcommand{\ang}[1]{|#1\rangle\!\rangle}
\newcommand{\ii}{\mathrm i}
\newcommand{\dis}{\operatorname{dist}}
\newcommand{\U}{\mathrm U}

\newcommand{\swe}{\mathcal S}
\newcommand{\rG}{\operatorname{diam}(G)}
\newcommand{\one}{\mathbf 1}

\newcommand{\Exp}{\EE}

\newcommand{\prob}{\mathbb P}

\newcommand{\lem}[2]{\Needspace{4\baselineskip}\begin{lemma}[#2]\label{#1}}
\newcommand{\thm}[2]{\Needspace{4\baselineskip}\begin{theorem}[#2]\label{#1}}
\newcommand{\prf}{\begin{proof}}
\newcommand{\done}{\end{proof}}

\providecommand{\abs}[1]{\lvert #1\rvert}
\providecommand{\bra}[1]{\langle #1|}
\providecommand{\ket}[1]{|#1\rangle}

\providecommand{\ketbra}[2]{|#1\rangle\!\langle #2|}
\providecommand{\Var}{\operatorname{Var}}
\providecommand{\Cov}{\operatorname{Cov}}

\providecommand{\diam}{\operatorname{diam}}
\providecommand{\TV}{\mathrm{TV}}
\providecommand{\Unif}{\mathrm{Unif}}

\newtheoremstyle{result}{7pt plus 2pt minus 1pt}{4pt plus 1pt minus 1pt}{\normalfont}{}{\bfseries\color{navy}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem*{theorem*}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{env/theorem/before}{\Needspace{4\baselineskip}}
\AddToHook{env/prop/before}{\Needspace{4\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{4\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{4\baselineskip}}
\AddToHook{env/definition/before}{\Needspace{4\baselineskip}}
\AddToHook{env/remark/before}{\Needspace{4\baselineskip}}
\numberwithin{equation}{section}

\setlist{itemsep=2pt,topsep=3pt}
\allowdisplaybreaks[1]
\hypersetup{bookmarksdepth=2}
\makeatletter
\def\l@subsection#1#2{}
\def\l@subsubsection#1#2{}
\def\l@paragraph#1#2{}
\makeatother
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric,fit,backgrounds,decorations.pathreplacing,shadows}
\pgfplotsset{compat=1.18}

\begin{document}

\title{Strong and weak unitary designs from local random circuits on graphs}

\author{J\'ulia Barber\`a-Rodr\'iguez}
\affiliation{ICFO -- Institut de Ci\`encies Fot\`oniques, The Barcelona Institute of Science and Technology, Avinguda Carl Friedrich Gauss 3, 08860 Castelldefels (Barcelona), Spain}

\author{Daniel Belkin}
\affiliation{Institute for Condensed Matter Theory and IQUIST and NCSA Center for Artificial Intelligence Innovation and Department of Physics, University of Illinois at Urbana-Champaign, IL 61801, USA}

\author{Jens Eisert}
\affiliation{Dahlem Center for Complex Quantum Systems, Department of Physics, Freie Universit\"at Berlin, Arnimallee 14, 14195 Berlin, Germany}
\affiliation{Helmholtz-Zentrum Berlin f\"ur Materialien und Energie, 14109 Berlin, Germany}
\affiliation{Fraunhofer Heinrich Hertz Institute, 10587 Berlin, Germany}

\author{Antonio A.~Mele}
\affiliation{Dahlem Center for Complex Quantum Systems, Department of Physics, Freie Universit\"at Berlin, Arnimallee 14, 14195 Berlin, Germany}

\author{Salvatore F.~E.~Oliviero}
\affiliation{Dahlem Center for Complex Quantum Systems, Department of Physics, Freie Universit\"at Berlin, Arnimallee 14, 14195 Berlin, Germany}

\author{Teodor Parella-Dilm\'e}
\affiliation{ICFO -- Institut de Ci\`encies Fot\`oniques, The Barcelona Institute of Science and Technology, Avinguda Carl Friedrich Gauss 3, 08860 Castelldefels (Barcelona), Spain}

\author{Niklas Ziereis}
\affiliation{Dahlem Center for Complex Quantum Systems, Department of Physics, Freie Universit\"at Berlin, Arnimallee 14, 14195 Berlin, Germany}

\begin{abstract}
At fixed design order $k\geq 2$, measurable error and local Hilbert space dimension $\geq 2$, we show that strong unitary
designs require depth $\Theta(n^{1/d})$ for brickwork random circuits on $d$-dimensional lattices and $\Theta ( \log n)$ for
both brickwork random circuits on bounded-degree expanders and all-to-all random perfect-matching
circuits. We also show that brickwork circuits on every connected graph of bounded degree and random
perfect-matching circuits form weak unitary designs of any fixed order $k\geq 2$ with relative error $\eps$ in depth $\Theta ( \log (n/\eps))$. These results answer open questions of Schuster et al. \cite{SHH}, Parella-Dilmé et al. \cite{PM},
and LaRacuente and Leditzky \cite{ll} and show that these circuits anticoncentrate in depth $\Theta ( \log n)$, as
conjectured by Dalzell et al. \cite{DHB}.

These results are part of a unified theory of random quantum circuits spanning different architectures and interaction graphs, including sharp constants for several standard circuits. We give a human-readable, detailed summary of our results on the first pages.

\end{abstract}

\maketitle

\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{4pt}
\vspace{-8pt}
\noindent\textcolor{slate!35}{\rule{\linewidth}{0.4pt}}\\[4pt]
\textit{\textcolor{slate}{AI disclosure.}}
AI models---including GPT-6.3 Astra, GPT-6.2 Astra, Fable 5.2, Opus 5.6, and Google Neon---were used extensively to obtain many of the proofs and technical estimates in this manuscript, as well as to draft and organize the exposition.

\textit{\textcolor{slate}{Human understanding assessment.}}
We have partially reviewed this manuscript and have partially digested the results. While we have worked through parts of the structure and arguments, we have not independently checked every proof in full.

\textit{\textcolor{slate}{Verification.}}
Most of the results have been partially checked by us, cross-checked by the AI agents mentioned above, and formalized in Lean~4; the Lean files are available in our \href{https://github.com/ClarkResearchGroup/rqc-lean}{GitHub repository} (see Appendix~\ref{sec:lean-map} for the index of declarations and the scope of the formalization).

\vspace{4pt}
\endgroup

\section{Introduction to the problem}\label{sec:intro}

Random quantum circuits on an interaction graph $G$ model information scrambling and pseudorandomness in many-body systems, yet their convergence to global Haar randomness splits sharply according to the adversary's query model.
\emph{Weak} unitary $k$-designs match Haar statistics under $k$ forward-only calls to $U$, whereas \emph{strong} unitary $k$-designs resist adaptive queries to $U, U^\dagger, U^T$, and $U^*$. Our bounds on strong measurable error also hold when the types are chosen in superposition.

We distinguish between two classes of circuit architectures. Fixed layouts apply parallelized layers of gates. Multiple layers are collected into a sweep if they cover every edge exactly once.
The best-studied fixed layouts are brickwork circuits. They are defined by a colouring of the interaction graph's edges such that no vertex connects to two edges of the same colour. In every sweep, parallel layers of random two-site gates are applied one colour at a time. 

Independent random-edge circuits, on the other hand, are constructed by applying a random two-site gate to a uniformly random edge on $G$.

\section{Overview of the main results}\label{sec:overview}

In the following, $n\ge3$, $0<\eps\le1/4$ and each site has dimension $q\ge2$. A \emph{layer} acts on disjoint pairs.

\subsection{Weak 2-designs and anticoncentration are controlled by connectedness}
On every geometry, connecting all sites $O\left(\log \frac{n}{\eps}\right)$ times is enough for a weak relative-error 2-design. The asymptotic number of sweeps needed to form relative-error two-designs is thus essentially independent of the connectivity graph's geometry. For uniformly sampled edges, the number of gates needed to form a relative-error two-design is $O\left(\frac{E}{\lambda}\log(n/\eps)\right)$, where $E$ is the number of edges and $\lambda$ is the size of a minimum edge cut.

Furthermore, at fixed $k\geq 2$ and accuracy, brickwork circuits on connected bounded-degree graphs and random perfect-matching circuits form weak $k$-designs in relative error essentially at the depth at which they anticoncentrate. For a fixed gate layout, let $T_{\mathrm{AC}}(\eps)$ and $T_{\mathrm{rel}}(\eps)$ be the depths at which the circuit anticoncentrates and satisfies the relative-error two-design condition, respectively. We show that there is a constant $C>0$ such that
\[
T_{\mathrm{AC}}(\eps)
\le T_{\mathrm{rel}}(\eps)
\le T_{\mathrm{AC}}(\eps)+C\ell,
\]
where every $\ell$ consecutive layers connect all sites. For a brickwork circuit defined by a colouring of the graph, $\ell$ can be taken to be the number of colours. The same holds for random edges of any connected graph with $\ell = \text{edges}/(\text{minimum cut})$, where $T_{\mathrm{AC}}$ and $T_{\mathrm{rel}}$ count the number of gates.

\subsection{Strong two-designs form when operators have spread}
Compared to weak designs, strong 2-designs are highly sensitive to the graph's geometry. Up to a logarithmic factor, a circuit becomes a strong 2-design once local operators have spread over the whole system. For any architecture that is periodic in time, let $T_{\mathrm{spread}}$ be the time needed for local operators to spread and $T_2(\eps)$ be the time needed to form a strong 2-design with measurable error $\eps$. Then, in periods,
\begin{align}
    T_{\mathrm{spread}} \leq T_2(\eps) \leq C \log (n/\eps) T_{\mathrm{spread}}.
\end{align}
For uniformly random edges, the same comparison holds, with $T_{\mathrm{spread}}$ and $T_2(\eps)$ referring to the number of gates.
On a $d$-dimensional grid, $T_2(\eps)=O(n^{1/d}+\log(1/\eps))$ and $T_{\mathrm{spread}}=O(n^{1/d})$ for brickwork circuits. On graphs of degree $\Delta \leq q^2 + 1$, strong $2$-designs form in $T_2(\eps) = O(\mathrm{diam}+\log(n/\eps))$ sweeps, and the constraint on the degree can be lifted for bounded-degree expander graphs. In both cases, uniformly random edges and brickwork circuits require asymptotically the same number of gates, $\Theta(n(\mathrm{diam}+\log(1/\eps)))$.

When the graph's degree becomes large compared to the local Hilbert space dimension, the behaviour becomes qualitatively different. For qubits on complete $b$-ary trees with uniformly random edges, $O(n\log n\,(\log\log n)^a\log(n/\eps))$ gates suffice for fixed $2\leq b\leq31$ and some constant $a>0$.
For fixed $b\geq43$, at least $n\exp(\Omega(\sqrt{\log n}))$ gates are needed even at fixed accuracy. For fixed brickwork architectures, the time scale changes from $\log(n/\eps)$ for $2\leq b\leq4$ to superpolylogarithmic in $n$ for $b\geq17$. The behaviour in the intermediate regimes remains an open question.

\subsection{\texorpdfstring{$k$}{k}-designs form soon after 2-designs}
Once a circuit is a $2$-design, it does not take much longer to become a $k$-design. For $k\ge2$, let $T_k(\eps)$ be the time needed to form a $k$-design with error $\eps$, using the same notion of design for $T_2$ and $T_k$. For a periodic architecture with boundedly many gates per site in each connected period, the number of periods satisfies
\begin{align}
    T_k(\eps) &\le C\,\bigl(T_2(\eps)+k\bigr) && \text{(weak relative)},\label{eq:fixed-weak-two}\\
    T_k(\eps) &\le 2\,T_2(c\eps/k^4)+Ck\log k\log(nk/\eps) && \text{(strong measurable)}.\label{eq:fixed-strong-two}
\end{align}
For uniformly random edges on any connected graph, the number of gates satisfies
\begin{align}
    T_k(\eps) &\le C\,\bigl(T_2(\eps)+\tfrac{E}{\lambda}(k+\log n)\log k\bigr) && \text{(weak relative)},\label{eq:edge-weak-two}\\
    T_k(\eps) &\le Ck\log^2 k\,(\log\log n)\,T_2(\eps) && \text{(strong measurable)}.\label{eq:edge-strong-two}
\end{align}
The first bound generalizes Li's result for 1D qubit brickwork~\cite{Li}, where it is tight up to constants for $2\le k\le 2^n$. For random edges on a path, the $k\log k$ term in~\eqref{eq:edge-weak-two} is necessary when $\log n\le k\le q^{n/8}$. We suspect that both strong bounds and the $\log n$ term in~\eqref{eq:edge-weak-two} can be improved. On bounded-degree graphs the $\log\log n$ in~\eqref{eq:edge-strong-two} disappears.
These estimates reduce the study of higher designs to two-query bounds, which we obtain from classical Markov chains.

\subsection{Sharp constants for standard circuits}

A strong relative guarantee must control even rare outcomes of tests using the inverse. The following are the leading counts for qubits at large $n$, $k = 2$, and constant $\eps < \frac{1}{8}$.
\begin{center}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Circuit and time unit & Weak additive & Weak relative & Strong measurable & Strong relative\\
\midrule
1D brickwork, layers & $2.24\log n$ & $4.48\log n$ & $1.67n$ & $6.21n$\\
2D brickwork, layers & $0.55\log n$ & $1.10\log n$ & $2.54\sqrt n$ & $2.19n$\\
Perfect matchings, layers & $0.55\log n$ & $1.09\log n$ & $2.67\log n$ & $1.51n$\\
Complete graph, gates & $0.42n\log n$ & $0.83n\log n$ & $1.25n\log n$ & $1.16n^2$\\
\bottomrule
\end{tabular*}
\end{center}
Coefficients are rounded. Section~\ref{supp:constants} gives exact coefficients for all $q$ in some cases. 

\subsection{The fastest and slowest circuits}

For even $n$, fresh perfect matchings minimize the leading depth in all four two-query comparisons. Beating this weak-design depth requires ancillae or structured non-Haar-random gates~\cite{Cui,DCM}. For qubits the best weak additive and strong measurable depths are, to leading order, $0.55\log n$ and $2.67\log n$. If we optimize gate count instead, a modified hypercube architecture is optimal for both weak additive and strong measurable error. It needs only $0.27n\log n$ gates to leading order (Sec.~\ref{sec:extremes}).

For uniform edges the complete graph is fastest to leading order for both relative errors. For strong measurable error, joining many cliques through a small central clique cuts its time by a factor of three. At the slow end a lollipop graph with clique size $\frac{2n}{3}$ needs $0.123n^3$ gates for strong measurable error on qubits. Clique size $\left(1 - \frac{1}{\log n}\right)n$, meanwhile, gives $2.5n^2\log n$ for weak relative error. Both of these leading constants are the slowest possible. 

Cycling through a star takes $\Theta_q(n^2)$ gates for strong measurable error, while sampling leaves independently takes $\Theta_q(n\log n)$. On bounded-degree graphs a suitable schedule attains depth $\Theta(\mathrm{diam})$ at fixed order and accuracy.

Tables~\ref{tab:two} and~\ref{tab:orders} give sufficient counts up to constants. Bold entries have matching lower bounds.

\clearpage

\begin{table}[!htbp]
\centering
\caption{Two queries. Sufficient counts at fixed $0<\eps\le1/4$. The first fixed row counts sequences of gates connecting all sites, while the others count repeated sweeps of the same graph. The random columns count independent uniform edge choices, averaged before taking the error. Bold entries have matching lower bounds up to constants, in the worst case over the indicated class.}
\label{tab:two}
\begingroup\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.16}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
&\multicolumn{2}{c}{Fixed schedule}&\multicolumn{2}{c}{Random edges}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
&Weak rel.&Strong meas.&Weak rel.&Strong meas.\\
\midrule
Arbitrary blocks &$\boldsymbol L$&$\boldsymbol n$&---&---\\
Connected graph &$\boldsymbol L$&$\boldsymbol n$&$\boldsymbol{EL/\lambda}$&$En/\lambda$\\
Using expansion &$\boldsymbol L$&$\Delta L/h$&$\boldsymbol{EL/\lambda}$&$EL/h$\\
Complete graph &$\boldsymbol L$&$\boldsymbol L$&$\boldsymbol{nL}$&$\boldsymbol{nL}$\\
Star &$\boldsymbol L$&$\boldsymbol n$&$\boldsymbol{nL}$&$\boldsymbol{nL}$\\
Bounded-degree expander &$\boldsymbol L$&$\boldsymbol L$&$\boldsymbol{nL}$&$\boldsymbol{nL}$\\
Bounded $\Delta\le Q+1$ &$\boldsymbol L$&$\boldsymbol D$&$\boldsymbol{nL}$&$\boldsymbol{nD}$\\
Path or cycle &$\boldsymbol L$&$\boldsymbol n$&$\boldsymbol{nL}$&$\boldsymbol{n^2}$\\
Bounded $\Delta>Q+1$ &$\boldsymbol L$&$\Phi$&$\boldsymbol{nL}$&$n\Phi$\\
$d$-dimensional grid &$\boldsymbol L$&$\boldsymbol{n^{1/d}}$&$\boldsymbol{nL}$&$\boldsymbol{n^{1+1/d}}$\\
\midrule
Complete tree, $2\le b\le Q$ &$\boldsymbol L$&$\boldsymbol L$&$\boldsymbol{nL}$&$\boldsymbol{nL}$\\
\quad fixed $b>Q$ &$\boldsymbol L$&$\Phi_b$&$\boldsymbol{nL}$&$n\Phi_b$\\
\bottomrule
\end{tabular*}
\endgroup

\smallskip
\begin{minipage}{\linewidth}\raggedright\footnotesize
Here $L=\log n$, $Q=q^2$, $E$ is the edge count, $\lambda$ the minimum cut, $\Delta$ is maximum degree, $h$ edge expansion and $D$ diameter. For $\Delta>Q+1$, $\Phi=n(D/n)^{\log_{\Delta-1}Q}$. For a complete $b$-ary tree set $\Phi_b=n(L/n)^{\log_b Q}$. Constants may depend on $q$ and the fixed degree, dimension or expansion bounds. Theorem~\ref{th:randdiam} gives the bounded-degree random-edge bounds, including the boundary $\Delta=Q+1$.
\end{minipage}
\end{table}

\begin{table}[!htbp]
\caption{\label{tab:orders}Sufficient counts for $k\ge2$ at fixed error.
The first four rows count blocks, sweeps or layers as indicated, and
brickwork on the line and the grids counts layers.
Random edges count gates and matchings count layers. Bold indicates
matching lower bounds (often with some restriction on the regime; see theorems for details).}
\centering
\begingroup\small
\setlength{\tabcolsep}{3.2pt}\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Architecture & Weak relative & Strong measurable & Strong relative\\
\midrule
Fixed circuit (blocks) &$\boldsymbol{k+\log n}$&$nk$&$nk$\\
\quad bounded-degree sweeps &$\boldsymbol{k+\log n}$&$2T_2+A$&$nk$\\
\quad 1D brickwork &$\boldsymbol{k+\log n}$&$n+A$&$\boldsymbol{nk/L_k}$\\
\quad $d$D grid, $d\ge2$ &$k+\log n$&$n^{1/d}+A$&$\boldsymbol{nk/L_k}$\\
\midrule
Uniform edges, connected &$\boldsymbol{mB}$&$2T_2+mA$&$\boldsymbol{mnk}$\\
\quad bounded degree &$\boldsymbol{nB}$&$2T_2+nA$&$\boldsymbol{n^2 k}$\\
Uniform pairs &$\boldsymbol{n(k+\log n)}$&$nA$&$\boldsymbol{n^2 k}$\\
Uniform maximum matchings &$k+\log n$&$A$&$\boldsymbol{nk/\log(1+\min\{n,k\})}$\\
\bottomrule
\end{tabular*}
\endgroup

\smallskip
\begin{minipage}{\linewidth}\raggedright\footnotesize
Here $L_k=\log(2k)$, $A=k L_k\log(2nk/\eps)$, $m=E/\lambda$ with
$\lambda$ the minimum cut, and $B=k\min\{L_k,n\}+L_k\log n$.
Take $0<\eps\le1/4$. The strong measurable two-query cost $T_2$ uses error $2^{-23}\eps/k^4$ for consecutive sweeps of the same graph, even in varying orders, and $\eps^4/(160000k^6)$ for uniform edges. Constants may depend on $q$ and the indicated fixed degree or dimension.
The path gives matching weak lower bounds for the first two rows and the two uniform-edge rows in the ranges discussed in Sec.~\ref{app:weaklower}. For qubits the 1D weak entry is due to Li~\cite{Li}. The last two weak entries use Theorem~\ref{th:fastmatch}.
\end{minipage}
\end{table}

\clearpage

\tableofcontents

\clearpage

\section{Preliminaries}\label{sec:framework}

We distinguish three choices in a design statement. Which pairs receive gates? Does the tester learn their locations? Which calls may the tester make to the same draw of the resulting unitary? Figure~\ref{fig:overview} illustrates the last choice.

\begin{figure}[!htbp]
\centering
\definecolor{figNavy}{HTML}{1B3A5C}
\definecolor{figTeal}{HTML}{1F6E7A}
\definecolor{figCoral}{HTML}{B83B3B}
\definecolor{figAmber}{HTML}{C67D1E}
\definecolor{figSlate}{HTML}{475569}
\definecolor{figMuted}{HTML}{94A3B8}
\definecolor{figBorder}{HTML}{CBD5E1}
\definecolor{figSoftNavy}{HTML}{EEF4F9}
\definecolor{figSoftTeal}{HTML}{E8F5F3}
\definecolor{figSoftCoral}{HTML}{FCEEEE}
\definecolor{figSoftAmber}{HTML}{FFF6E5}
\definecolor{figSoftGray}{HTML}{F8FAFC}
\begin{tikzpicture}[
  >=Stealth,
  font=\sffamily,
  paneltitle/.style={font=\sffamily\bfseries\small, text=figNavy, anchor=west},
  wire/.style={draw=figSlate, line width=0.8pt},
  ctrlwire/.style={draw=figNavy, line width=0.7pt, densely dotted},
  memwire/.style={draw=figSlate!80, line width=0.85pt, dashed},
  ubox/.style={draw=figTeal, fill=figSoftTeal, line width=0.85pt, rounded corners=2pt,
               minimum width=0.68cm, minimum height=0.42cm, font=\footnotesize\bfseries, text=figNavy},
  obox/.style={draw=figCoral, fill=figSoftCoral, line width=0.85pt, rounded corners=2pt,
               minimum width=0.76cm, minimum height=0.48cm, font=\scriptsize\bfseries, text=figCoral!90!black},
  mbox/.style={draw=figNavy, fill=figSoftNavy, line width=0.8pt, rounded corners=2pt,
               minimum width=0.52cm, minimum height=1.46cm, font=\scriptsize\bfseries, text=figNavy},
  prepbox/.style={draw=figSlate, fill=figSoftGray, line width=0.8pt, rounded corners=2.5pt,
                  font=\footnotesize\bfseries, text=figNavy},
  badge/.style={rounded corners=3pt, inner xsep=4.5pt, inner ysep=2.2pt, font=\scriptsize}
]

\node[paneltitle] at (0, 7.38) {(a) Operational query models};

\draw[draw=figTeal!55, fill=figSoftGray, rounded corners=6pt, line width=0.8pt]
  (0, 4.18) rectangle (7.18, 7.08);
\node[anchor=west, font=\sffamily\bfseries\footnotesize, text=figTeal]
  at (0.24, 6.79) {Weak (forward-only) $k$-copy test};

\foreach \y/\lbl in {6.20/1, 5.66/2, 4.92/k} {
  \draw[wire] (1.06, \y) -- (5.84, \y);
  \node[font=\scriptsize, text=figSlate] at (1.52, \y+0.17) {$\lbl$};
}
\node[font=\scriptsize, text=figSlate] at (2.15, 5.31) {$\vdots$};
\node[font=\scriptsize, text=figSlate] at (4.95, 5.31) {$\vdots$};

\node[prepbox, minimum width=0.66cm, minimum height=1.68cm] at (0.76, 5.56) {$\rho$};

\draw[draw=figTeal!70, fill=figSoftTeal!45, dashed, rounded corners=4pt, line width=0.75pt]
  (2.84, 4.62) rectangle (4.28, 6.50);
\node[ubox] at (3.56, 6.20) {$U$};
\node[ubox] at (3.56, 5.66) {$U$};
\node[ubox] at (3.56, 4.92) {$U$};
\node[font=\scriptsize, text=figTeal] at (3.56, 5.31) {$\vdots$};
\node[font=\scriptsize\bfseries, text=figTeal, fill=figSoftGray, inner sep=1.5pt]
  at (3.56, 6.50) {$U^{\otimes k}$};

\draw[draw=figSlate, fill=figSoftGray, line width=0.8pt, rounded corners=2.5pt]
  (5.82, 4.72) rectangle (6.84, 6.40);
\draw[draw=figNavy, line width=0.75pt] (6.04, 5.46) arc[start angle=160, end angle=20, radius=0.31cm];
\draw[draw=figCoral, line width=0.8pt, ->] (6.33, 5.42) -- (6.54, 5.78);
\node[font=\footnotesize\bfseries, text=figNavy] at (6.33, 5.06) {$\Pi$};

\node[badge, draw=figTeal!60, fill=figSoftTeal, text=figTeal!90!black, inner xsep=3.5pt]
  at (3.59, 4.42) {Single call $\cdot$ lightcone-blind; $O(\log n)$ on all graphs};

\draw[draw=figCoral!55, fill=figSoftGray, rounded corners=6pt, line width=0.8pt]
  (0, 0.14) rectangle (7.18, 3.90);
\node[anchor=west, font=\sffamily\bfseries\footnotesize, text=figCoral]
  at (0.24, 3.62) {Strong adaptive mixed-query comb};

\draw[wire]     (0.90, 2.86) -- (6.24, 2.86);
\draw[memwire]  (0.90, 2.04) -- (6.24, 2.04);

\node[font=\tiny\sffamily, text=figNavy, anchor=west]  at (0.98, 3.04) {sys $\mathsf{Q}$};
\node[font=\tiny\sffamily, text=figSlate, anchor=west] at (0.98, 1.86) {mem $\mathsf{M}$};

\node[prepbox, minimum width=0.58cm, minimum height=1.36cm] at (0.60, 2.45) {$\rho_0$};

\node[obox] (o1) at (1.92, 2.86) {$\mathcal{V}_{s_1}^{U}$};

\node[mbox, minimum height=1.36cm] (m1) at (2.82, 2.45) {$\mathcal{W}_1$};

\node[obox] (o2) at (3.72, 2.86) {$\mathcal{V}_{s_2}^{U}$};

\fill[figSoftGray] (4.22, 1.88) rectangle (4.58, 3.16);
\node[font=\footnotesize, text=figSlate] at (4.40, 2.45) {$\cdots$};

\node[mbox, minimum width=0.66cm, minimum height=1.36cm] (mk) at (4.94, 2.45) {$\mathcal{W}_{k-1}$};

\node[obox] (ok) at (5.84, 2.86) {$\mathcal{V}_{s_k}^{U}$};

\draw[draw=figSlate, fill=figSoftGray, line width=0.8pt, rounded corners=2.5pt]
  (6.34, 1.77) rectangle (6.98, 3.13);
\draw[draw=figNavy, line width=0.7pt] (6.45, 2.44) arc[start angle=160, end angle=20, radius=0.22cm];
\draw[draw=figCoral, line width=0.75pt, ->] (6.66, 2.41) -- (6.82, 2.70);
\node[font=\scriptsize\bfseries, text=figNavy] at (6.66, 2.04) {$\Pi$};

\node[font=\scriptsize, text=figNavy, fill=white, draw=figBorder, rounded corners=2.5pt,
      inner xsep=5pt, inner ysep=2.0pt]
  at (3.59, 1.24) {$\mathcal{V}_{s_j}^{U}(X) = U^{s_j} X (U^{s_j})^{\dagger}$, \quad $s_j \in \{1,\dagger,T,*\}$ \quad ($k$ sequential calls)};

\node[badge, draw=figCoral!60, fill=figSoftCoral, text=figCoral!90!black, inner xsep=3.5pt]
  at (3.59, 0.56) {Adaptive mixed queries $\cdot$ sees spreading \& reversal};

\node[paneltitle] at (8.05, 7.38) {(b) Depth landscape vs.\ graph branching};

\begin{axis}[
  at={(9.58cm, 0.92cm)},
  anchor=south west,
  width=6.12cm,
  height=6.15cm,
  xmin=0, xmax=10.6,
  ymin=0.22, ymax=3.62,
  axis lines=left,
  axis line style={draw=figNavy, line width=0.85pt, -Stealth},
  xlabel={Graph branching $\Delta - 1$},
  ylabel={Strong $k$-design depth},
  xlabel style={font=\sffamily\footnotesize\bfseries, text=figNavy, yshift=-3pt},
  ylabel style={font=\sffamily\footnotesize\bfseries, text=figNavy, yshift=3pt},
  xtick={0.8, 4.1, 6.7},
  xticklabels={$1$, $q^2$, $17$},
  ytick={0.85, 1.85, 2.95},
  yticklabels={$O(\log n)$, $\Theta(D)$, $e^{\Omega(\sqrt{\log n})}$},
  tick label style={font=\scriptsize, text=figSlate},
  x tick label style={yshift=-1pt},
  ymajorgrids=true,
  grid style={draw=figBorder!60, densely dotted},
  clip=true
]

  \fill[figSoftTeal!75] (axis cs:0, 0.22) rectangle (axis cs:4.1, 3.55);
  \fill[figSoftGray] (axis cs:4.1, 0.22) rectangle (axis cs:6.7, 3.55);
  \fill[figSoftCoral!85] (axis cs:6.7, 0.22) rectangle (axis cs:10.5, 3.55);

  \draw[draw=figTeal!80, dashed, line width=0.8pt] (axis cs:4.1, 0.22) -- (axis cs:4.1, 3.50);
  \draw[draw=figCoral!85, dashed, line width=0.9pt] (axis cs:6.7, 0.22) -- (axis cs:6.7, 3.50);

  \node[font=\sffamily\tiny\bfseries, text=figTeal, align=center]
    at (axis cs:2.05, 3.34) {Subcritical\\$\Delta - 1 \le q^2$};
  \node[font=\sffamily\tiny, text=figSlate, align=center]
    at (axis cs:5.40, 3.34) {Open\\gap};
  \node[font=\sffamily\tiny\bfseries, text=figCoral, align=center]
    at (axis cs:8.65, 3.34) {Erosion barrier\\($b \ge 17$ trees)};

  \addplot[draw=figNavy, line width=1.4pt, densely dashed]
    coordinates {(0.3, 0.85) (10.2, 0.85)};
  \node[font=\sffamily\scriptsize\bfseries, text=figNavy, fill=white, fill opacity=0.88,
        text opacity=1, inner sep=1.5pt, anchor=west]
    at (axis cs:0.45, 0.52) {Weak relative-CP (all graphs)};

  \addplot[draw=figTeal, line width=1.6pt]
    coordinates {(0.3, 1.77) (10.2, 1.77)};
  \addplot[only marks, mark=*, mark size=1.8pt, draw=figTeal, fill=white, line width=0.8pt]
    coordinates {(1.5, 1.77) (4.1, 1.77) (6.7, 1.77) (9.1, 1.77)};
  \node[font=\sffamily\scriptsize\bfseries, text=figTeal, fill=white, fill opacity=0.9,
        text opacity=1, inner sep=1.8pt, anchor=east]
    at (axis cs:10.25, 1.42) {Designed matching schedules};

  \addplot[draw=figCoral, line width=1.8pt]
    coordinates {(0.3, 1.93) (4.1, 1.93)};
  \addplot[draw=figCoral, line width=1.3pt, densely dotted]
    coordinates {(4.1, 1.93) (5.4, 2.12) (6.7, 2.90)};
  \addplot[draw=figCoral, line width=1.8pt]
    coordinates {(6.7, 2.90) (10.2, 2.90)};
  \addplot[only marks, mark=*, mark size=2.2pt, draw=figCoral, fill=figCoral]
    coordinates {(4.1, 1.93) (6.7, 2.90)};

  \node[font=\sffamily\scriptsize\bfseries, text=figCoral, fill=white, fill opacity=0.9,
        text opacity=1, inner sep=1.8pt, anchor=west]
    at (axis cs:0.45, 2.30) {Fixed periodic sweeps};
  \node[font=\sffamily\tiny\bfseries, text=figCoral, align=center]
    at (axis cs:8.65, 2.58) {super-poly.\\lower bound};

\end{axis}

\end{tikzpicture}
\caption{\textbf{Weak versus strong unitary designs and the depth landscape on graphs.}
(a) A parallel forward test and an adaptive mixed-query comb on the same draw, querying $U, U^\dagger, U^T$, and $U^*$ interleaved with arbitrary channels and quantum memory. The support measurement in Fig.~\ref{fig:tests} needs just two of these types.
(b)~\emph{Depth at fixed order and accuracy.} The depth $\Theta(D)$ for strong designs holds for periodic sweeps throughout $\Delta-1\le q^2$. Beyond this range the plot illustrates the lower bound on complete $b$-ary qubit trees with $b\ge17$. Expanders and cubic lattices still attain diameter depth there by Corollary~\ref{cor:graphs}. Designed schedules attain diameter depth on all bounded-degree graphs. Weak designs require $\Theta(\log n)$ depth for the sweeps shown.}
\label{fig:overview}
\end{figure}

\subsection{Circuit models and query ensembles}\label{sec:models}

Let $G = (V, \mathsf E)$ be a connected simple graph on $n \ge 2$ vertices (sites) with edge count $E = |\mathsf E|$, maximum degree $\Delta = \max_{v \in V} \deg_G(v)$, and graph diameter $D = \rG$.
Fix a local qudit dimension $q \ge 2$ and associate to each site a Hilbert space $\mathbb C^q$, so the system register is $\mathsf Q$ with Hilbert space $\reg = (\mathbb C^q)^{\otimes n}$ of dimension $q^n$, equipped with a fixed product computational basis $\{\ket{x} : x \in \{0,\dots,q-1\}^n\}$ with respect to which entrywise conjugation $U^*$ (also written $U^*$) and transposition $U^T$ are defined.
Every two-site gate acts on a pair $e = \{u,v\} \in \mathsf E$ as an independent draw from the normalized Haar measure $\mu_H$ (also written $\mu_H$) on $\U(q^2)$, tensored with the identity on $V \setminus e$.
All logarithms are natural unless a base is displayed, and we write $L_k := \log(2k)$ and $L := \log(2nk/\eps)$.

We analyze four circuit ensembles on $G$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Fixed periodic sweeps (brickwork).} Fix a proper edge coloring of $G$ with $\chi$ nonempty color classes (each a matching in $G$). A greedy coloring achieves $\chi\le2\Delta-1$. For bounded-degree families we take $\chi$ bounded in terms of $\Delta$ unless otherwise specified. A \emph{physical layer} applies independent $\mathrm{Haar}(\U(q^2))$ gates simultaneously on all edges of one matching, leaving unmatched sites idle. A \emph{sweep} applies the $\chi$ matchings once in a fixed cyclic order; a periodic brickwork circuit repeats this sweep (or its reverse). Depth counts physical layers.
\item \emph{Independent random-edge circuits.} Fix a probability distribution $w$ on the unordered (or ordered) distinct-site pairs of $V$ (typically $w = \Unif(\mathsf E)$). Given a gate count $T \ge 0$, draw a schedule $\mathbf e = (e_1, \dots, e_T) \sim w^{\otimes T}$ of $T$ independent edges and, conditioned on $\mathbf e$, apply independent $\mathrm{Haar}(\U(q^2))$ gates $U_1, \dots, U_T$ on $e_1, \dots, e_T$ to form $U = U_T \cdots U_1$. When isolating schedule-level effects without site-coverage artifacts (Theorem~\ref{th:quenched-annealed}), we also consider the \emph{single-site-initialized} circuit $U = U_T \cdots U_1 U_0$, where $U_0 = \bigotimes_{v \in V} u_v$ is a depth-$1$ layer of independent single-qudit $\mathrm{Haar}(\U(q))$ gates.
\item \emph{Designed matching schedules.} A predetermined sequence of matchings in $G$ (which may repeat gates inside local subgraphs before advancing and may depend on $G, k, \eps$), with independent $\mathrm{Haar}(\U(q^2))$ gates on every matched edge.
\item \emph{All-to-all random matchings.} On the complete graph $K_n$, each physical layer draws an independent uniform maximum matching (leaving one uniformly random site idle when $n$ is odd) and applies independent $\mathrm{Haar}(\U(q^2))$ gates on its edges.
\end{enumerate}

Figure~\ref{fig:architecture} compares the fixed sweep in model~(1) with the fresh matchings in model~(4). The former repeats the pairs, while both models resample the gates.

\begin{figure}[htbp]
\centering
\definecolor{wire}{HTML}{304454}
\definecolor{inkblue}{HTML}{235486}
\definecolor{inkteal}{HTML}{006D66}
\definecolor{inkred}{HTML}{993F30}
\definecolor{inkgold}{HTML}{A25C05}
\definecolor{inkpurple}{HTML}{654589}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 dot/.style={circle,fill=wire,inner sep=0pt,minimum size=3.7pt},
 bond/.style={line width=1.6pt,line cap=round},
 guide/.style={wire!30,line width=.38pt}]
\node[anchor=west] at (-1.20,1.58) {\textbf{(a)}\quad Brickwork on a square lattice};
\foreach \c/\clr in {0/inkblue,1/inkteal,2/inkred,3/inkpurple,4/inkblue}{
  \begin{scope}[shift={({3.16*\c},0)}]
  \foreach \i in {-1,0,1}{
    \draw[guide] (-.76,.76*\i)--(.76,.76*\i);
    \draw[guide] (.76*\i,-.76)--(.76*\i,.76);
    \ifnum\c=0 \draw[bond,\clr] (-.76,.76*\i)--(0,.76*\i);\fi
    \ifnum\c=4 \draw[bond,\clr] (-.76,.76*\i)--(0,.76*\i);\fi
    \ifnum\c=1 \draw[bond,\clr] (0,.76*\i)--(.76,.76*\i);\fi
    \ifnum\c=2 \draw[bond,\clr] (.76*\i,0)--(.76*\i,.76);\fi
    \ifnum\c=3 \draw[bond,\clr] (.76*\i,-.76)--(.76*\i,0);\fi
    \foreach \j in {-1,0,1}\node[dot] at (.76*\i,.76*\j){};
  }
  \end{scope}
}
\draw[decorate,decoration={brace,amplitude=4pt,mirror},wire] (-.85,-.95)--(10.33,-.95)
 node[midway,below=4pt]{One sweep};
\node at (12.64,-1.30) {Next sweep};
\node[anchor=west] at (-1.20,-1.98) {\textbf{(b)}\quad Independent uniform perfect matchings};
\foreach \c/\clr/\edges in {0/inkblue/{1/4,2/3,5/7,6/8},1/inkteal/{1/3,2/7,4/8,5/6},2/inkred/{1/7,2/5,3/4,6/8},3/inkpurple/{1/2,3/6,4/5,7/8},4/inkgold/{1/6,2/4,3/8,5/7}}{
 \begin{scope}[shift={({3.16*\c},-3.42)}]
 \foreach \i in {1,...,8}\coordinate (v\i) at ({112.5-45*\i}:.88);
 \foreach \i/\j in \edges \draw[bond,\clr] (v\i)--(v\j);
 \foreach \i in {1,...,8}\node[dot] at (v\i){};
 \node at (0,-1.28) {Layer \the\numexpr\c+1\relax};
 \end{scope}
}
\end{tikzpicture}
\caption{\label{fig:architecture}Two matching schedules. Each dot is a site and each colored edge carries a fresh two-site Haar gate.
\textbf{(a)} Four layers cover every edge of the $3\times3$ lattice once. The fifth layer starts the next sweep with the pairs of the first layer.
\textbf{(b)} On the complete graph we resample the pairs in each layer. The eight sites retain their order around the circle. Crossings of edges do not represent gates.}
\end{figure}

When the schedule is random, its disclosure changes the class of tests.
Let $\operatorname{Err}_2(S)$ denote the strong error of the gate-averaged circuit conditioned on a fixed schedule $S$ (so the distinguisher may know $S$ and tailor its test to $S$).
The \emph{quenched} error averages the distinguisher's advantage over the schedule,
\begin{equation}
 \eps_{\rm quench}(\nu_T) := \EE_{S \sim \nu_T}\big[\operatorname{Err}_2(S)\big],
 \label{eq:quench_def}
\end{equation}
whereas the \emph{annealed} error tests the schedule-averaged ensemble where $S$ is hidden from the distinguisher,
\begin{equation}
 \eps_{\rm ann}(\nu_T) := \sup_{\mathcal T} \frac{1}{2}\big\|\EE_{S \sim \nu_T}\EE_{U \mid S}[\mathcal T(U)] - \EE_{U \sim \mu_H}[\mathcal T(U)]\big\|_1.
 \label{eq:ann_def}
\end{equation}
Convexity of the trace norm gives $\eps_{\rm ann}(\nu_T)\le\eps_{\rm quench}(\nu_T)$. In Theorem~\ref{th:quenched-annealed} one error tends to zero while the other tends to one.

\subsection{Query models and approximation errors}\label{sec:error-notions}

We adopt the three-tier approximation framework of Refs.~\cite{SMLBH,PM}: \emph{additive error} (parallel queries), \emph{relative error} (multiplicative completely positive order), and \emph{measurable error} (adaptive mixed-query combs).
For an ensemble $\mathcal E$ on $\U(q^n)$ and integers $p,r \ge 0$ (using $(p,r)$ rather than $(p,q)$ since $q \ge 2$ denotes local qudit dimension), define the mixed tensor representation $R_{p,r}(U) := U^{\otimes p} \otimes U^{*,\otimes r}$ and its mixed moment channel
\[
 \Phi_{\mathcal E}^{(p,r)}(X)
 := \EE_{U \sim \mathcal E}\!\left[
  \bigl(U^{\otimes p} \otimes U^{*,\otimes r}\bigr)\, X\,
  \bigl(U^{\dagger,\otimes p} \otimes U^{T,\otimes r}\bigr)
 \right],
\]
with global Haar counterpart $\Phi_{\mu_H}^{(p,r)}$.
For forward-only moments ($r = 0$) we abbreviate $\Phi_{\mathcal E}^{(k)} := \Phi_{\mathcal E}^{(k,0)}$; for a fixed periodic sweep we write $\swe$ for one sweep of $\Phi^{(k)}$ and $E := \Phi_{\mu_H}^{(k)}$ when working in forward moment proofs.

\begin{definition}[Weak and strong additive error]\label{def:additive}
An ensemble $\mathcal E$ on $\U(q^n)$ is a \emph{weak $\eps_a$-approximate unitary $k$-design in additive error} if $\frac{1}{2}\|\Phi_{\mathcal E}^{(k,0)} - \Phi_{\mu_H}^{(k,0)}\|_\diamond \le \eps_a$, and a \emph{strong $\eps_a$-approximate unitary $k$-design in additive error} if its parallel mixed-moment error obeys $a_k^\to(\mathcal E) \le \eps_a$, where
\begin{equation}
 a_k^\to(\mathcal E) := \frac{1}{2}\max_{1 \le p+r \le k} \big\|\Phi_{\mathcal E}^{(p,r)} - \Phi_{\mu_H}^{(p,r)}\big\|_\diamond,
 \qquad
 b(\mathcal E) := \frac{1}{2}\big\|\Phi_{\mathcal E}^{(1,1)} - \Phi_{\mu_H}^{(1,1)}\big\|_\diamond.
 \label{eq:parallel_err}
\end{equation}
\end{definition}
Additive error controls single-round parallel queries (allowing arbitrary entanglement with a reference register). By Helstrom's theorem, the factor $\frac{1}{2}$ matches the optimal distinguishing bias; the full diamond norm used in Ref.~\cite{PM} is twice \eqref{eq:parallel_err}.

\begin{definition}[Weak and strong relative error]\label{def:relative}
An ensemble $\mathcal E$ on $\U(q^n)$ is a \emph{weak $\eps_r$-approximate unitary $k$-design in relative error} if its forward moment channel satisfies
\begin{equation}
 (1-\eps_r)\,\Phi_{\mu_H}^{(k,0)} \;\preceq_{\mathrm{CP}}\; \Phi_{\mathcal E}^{(k,0)} \;\preceq_{\mathrm{CP}}\; (1+\eps_r)\,\Phi_{\mu_H}^{(k,0)},
 \label{eq:cp}
\end{equation}
where $\Psi \preceq_{\mathrm{CP}} \Phi$ (also written $\Psi \preceq_{\mathrm{CP}} \Phi$) means that $\Phi - \Psi$ is completely positive.
A \emph{strong $\eps_r$-approximate unitary $k$-design in relative error} places the probability of every outcome of any adaptive $k$-query mixed-query experiment (as defined below) between $1-\eps_r$ and $1+\eps_r$ times its Haar value, including outcomes of zero Haar probability (in particular implying $(1-\eps_r)\Phi_{\mu_H}^{(p,r)} \preceq_{\mathrm{CP}} \Phi_{\mathcal E}^{(p,r)} \preceq_{\mathrm{CP}} (1+\eps_r)\Phi_{\mu_H}^{(p,r)}$ for all $p+r \le k$).
\end{definition}
For a fixed word over $\{U, U^T\}$, purifying the tester and resolving the final measurement into rank-one effects shows that each outcome probability is a sum of squares of linear functionals of $U^{\otimes k}$, and transposing a slot only exchanges input and output indices; hence \eqref{eq:cp} gives the same multiplicative comparison for adaptive forward experiments and for words over $\{U, U^T\}$ (and by conjugation over $\{U^*, U^\dagger\}$). Mixing the two families requires a partial transpose of the Choi matrix, which need not preserve positivity; the dimension cost of a general conversion is given in Theorem~\ref{th:weakstrongrelative}.

To capture adaptive mixed-query experiments without the $\Omega(n)$ depth obstruction of strong relative error~\cite{SMLBH}, we use the quantum comb formalism~\cite{gut,Gutoski,PM}.
Fix a query word $\boldsymbol s = (s_1,\dots,s_k) \in \{1,\dagger,T,*\}^k$, and write $\mathcal V_{s_j}^U(X) := U^{s_j} X (U^{s_j})^\dagger$ for the corresponding unitary channel acting on the system register $\mathsf Q$.
A $k$-slot adaptive quantum comb $\mathcal W$ prepares an initial state $\rho_0$ on $\mathsf Q \otimes \mathsf M$ (with arbitrary finite-dimensional memory register $\mathsf M$) and interleaves the $k$ calls to $\mathcal V_{s_j}^U \otimes \id_{\mathsf M}$ with arbitrary quantum channels $\mathcal W_1,\dots,\mathcal W_{k+1}$ on $\mathsf Q \otimes \mathsf M$, producing the output state
\[
 \rho_{\mathcal W,\boldsymbol s}^U
 := \mathcal W_{k+1} \circ (\mathcal V_{s_k}^U \otimes \id_{\mathsf M}) \circ \mathcal W_k \circ \cdots \circ (\mathcal V_{s_1}^U \otimes \id_{\mathsf M}) \circ \mathcal W_1(\rho_0).
\]

\begin{definition}[Strong unitary $k$-design in measurable error]\label{def:measurable}
An ensemble $\mathcal E$ on $\U(q^n)$ is a \emph{strong $\eps_m$-approximate unitary $k$-design in measurable error} if
\begin{equation}
 \operatorname{Err}_k(\mathcal E)
 := \frac{1}{2}\operatorname{Err}_k^{\rm full}(\mathcal E)
 := \frac{1}{2}\sup_{\boldsymbol s, \mathcal W}
 \big\|\EE_{U \sim \mathcal E}[\rho_{\mathcal W,\boldsymbol s}^U] - \EE_{U \sim \mu_H}[\rho_{\mathcal W,\boldsymbol s}^U]\big\|_1
 \le \eps_m,
 \label{eq:measurable_err}
\end{equation}
where the supremum ranges over all query words $\boldsymbol s \in \{1,\dagger,T,*\}^k$ and all finite-memory $k$-slot combs $\mathcal W$.
\end{definition}
As in Ref.~\cite{PM}, $\operatorname{Err}_k^{\rm full}$ denotes the full trace norm and $\operatorname{Err}_k = \frac{1}{2}\operatorname{Err}_k^{\rm full}$ the operationally normalized distinguishing bias; all explicit constants in this paper are stated in the distinguishing-bias convention $\operatorname{Err}_k$.
At $k=2$, we write $\operatorname{Err}_2^{\rm mix}(\mathcal E)$ and $\operatorname{Err}_2^{\rm same}(\mathcal E)$ when restricting to mixed words (one query in $\{U,U^T\}$ and one in $\{U^\dagger,U^*\}$) and same-type words, respectively, and we denote by $T_k(\eps)$ the least circuit depth achieving $\operatorname{Err}_k \le \eps$.
Note that $b(\mathcal E) \le a_2^\to(\mathcal E) \le \operatorname{Err}_2(\mathcal E)$.
When time counts complete periods, blocks, or single gates we specify that unit explicitly.

\begin{remark}[Coherently controlled queries and phase randomization]\label{rem:ctrl-remark}
Definition~\ref{def:measurable} fixes the query word $\boldsymbol s$ before the interaction, matching the standard notion of strong unitary designs in Refs.~\cite{SMLBH,PM,FGHD}.
For ensembles invariant under a random global phase $U \mapsto e^{\ii\phi} U$---which holds automatically for every non-empty circuit containing at least one independent $\mathrm{Haar}(\U(q^2))$ gate---our two-factor cascade lift (Theorem~\ref{th:cascade}) upgrades strong measurable-error guarantees with no depth overhead to coherently controlled queries to the direct-sum oracle $\mathcal O(U) = I \oplus U \oplus U^* \oplus U^T \oplus U^\dagger$ (allowing superposed query orientations and an idle branch).
Without global-phase invariance, uncontrolled and controlled strong security separate.
We establish both this separation and the phase-decontrolling equivalence in Appendix~\ref{app:controlled-equiv}.
\end{remark}

\subsection{Relation to previous results}\label{sec:related}

\paragraph{Forward moments on a graph.}
Brand\~ao, Harrow and Horodecki~\cite{BHH} related the convergence of local moments on a line to the gap of a frustration-free Hamiltonian. For random edges, Mittal and Hunter-Jones~\cite[Theorems~4--5]{MHJ} compared the Hamiltonians of different graphs. Belkin et al.~\cite[Theorem~12]{Belkin} treated nonperiodic architectures by counting connected blocks, with an additive-error estimate depending on the average block length. In Theorem~\ref{th:weakall} we bound relative error by the number of such blocks. Their lengths can vary arbitrarily. This distinction matters, for instance, if a block contains many gates on one side of a sparse cut.

\paragraph{Logarithmic depth.}
Schuster, Haferkamp and Huang~\cite[Theorem~1 and Corollary~1]{SHH} and LaRacuente and Leditzky~\cite{ll} obtained shallow designs by composing local designs on overlapping regions. A question raised in these works is whether ordinary brickwork retains logarithmic depth when the intervening gates are present. For structured circuits, Liu and Helsen~\cite[Theorem~1]{LH} achieved near-optimal 1D weak relative-error depth with $O(nk\log k)$ $T$ gates, while Cui et al.~\cite[Theorem~6]{Cui} (using extra workspace qubits) and Du, Cheng and Ma~\cite[Theorem~1]{DCM} (without extra qubits) broke the logarithmic barrier for weak designs using structured non-Haar gates. LaRacuente~\cite[Theorems~13 and 15]{LR} used relative entropy decay to obtain additive estimates for sequential circuits and periodic layers. For relative error at order two, Thabet et al.~\cite[Theorem~1]{Thabet} treated the open qudit line and Cho et al.~\cite{CGJLO} treated the qubit square lattice and graphs of polynomial growth. Li~\cite[Theorems~1--2]{Li} obtained optimal order dependence for qubit brickwork on a line and for independent uniform pairs (whereas correlated non-Haar clustered-star circuits improve on unstructured scaling at high orders $k\ge n^\gamma$~\cite[Theorem~1]{LHL}). We use the partition method of Ref.~\cite{Li} in Sec.~\ref{app:weakall}, where the edge order can change from sweep to sweep and the matching edges within one layer are sampled without replacement.

\paragraph{Which experiment is controlled?}
Dalzell, Hunter-Jones and Brand\~ao~\cite[Theorem~4 and Conjecture~1]{DHB} obtained a general collision lower bound and asked when connectivity gives a matching upper bound. Heinrich et al.~\cite[Theorem~1]{HHRH} showed that for locally invariant circuits, anticoncentration implies a relative \emph{state} two-design from a product input. The weak \emph{unitary} comparison in~\eqref{eq:cp} ranges over inputs entangled with a reference. Section~\ref{sec:weak-two} identifies the collision experiment inside this larger family and proves its depth scaling for sweeps and fresh matchings. The individual matrix-entry bound in Corollary~\ref{cor:monomial} also addresses the binary-tree example of Harrow and Mehraban~\cite[Sec.~1.5, Question~4]{HM}.

\paragraph{Strong designs.}
Building on strong pseudorandom unitaries with inverse-query security introduced by Ma and Huang~\cite{MH}, Schuster et al.~\cite[Definition~7 and Theorem~1]{SMLBH} considered adaptive operations between calls of prescribed types. Their output trace norm is twice our distinguishing bias. Their Proposition~3 already gives a linear-depth obstruction for strong relative error with local Haar gates on qubits. Folkertsma et al.~\cite[Theorem~22]{FGHD} constructed ancilla-free strong designs in diameter depth on qubit grids at fixed order and accuracy, and Du, Cheng and Ma~\cite[Theorem~2]{DCM} obtained exact designs in $\tilde O(k)n^{1/d}$ and $\tilde O(k)\log n$ depth via classical reweighting. Here every bounded-color sweep on the open grid has diameter-depth scaling in every local dimension. Parella-Dilm\'e et al.~\cite{PM} used Pauli mixing under random perfect matchings as an ingredient in an optimal-depth construction. Theorem~\ref{th:other} uses independent uniform maximum matchings throughout, including when one site must be idle. Its strong bound allows coherent choice of the query type.

\paragraph{Inputs to the proofs.}
Baer and Haah~\cite[Theorem~1.3]{BH} and Dong and Fan~\cite[Theorem~1.1]{DF} give order-independent spectral estimates on qubit paths. We specify the extension to general $q$ in Appendix~\ref{sec:allq}. The passage from parallel to adaptive tests uses the two-factor construction of Ref.~\cite{cascade} and the characterization of quantum strategies in Refs.~\cite{gut,Gutoski}. The point of the two-sided estimate in Sec.~\ref{adaptive} is quantitative. Cancellation of the terms linear in the two errors allows the initial two-query accuracy in~\eqref{main} to be proportional to $\eps$.

\subsection{How the proofs fit together}\label{sec:pillars}

\paragraph{Two classical processes.}\label{sec:pillar-voter}
The two-copy swap at each site has eigenvalues $+1,-1$. A Haar gate resamples two such signs conditional on their product. This yields the forward comparison. To study $U\otimes U^*$, vectorize an operator and record the sites where its basis string is traceless. A gate leaves empty support empty and redistributes nonempty support uniformly among nonidentity two-site basis strings, giving the classical Pauli-support Markov chain of operator spreading~\cite[Secs.~II.A and III.A]{NVH}. Reading these updates backwards gives the biased voter process in Sec.~\ref{sec:support}.

\paragraph{Higher moments.}\label{sec:pillar-harmonic}
One ordinary and one conjugate copy can form an invariant Bell vector. After we remove invariant pairs, a two-query estimate bounds the local Bell probabilities. Sections~\ref{harm}--\ref{align} then compare all mixed sectors with Haar at once.

\paragraph{Adaptive tests.}\label{sec:pillar-lift}
Write $U=XY$. The left and right intervals are independent, and one can analyze $Y$ and $X^\dagger$ starting from opposite ends of the circuit. Their parallel estimates yield an adaptive comparison by Theorem~\ref{th:cascade}. Theorem~\ref{th:sandwich} gives a second argument for prescribed words when the available estimates apply only in chronological order.

\paragraph{Local spectral estimates.}\label{sec:pillar-gap}
The gap on a path controls both the entropy loss of the mixed sectors and the forward moment estimates. We give two proofs of the logarithmic weak bound. Random partitions give the general block theorem in Sec.~\ref{app:weakall}. The interval decomposition in Appendix~\ref{sec:weakproof} gives a separate estimate for periodic sweeps and also applies to the union of three fresh matchings. Figure~\ref{fig:roadmap} shows where these arguments enter.

\begin{figure}[t]
\centering
\definecolor{figNavy}{HTML}{1B3A5C}
\definecolor{figTeal}{HTML}{1F6E7A}
\definecolor{figCoral}{HTML}{B83B3B}
\definecolor{figAmber}{HTML}{C67D1E}
\definecolor{figSlate}{HTML}{475569}
\definecolor{figBorder}{HTML}{CBD5E1}
\definecolor{figSoftNavy}{HTML}{EEF4F9}
\definecolor{figSoftTeal}{HTML}{E8F5F3}
\definecolor{figSoftCoral}{HTML}{FCEEEE}
\definecolor{figSoftAmber}{HTML}{FFF6E5}
\definecolor{figSoftGray}{HTML}{F8FAFC}
\begin{tikzpicture}[
  >=Stealth,
  font=\sffamily,
  cardshadow/.style={drop shadow={shadow xshift=0.8pt, shadow yshift=-1.2pt, opacity=0.14, fill=figNavy}},
  pillarcard/.style={rounded corners=6pt, line width=0.85pt, cardshadow},
  pill/.style={rounded corners=7pt, draw=figBorder, fill=white, line width=0.6pt,
               font=\sffamily\itshape\scriptsize, text=figSlate, inner xsep=7pt, inner ysep=2pt},
  conn/.style={draw=figSlate!75, line width=1.0pt, -Stealth}
]

\draw[draw=figAmber!70, top color=figSoftAmber!65, bottom color=figSoftAmber!30,
      rounded corners=9pt, line width=1.0pt, cardshadow]
  (0, 7.65) rectangle (15.60, 12.60);
\node[font=\sffamily\bfseries\normalsize, text=figNavy]
  at (7.80, 12.26) {Ingredients of the proofs};

\draw[draw=figTeal, top color=white, bottom color=figSoftTeal!85, pillarcard]
  (0.32, 10.05) rectangle (7.64, 11.88);
\begin{scope}[shift={(0.56, 10.34)}]
  \draw[draw=figTeal!35, fill=white, rounded corners=4pt, line width=0.6pt]
    (0,0) rectangle (1.30, 1.24);
  \draw[draw=figSlate, line width=0.8pt] (0.32, 0.88) -- (0.98, 0.62) -- (0.32, 0.36);
  \draw[draw=figTeal, line width=0.85pt, ->] (0.44, 0.90) to[bend left=18] (0.86, 0.74);
  \draw[draw=figCoral, line width=0.85pt, ->] (0.86, 0.50) to[bend left=18] (0.44, 0.34);
  \fill[figNavy] (0.32, 0.88) circle (3.0pt);
  \fill[figTeal] (0.98, 0.62) circle (3.0pt);
  \draw[draw=figSlate, fill=white, line width=0.8pt] (0.32, 0.36) circle (3.0pt);
  \node[font=\tiny\bfseries, text=figTeal] at (0.72, 1.07) {$p$};
  \node[font=\tiny\bfseries, text=figCoral] at (0.78, 0.18) {$1{-}p$};
\end{scope}
\node[anchor=north west, text width=5.45cm, align=left] at (2.00, 11.76) {\raggedright
  {\footnotesize\bfseries\color{figTeal} Support and the voter process}\\[2pt]
  {\scriptsize\color{figNavy} Pauli support evolution $\leftrightarrow$ backwards biased voter ($p = \frac{q^2}{q^2+1}$); full activation controls $2$-copy diamond error $b(\nu)$.}
};

\draw[draw=figNavy, top color=white, bottom color=figSoftNavy!85, pillarcard]
  (7.96, 10.05) rectangle (15.28, 11.88);
\begin{scope}[shift={(8.20, 10.34)}]
  \draw[draw=figNavy!35, fill=white, rounded corners=4pt, line width=0.6pt]
    (0,0) rectangle (1.30, 1.24);
  \foreach \x in {0.30, 0.65, 1.00} {
    \draw[draw=figNavy, line width=0.7pt] (\x, 0.34) -- (\x, 0.92);
    \fill[figNavy] (\x, 0.92) circle (2.1pt);
    \fill[figCoral] (\x, 0.34) circle (2.1pt);
  }
  \draw[draw=figTeal, line width=0.9pt] (0.30, 0.63) to[bend left=42] (0.65, 0.63);
  \draw[draw=figTeal, line width=0.9pt] (0.65, 0.63) to[bend right=42] (1.00, 0.63);
  \node[font=\tiny\bfseries, text=figNavy] at (0.65, 1.10) {$U^{\otimes r}\!\otimes\!U^{*,\otimes s}$};
  \node[font=\tiny, text=figTeal] at (0.65, 0.14) {Bell pairs};
\end{scope}
\node[anchor=north west, text width=5.45cm, align=left] at (9.64, 11.76) {\raggedright
  {\footnotesize\bfseries\color{figNavy} Harmonic tensors and Bell pairs}\\[2pt]
  {\scriptsize\color{figNavy} Mixed moments $U^{\otimes r}\!\otimes\!U^{*,\otimes s}$ decompose via the harmonic filtration; Bell-pair transport drives coupled voter entropy decay.}
};

\draw[draw=figAmber, top color=white, bottom color=figSoftAmber!90, pillarcard]
  (0.32, 7.95) rectangle (7.64, 9.78);
\begin{scope}[shift={(0.56, 8.24)}]
  \draw[draw=figAmber!45, fill=white, rounded corners=4pt, line width=0.6pt]
    (0,0) rectangle (1.30, 1.24);
  \draw[draw=figSlate, line width=0.7pt] (0.10, 0.78) -- (1.20, 0.78);
  \draw[draw=figSlate, line width=0.7pt] (0.10, 0.46) -- (1.20, 0.46);
  \draw[draw=figTeal, fill=figSoftTeal, rounded corners=1.5pt, line width=0.7pt]
    (0.20, 0.34) rectangle (0.54, 0.90);
  \node[font=\tiny\bfseries, text=figNavy] at (0.37, 0.62) {$Y$};
  \draw[draw=figCoral, fill=figSoftCoral, rounded corners=1.5pt, line width=0.7pt]
    (0.60, 0.34) rectangle (0.94, 0.90);
  \node[font=\tiny\bfseries, text=figCoral] at (0.77, 0.62) {$X$};
  \draw[draw=figAmber, fill=figSoftAmber, line width=0.7pt] (1.09, 0.62) circle (3.5pt);
  \node[font=\tiny\bfseries, text=figAmber!90!black] at (0.65, 1.08) {$e^{i\phi} X Y$};
  \node[font=\tiny, text=figSlate] at (0.65, 0.14) {2 seeds};
\end{scope}
\node[anchor=north west, text width=5.45cm, align=left] at (2.00, 9.66) {\raggedright
  {\footnotesize\bfseries\color{figAmber!90!black} Adaptive comparisons}\\[2pt]
  {\scriptsize\color{figNavy} One-sided peeling ($k{-}1$ seeds, no reversal) and $U = e^{i\phi}XY$ two-sided quadratic cancellation ($2$ seeds, coherent $\mathcal{O}(U)$).}
};

\draw[draw=figSlate, top color=white, bottom color=figSoftGray, pillarcard]
  (7.96, 7.95) rectangle (15.28, 9.78);
\begin{scope}[shift={(8.20, 8.24)}]
  \draw[draw=figSlate!40, fill=white, rounded corners=4pt, line width=0.6pt]
    (0,0) rectangle (1.30, 1.24);
  \draw[draw=figSlate, line width=0.75pt] (0.16, 0.62) -- (1.14, 0.62);
  \foreach \x in {0.20, 0.425, 0.65, 0.875, 1.10} {
    \fill[figNavy] (\x, 0.62) circle (1.9pt);
  }
  \draw[draw=figTeal, line width=1.1pt, rounded corners=1.5pt] (0.16, 0.78) -- (0.16, 0.88) -- (0.72, 0.88) -- (0.72, 0.78);
  \draw[draw=figCoral, line width=1.1pt, rounded corners=1.5pt] (0.56, 0.46) -- (0.56, 0.36) -- (1.14, 0.36) -- (1.14, 0.46);
  \node[font=\tiny\bfseries, text=figNavy] at (0.65, 1.07) {$\gamma_q = \Omega(1)$};
  \node[font=\tiny, text=figSlate] at (0.65, 0.16) {intervals};
\end{scope}
\node[anchor=north west, text width=5.45cm, align=left] at (9.64, 9.66) {\raggedright
  {\footnotesize\bfseries\color{figSlate} Path gap and overlapping blocks}\\[2pt]
  {\scriptsize\color{figNavy} Uniform-in-$q$ spectral gap on local paths combined with overlapping interval projections yields relative-CP weak designs.}
};

\draw[conn] (3.98, 7.65) -- (3.98, 6.42);
\draw[conn] (11.62, 7.65) -- (11.62, 6.42);
\node[pill] at (3.98, 7.12) {From spreading to adaptive tests};
\node[pill] at (11.62, 7.12) {From local mixing to relative error};

\draw[draw=figNavy!35, fill=figSoftGray!80, dashed, rounded corners=9pt, line width=0.8pt]
  (0, 3.92) rectangle (15.60, 6.55);
\node[font=\sffamily\bfseries\scriptsize, text=figSlate, fill=figSoftGray!80, inner sep=3pt]
  at (7.80, 6.55) {Higher moments and adaptive queries};

\draw[draw=figAmber, top color=white, bottom color=figSoftAmber!80, pillarcard]
  (0.32, 4.16) rectangle (7.64, 6.26);
\begin{scope}[shift={(0.58, 4.58)}]
  \draw[draw=figAmber!45, fill=white, rounded corners=4pt, line width=0.6pt]
    (0,0) rectangle (1.16, 1.24);
  \node[font=\footnotesize\bfseries, text=figTeal] at (0.30, 0.90) {$2$};
  \draw[draw=figAmber, line width=1.1pt, ->] (0.45, 0.90) -- (0.79, 0.90);
  \node[font=\footnotesize\bfseries, text=figCoral] at (0.94, 0.90) {$k$};
  \draw[draw=figNavy, fill=figSoftNavy, rounded corners=2pt, line width=0.65pt]
    (0.16, 0.22) rectangle (1.00, 0.58);
  \node[font=\tiny\bfseries, text=figNavy] at (0.58, 0.40) {$\mathcal{O}(U)$};
\end{scope}
\node[anchor=north west, text width=5.52cm, align=left] at (1.90, 6.14) {\raggedright
  {\small\bfseries\color{figNavy} $2$-designs $\Longrightarrow$ strong $k$-designs}\\[3pt]
  {\scriptsize\color{figNavy}
\(\bullet\)~\textbf{Cascade} (Theorems~\ref{th:k-from-2}, \ref{th:cascade}). Two seeds at \(z\propto\eps/k^4\) allow coherent queries.\\[2.5pt]
  \(\bullet\)~\textbf{Sandwich} (Theorem~\ref{th:sandwich}) with \(k-1\) seeds in forward circuit order.}
};

\draw[draw=figTeal, top color=white, bottom color=figSoftTeal!80, pillarcard]
  (7.96, 4.16) rectangle (15.28, 6.26);
\begin{scope}[shift={(8.22, 4.58)}]
  \draw[draw=figTeal!45, fill=white, rounded corners=4pt, line width=0.6pt]
    (0,0) rectangle (1.16, 1.24);
  \draw[draw=figSlate, line width=0.6pt, ->] (0.16, 0.22) -- (1.02, 0.22);
  \draw[draw=figSlate, line width=0.6pt, ->] (0.16, 0.22) -- (0.16, 1.06);
  \draw[draw=figTeal, line width=1.2pt] (0.20, 0.30) .. controls (0.38, 0.72) and (0.68, 0.86) .. (1.00, 0.92);
  \node[font=\tiny\bfseries, text=figTeal] at (0.66, 0.48) {$\log n$};
\end{scope}
\node[anchor=north west, text width=5.52cm, align=left] at (9.54, 6.14) {\raggedright
  {\small\bfseries\color{figNavy} Universal weak $k$-designs}\\[3pt]
  {\scriptsize\color{figNavy}
\(\bullet\)~\textbf{Relative CP order} for fixed sweeps and fresh all-to-all matchings.\\[2.5pt]
  \(\bullet\)~\(\Theta(\log(n/\eps))\) layers for fixed \(q,k\) (Corollary~\ref{cor:sharp}).}
};

\draw[draw=figSlate!65, line width=0.95pt] (3.98, 3.92) -- (3.98, 3.68);
\draw[draw=figSlate!65, line width=0.95pt] (11.62, 3.92) -- (11.62, 3.68);
\draw[draw=figSlate!65, line width=0.95pt] (2.48, 3.68) -- (13.12, 3.68);
\draw[conn] (2.48, 3.68) -- (2.48, 3.04);
\draw[conn] (7.80, 3.68) -- (7.80, 3.04);
\draw[conn] (13.12, 3.68) -- (13.12, 3.04);
\node[pill] at (2.48, 3.36) {periodic colorings};
\node[pill] at (7.80, 3.36) {i.i.d.\ random edges};
\node[pill] at (13.12, 3.36) {chosen matchings};

\node[font=\sffamily\bfseries\scriptsize, text=figSlate]
  at (7.80, -0.58) {Applications to graph families};

\draw[draw=figCoral, top color=white, bottom color=figSoftCoral!75, pillarcard]
  (0, -0.26) rectangle (4.96, 2.98);
\begin{scope}[shift={(0.20, 2.22)}]
  \draw[draw=figCoral!40, fill=white, rounded corners=3pt, line width=0.55pt]
    (0,0) rectangle (0.76, 0.56);
  \foreach \y in {0.12, 0.28, 0.44} { \draw[draw=figSlate!70, line width=0.5pt] (0.06,\y) -- (0.70,\y); }
  \draw[draw=figNavy, fill=figSoftNavy, line width=0.5pt] (0.14,0.08) rectangle (0.32,0.32);
  \draw[draw=figCoral, fill=figSoftCoral, line width=0.5pt] (0.42,0.24) rectangle (0.60,0.48);
\end{scope}
\node[anchor=west, font=\sffamily\bfseries\footnotesize, text=figCoral!90!black]
  at (1.06, 2.62) {Fixed Periodic Sweeps};
\node[anchor=west, font=\sffamily\scriptsize, text=figSlate]
  at (1.06, 2.32) {Sec.~\ref{sec:main}};
\node[anchor=north west, text width=4.55cm, align=left, font=\scriptsize, text=figNavy]
  at (0.18, 2.10) {\raggedright
  $\bullet$~\textbf{Grids and expanders} have strong depth $\Theta(D)$ at fixed order.\\[3pt]
  $\bullet$~\textbf{Erosion barrier}: qubit trees ($b\ge 17$) need $\exp(\Omega(\sqrt{\log n}))$.\\[3pt]
  $\bullet$~\textbf{Weak error}: $O(\log n)$ sweeps.
};

\draw[draw=figTeal, top color=white, bottom color=figSoftTeal!75, pillarcard]
  (5.32, -0.26) rectangle (10.28, 2.98);
\begin{scope}[shift={(5.52, 2.22)}]
  \draw[draw=figTeal!40, fill=white, rounded corners=3pt, line width=0.55pt]
    (0,0) rectangle (0.76, 0.56);
  \foreach \ang in {0, 60, 120, 180, 240, 300} {
    \draw[draw=figTeal, line width=0.6pt] (0.38, 0.28) -- ++(\ang:0.20cm);
    \fill[figNavy] ($(0.38,0.28)+(\ang:0.20cm)$) circle (1.2pt);
  }
  \fill[figCoral] (0.38, 0.28) circle (1.8pt);
\end{scope}
\node[anchor=west, font=\sffamily\bfseries\footnotesize, text=figTeal!90!black]
  at (6.38, 2.62) {Random-Edge Circuits};
\node[anchor=west, font=\sffamily\scriptsize, text=figSlate]
  at (6.38, 2.32) {Sec.~\ref{sec:random-edges}};
\node[anchor=north west, text width=4.55cm, align=left, font=\scriptsize, text=figNavy]
  at (5.50, 2.10) {\raggedright
  $\bullet$~\textbf{Star $S_n$}: $O(n\log n)$ random gates, $\Omega(n)$ fixed sweeps.\\[3pt]
  $\bullet$~\textbf{Caterpillar $G_{L,d}$}: $\Theta(EL\ln d)$ voter slowdown.\\[3pt]
  $\bullet$~\textbf{Clique + leaves $G_m$}: quenched--annealed gap ($5/8<c<1$, $q=2$).
};

\draw[draw=figNavy, top color=white, bottom color=figSoftNavy!80, pillarcard]
  (10.64, -0.26) rectangle (15.60, 2.98);
\begin{scope}[shift={(10.84, 2.22)}]
  \draw[draw=figNavy!40, fill=white, rounded corners=3pt, line width=0.55pt]
    (0,0) rectangle (0.76, 0.56);
  \foreach \ang in {30, 90, 150, 210, 270, 330} {
    \fill[figNavy] ($(0.38,0.28)+(\ang:0.19cm)$) circle (1.3pt);
  }
  \draw[draw=figTeal, line width=0.8pt] ($(0.38,0.28)+(30:0.19cm)$) -- ($(0.38,0.28)+(210:0.19cm)$);
  \draw[draw=figAmber, line width=0.8pt] ($(0.38,0.28)+(90:0.19cm)$) -- ($(0.38,0.28)+(330:0.19cm)$);
  \draw[draw=figCoral, line width=0.8pt] ($(0.38,0.28)+(150:0.19cm)$) -- ($(0.38,0.28)+(270:0.19cm)$);
\end{scope}
\node[anchor=west, font=\sffamily\bfseries\footnotesize, text=figNavy]
  at (11.70, 2.62) {Designed \& All-to-All};
\node[anchor=west, font=\sffamily\scriptsize, text=figSlate]
  at (11.70, 2.32) {Sec.~\ref{sec:designed}};
\node[anchor=north west, text width=4.55cm, align=left, font=\scriptsize, text=figNavy]
  at (10.82, 2.10) {\raggedright
\(\bullet\)~\textbf{Chosen schedules} on bounded-degree graphs achieve \(O(D+kL)\).\\[3pt]
  \(\bullet\)~\textbf{Fresh matchings} on \(K_n\) give strong depth \(O(A)\) and weak depth \(O(k+\log n)\) at fixed error.
};

\end{tikzpicture}
\caption{\textbf{How the bounds depend on one another.}
The upper panels summarize the ingredients in Section~\ref{sec:pillars}. The middle panels describe the lift from two queries to $k$ queries and the weak relative-error bound. The lower panels specialize these estimates to periodic sweeps, independent random edges and matching schedules. The weak bound for random matchings also uses the three-layer estimate in Appendix~\ref{sec:weakmatch}.}
\label{fig:roadmap}
\end{figure}

\section{Weak two-designs and anticoncentration}\label{sec:weak-two}

Two identical computational-basis outcomes are a single event on two copies. To see which other events matter, measure instead the local swaps of the copies. Each gate preserves the product of the two signs it touches. A connected sequence of gates removes local sign constraints even when an operator cannot yet travel between distant sites. We first prove the estimate for general connected blocks, then study the collision event and the tests giving matching lower bounds.

\subsection{A bound from connectivity}\label{sec:two-apps}

Write $Q=q^2$ and let $n,q\ge2$. A run is a consecutive list of gates. We allow independent random runs, with arbitrary dependence among the edges of a single run. Conditional on the list, the gates are independent two-site Haar draws. We call a run a block if its edges connect all sites. A sweep uses each edge of a specified connected graph once, in any order. The order can change between sweeps.

\begin{theorem}[Connectivity]\label{th:two-run}
Suppose each of $R$ independent runs crosses each given nontrivial cut with probability at least $c>0$. For two queries of the same type the additive bias is at most
\[
 (n-1)\left(1-\frac{(q-1)^2 c}{2(q^2+1)}\right)^R .
\]
If for every $j$ disjoint nonempty sets with proper union the probability that a run crosses none of their boundaries is at most $(1-c)^j$, then $R\ge C_q c^{-1}\log(n/\eps)$ gives weak relative error at most $\eps$. Extra independent runs are harmless.
\end{theorem}

For a block take $c=1$. For a uniform random edge take $c=\lambda/(2E)$, since any edge is counted at most twice among disjoint boundaries. This proves the weak upper bounds in Table~\ref{tab:two}. For independent maximum matchings the direct bound is Theorem~\ref{th:fastmatch}.

\subsection{Signs, clusters and independent runs}
\begin{proof}[Proof of Theorem~\ref{th:two-run}]
Write $\Pi_x$ for the simultaneous eigenspace projector of the site swaps on two copies, with signs $x\in\{\pm1\}^n$. The one-site weights are $(1\pm q^{-1})/2$. Let $\pi_s$ be this product measure conditioned on total sign $s$. A gate resamples the two signs conditional on their product, by the symmetric and antisymmetric decomposition on the edge. Write $P_S$ for the sign kernel of a list $S$. The transition rule holds even on an incomplete list if we only ask for the measured signs of an initial sign eigenstate.

Fix an output string $y$ with product $s$.
Start with singleton clusters labelled by $y_i$. For clusters partitioning the sites, with signs $t_A$ of product $s$, set
\[
 g_X(x)=\prod_A(1+t_A\prod_{i\in A}x_i).
\]
Keep the labels of empty clusters. Going backwards across an edge between distinct clusters $A,B$, merge them with product sign with probability $a_0=(q-1)^2/(q^2+1)$, or move either endpoint to the other cluster, keeping both signs, with probability $q/(q^2+1)$ each. Internal edges do nothing. Expanding the factors gives $P_e g_X=\mathbb E g_{X'}$ since either sign averages to $[q/(q^2+1)](1+x_ix_j)$. Hence $2^n P_S(x,y)=\mathbb E g_{X_{\rm end}}(x)$.
Here the labels carried by distinct clusters, including empty ones, are products over disjoint nonempty groups of the original labels. For a fixed history of choices, $2^{-n}g_{X_{\rm end}}(x)$ is therefore a probability law on $y$ for each $x$. Its support has the parity of $x$.

Let $r$ be the number of nonempty clusters minus one. When $r=0$ the last law depends on $x$ only through its parity. Since the choices are independent of $y$, comparison with an initial $x$ drawn from $\pi_s$ gives
\[
 \max_{\prod x_i=s}d_{\rm TV}(P_S(x,\cdot),\pi_s)\le\Pr(r_{\rm end}>0\mid S).
\]
On a covering list the Choi matrix has coefficients $P_S(x,y)/\Tr\Pi_y$ on $\Pi_y\otimes\Pi_x^T$, by absorbing local twirls into first and last incident gates. Each normalized projector has both partial traces $I/N$. Thus row variation in one of the two orientations bounds the bias of any prescribed same-type word, by the trace argument below in the proof of Theorem~\ref{th:influence}. The orientation depends only on the word. Conjugating both letters conjugates the representation. On an incomplete list an untouched singleton persists and the right side is one.

Contract the initial clusters of a run. Let $d$ be the number of vertices of this contracted graph minus the number of connected components after adding the run edges. At least $d$ decisions are made between different clusters, since at every stage the current partition refines the coarsening obtained by adding the edges so far. The first $d$ decisions give at least $\mathrm{Bin}(d,a_0)$ decreases of $r$ in stochastic order. For $r>0$ the expected number of nonisolated vertices is at least $c(r+1)$ and $d$ is at least half that number. This gives $\mathbb E r'\le(1-ca_0/2)r$ for the next run boundary. Iteration in either orientation proves the first assertion.

\paragraph{Relative error.}
Put $H(X)=\mathbb E_{\pi_s}g_X$. Stationarity gives $\mathbb E H(X')=H(X)$. Tilt each transition by $H(X')/H(X)$ and omit zero-weight states. Writing $\widetilde{\mathbb E}$ for this law and using $H(X_0)=2^n\pi_s(y)$, we get
\[
 \frac{P_S(x,y)}{\pi_s(y)}
 =\widetilde{\mathbb E}\frac{g_{X_{\rm end}}(x)}{H(X_{\rm end})}
 \quad\text{if }\prod_i x_i=s.
\]
Each moved function is pointwise at most twice the merged function. Thus the tilted merge probability is at least $a=(q-1)^2/(q+1)^2$. The tilt is conditional on the schedule, and the transition uses only the current state and gate. Fresh runs therefore retain their original law in this backwards exploration.
At $r=0$ the density $g_X/H(X)$ is one. Otherwise it is at most $[2q/(q-1)]^{r+1}\le16^r$, since every cluster has its prescribed sign with probability at least $(q-1)/(2q)$ before conditioning on parity.

\paragraph{Factorial moments.}
Let $U_0$ count nonisolated clusters among any $r$ of the $r+1$ initial clusters. Since $d\ge\lceil U_0/2\rceil$, for $j\ge1$ we have
\[
 \widetilde{\mathbb E}\binom{r'}j
 \le\mathbb E\binom{r-\mathrm{Bin}(U_0,a/2)}j
 \le\binom rj(1-ca/2)^j.
\]
For the first inequality discard excess trials, pair the $U_0$ clusters and replace one trial of parameter $a$ per pair by two independent trials of parameter $a/2$. This increases the expectation of the convex function $l\mapsto\binom{r-l}j$ on the integers, by $a^2/4$ times its nonnegative second difference. Thin a leftover trial. For the second inequality the survival probability of each specified set of $j$ clusters, conditional on which are isolated, is
$\prod_{i=1}^j(1-a/2+(a/2){\bf1}_{i\ {\rm isolated}})$. Expand and use the joint cut hypothesis on every term.
Iteration and the binomial theorem give, for $z\ge1$,
\[
 \widetilde{\mathbb E} z^{r_{\rm end}}
 \le (1+(z-1)e^{-caR/2})^{n-1}.
\]
Insert independent one-site Haar gates before the circuit. They are absorbed on all touched sites, and the sign formula now holds on every schedule. On each untouched site the identity channel is CP-dominated by $q^4$ times its two-copy twirl. Its Choi matrix has norm $q^2$ and is supported on the twirl support, on which the latter has eigenvalues at least $q^{-2}$. The number of untouched sites is at most $2r_{\rm end}$. Comparing the averaged Choi coefficients with Haar therefore gives upper ratio at most $\widetilde{\mathbb E}(16q^8)^{r_{\rm end}}$. For the lower bound retain only the term $r_{\rm end}=0$, which occurs exclusively on covering schedules. The ratio is at least $1-\widetilde{\Pr}(r_{\rm end}>0)$. Both estimates suffice for the stated run count. For a uniform random edge, the union of the $j$ boundaries has size at least $j\lambda/2$, and $1-jc\le(1-c)^j$.
\end{proof}

\paragraph{A converse for repeated run laws.}
Take $c_*$ maximal in the joint cut condition for one run. If $R$ independent copies obey the upper relative comparison with factor $1+\eps$, then $Rc_*\ge(1-\eps)/2$. Indeed, complete a disjoint family of $j$ sets by adding its nonempty complement. Start in a sign sector with negative product on every part and test for the same property. Haar passes with probability at most $2^{-j}$. To see this, write $t_i=q^{-|A_i|}$ for the $j+1$ parts. The probability is $2^{-j}\prod_i(1-t_i)/(1+(-1)^{j+1}\prod_i t_i)\le2^{-j}$. No crossing in any run forces success. For a maximizing family for the failure probability per set this implies $(1-c_*)^{Rj}\le(1+\eps)2^{-j}$, which gives the claim.

\subsection{The collision experiment}\label{sec:consequences}

For a fixed schedule $S$ touching all sites, let $+$ denote the all-positive sign string. A pure product input on two copies lies entirely in this sector. The collision effect is supported there as well, since every vector $\ket{xx}$ is symmetric at each site. Conditional on the signs the output is maximally mixed in the sector, so the same factor multiplies the circuit and Haar probabilities. Hence
\begin{equation}\label{eq:collision-sign}
 \frac{Z_S(0^n)}{Z_{\mu_H}}=\frac{P_S(+,+)}{\pi_+(+)}.
\end{equation}
This equality explains both the connection and the scope of the comparison. The collision experiment reads one entry. A relative unitary two-design controls every input and output sign, including the negative-parity sector. Theorem~\ref{th:two-run} achieves that uniformity by tilting separately for each output.

\paragraph{What can be compared at the same accuracy?}
Let $T_{\rm AC}(\eps)$ be the first time $Z(0^n)\le(1+\eps)Z_{\mu_H}$ and $T_{\rm rel}(\eps)$ the weak relative two-design time. The collision event gives $T_{\rm AC}\le T_{\rm rel}$ directly. If every $\ell$ consecutive layers connect the graph, or if each step is an independent uniform edge, respectively, the finite bounds of Appendix~\ref{sec:finite} give
\[
 T_{\rm rel}(\eps)\le
 \begin{cases}
 \displaystyle \ell\left\lceil\frac{2\log(n/\eps)}
 {\log((q+1)^2/(4q))}\right\rceil &\text{layers},\\[5pt]
 \displaystyle \left\lceil 20(E/\lambda)\log(16qn^2/\eps)\right\rceil &\text{gates}.
 \end{cases}
\]
The following comparison gives an additive delay for a specified family of inputs. Here $d$ counts antisymmetric sites, independently of any geometric dimension.

\begin{prop}[From collisions to tests on a restricted input space]\label{prop:ac-restricted}
Let $n,q\ge2$, $0<\eps\le1$, and $0\le d\le n$. Restrict the input of the
two-copy channel in~\eqref{eq:cp} to the direct sum of the sign spaces
$\Pi_x$ with at most $d$ negative signs. Allow an arbitrary reference
and arbitrary output effects. Write $T_d(\eps)$ for the first time this
comparison holds. If every $\ell$ consecutive layers connect the sites,
then
\[
 T_{\rm AC}(\eps)\le T_d(\eps)
 \le T_{\rm AC}(\eps)+O_q((d+1)\ell).
\]
The same bounds hold in gates for independent uniform edges of a connected
graph, with $\ell=E/\lambda$. In particular the offset is uniform in
$n,\eps$ for two copies of any pure product input. The unrestricted
comparison would require control independent of $d$.
\end{prop}

\begin{proof}[Proof sketch]
The collision test on $0^n$ supplies the lower bound. Extending the positive swap expansion of Heinrich et al.~\cite[Theorem~1]{HHRH}, write $C_S = Z_S(0^n)/Z_{\mu_H}$ and $A_S = P_S(+,+)/\pi_+(+)$. Inserting independent single-site Haar gates at the input changes the collision probability by $2/(q+1)$ on each of the $u$ untouched sites while leaving touched sites unchanged, giving $C_S = h^u A_S$ with $h = (q+1)/2$.

Next, expand the centered swap-sign transition kernel in the centered characters $f_D^s = \chi_D - \EE_{\pi_s}\chi_D$ (which obey $|\EE_{\pi_s}\chi_D| \le \eta = 2q/(q^2+1)$ for nonempty proper $D$). A gate crossing $D$ maps $f_D^s$ to $\frac{\eta}{2}(f_{D\setminus\{i\}}^s + f_{D\cup\{j\}}^s)$, yielding a nonnegative chronological propagation matrix $L_S$ in which every surviving term at $x=y=+$ is at least $(1-\eta)$ times its coefficient. On the restricted input space $\pi_+(+)/\pi_s(x) \le ((q+1)/(q-1))^d$, so appending a fresh suffix $B'$ whose row sums $\EE L_{B'}$ are at most $\gamma$ cuts the sign-chain (and hence diagonal Choi-matrix) error to $K_d \gamma (A_S - 1)$ with $K_d = ((q+1)/(q-1))^{d+2}$. Every connected block forces at least one crossing per surviving path ($\gamma = \eta^R$), which immediately gives the layer bound with $R = \ceil{\log K_d / \log(1/\eta)}$.

For $t$ fresh uniform random edges, $\gamma = \exp(-(1-\eta)t\lambda/E)$ and each $j$-subset of the $u$ untouched sites survives with probability at most $p^j$ ($p = \exp(-t\lambda/(2E))$). Removing the initial single-site Haar gates perturbs the Choi matrix by at most $z^J - 1$ ($z = q^4$) on the $J$ still-untouched sites, and convexity bounds $\EE[z^J - 1 \mid S] \le \kappa(h^u - 1)$. Combining both errors yields at most $K_d \max(\gamma,\kappa)(C_S - 1)$, so $t = O_q((d+1)E/\lambda)$ suffices. The complete proof is given in Appendix~\ref{app:proof-prop:ac-restricted}.
\end{proof}

We now specialize to bounded-color sweeps on a bounded-degree graph and to fresh maximum matchings on $K_n$.

\begin{corollary}[Collision probability]\label{cor:collision}
Let $\ket{\psi}$ be any fixed pure input and let $s$ count two-site gates in either architecture. For a measurement in the computational basis put
\[
 Z_s(\psi)=\EE_U\sum_x|\langle x|U|\psi\rangle|^4,
 \qquad Z_{\mu_H}=\frac{2}{q^n+1}.
\]
There is a constant $C$ independent of $n$ and $\psi$ such that, for $s_0=Cn\log(2n)$,
\begin{equation}
 \left|\frac{Z_s(\psi)}{Z_{\mu_H}}-1\right|
 \le \tfrac12\exp\!\left(-\frac{s-s_0}{Cn}\right)
 \qquad(s\ge s_0).
 \label{eq:ac}
\end{equation}
For the input $\ket{0^n}$, the minimum size and depth for $Z_s\le2Z_{\mu_H}$ are $\Theta(n\log n)$ gates and $\Theta(\log n)$ layers, respectively.
\end{corollary}
\begin{proof}
The collision event is the positive effect $\sum_x\ket{xx}\bra{xx}$ on two copies. Its Haar probability follows by averaging the input over the symmetric subspace. Apply relative CP order at $k=2$.
A sweep or matching uses $O(n)$ gates, so $s\ge Cn\log(n/\eps)$ gives relative error at most $\eps$ after enlarging $C$ to absorb rounding. A partial final step preserves CP order by composition and Haar invariance. Within each matching we use any ordering determined by the current matching alone, so the final prefix is independent of the preceding full steps.
Setting $\eps=n\exp[-s/(Cn)]$ proves~\eqref{eq:ac}.
The estimate also holds for an independently sampled pure input after averaging.

For the product input, Dalzell, Hunter-Jones and Brand\~ao~\cite[Theorem~4, Eqs.~(10)--(12)]{DHB} give
$s\ge n\log n/[2\log(q^2+1)]-O_q(n)$ when $Z_s\le2Z_{\mu_H}$.
Their initial one-site gates are absorbed at each first incident gate. At an untouched site the collision probability here is one, at least as large as after randomization. Thus their lower estimate applies conditionally on the schedule and survives averaging. There are at most $n/2$ gates per layer. Equation~\eqref{eq:weaksharp} gives the upper depth bound.
\end{proof}

Equation~\eqref{eq:ac} gives the onset and exponential tail in Conjecture~1 of Dalzell, Hunter-Jones and Brand\~ao~\cite{DHB} for these two families. Their Theorem~4 gives a general lower bound for product inputs. A full sweep crosses every nontrivial cut. In a fresh maximum matching, a specified vertex on the smaller side has probability at least $1/2$ of being matched across the cut, also for odd $n$. The upper bound here uses the particular structure of these two ensembles.

\subsection{Individual matrix entries}

For both architectures in~\eqref{eq:weaksharp}, let $t$ count full sweeps or fresh matching layers, respectively. Define
\[
 B_{\rm w}=k\log(2k)\log\!\left(1+\frac{n}{\log(2k)}\right)+\log(1/\eps).
\]
In each case $\nu_t$ denotes the law after $t$ steps.

\begin{corollary}[Individual matrix-entry moments]\label{cor:monomial}
If $t\ge C B_{\rm w}$, then for every product $M$ of $k$ matrix entries of $U$ and $k$ entries of $U^*$,
\begin{equation}
 \big|\EE_{\nu_t}M(U)-\EE_{\mu_H}M(U)\big|\le\eps q^{-nk}.
 \label{eq:monomial}
\end{equation}
Here $C$ depends on $q$ and, for fixed sweeps, the degree and color bounds.
\end{corollary}
\begin{proof}
The two expectations are entries of the unnormalized Choi matrices of the forward moment channels. Their difference in modulus is bounded by the operator norm of the Choi difference. Apply~\eqref{eq:choi} with the estimates of Appendix~\ref{sec:finish} for sweeps, or~\eqref{eq:weakmatch} for matchings. Further independent steps preserve the bound, since the corresponding map on the output leg is unital and completely positive.
\end{proof}

In particular the monomial criterion of Harrow and Mehraban~\cite[Definition~1]{HM} holds on a complete binary tree in $O_{q,k}(\log(n/\eps))$ layers for bounded-color sweeps. A single edge separates two subtrees of comparable total size, yet the linear-depth obstruction suggested in their Question~4 does not arise for these moments. The same tree has maximum degree three, so Corollary~\ref{cor:graphs} also gives logarithmic strong depth at fixed order and accuracy.

\subsection{Two copies require logarithmic depth}

When the matching schedule is hidden, the tester cannot select output sites
according to their light cones. Instead we measure every site and use the
light cones only to bound the variance conditional on the schedule.

\begin{lemma}[Two forward queries with a hidden schedule]\label{lem:swaplower}
Let $\nu$ be the law of a circuit of $t$ matching layers on $n\ge2$
qudits of local dimension $q\ge2$. The schedule may be fixed or sampled
independently of the fresh two-site Haar gates. Prepare two copies of
$U\ket{0^n}$ with the same $U$, write $\omega_\nu$ for the averaged
two-copy state, and measure the local swaps with outcomes $X_v\in\{-1,1\}$.
Put $b_t=(1-1/q)(q^2+1)^{-t}$. Then
\[
 \norm{\omega_\nu-\omega_{\mu_H}}_1
 \ge 2\left(1-\frac{4\cdot4^t+8}{n b_t^2}\right).
\]
For $k\ge2$, relative CP error at most $0<\eps\le1$ requires
\begin{equation}
 n b_t^2\le 4\cdot4^t+16,
 \qquad
 n\le \frac{20}{(1-1/q)^2}\,[4(q^2+1)^2]^t .
 \label{eq:weaklog}
\end{equation}
For $n\ge3$, every site $v$ also satisfies
\begin{equation}
 \Pr_\nu(X_v=1)-\Pr_{\mu_H}(X_v=1)
 \ \ge\ \frac{(q-1)^2}{2(q^2-q+1)}
       \left(\frac{q}{q^2+1}\right)^{2t}.
 \label{eq:purprecision}
\end{equation}
The right-hand side lower bounds both the weak relative CP error and the
strong distinguishing bias, even for two forward calls.
\end{lemma}

\begin{proof}[Proof sketch]
The argument splits into three parts: a single-site purity lower bound, a schedule-independent concentration test, and an accuracy-dependent backward swap expansion.

First, condition on any schedule $S$ and let $F_A$ be the swap operator on $A \subseteq V$ ($F_i = F_{\{i\}}$). Using the two-site swap identity $E_{\{i,j\}}(F_i) = a(I + F_i F_j)$ with $a = q/(q^2+1)$~\cite[Eq.~(2)]{HSZ} together with $\Tr\rho_{ij}^2 \ge \Tr\rho_i^2 / q$, each gate contracts the purity excess $\Tr\rho_i^2 - 1/q$ by at most $1/(q^2+1)$ while idle layers preserve it, yielding $\EE[X_v \mid S] \ge 1/q + b_t$ at every site $v$.

Second, test whether the empirical average $\bar X = n^{-1}\sum_v X_v$ exceeds $1/q + b_t/2$. Because each backward light cone of depth $t$ contains at most $2^t$ input sites, at most $4^t$ output cones intersect any given cone; disjoint cones are independent conditional on $S$, so $\Var(\bar X \mid S) \le 4^t/n$. Chebyshev's inequality bounds the rejection probability under $\nu$ by $4\cdot 4^t/(n b_t^2)$ uniformly in $S$ (hence after averaging over the hidden schedule), while under Haar measure $\omega_{\mu_H} \le 2I/N^2$ bounds acceptance by $8/(n b_t^2)$, yielding~\eqref{eq:weaklog}.

Third, to capture the $\eps$-dependence, pull $F_v$ backwards through the gates: a crossing edge replaces $F_A$ by $a F_{A\setminus e} + a F_{A\cup e}$ with nonnegative coefficients. Tracking a single surviving path whose support stays of size $1$ or $2$ after every layer gives weight at least $a^{2t}$. Since every nonempty proper subset obeys $\Tr(F_A\omega_{\mu_H}) \le q/(q^2-q+1) < 1$, all terms contribute nonnegatively to the signal over Haar, and the tracked term alone gives~\eqref{eq:purprecision}. The complete proof is given in Appendix~\ref{app:proof-lem:swaplower}.
\end{proof}

\noindent\emph{Depth consequences.}
For qubits, \eqref{eq:weaklog} gives $n\le80\cdot100^t$, and
\eqref{eq:purprecision} gives bias at least $(4/25)^t/6$.
Thus $n/\eps\le480\cdot625^t$ for weak designs on $n\ge3$ qubits.
For every fixed $q\ge2$ and $n\ge3$, the same two estimates give
$\Omega_q(\log(n/\eps))$ layers for relative CP error $0<\eps\le1$.
The full trace-norm bound and~\eqref{eq:purprecision} give the same depth
lower bound for strong bias $0<\eps\le1/2$. Indeed, depth zero outputs
$\ket{0^n}$ with certainty on that input, whereas Haar gives probability
$q^{-n}$ for this outcome. This excludes depth zero in both stated
ranges and absorbs the additive constants. For $n=2$, a single gate on
the two sites is already exactly Haar, so the accuracy lower bound requires
$n\ge3$.

For $n\ge3$ and fixed $k\ge2$, Theorem~\ref{th:main} consequently gives weak depth
$\Theta_{q,\Delta,k}(\log(n/\eps))$ for bounded-degree periodic sweeps
with a bounded number of colors. For strong designs, the diametral path
test of Section~\ref{sec:main} and~\eqref{eq:purprecision} together require
$\Omega_q(D+\log(1/\eps))$ layers on every connected graph when
$n\ge3$ and $0<\eps\le1/2$.

\subsection{Lower bounds from the graph}
All tests below already use two queries, so the necessary inequalities hold at every order $k\ge2$.

\begin{prop}[Cut lower bounds for weak additive error]\label{prop:two-cuts}
Let $n\ge3$, $0<\eps\le1/4$. For weak additive error $\eps$ after $T$ independent uniform random edges, every nontrivial cut of size $b>0$ forces $T\ge(E/(4b))\log(1/\eps)$. If $r$ disjoint nonempty proper sets have boundary sizes at most $b$, then
\[
 T\ge\frac{E}{4b}(\log r-9).
\]
In particular one can take $r$ vertices of degree at most $b$.
\end{prop}
\begin{proof}
Measure the commuting site swaps and write $\chi_A(x)=\prod_{i\in A}x_i$. Across the boundary of $A$ the conditional expectation of $\chi_A$ is the sum of the characters obtained by adding or deleting the corresponding endpoint, each with coefficient $u=q/(q^2+1)$. Other gates preserve it. Compare the all-positive input and a sign input of positive total parity but $\chi_A=-1$. All initial character differences are nonnegative and remain so. For Haar the laws coincide. The difference of means is at least $2(1-b/E)^T$ by retaining the event of no crossing, and at most $4\eps$ by the error assumption. Apply this first to a minimum cut, of size at most $2E/n$, and use $-\log(1-x)\le2x$ for $0\le x\le2/3$ and $\log(1/(2\eps))\ge\frac12\log(1/\eps)$. This proves the first assertion for all cuts, including those larger than $2E/3$.

For the second assertion take the all-positive input and let $X=\sum_i\chi_{A_i}$, with Haar mean $H_0$. Under Haar the signs have product law conditioned on positive parity. Thus $\operatorname{Var}_{\rm H}X\le2r$ by conditioning the squared deviation from the unconditioned mean. The individual Haar means are $(q^{-|A_i|}+q^{-|A_i^c|})/(1+q^{-n})\le2q/(q^2+1)\le4/5$. For any fixed list the character expansion has nonnegative coefficients and the all-positive input maximizes every character. The Haar law is stationary. Therefore if $M$ of the sets are uncrossed the conditional mean of $X$ is at least $H_0+M/5$.

For completeness the conditional variance is at most $10r$ for every list. Expose successive sign updates and use the Doob martingale for $X$. To compute the conditional expectation after a gate, propagate the final characters backwards through the subsequent gates. At a crossing choose either endpoint uniformly to supply membership of both endpoints and multiply the weight by $2u$. Use the same choice for every set. The sets stay disjoint, and the construction represents the character expansion by averaging. At the gate being exposed, let $a$ be the expected sum of the current weights of the sets it crosses. Only these terms can vary, so the range of the conditional expectation has length at most $2a$. Disjointness gives $a\le2$. The conditional variance contribution is at most $a^2\le2a$. In the backwards construction the expected total weight decreases by $(1-2u)a$ at this gate. Summing proves the variance bound.

The event $X\ge H_0+4\sqrt r$ has Haar probability at most $1/8$ and conditional probability at least $1-10/36$ if $M\ge50\sqrt r$, by Chebyshev. Thus $\Pr(M\ge50\sqrt r)\le7/8$. Write $p_i$ for the boundary probability and $p_{ij}$ for the probability of hitting both boundaries. The covariance of two distinct no-hit indicators is at most $T p_{ij}(1-p_i)^{T-1}$, by subtracting their product and bounding the difference of powers. Since $\sum_{j\ne i}p_{ij}\le p_i$ and $Tp_i(1-p_i)^{T-1}\le1$, we have $\operatorname{Var}M\le2r$. Consequently $\mathbb E M\le60\sqrt r$.

It suffices to consider $\log r>9$. By convexity $\mathbb E M\ge r(1-\bar p)^T$, where $\bar p$ is the average boundary probability, at most $\min(b/E,2/r)$. Taking logarithms gives the claim.
\end{proof}

\paragraph{Fixed sweeps.}
The same conditional variance estimate gives a convenient way to see the logarithmic worst case even for complete-graph sweeps. Follow a singleton character backwards through one sweep. It can move from site $a$ to $w$ in two crossings, adding $w$ at edge $aw$ and deleting $a$ at edge $ac$ with a spare site $c$. The coefficient retained is $u^2$. Take disjoint triples $(a_i,w_i,b_i)$ and one common spare $c$, covering all but at most two sites. In backwards order transfer all $a_i$ to $w_i$, all $w_i$ to $b_i$, then all $b_i$ to $a_i$, each transfer using the two consecutive edges just described. All reserved edges are distinct. Place every other edge in a gap when neither endpoint belongs to the current singleton collection. Such a gap exists because at the three stages the current sets of sites are disjoint and an edge has only two endpoints. Each initial singleton thus returns to itself with coefficient at least $u^6$ per sweep. After $R$ repetitions its mean exceeds the Haar mean by at least $u^{6R}/5$, by nonnegativity of the character expansion. For $r$ triples, comparison of the two variances as above forces $ru^{6R}=O(\sqrt r)$ at error at most $1/4$. This proves the claimed $\Omega_q(\log n)$ lower bound. On a star the same argument works for each leaf except the last in backwards order. Add the center at the leaf's gate, then drop it at the next gate, retaining $u^2$ per sweep.

For bounded degree one may simply use a proper coloring of bounded size and the logarithmic weak depth lower bound. Here is a direct variant. For an initial singleton and each layer of a backwards list of matchings, require the set to stay nonempty and proper. A singleton at a crossing is enlarged to a pair. From a pair, if just one crossing occurs shrink to a singleton, and if two occur delete one endpoint and add one. Other layers preserve the character. Thus for $n\ge3$ some character on one or two sites persists with coefficient at least $u^{2t}$ after $t$ layers. Apply the same mean and variance bounds to all $n$ final singletons. This proves the fixed weak lower bounds in the table. For random edges Proposition~\ref{prop:two-cuts} applies to bounded-degree graphs, stars and complete graphs, giving respectively $\Omega(n\log n)$, $(n-1)(\log(n-1)-9)/4$ and $n(\log n-9)/8$. More generally the minimum-cut dependence is attained when polynomially many disjoint regions have boundary comparable to $\lambda$.

\section{Strong two-designs and operator spreading}\label{sec:architectures}\label{app:spread}

One forward and one conjugate call turn an operator into a state whose support can be measured. We first relate this experiment to the best possible adaptive two-query test. We then bound the time to spread using either paths or the sizes of matchings across cuts. Throughout this section $Q=q^2$, $p=Q/(Q+1)$ and $N=q^n$.

\begin{theorem}[Influence]\label{th:influence}
For a traceless local operator $O_u$ at $u$ of normalized Hilbert--Schmidt norm one, let $I_{uv}$ be the expected squared norm of the component of $U^\dagger O_u U$ with traceless factor at $v$. Put $I_{\rm H}=(1-Q^{-1})/(1-Q^{-n})$. For one query of each type, in any prescribed order, the optimal additive bias satisfies
\[
 \max_{u,v}(I_{\rm H}-I_{uv})\ \le\ \operatorname{Err}_2^{\rm mix}
 \ \le\ \frac{Q+1}{Q-1}\sum_{u,v}(I_{\rm H}-I_{uv}).
\]
Here the types are $\{U,U^T\}$ and $\{U^*,U^\dagger\}$. The summands need not be positive.
\end{theorem}

The two lower bounds use different information from two calls to the same draw (Figure~\ref{fig:tests}). The support test uses a conjugate call to probe the lightcone. The swap test uses only forward calls and applies even when the schedule is hidden.

\begin{figure}[htbp]
\centering
\definecolor{wire}{HTML}{304454}
\definecolor{inkblue}{HTML}{235486}
\definecolor{inkteal}{HTML}{006D66}
\definecolor{inkred}{HTML}{993F30}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 reg/.style={line width=.6pt,wire},
 box/.style={draw=inkblue,fill=inkblue!5,minimum height=.56cm,minimum width=1.1cm,rounded corners=1.5pt},
 test/.style={draw=inkteal,fill=inkteal!5,minimum height=1.63cm,minimum width=1.7cm,rounded corners=1.5pt,align=center},
 output/.style={-{Latex[length=1.6mm]},wire,thin}]
\foreach \x/\title in {0/{\textbf{(a)}\quad Operator support},8.25/{\textbf{(b)}\quad Single-qubit purities}}{
 \begin{scope}[shift={(\x,0)}]
 \node[anchor=west] at (-.3,1.02) {\title};
 \foreach \y in {0,-1}\draw[reg] (1.45,\y)--(4.0,\y);
 \node[box] at (2.65,0) {$U$};
 \end{scope}
}
\node[test,draw=inkred,fill=inkred!5] at (.7,-.5) {$2^{-n/2}$\\[-2pt]$\ang{Z_v}$};
\node[box] at (2.65,-1) {$\overline U$};
\node[test] at (4.72,-.5) {Bell basis\\on each\\pair};
\draw[output] (5.58,-.5)--(6.10,-.5) node[right] {$S$};
\begin{scope}[shift={(8.25,0)}]
 \foreach \y in {0,-1}\node[anchor=east] at (1.53,\y) {$\ket{0^n}$};
 \node[box] at (2.65,-1) {$U$};
 \node[test] at (4.72,-.5) {Swap on\\each pair};
 \draw[output] (5.58,-.5)--(6.02,-.5) node[right] {$\bar X$};
\end{scope}
\end{tikzpicture}
\caption{\label{fig:tests}Two tests of a single circuit draw, shown for qubits. Each wire carries an $n$-qubit register.
\textbf{(a)} Apply $Z$ at $v$ to one half of a product of Bell pairs. The two calls produce the normalized vectorization of $UZ_vU^\dagger$. The Bell outcomes identify its sampled Pauli support $S$.
\textbf{(b)} Two forward calls prepare copies of $U\ket{0^n}$. Each local swap has conditional mean $\Tr\rho_v^2$, where $\rho_v$ is the one-site marginal. The mean $\bar X$ of the signs estimates the average purity.}
\end{figure}

\subsection{The support chain and its backwards process}\label{sec:support}
Vectorize operators using the Hilbert--Schmidt inner product. The action of $U\otimes U^*$ becomes $X\mapsto UXU^\dagger$. The one-site operator space splits into the identity line (bit 0) and its traceless complement (bit 1) of dimension $Q-1$. On two sites the identity line and the full traceless space are inequivalent irreducibles, by simplicity of the complex traceless Lie algebra. Haar twirling depolarizes each of these sectors.

Consequently, a gate leaves $00$ unchanged. For any nonempty input pair use a fresh mark of law
\begin{equation}
 \Pr(10)=\Pr(01)=\frac{1}{Q+1},
 \qquad \Pr(11)=\frac{Q-1}{Q+1}.
 \label{eq:mark}
\end{equation}
These are the dimensions of the three support sectors divided by $Q^2-1$. Conditional on a nonempty pair, either endpoint has marginal $p$. This update is used for the two-copy channel. Section~\ref{walk} will use a different process to study higher orders.

\paragraph{References and diamond error.}
After every vertex has been touched, the circuit law is invariant under right multiplication by a product of one-site unitaries. Absorb each factor into its first incident Haar gate. Thus we may insert the initial product of local twirls. Even for a state entangled with a reference, the result is a mixture of normalized support-sector projections tensored with conditional reference states. Only the support chain evolves in each summand.

The empty support is fixed. For every nonempty support the global Haar target is the product Bernoulli law of density $1-1/Q$, conditioned on being nonempty. This follows by dimensions and is stationary for each edge update. Indeed, conditional on whether the edge pair is empty, the product law already has the replacement distribution. It follows by convexity and orthogonality of the sectors that $b$ is at most the worst total variation distance to stationarity from a nonempty input. The argument applies to the stabilized channel distance because the reference is arbitrary.

\paragraph{Coupling by the marks.}
Use the same marks for all starting supports. An output site is occupied precisely when its backwards ancestor set meets the input support. At a gate the ancestor set keeps both endpoints or neither if their membership bits agree. If exactly one belongs to the set, that output bit is present in the mark with probability $p$. The ancestor set then takes both endpoints, and otherwise drops both. This defines a biased voter process in reverse gate order.

If the ancestors of a given site are either empty or the whole graph, the bit agrees for all nonempty inputs. Couple to stationarity, and take a union bound over output sites. A failure probability $\delta=z/n$ for consensus starting from each singleton therefore suffices. All the estimates below hold for any initial set. Reversing the original circuit simply reverses the order used in this argument.

\subsection{The mixed sector}
For a traceless local operator at $u$ of normalized Hilbert--Schmidt norm one let $I_{uv}$ be the mean squared norm of the component of $U^\dagger O_u U$ with traceless factor at $v$. Put $f(i)=(1-Q^{-i})/(1-Q^{-n})$ and $I_{\rm H}=f(1)$. 
\begin{proof}[Proof of Theorem~\ref{th:influence}]
Fix a schedule $S$. Lemma~\ref{lem:app-pair-test} identifies $I_{uv}(S)$ with $\Pr[u\in D_T^{(v)}(S)]$, where the voter process runs in firing order from $\{v\}$. This applies to every normalized traceless input since its first incident Haar gate makes its second moment isotropic on the two-site traceless subspace. An untouched input remains supported on its own site. For the lower bound start a normalized Bell vector corresponding to a local nonidentity Weyl $P$ and measure the support of the conjugated Weyl in the Bell basis. Parallel $U,U^*$ act on the two halves as $P\mapsto UPU^\dagger$, while sequential $U,U^\dagger$ with $P$ inserted give $U^\dagger P U$. Conjugation and transposition give the remaining cases, interchanging $u,v$ if necessary by the reciprocity proved below. The support event at one site gives the stated test after averaging. For a set $B$ of targets, testing whether the support meets $B$ gives the more general lower bound $1-Q^{-|B|}-\sum_{v\in B}I_{uv}$, or its transpose, by the union bound.

\paragraph{Mixed words.}
Suppose every site is touched. Let $P_A$ project onto the vectorized Weyl operators with support exactly $A$, $r_A=(Q-1)^{|A|}$, and $\omega_A=P_A/r_A$. Both partial traces of $\omega_A$ are $I/q^n$, since it is a mixture of normalized maximally entangled states. Denote the forward support kernel by $K_S$ and its stationary law on nonempty supports by $\pi(B)=r_B/(Q^n-1)$. Absorbing local Haar twirls gives the unnormalized Choi matrix of the averaged conjugation by $U\otimes U^*$ as
\[
 J_S=\sum_{A,B}r_A K_S(A,B)\,\omega_B\otimes\omega_A^T .
\]
The empty sector is fixed. For Haar replace every nonempty row by $\pi$. Each elementary update is reversible, hence $r_AK_S(A,B)=r_B K_{S^{\rm rev}}(B,A)$.

By conjugating the draw and reversing the schedule if necessary, consider the two words starting with $U$. The second letter is $U^*$ or $U^\dagger$. A purified adaptive test gives a positive linear map $\Lambda$ from this Choi matrix to the final state since its amplitude is linear in the entries of $U\otimes U^*$, including the index exchange for a transposed letter. Put $B_{AB}=\Lambda(\omega_B\otimes\omega_A^T)\ge0$. For $(U,U^*)$ the trace of $B_{AB}$ depends only on $A$, and for $(U,U^\dagger)$ only on $B$. Indeed tracing the last output wire leaves $I/q^n$ on the other wire of its factor, independent of the index of that factor.

In the first case write the trace as $t_A$. Trace normalization gives $\sum_A r_A t_A=1$. The triangle inequality bounds the bias by $\sum_{A\ne\varnothing} r_A t_A d_{\rm TV}(K_S(A,\cdot),\pi)\le\tau(S)$, where $\tau$ is the maximum row distance on nonempty supports. In the second case interchange $A,B$ by reversibility to obtain $\tau(S^{\rm rev})$.

\paragraph{From disagreement to influence.}
Write $\alpha_v(S)=\Pr[0<|D_T^{(v)}(S)|<n]$. The common support marks of Section~\ref{sec:support} give
\[
 \operatorname{Err}_2^{\rm mix}(S)\le\max\left\{\sum_v\alpha_v(S),\sum_v\alpha_v(S^{\rm rev})\right\}.
\]
Indeed if every backwards singleton process is absorbed, every nonempty starting support gives the same output under the marks. If a site is missed its singleton survives surely, so the estimate still holds. For $i=|D_T^{(v)}(S)|$, the martingale $Q^{-|D_t|}$ gives $\mathbb E f(i)=f(1)$. Hence
\[
 \sum_u(I_{\rm H}-I_{uv}(S))
 =\mathbb E[nf(i)-i]\ge\frac{Q-1}{Q+1}\alpha_v(S).
\]
The function $nf(i)-i$ is concave, vanishes at $0,n$ and on interior integers takes its minimum at $1$ or $n-1$. At $1$ it is at least its value for $n=2$ since $(1-Q^{-n})/n$ decreases. At $n-1$ it is $1-n(Q-1)/(Q^n-1)$, also minimized at $n=2$.

Finally $I_{uv}(S)=I_{vu}(S^{\rm rev})$. Average the input over nonidentity Weyls $P_u$ and take $R_v$ uniform over all local Weyls. Depolarization by $R_v$ gives
\[
 I_{uv}(S)=\tfrac12\mathbb E\|[U^\dagger P_u U,R_v]\|_2^2 .
\]
The identity contributes zero, so both averages can be taken over nonidentity Weyls with the same overall correction $(Q-1)/Q$. Conjugating by $U$ exchanges the roles of the sites and replaces the draw by its adjoint. Thus the same sum controls both orientations. Average over schedules by convexity.
\end{proof}

\subsection{From influence to mixing time}\label{sec:amplify}
\begin{corollary}[Spreading time]\label{cor:spreadtime}
Let one step be an independent draw of a fixed run law, including a full period with fresh gates or one independent edge. Write $T_{\rm spread}$ for the first number of steps with $I_{uv}\ge1/4$ for all $u\ne v$. In the same units, for $0<\eps\le1/2$,
\[
 T_{\rm spread}\le T_{2}(\eps)
 \le T_{\rm spread}\left\lceil 72\log(n^2/\eps)+1\right\rceil .
\]
\end{corollary}
\begin{proof}

Suppose every off-diagonal $I_{uv}$ of a random run law is at least $\gamma>0$. From any nonempty $D$, each absent site is then present at the end with probability at least $\gamma$, by monotonicity and reciprocity, in either orientation. If $J$ is the number of crossings, the expected size gain is $(2p-1)\mathbb E J$, while the expected number of newly occupied sites is at most $p\mathbb E J$. Thus expected size gain is at least $\gamma(1-1/Q)(n-|D|)$. This calculation extends to unbounded random lengths by first conditioning on the list. The expected number of absent sites, counted as zero at extinction, contracts by a factor at most $1-\gamma(1-1/Q)$. It bounds nonconsensus probability. Every cut is crossed with probability at least $\gamma$ as well. Hence $O_\gamma(\log(n/\eps))$ independent copies suffice for all words. In particular, if $\tau$ independent copies of one law have influences at least $1/4$, any $T\ge\tau(72\log(n^2/\eps)+1)$ copies suffice, by grouping them into runs of length $\tau$ and using Theorem~\ref{th:two-run}. Conversely, mixed error at most $1/2$ forces each influence to be at least $1/4$.

\end{proof}

\subsection{From spreading to blocks}
For any nonempty proper voter set of size $i$, assign a charge $w_i\in(0,1]$ to each crossing at that size. Suppose that in each of $R$ independent runs, for each starting nonconstant configuration and in either time orientation, the minimum total charge over all crossing choices, clipped at one, has expectation at least $\beta$. Then strong measurable two-query error is at most $\eps$ provided
\[
 \beta R\ge 8\sum_{i=1}^{n-1}w_i+18\log(2n/\eps).
\]
To see this put $y_0=0$, $y_i=y_{i-1}/2+w_i/4$ and $W(i)=\exp(\sum_{j=i}^{n-1}y_j)$ on interior states, with $W(0)=W(n)=0$. For a crossing from $i$ to $i'$,
\[
 \mathbb E[e^{w_i/8}W(i')]/W(i)
 \le p e^{-y_{i-1}/2-w_i/8}+(1-p)e^{y_{i-1}+w_i/8}\le1 .
\]
The right side is largest at $p=4/5$, and convexity reduces its verification to the four corners of $[0,1/2]\times[0,1]$ for $(y_{i-1},w_i)$. Thus for a fixed list with clipped minimum charge $z$, expectation contracts by $e^{-z/8}\le1-z/16$. Averaging over the run and iterating, the nonconsensus probability from a singleton is at most $\exp(\frac12\sum_iw_i-\beta R/16)$ since $W\ge1$ in the interior. This suffices for the union bound in both orientations. From a fixed initial cut the charge is zero if no edge crosses that cut. Thus Theorem~\ref{th:two-run} handles the other words with $c=\beta$.

With $w_i=1$ this gives $8(n-1)+18\log(2n/\eps)$ arbitrary connected blocks, rounded up. If each run contains all edges of a common graph then the sharper count $O(W_G+\log(n/\eps))$ follows from Section~\ref{sec:profile}, which uses only coverage of each matched edge. A greedy matching gives $f_G(s)\ge hs/(2\Delta-1)$. For the grid use Corollary~\ref{cor:graphs} and its cut estimate. For random edges the two general bounds in Table~\ref{tab:two} follow from Theorem~\ref{th:rand-profile}, using respectively $\lambda$ and $h\min(i,n-i)$ for the boundary size.

\paragraph{Lightcone lower bounds.}
To benchmark~\eqref{eq:mainstrong}, recall that the forward lightcone of a vertex begins at that vertex and absorbs both endpoints of every subsequent gate intersecting the current set.
The lightcone depth $T_{\rm LC}$ is the earliest layer at which every vertex's lightcone equals $V$; it obeys $\max(D, \ceil{\log_2 n}) \le T_{\rm LC} \le \chi D$ for any periodic sweep.
If a target site lies outside the lightcone of a source site, applying $U \otimes U^*$ to a vectorized normalized traceless operator at the source (tensored with normalized identities elsewhere) outputs an operator acting trivially at the target.
Under Haar measure, irreducibility on traceless operators implies that the probability of finding a traceless component at the target is
\begin{equation}
 \frac{(q^2-1)q^{2(n-1)}}{q^{2n}-1} \;>\; 1 - q^{-2}.
 \label{eq:light}
\end{equation}
Hence for any $\eps < 1 - q^{-2}$, every deterministic schedule requires depth at least $T_{\rm LC}$.
More generally, let $A$ be any fixed set of sites outside the forward lightcone of the source for every schedule in the ensemble. The support test in Figure~\ref{fig:tests}(a) finds no support in $A$ with certainty. Of the $q^{2n}-1$ nonidentity basis strings, exactly $q^{2(n-|A|)}-1$ are trivial throughout $A$. Haar assigns the same probability to each string, so for $k\ge2$
\begin{equation}
 \operatorname{Err}_k(\mathcal E)\ \ge\ 1-\frac{q^{2(n-|A|)}-1}{q^{2n}-1}
 \ \ge\ 1-q^{-2|A|}.
 \label{eq:missedset}
\end{equation}
This applies even to a hidden random schedule on $G$. At depth $t<D$, take the source to be one end of a diametral path and $A$ the $D-t$ vertices on that path at distance greater than $t$. This forces depth at least $D-O_{q,\eps}(1)$ for every fixed $\eps<1$.
For any matching schedule, even a hidden random one, the measured support size after $t$ layers is at most $2^t$. Under Haar it is distributed as $\mathrm{Bin}(n,1-q^{-2})$ conditioned to be positive, since the nonidentity strings in a local orthonormal operator basis are equiprobable. Testing for size at most $n/2$ has distinguishing bias tending to one whenever $2^t\le n/2$. This forces $\Omega(\log n)$ depth for every fixed $\eps<1$.

\paragraph{Strong error and traversal.}
Let $\eps\le1/4$. A strong design must transmit between each ordered pair with probability at least $1/2$. In $t$ layers no site at distance greater than $t$ can be reached. This gives the diameter lower bound for bounded-color sweeps, including $d(L_0-1)$ layers on a grid of side $L_0$. For a fixed star sweep start the voter at its center, with leaves numbered by firing order. If the largest leaf index ever reached is $j$ (initially zero), the probability to advance by at least $s$ in the next sweep is at most $p^s$, since the first failed crossing beyond $j$ resets the center. The expected advance is at most $p/(1-p)=Q$. Reaching the final leaf has probability at most $RQ/(n-1)$, hence
\[
 R\ge(1-Q^{-1}-\eps)(n-1)/Q .
\]
This slightly strengthens \eqref{eq:star_fixed}.

For random edges a site at distance $D$ from a source forces
\[
 T\ge\frac{\log 2}{4}\frac{E}{\Delta}D.
\]
Indeed, grow the entire causal set from the source and weight a site at distance $j$ by $2^j$. The expected weight increases by a factor at most $1+2\Delta/E$ each step. The final expectation must be at least $2^{D-1}$, which suffices for $D\ge2$. For $D=1$ the target must be touched with probability at least $1/2$. In particular the path needs at least $(\log2)(n-1)^2/8$ gates.

More generally let an integer level function $f$ change by at most one on edges, and bound the number of edges from level $i$ to $i+1$ by $B_i>0$. For any $x,y$ with $f(x)<f(y)$ put $S=E\sum_{f(x)\le i<f(y)}B_i^{-1}$. These boundaries must be crossed in order, even by a causal path. The time $W$ to see one edge of each in succession is a sum of independent geometric waiting times of parameters at most $B_i/E$. Thus $\mathbb E e^{-sW}\le\prod_i(1+sE/B_i)^{-1}\le(1+sS)^{-1}$. Using $s=3/S$ gives $1/2\le\Pr(W\le T)\le e^{3T/S}/4$, or $T\ge(\log2)S/3$.

\subsection{Fixed periodic sweeps}\label{sec:main}

To capture the two-query mixing time of a fixed periodic sweep on a connected graph $G=(V,\mathcal E)$ of maximum degree $\Delta$ and diameter $D$, let $\mu_G(A)$ denote the maximum size of a matching crossing a cut $(A, V \setminus A)$, and define the matching-profile sum $W_G$ and degree--diameter exponent $\Phi(G)$ by
\begin{align}
 f_G(s) &= \min_{s \le \abs{A} \le n-s} \mu_G(A), &
 W_G &= \sum_{s=1}^{\lfloor n/2 \rfloor} \frac{1}{f_G(s)}, \label{eq:matching}\\
 \Phi(G) &= \begin{cases}
 D, & \Delta - 1 \le q^2, \\
 D^\alpha n^{1-\alpha}, \quad \alpha = \log(q^2)/\log(\Delta - 1), & \Delta - 1 > q^2.
 \end{cases} \label{eq:phi}
\end{align}
Since $1 \le f_G(s) \le s$ and volume growth at bounded degree gives $D = \Omega_\Delta(\log n)$, both $W_G$ and $\Phi(G)$ are $\Omega(\log n)$.

\begin{theorem}[Strong designs for a fixed sweep]\label{th:result}
For either order of traversal of any fixed periodic sweep with $\chi$ colors, every $k \ge 2$, and every $0 < \eps \le 1$,
\begin{equation}
 T_k(\eps) \;\le\; C\chi\big[\min\{W_G, \Phi(G)\} + k L_k L\big].
 \label{eq:mainstrong}
\end{equation}
In the estimate with $W_G$ one may take $(256/3)\chi W_G + C\chi k L_k L$.
This bound is obtained by substituting our two-copy seed estimate into the master reduction~\eqref{eq:mixedpairtime}.
\end{theorem}

\begin{proof}
Proposition~\ref{prop:seed} below bounds the mixed-pair error $b$ in both orientations. Choose $z=2^{-23}\eps/k^4$ there and substitute the smaller of the two counts in~\eqref{eq:mixedpairtime}, proved in Sec.~\ref{sec:reduce}. This doubles the coefficient $128/3$ of $W_G$. The extra $O(\chi\log(n/z))$ layers are absorbed by the second term.
\end{proof}

Combining Theorem~\ref{th:result} with these lightcone lower bounds yields tight $\Theta(D)$ strong depth across standard graph families.

\begin{corollary}[Graph families and accuracy dependence]\label{cor:graphs}
Let $n\ge3$, $q,k\ge2$, and consider a fixed periodic sweep with a bounded number of colors on a connected bounded-degree graph. Suppose that
$\Delta-1\le q^2$ or $W_G=O(D)$. For fixed $q,k$ and $0<\eps\le1/2$,
\begin{equation}
 T_k(\eps)=\Theta\big(D+\log(1/\eps)\big).
 \label{eq:graphsharp}
\end{equation}
For each fixed $0<\eps<1$ the depth is $\Theta(D)$.
The implicit constants may depend on the degree and color bounds and on the constant in $W_G=O(D)$.
This covers paths, cycles, trees of maximum degree at most $q^2+1$, bounded-degree edge expanders and open cubic lattices in every fixed dimension.

In particular, on the nearest-neighbor lattice $\{1,\ldots,m\}^d$, where $n=m^d$, every fixed ordering of a bounded-color sweep satisfies
\begin{equation}
 T_k(\eps)\le C_{q,d,\chi}
 \big[n^{1/d}+k\log(2k)\log(2nk/\eps)\big].
 \label{eq:latticeupper}
\end{equation}
Here $k$ may vary and no relation between $q$ and $d$ is required.
At fixed $k$ the depth is $\Theta(n^{1/d}+\log(1/\eps))$ for $0<\eps\le1/2$.
\end{corollary}
\begin{proof}
Bounded degree gives $\log n=O_\Delta(D)$ by counting vertices in balls.
Theorem~\ref{th:result} therefore proves the upper bound in~\eqref{eq:graphsharp}.
The diametral path test requires depth at least $D$ for $\eps\le1/2$, and at least $D-O_{q,\eps}(1)$ for every fixed $\eps<1$.
Independently, the single-site swap in Lemma~\ref{lem:swaplower} gives an $\Omega_q(\log(1/\eps))$ lower bound for $\eps\le1/2$ by~\eqref{eq:purprecision}. Taking the maximum proves~\eqref{eq:graphsharp}.

Paths and cycles have $D=\Theta(n)$. A rooted tree of height $H$ satisfies $H\le D\le2H$.
For an edge expander with $|\partial_E A|\ge h|A|$ for $0<|A|\le n/2$, greedy matching retains at least a $1/(2\Delta-1)$ fraction of the cut edges. Thus $f_G(s)\ge hs/(2\Delta-1)$ and $W_G=O_{\Delta,h}(\log n)=O_{\Delta,h}(D)$.

\paragraph{Lattice cuts.}
Let $d\ge2$ and let $A$ be the smaller side of the cut, of size $u$. Write $A_j$ for the projection deleting coordinate $j$. The discrete Loomis--Whitney inequality~\cite[Eq.~(4)]{EFKY} gives
$\prod_{j=1}^d |A_j|\ge u^{d-1}$.
Choose a direction $j$ with $|A_j|\ge u^{1-1/d}$. Of the parallel lines meeting $A$, at most $u/m$ lie entirely in $A$. Every other such line supplies a cut edge. Edges from distinct lines have disjoint endpoints, so
\begin{equation}
 \mu_G(A)\ge u^{1-1/d}-u/m
      \ge (1-2^{-1/d})u^{1-1/d}.
 \label{eq:latticecut}
\end{equation}
Here $u\le m^d/2$. For $d=1$ a single edge suffices.
Taking the minimum over all cuts with smaller side at least $s$ gives
\[
 f_G(s)\ge(1-2^{-1/d})s^{1-1/d},
 \qquad
 W_G\le\frac{1}{1-2^{-1/d}}\sum_{s=1}^{\lfloor n/2\rfloor}s^{-1+1/d}
      =O_d(n^{1/d}).
\]
Since $D=d(m-1)$, Theorem~\ref{th:result} proves~\eqref{eq:latticeupper} through its $W_G$ term even when $2d-1>q^2$.
\end{proof}

A complete binary tree has $W_G=\lfloor n/2\rfloor$ because deleting a root edge cuts off $\lfloor n/2\rfloor$ vertices. The diameter estimate $\Phi(G)=D$ gives the logarithmic depth here. For qubits it covers trees up to branching $b=4$ ($\Delta=5$).

\subsection{The geometric estimate for a fixed sweep}\label{sec:base}

A \emph{seed} is a segment whose mixed-pair error $b$ in~\eqref{eq:parallel_err} is small. We give two bounds, one using the size of the cuts and one following paths. Either can be used in the reduction to higher order.

\begin{prop}[Two-copy seed]\label{prop:seed}
For $0<z\le1$, let $R_G(z)$ be the number of sweeps sufficient to obtain $b\le z$. In either orientation one may use the better of
\begin{equation}
 \ceil{\tfrac{128}{3}W_G+40\log(n/z)}
 \qquad\text{and}\qquad
 \ceil{C\big(\Phi(G)+\log(n/z)\big)} .
 \label{eq:seed}
\end{equation}
The first estimate holds for arbitrary numbers of colors. In the second, the bound on the number of colors is used for the diameter argument.
\end{prop}

\subsubsection{A scalar estimate at disagreeing edges}\label{sec:drift}
Call a gate whose input bits disagree a crossing. It increases the number $i$ of ones by one with probability $p$, and decreases it by one otherwise. These signs are fresh at successive crossings. Every sweep starting without consensus contains a crossing by connectivity. Consensus occurs almost surely since $n$ successive positive signs suffice. At a crossing write $s=\min(i,n-i)$ before the update.

For positive $h\le1$ nonincreasing on $1,\ldots,\ceil{n/2}$, assume $h(t+1)\ge r h(t)$ where $1/2\le r\le1$. Define
\[
 F(i)=\sum_{j=1}^i h\big(\min(j,n+1-j)\big).
\]
The upward increment is at least $r h(s)$, the downward magnitude is at most $h(s)$, and $|\Delta F|\le h(s)$. Thus $\Exp[\Delta F\mid\text{past}]\ge(pr-(1-p))h(s)$. For $\lambda>0$, Hoeffding's elementary exponential bound on an interval of length $2h(s)$ gives
\[
 \Exp\big[\exp\{\lambda(c h(s)-\Delta F)\}\mid\text{past}\big]\le1
 \quad\text{if}\quad c\le pr-(1-p)-\lambda/2 .
\]
Indeed the centered log moment generating function is at most $\lambda^2 h(s)^2/2$, by bounding its second derivative by the maximal variance on that interval.

Multiply the conditional estimates to consensus, stopping first at a bounded number of crossings and applying Fatou's lemma. Since $0\le F(i)\le F(n)$, except with probability $\delta$,
\begin{equation}
 \sum_{\text{crossings}} h(s)\le
 \frac{F(n)}{c}+\frac{\log(1/\delta)}{\lambda c}
 \qquad(c>0).
 \label{eq:scalar}
\end{equation}
This estimate will also control the high-degree bound.

\subsubsection{The matching-profile estimate}\label{sec:profile}
For $1\le t\le\ceil{n/2}$, smooth the reciprocal matching profile by setting
\[
 h_0(t)=\frac{1}{f_G(\ceil{t/2})},
 \qquad h(t)=\max_{1\le j\le t}(5/8)^{t-j} h_0(j).
\]
Here $\ceil{t/2}\le\lfloor n/2\rfloor$ even at the last index. Since $h_0$ is nonincreasing and at most one, $h(t+1)=\max\{h_0(t+1),(5/8)h(t)\}$ has the required properties with $r=5/8$. Summing the geometric series gives
\[
 F(n)\le2\sum_t h(t)\le\frac{16}{3}\sum_t h_0(t)\le\frac{32}{3}W_G .
\]
Take $\lambda=1/10$ and $c=1/4$ in \eqref{eq:scalar}.

Consider a sweep starting with smaller side $s_0\ge1$. Fix a crossing matching of size at least $f_G(s_0)$ for this initial cut. Each of its edges must either fire across a disagreement or have an endpoint flip before that firing. In the first case one endpoint flips at the firing itself. Since every crossing flips exactly one vertex and the matching is disjoint, this accounts for at least $f_G(s_0)$ distinct crossings. This count includes a sweep in which consensus is reached.

During the first $f_G(s_0)$ crossings, $s\le s_0+f_G(s_0)\le 2s_0$. Hence $h(s)\ge h_0(s)\ge 1/f_G(s_0)$. Every sweep started before consensus therefore contributes at least one to the left side of \eqref{eq:scalar}. Substituting $\delta=z/n$ proves the first estimate in \eqref{eq:seed}.

\paragraph{Expander consequence.}
This already supplies the entire geometric input for a bounded-degree expander. Only the crossing-matching estimate uses expansion. The middle and the sandwich theorem below apply without it.

\subsubsection{A path estimate above the degree threshold}\label{sec:high}
Assume $\Delta-1>Q$ and put $\alpha=\log Q/\log(\Delta-1)\in(0,1)$. We show that with failure probability at most $\delta$ the backwards process reaches consensus in
\[
 O_{q,\Delta}\big(D^\alpha n^{1-\alpha}+\log(2/\delta)\big)
 \quad\text{sweeps}.
\]

\paragraph{One path.}
Fix a shortest path $P$. Give vertex $v$ the weight $w_P(v)=\log(1+z_{j(v)})$, where
\[
 j(v)=\max\{0,\dis(v,P)-1\},\qquad
 z_0=1,\quad z_{j+1}=\frac{z_j}{Q-z_j}.
\]
Thus $P$ and its entire one-neighborhood have weight $\log 2$. The sequence decreases and $z_j\le C Q^{-j}$, since $1/z_{j+1}=Q/z_j-1$. Write $W_P$ for the weighted mass of ones. At a crossing with a one at $x$ and a zero at $y$, the increment is either $w_P(y)$ or $-w_P(x)$. The smallest possible weight at $y$, given $j(x)=j$, is bounded below by $\log(1+z_{j+1})$. Thus
\[
 \Exp[e^{-\Delta W_P}\mid\text{past}]
 \le \frac{p}{1+z_{j+1}}+(1-p)(1+z_j)=1 .
\]
When the crossing edge has \emph{at least one endpoint on $P$}, both weights are $\log2$, and the expectation is $p/2+2(1-p)\le4/5$. Put $c_*=\log(5/4)$ and let $I_P$ indicate such an incident crossing. Then
\begin{equation}
 \Exp[\exp(c_* I_P-\Delta W_P)\mid\text{past}]\le1 .
 \label{eq:pathmgf}
\end{equation}
Convexity of the exponential permits averaging both $I_P$ and $\Delta W_P$ over any distribution of paths chosen before the gate. The one-neighborhood in $j(v)$ is essential for this counting argument. A gate leaving $P$ can flip an internal path bit.

\paragraph{Choosing paths before a group of crossings.}
With $i$ ones and $s_0=\min(i,n-i)>0$, begin a group of
$m=\max\{1,\lfloor s_0/2\rfloor\}$ consecutive crossings. Choose uniformly over all ordered pairs of a current one and a current zero, assigning a fixed shortest path to each pair. Use the resulting average weights throughout the group, beginning immediately after the previous group, including intervening noncrossing gates. At the end choose new weights. A group can always finish, since at least $s_0$ crossings would be needed for consensus at its start.

Let $R$ be the sum of the averaged indicators and $L$ the sum of changes of the frozen weighted masses over all groups. No increment is added when weights are reset. By \eqref{eq:pathmgf}, multiplication and stopping as above, except with probability $\delta/2$,
\begin{equation}
 c_* R\le L+\log(2/\delta).
 \label{eq:pathsum}
\end{equation}

When $s_0\ge2$, at least half the initial vertices of each type never flip in this group. At least one quarter of the pairs thus have opposite bits throughout. Each complete sweep inside the group has a crossing incident to each such path. Indeed, without an incident crossing all bits on the path remain unchanged and every path edge fires on equal bits, forcing equal endpoints. A group with $s_0=1$ finishes at its first crossing and has length at most two sweeps. Allowing two partial sweeps per group, the total number of sweeps is at most $4R$ plus twice the number of groups, up to rounding.

\paragraph{Cost per group.}
At most $m$ vertices can have changed in a group. Fix one of the chosen paths. At most $C_\Delta D(\Delta-1)^j$ vertices lie within distance $j+1$ of this path. Since $z_j\le C Q^{-j}$, its $t$-th largest vertex weight is at most $C h(t)$, with
\[
 h(t)=\min\{1,(D/t)^\alpha\}.
\]
As $\alpha<1$, summing the $m$ largest weights costs at most $C m h(m)\le C' m h(s_0)$, using $m\ge s_0/3$. This estimate survives averaging over paths and bounds the net increase in each group. Also $m h(s_0)\ge1/3$, so the same costs cover the number of groups.

\paragraph{Summing the costs.}
The current smaller side $s$ at any crossing of a group satisfies $s\le 3s_0/2$, including the singleton case. Hence $h(s)\ge(2/3)h(s_0)$. Apply \eqref{eq:scalar} with $r=1/2$, $\lambda=1/10$, $c=3/20$. Except with probability $\delta/2$,
\[
 \sum_{\text{groups}}m h(s_0)\le \tfrac32\sum_{\text{crossings}}h(s)
 \le C\big(D^\alpha n^{1-\alpha}+\log(2/\delta)\big)
\]
because $F(n)\le2\sum_{t=1}^n h(t)\le C D^\alpha n^{1-\alpha}$. Inserting this in \eqref{eq:pathsum} proves the assertion. This alternative to $W_G$ is useful for graphs with short paths and narrow cuts.

\subsubsection{Diameter depth through the critical degree}\label{sec:critical}
Suppose $\Delta-1\le Q$. We prove a two-sweep contraction that will also apply to the graph of tiles in Section~\ref{sec:tiles}. The potential measures the weighted mass of zeros from the most favorable choice of root. At the critical degree, a single crossing can increase this mass in expectation. A second crossing on a nearby edge compensates for this loss.

\begin{lemma}[Contraction over two sweeps]\label{lem:diamdrift}
Let $H$ be a connected simple graph of maximum degree at most $d$. Repeat a fixed proper edge coloring in at most $\ell$ layers per sweep. Leave agreeing bits unchanged and replace each disagreeing pair by $11$ with probability $p_*$ and by $00$ otherwise, using fresh coins. Assume
\[
  4/5\le p_*<1,\qquad d-1\le R_*,\qquad R_*=\frac{p_*}{1-p_*}.
\]
There are constants $c>0$, $a>1$, $0<\rho<1$ depending only on $d,\ell,p_*$, and a function $F$ of the bit string, nonincreasing in every bit, with $F(\mathbf 0)=1$ and $F(\mathbf 1)=0$. For the string $x'$ after two sweeps starting at $x$,
\begin{align}
 F(x)&\ge c\,a^{-\diam(H)} &&(x\ne\mathbf 1),\label{eq:diamfloor}\\
 F(x)&\le 1-c,\qquad \Exp[F(x')\mid x]\le\rho F(x) &&(x\ne\mathbf 0).\label{eq:diamcontract}
\end{align}
\end{lemma}
\begin{proof}[Proof sketch]
For each root $o \in V(H)$, lift the biased voter chain to the tree of non-backtracking walks starting at $o$ (sharing one coin per physical gate across all lifted copies). Assign root weight $1$, dividing a node's weight by $2$ if it has a single child or by $a = R_* + \eta$ ($\eta \in (0,1]$ small) if it has at least two children, so every nonroot subtree has geometric branching ratio at most $\gamma = \max\{1/2, (d-1)/a\} < 1$. Defining $M_o = \sum_u w_u$, $Z_o(x) = \sum_{u:x_u=0} w_u$, and $F(x) = \min_o Z_o(x)/M_o$ immediately gives monotonicity, $F(x) \le 1 - 1/M_*$ ($x \ne \mathbf 0$), and the diameter floor $F(x) \ge c a^{-\diam(H)}$ ($x \ne \mathbf 1$).

At a fixed root, every lifted crossing of parent weight $w$ yields positive expected decrease at least $w/5$ except an \emph{unfavorable} crossing (parent bit $1$, child weight $w/a$), which has small negative drift $-\eta w/[a(R_*+1)]$. The key step is showing that over two periodic sweeps, the expected total favorable crossing weight $\Exp[G_+ \mid x]$ dominates the unfavorable weight $\Exp[G_- \mid x]$ by a constant $c_1 > 0$ independent of $\eta$: whenever a first-sweep unfavorable crossing occurs on $yu$, choosing a second child $v$ and prescribing boundedly many gate outcomes (preserving opposite bits until $yv$ or $yu$ repeats in sweep two) produces a favorable witness crossing of comparable weight with probability bounded below, and every second-sweep crossing traces back within $\ell$ layers to sweep one.

Choosing $\eta$ small enough that $\eta/[a(R_*+1)] \le c_1/10$ makes the net two-sweep drift negative and bounded below by $c_3 I_o$, where $I_o$ is the initial disagreeing-edge weight. At a minimizing root $o$, charging every node differing from the root to the first disagreeing edge on its path yields $Z_o(x) \le C I_o$, giving uniform contraction $\Exp[F(x') \mid x] \le \rho F(x)$. The complete proof is given in Appendix~\ref{app:proof-lem:diamdrift}.
\end{proof}

Apply Lemma~\ref{lem:diamdrift} to $H=G$ with $p_*=p$, so $R_*=q^2$. Write $A_j$ for the ancestor set after $2j$ sweeps. Set the potential to zero at extinction, which can only decrease its expectation. Iterating \eqref{eq:diamcontract} and using \eqref{eq:diamfloor} gives
\[
 \Pr(A_j\notin\{\varnothing,V\})\le c^{-1}a^D
 \Exp\big[\one_{\{A_j\ne\varnothing\}}F(\one_{A_j})\big]
 \le c^{-1}a^D\rho^j .
\]
Thus $O(D+\log(n/z))$ sweeps suffice for failure probability $z/n$ in either order. The coupling in Section~\ref{sec:support} completes Proposition~\ref{prop:seed}.

\subsection{Changing the order of the sweeps}
\begin{theorem}[Strong two-designs from arbitrary sweep orders]\label{th:varorder}
For maximum degree bounded by $\Delta$, $O_{q,\Delta}(\Phi(G)+\log(n/\eps))$ consecutive sweeps in arbitrary orders suffice for a strong measurable two-design. For $\Delta-1\ne Q$ it suffices to have that many disjoint windows containing every edge, with repetitions and intervening gates on the graph allowed.
\end{theorem}
\begin{proof}
The argument in Section~\ref{sec:high} uses only the coverage of paths in a complete window, so it applies above the threshold. For $\Delta-1<Q$ take the potential of Lemma~\ref{lem:diamdrift} with branching divisor $a$ strictly between $\max(2,\Delta-1)$ and $Q$, retaining divisor two at a unique child. Every crossing has strictly positive drift proportional to its weight, so \eqref{eq:zdrift} holds on a single covering window. Intervening gates preserve the supermartingale property up to extinction.

At equality the second sweep of the proof of Lemma~\ref{lem:diamdrift} need no longer pay for its own unfavorable crossings. We include the expected contribution of the next two sweeps in the potential. Extend the sequence arbitrarily beyond the last sweep. At a fixed root $o$ and the start of sweep $t$, condition on the past and denote the expected favorable weight in sweep $t+j$ by $P_j$ and the expected unfavorable weight in sweep $t$ by $B$. Write $Z$ for $Z_o$ at this boundary, and $Z'$ for its value one sweep later. The witness construction there gives
\[
 B\le C(P_0+P_1+P_2),\qquad I_o\le C(P_0+B),
 \qquad
 Z-\mathbb E_t Z'\ge P_0/5-\eta B ,
\]
where $C$ is independent of $\eta$. Indeed, if the sibling has bit zero, after requiring $yu$ to output $11$ we may keep $y=u=1$ until the next $yv$, even if $yu$ repeats first. After $yv$ outputs $00$, the next $yu$ occurs by the end of sweep $t+2$. There are at most $9\Delta$ incident gates to control, and the same bounded multiplicity argument applies. The other sibling case is unchanged. For the second estimate, each initially disagreeing edge witnesses a crossing or has an earlier incident crossing.

Put $Z^*=Z-\xi(2P_0+P_1)$ for a small constant $\xi>0$. By the tower property
\[
 Z^*-\mathbb E_t (Z^*)'\ge
 (1/5-2\xi)P_0+\xi(P_1+P_2)-\eta B
 \ge \tfrac{\xi}{2}(P_0+P_1+P_2)
\]
if $\xi\le1/20$ and $\eta C\le\xi/2$. We can also arrange $Z^*\ge Z/2$. In fact, summing the uncorrected drift over future sweeps with weights $2^{-j}$ gives
\[
 Z\ge(1/5-7C\eta)\sum_{j\ge0}2^{-j}P_j .
\]
The left inequality used here is telescoping with nonnegative $Z$, and the series converge because each edge fires only once per sweep and the lifted mass is finite. Choose $\xi$ sufficiently small, then $\eta$ sufficiently small.

Now minimize $Z^*/M_o$ over roots. If any bit is one the minimum is at most $1-1/M_*$ as in \eqref{eq:walkpot}. At a minimizing root of bit one the subtree estimate gives $Z\le I_o/(1-\gamma)$. At a minimizing root of bit zero the same estimate gives
\[
 M_o/M_*\le M_o-Z^*\le I_o/(1-\gamma)+\xi(2P_0+P_1).
\]
In either case $Z^*\le C'(P_0+P_1+P_2)$. Keep this root for one step, then minimize again. We have uniform contraction and a lower bound $a^{-D}/(2M_*)$ in every nonconsensus state. Killing at extinction and taking the union bound as after Lemma~\ref{lem:diamdrift} proves the assertion. Reversing the list preserves the hypotheses.
\end{proof}

\subsection{Random-edge circuits on arbitrary graphs}\label{sec:random-edges}

We now turn to sequential independent random-edge circuits, where $T$ independent $\mathrm{Haar}(\U(q^2))$ gates act on edges $e_1, \dots, e_T$ drawn i.i.d.\ from a distribution $w$ on distinct-site pairs of $V$.
The appropriate quantity now counts edges rather than disjoint pairs, because each step samples a single edge.

For any subset $A \subseteq V$, write $w(\partial A) := \Pr_{e\sim w}[\abs{e \cap A} = 1]$, define the \emph{isoperimetric cut profile}
\begin{equation}
 \phi(s) := \min_{\substack{A \subseteq V \\ \abs{A} = s}} w(\partial A) \qquad (1 \le s \le n-1),
 \qquad \phi_{\min} := \min_{1 \le s \le n-1} \phi(s),
 \qquad S := \sum_{s=1}^{n-1} \frac{1}{\phi(s)},
 \label{eq:iso_profile}
\end{equation}
and set $p := q^2/(q^2+1)$, $\rho := (1-p)/p = q^{-2}$, and $A_q := 2(q^2+1)/(q^2-2)$.
Our first random-edge theorem gives a completely general strong $2$-design gate bound for \emph{every} connected graph in terms of $S$ and $\phi_{\min}$, with an \emph{additive} rather than multiplicative logarithm.

\begin{theorem}[Random-edge strong $2$-designs from the isoperimetric profile]\label{th:rand-profile}
Let $n \ge 2$, $q \ge 2$, and let $w$ be a probability distribution on distinct-site pairs of $V$ with $\phi_{\min} > 0$.
Let $(D_t)_{t\ge 0}$ be the random-edge biased voter Markov chain on $2^V$ driven by $w$, and let $U = U_T \cdots U_1$ be the $T$-gate i.i.d.\ random-edge circuit.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Biased voter survival bound.} For every $\bar u \in (0, 1-\rho)$, with $\theta := p\,\phi_{\min}\,\bar u(1-\bar u-\rho)/(1-\bar u)$, every site $y \in V$, and every integer $T \ge 0$,
\begin{equation}
 \Pr\big[D_T \notin \{\emptyset, V\} \mid D_0 = \{y\}\big]
 \;\le\; \exp\!\left(\theta\left(\frac{S}{p(1-\bar u-\rho)} - T\right)\right).
 \label{eq:voter_profile}
\end{equation}
\item \emph{Strong $2$-design gate count.} For every $0 < \eps \le 1$, the annealed strong two-query error obeys $\operatorname{Err}_2 \le \eps$ whenever
\begin{equation}
 T \;\ge\; A_q\,S + \frac{2}{\phi_{\min}}\left(\frac{q+1}{q-1}\right)^2 \ln\frac{35n}{\eps}.
 \label{eq:rand_profile_T}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For~(i), we construct a size-dependent multiplicative potential $F(s) = \prod_{j=s}^{n-1}(1 + a_j)$ (with $F(0)=F(n)=0$), choosing $a_s = u_s/(1-u_s)$ recursively from $\phi(s)$ so that every single random gate contracts $\EE[F(\abs{D_{t+1}})\mid D_t]$ by a uniform factor $1 - \theta$ while keeping $\ln F(1) \le \theta S/[p(1-\bar u-\rho)]$.
Setting $\bar u = 1/2$ gives $p(1-\bar u-\rho) = A_q^{-1}$ and $\theta = \phi_{\min}/A_q$, cleanly separating the traversal sum $A_q S$ from the additive logarithmic tail.
For~(ii), we split over the site-coverage event (missed with probability $\le \eps/2450$ by a union bound): on covering schedules, mixed queries are bounded via Pauli-chain duality and i.i.d.\ time-reversal symmetry using~(i), while same-type queries are bounded via a positive Choi realization and the relative-error bound for the averaged sign chain at cut weight $\phi_{\min}$ and target $\eps/2$.
The full proof appears in Appendix~\ref{app:rand-profile}.
\end{proof}

\begin{prop}[Uniform random edges on standard graphs]\label{prop:app-profile-examples}
For $T$ i.i.d.\ uniformly random $\mathrm{Haar}(\U(q^2))$ gates on an $E$-edge connected graph $G$, strong two-query error at most $\eps \in (0, 1]$ holds under the following gate counts:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Star $S_n$ ($E = n-1$):} $\phi(s) = \frac{\min(s, n-s)}{n-1}$, $\phi_{\min} = \frac{1}{n-1}$, $S \le 2(n-1)(1+\ln n)$, giving $T = O_q(n\log(n/\eps))$ gates ($O_q(\log(n/\eps))$ effective sweeps).
\item \emph{Complete graph $K_n$ ($E = \binom{n}{2}$):} $\phi(s) = \frac{2s(n-s)}{n(n-1)}$, $\phi_{\min} = \frac{2}{n}$, $S = (n-1) H_{n-1}$, giving $T = O_q(n\log(n/\eps))$ gates.
\item \emph{Path $P_n$ ($E = n-1$):} $\phi(s) = \frac{1}{n-1}$, $\phi_{\min} = \frac{1}{n-1}$, $S = (n-1)^2$, giving $T = O_q(n^2 + n\log(n/\eps))$ gates.
\item \emph{$d$-dimensional edge-isoperimetric graphs ($d \ge 2$):} whenever $|\partial A| \ge c_d\min(|A|, n-|A|)^{1-1/d}$ (e.g.\ $d$-dimensional grids with $E = \Theta_d(n)$), $S \le \frac{2dE}{c_d}\ceil{n/2}^{1/d} = O_d(E n^{1/d})$, giving $T = O_{q,d}(E n^{1/d} + \phi_{\min}^{-1}\log(n/\eps))$ gates.
\item \emph{Edge expanders ($|\partial_E A| \ge h\min(|A|, n-|A|)$):} $\phi(s) \ge \frac{h}{E}\min(s, n-s)$, $\phi_{\min} \ge \frac{h}{E}$, $S \le \frac{2E}{h}(1+\ln n)$, giving $T = O_q\big(\frac{E}{h}\log(n/\eps)\big)$ gates.
\end{enumerate}
\end{prop}
\begin{proof}
Each item evaluates $\phi(s) = \min_{|A|=s} |\partial A|/E$ and substitutes $S = \sum_{s=1}^{n-1} 1/\phi(s)$ into Theorem~\ref{th:rand-profile}:
(i) For $S_n$, $|\partial A| = n-s$ if the hub is in $A$ and $s$ otherwise, so $S \le 2(n-1)H_{\ceil{(n-1)/2}} \le 2(n-1)(1+\ln n)$.
(ii) For $K_n$, $|\partial A| = s(n-s)$, so $S = \frac{n(n-1)}{2}\sum_{s=1}^{n-1}\frac{1}{n}(\frac{1}{s}+\frac{1}{n-s}) = (n-1)H_{n-1}$.
(iii) For $P_n$, $|\partial A| \ge 1$ is attained by every prefix, giving $S = (n-1)^2$.
(iv) Comparing the sum to an integral gives $\sum_{s=1}^m s^{-(1-1/d)} \le \int_0^m x^{-(1-1/d)}\,dx = d\,m^{1/d}$, whence $S \le \frac{2dE}{c_d}\ceil{n/2}^{1/d}$.
(v) Directly $\phi(s) \ge \frac{h}{E}\min(s, n-s)$, so $\phi_{\min} \ge \frac{h}{E}$ and $S \le \frac{2E}{h}H_{\ceil{(n-1)/2}} \le \frac{2E}{h}(1+\ln n)$.
\end{proof}

\begin{theorem}[Diameter and random edges]\label{th:randdiam}
On a connected bounded-degree graph $O_{q,\Delta}(E[\Phi(G)+\log(n/\eps)])$ independent uniform random gates suffice for annealed strong measurable two-query error $\eps$, with $\Phi(G)$ as in \eqref{eq:phi}.
\end{theorem}
\begin{proof}
Same-type and coverage estimates from Theorem~\ref{th:rand-profile} cost $O_q(E\log(n/\eps))$ gates. The random list is reversal invariant. For the mixed part take failure probability $\delta=\eps/(2n)$ for every singleton.

\paragraph{Degree $\Delta-1\le Q$.}
Use the lifted tree, weights and potential of Lemma~\ref{lem:diamdrift}. Replace the two sweeps there by $E$ independent gates. For a fixed root let $I_t$ be the total parent weight of disagreeing lifted edges after $t$ gates. The next mean crossing weight is $I_t/E$. A flip creates disagreements only on incident edges of total weight at most $C$ times the crossing weight, uniformly in the weight parameter $0<\eta\le1$. Thus $\mathbb E[I_{t+1}\mid\mathrm{past}]\le(1+C/E)I_t$, giving
\[
 \mathbb E[G_++G_-\mid x]\le E^{-1}\sum_{t=0}^{E-1}(1+C/E)^t I_0\le e^C I_0
\]
for the cumulative favorable and unfavorable crossing weights.

Conversely $\mathbb E[G_+\mid x]\ge c_1 I_0$ uniformly in $\eta$. For each initially disagreeing lifted edge require its physical gate to fire first among edges meeting its endpoints and, in the unfavorable case, the chosen sibling. For an unfavorable edge also prescribe the one or two subsequent witness gates and outcomes of Lemma~\ref{lem:diamdrift}. The favorable crossing obtained has weight at least the initial weight divided by $Q+1$. Reserve consecutive thirds of the block for the at most three prescribed gates. Require one occurrence of the specified gate in each used third and forbid other gates meeting the at most three vertices throughout. For $E\ge6\Delta$ the scheduling probability is at least $(\lfloor E/3\rfloor/E)^3(1-3\Delta/E)^E$, uniformly positive at bounded degree. The coin outcomes also have uniformly positive probability. Apply the bounded multiplicity estimate in the lemma. For $E<6\Delta$ use Theorem~\ref{th:rand-profile} on the bounded-size graph. Taking $\eta$ small in the signed drift calculation gives $\mathbb E[Z_o(x')\mid x]\le Z_o(x)-c_2I_0$. Minimization over roots and killing at extinction give failure probability at most $c^{-1}a^D\rho^j$ after $j$ blocks, with $a>1,\rho<1$ as there.

\paragraph{Degree $\Delta-1>Q$.}
Use the crossing groups and frozen path distributions in Section~\ref{sec:high}. Before each gate up to consensus let $J_t\in[0,1]$ be the path average of the indicator that the gate crosses a disagreement and meets that path. At least one quarter of the ordered pairs retain opposite bits since fewer than $\max\{1,\lfloor s_0/2\rfloor\}$ vertices have flipped in the group. Each such path contains a disagreeing edge. Hence $\mathbb E[J_t\mid\mathrm{past}]\ge1/(4E)$. For the consensus time $\tau$, convexity on $[0,1]$ gives the nonnegative supermartingale
\[
 \exp\left(\frac{1-e^{-1}}{4E}(t\wedge\tau)
 -\sum_{j=1}^{t\wedge\tau}J_j\right).
\]
Consensus occurs almost surely by connectivity and independence. Stop at bounded times and apply Fatou to get, except with probability $\delta/2$,
\[
 \tau\le\frac{4E}{1-e^{-1}}\left(\sum_{j\le\tau}J_j+\log(2/\delta)\right).
\]
The sum is the path cost in \eqref{eq:pathsum}. Its proof conditions on the edge before sampling the crossing coin. The group and scalar estimates count crossings and apply unchanged, with failure probability $\delta/4$ in each of \eqref{eq:pathsum} and \eqref{eq:scalar}. They bound the sum by $C[D^\alpha n^{1-\alpha}+\log(4/\delta)]$.
\end{proof}

\subsection{The seed for a fresh matching at every layer}
\begin{lemma}[Two-copy seed for independent uniform matchings]\label{lem:iidseed}
Independent uniform maximum matchings on $K_n$, with independent Haar gates on their edges, give $b\le z$ in $O_q(\log(n/z))$ layers for $0<z\le1$.
\end{lemma}
\begin{proof}
First reserve a prefix of $r=\ceil{2+\log(2/z)/\log 2}$ layers. For odd $n$, the probability that a vertex is missed throughout is at most $n^{1-r}\le z/2$, by a union bound. For even $n$ coverage is automatic. Conditional on a covering prefix list, Section~\ref{sec:support} gives the support description. The suffix is independent.

Read this suffix backwards. In a layer beginning with smaller side $s\ge1$ the number $J$ of crossings is just the number of matched cut edges. Indeed the gates are disjoint. We have $J\le s$ and $\EE[J\mid\text{past}]\ge s/2$, since a specified smaller-side vertex is matched across with probability at least $1/2$. Hence $J\ge s/4$ with probability at least $1/3$. Call such a layer good. Consensus occurs almost surely, since every nonconstant layer has conditional probability bounded below of a crossing and the signs at crossings are fresh.

Apply \eqref{eq:scalar} with $h(s)=1/s$, $r=1/2$ in the notation of that estimate, $\lambda=1/10$, $c=3/20$. Except with probability $\delta$, the accumulated cost to consensus is at most $C(\log n+\log(1/\delta))$. Each good layer contributes at least $1/8$, since the smaller side before any crossing is at most $2s$. Count all layers after stopping as good. By thinning the conditional probabilities, the number of good layers among the first $t$ dominates a binomial variable with parameters $t,1/3$. Its probability of being less than $t/6$ is at most $e^{-t/24}$. Thus $C\log(n/\delta)$ layers suffice except with probability $2\delta$. Take $\delta=z/(4n)$, union bound over the output sites, and add the probability of missing coverage.
\end{proof}

\subsection{When branching delays spreading}

The next obstruction comes from the repeated loss of support at a branching vertex.

\begin{theorem}[Counterexample to convergence in lightcone depth]\label{th:barrier}
Let $G_H$ be the complete $b$-ary tree of height $H$ with qubits ($q=2$) at the vertices, for any fixed $b \ge 17$.
Repeat any ordered proper edge coloring of $G_H$ with $\chi$ colors.
For fixed $0 < \eps < 1$ and $k \ge 2$, the lightcone depth $T_{\rm LC}$ and strong design depth obey
\begin{equation}
 2H \;\le\; T_{\rm LC} \;\le\; 2\chi H, \qquad
 T_k(\eps) \;\ge\; T_{2}(\eps) \;\ge\; \exp\!\big(\Omega(\sqrt{\log n})\big).
 \label{eq:barrier}
\end{equation}
Concretely, for $H \ge 22$ put $\ell = \lfloor \sqrt{H+99} - 10 \rfloor$.
At every depth $t \le \chi\, 2^\ell$ (including partial sweeps), a two-query test using only $U \otimes U^*$ achieves distinguishing bias at least $1 - 4^{-\ell} - \ell(0.388)^\ell$.
\end{theorem}

\begin{proof}[Proof sketch]
Initialize a single-site Pauli operator at the root of $G_H$ and track its support under the forward two-copy Markov chain.
Even though causal paths reach every leaf within $2\chi H$ layers, each downward move into a child subtree competes against $b \ge 17$ quiet sibling branches that repeatedly erode the parent.
By inductively doubling the time window $2^j$ while adding a collar of height linear in $j$ (giving quadratic total height $H \sim \ell^2$), we bound the probability that the Pauli support reaches any of $\ell$ target vertices within $\chi\, 2^\ell$ layers, yielding the explicit $U \otimes U^*$ bias bound.
The full proof is in Appendix~\ref{sec:treebarrier}.
\end{proof}

On the complete $17$-ary qubit tree ($\Delta = 18$), three depth scales coexist on the exact same graph: the lightcone depth and the weak relative-error $k$-design depth (Theorem~\ref{th:main}) are both $\Theta(\log n)$, whereas every fixed periodic sweep requires depth super-polynomial in the diameter, with $T_k(\eps)/T_{\rm LC} > 2^\ell/(2H)$ for strong security; as we show in Section~\ref{sec:designed}, allowing a designed matching schedule restores $\Theta(\log n)$ strong depth on this very tree.

Next we show that the high-degree erosion mechanism discovered for periodic sweeps on $b$-ary trees persists---and becomes even more transparent---in i.i.d.\ random-edge circuits (Figure~\ref{fig:erosion}).
The simplest graph separating random-edge strong $2$-designs from the causal lightcone is the \emph{caterpillar} $G_{L,d}$, obtained from a backbone path $x_0, \dots, x_{L-1}$ by attaching $d$ pendant leaves to every backbone vertex ($n = L(d+1)$ sites, $E = n-1$ edges).

\begin{figure}[t]
\centering
\definecolor{figNavy}{HTML}{1B3A5C}
\definecolor{figTeal}{HTML}{1F6E7A}
\definecolor{figCoral}{HTML}{B83B3B}
\definecolor{figAmber}{HTML}{C67D1E}
\definecolor{figSlate}{HTML}{475569}
\definecolor{figBorder}{HTML}{CBD5E1}
\definecolor{figSoftNavy}{HTML}{EEF4F9}
\definecolor{figSoftTeal}{HTML}{E8F5F3}
\definecolor{figSoftCoral}{HTML}{FCEEEE}
\definecolor{figSoftAmber}{HTML}{FFF6E5}
\definecolor{figSoftGray}{HTML}{F8FAFC}
\begin{tikzpicture}[
  >=Stealth,
  font=\sffamily,
  panelbox/.style={draw=figBorder, fill=figSoftGray!70, rounded corners=6pt, line width=0.8pt},
  bit1/.style={circle, draw=figNavy, fill=figNavy, inner sep=0pt, minimum size=6.0pt},
  bit0/.style={circle, draw=figSlate, fill=white, line width=0.85pt, inner sep=0pt, minimum size=6.0pt},
  bit1t/.style={circle, draw=figTeal, fill=figTeal, inner sep=0pt, minimum size=6.0pt},
  gate/.style={draw=figNavy, fill=figSoftNavy, rounded corners=2pt, line width=0.75pt,
               minimum width=0.62cm, minimum height=0.56cm, font=\tiny\bfseries, text=figNavy}
]

\draw[panelbox] (0, 0) rectangle (4.76, 6.80);
\node[anchor=west, font=\sffamily\bfseries\footnotesize, text=figNavy]
  at (0.20, 6.48) {(a) Biased voter gate rule};

\node[bit1, minimum size=5pt] at (0.46, 6.02) {};
\node[anchor=west, font=\tiny, text=figNavy] at (0.59, 6.02) {active (`1')};
\node[bit0, minimum size=5pt] at (2.38, 6.02) {};
\node[anchor=west, font=\tiny, text=figSlate] at (2.51, 6.02) {quiet (`0')};

\draw[draw=figBorder, fill=white, rounded corners=4pt, line width=0.6pt]
  (0.20, 4.78) rectangle (4.56, 5.70);
\node[bit0] (a0u) at (0.56, 5.40) {};
\node[bit0] (a0d) at (0.56, 5.08) {};
\draw[draw=figSlate, line width=0.7pt] (a0u) -- (1.06, 5.40) (a0d) -- (1.06, 5.08);
\node[gate] (g0) at (1.38, 5.24) {$U_e$};
\draw[draw=figSlate, line width=0.7pt, ->] (1.70, 5.40) -- (2.18, 5.40);
\draw[draw=figSlate, line width=0.7pt, ->] (1.70, 5.08) -- (2.18, 5.08);
\node[bit0] at (2.36, 5.40) {};
\node[bit0] at (2.36, 5.08) {};
\node[anchor=west, font=\scriptsize, text=figSlate] at (2.60, 5.24) {\texttt{00} $\to$ \texttt{00} (fixed)};

\draw[draw=figBorder, fill=white, rounded corners=4pt, line width=0.6pt]
  (0.20, 3.68) rectangle (4.56, 4.60);
\node[bit1] (a1u) at (0.56, 4.30) {};
\node[bit1] (a1d) at (0.56, 3.98) {};
\draw[draw=figSlate, line width=0.7pt] (a1u) -- (1.06, 4.30) (a1d) -- (1.06, 3.98);
\node[gate] (g1) at (1.38, 4.14) {$U_e$};
\draw[draw=figSlate, line width=0.7pt, ->] (1.70, 4.30) -- (2.18, 4.30);
\draw[draw=figSlate, line width=0.7pt, ->] (1.70, 3.98) -- (2.18, 3.98);
\node[bit1] at (2.36, 4.30) {};
\node[bit1] at (2.36, 3.98) {};
\node[anchor=west, font=\scriptsize, text=figNavy] at (2.60, 4.14) {\texttt{11} $\to$ \texttt{11} (fixed)};

\draw[draw=figAmber!70, fill=white, rounded corners=4pt, line width=0.8pt]
  (0.20, 0.76) rectangle (4.56, 3.48);
\node[anchor=west, font=\scriptsize\bfseries, text=figAmber!90!black]
  at (0.34, 3.24) {Discordant pair (\texttt{10} or \texttt{01})};

\node[bit1] (du) at (0.52, 2.30) {};
\node[bit0] (dd) at (0.52, 1.92) {};
\draw[draw=figSlate, line width=0.7pt] (du) -- (0.94, 2.30) (dd) -- (0.94, 1.92);
\node[gate, draw=figAmber, fill=figSoftAmber, text=figAmber!90!black] (gd) at (1.26, 2.11) {$U_e$};

\draw[draw=figTeal, line width=1.2pt, ->] (1.58, 2.28) to[out=22, in=180] (2.30, 2.68);
\node[bit1t] at (2.52, 2.82) {};
\node[bit1t] at (2.52, 2.52) {};
\node[anchor=west, font=\scriptsize\bfseries, text=figTeal, align=left]
  at (2.70, 2.67) {expand\\[-1pt]$p = \tfrac{q^2}{q^2+1}$};

\draw[draw=figCoral, line width=1.2pt, ->] (1.58, 1.94) to[out=-22, in=180] (2.30, 1.40);
\node[bit0] at (2.52, 1.54) {};
\node[bit0] at (2.52, 1.24) {};
\node[anchor=west, font=\scriptsize\bfseries, text=figCoral, align=left]
  at (2.70, 1.39) {erode\\[-1pt]$1{-}p = \tfrac{1}{q^2+1}$};

\node[font=\tiny, text=figSlate, align=center]
  at (2.38, 0.38) {Backwards support step on edge $e=(u,v)$};

\draw[panelbox] (5.02, 0) rectangle (10.34, 6.80);
\node[anchor=west, font=\sffamily\bfseries\footnotesize, text=figNavy]
  at (5.22, 6.48) {(b) Caterpillar $G_{L,d}$ \normalfont\scriptsize\color{figSlate}(Theorem~\ref{th:caterpillar})};

\draw[draw=figTeal, line width=1.25pt, dashed, ->] (5.68, 5.66) -- (9.68, 5.66);
\node[font=\scriptsize\bfseries, text=figTeal, fill=figSoftTeal, draw=figTeal!50,
      rounded corners=2.5pt, inner xsep=4pt, inner ysep=1.5pt]
  at (7.68, 5.98) {Lightcone: $O(EL)$};

\draw[draw=figCoral, line width=1.35pt, ->] (5.68, 4.92) -- (7.36, 4.92);
\node[font=\scriptsize\bfseries, text=figCoral, fill=figSoftCoral, draw=figCoral!50,
      rounded corners=2.5pt, inner xsep=4pt, inner ysep=1.5pt]
  at (7.76, 5.22) {Voter front: $\Theta(EL\ln d)$};

\coordinate (x0) at (5.68, 3.92);
\coordinate (x1) at (6.68, 3.92);
\coordinate (x2) at (7.68, 3.92);
\coordinate (x3) at (8.68, 3.92);
\coordinate (x4) at (9.68, 3.92);

\draw[draw=figNavy, line width=1.35pt] (x0) -- (x1);
\draw[draw=figSlate!80, line width=1.1pt] (x1) -- (x2) -- (x3) -- (x4);

\foreach \pt in {x0, x1, x2, x3, x4} {
  \foreach \dx in {-0.27, -0.09, 0.09, 0.27} {
    \draw[draw=figSlate!65, line width=0.65pt] (\pt) -- ($(\pt)+(\dx, -1.22)$);
    \node[bit0, minimum size=4.4pt] at ($(\pt)+(\dx, -1.22)$) {};
  }
}

\draw[draw=figCoral, line width=0.95pt, ->] ($(x1)+(-0.30,-1.08)$) to[bend left=22] ($(x1)+(-0.14,-0.18)$);
\draw[draw=figCoral, line width=0.95pt, ->] ($(x1)+(0.30,-1.08)$) to[bend right=22] ($(x1)+(0.14,-0.18)$);

\node[bit1, minimum size=7.8pt] at (x0) {};
\node[bit1t, minimum size=7.8pt] at (x1) {};
\node[bit0, minimum size=7.8pt] at (x2) {};
\node[bit0, minimum size=7.8pt] at (x3) {};
\node[bit0, minimum size=7.8pt] at (x4) {};

\node[font=\scriptsize\bfseries, text=figNavy, above=5pt] at (x0) {$x_0$};
\node[font=\scriptsize\bfseries, text=figTeal, above=5pt] at (x1) {$x_1$};
\node[font=\scriptsize, text=figSlate, above=5pt] at (x2) {$x_2$};
\node[font=\scriptsize, text=figSlate, above=5pt] at (x3) {$x_3$};
\node[font=\scriptsize, text=figSlate, above=5pt] at (x4) {$x_4$};

\draw[decorate, decoration={brace, amplitude=4pt, mirror}, draw=figCoral, line width=0.85pt]
  ($(x1)+(-0.33,-1.46)$) -- ($(x1)+(0.33,-1.46)$);
\node[font=\scriptsize\bfseries, text=figCoral, align=center]
  at ($(x1)+(0,-1.88)$) {$d$ quiet leaves\\[-1pt]\normalfont\tiny push $x_1 \to \texttt{0}$};

\draw[decorate, decoration={brace, amplitude=4pt, mirror}, draw=figNavy!70, line width=0.8pt]
  ($(x2)+(-0.18,-1.46)$) -- ($(x4)+(0.30,-1.46)$);
\node[font=\scriptsize, text=figNavy, align=center]
  at ($(x3)+(0.08,-1.84)$) {backbone of\\[-1pt]length $L$};

\node[draw=figCoral!45, fill=white, rounded corners=3pt, inner xsep=5pt, inner ysep=3.2pt,
      font=\tiny, text=figNavy, align=center, text width=4.68cm]
  at (7.68, 0.72) {Each hop across $x_i$ faces $d$ quiet pendant leaves that repeatedly erode $x_i$ back to \texttt{0}, multiplying the mixing time by $\ln d$.};

\draw[panelbox] (10.60, 0) rectangle (15.60, 6.80);
\node[anchor=west, font=\sffamily\bfseries\footnotesize, text=figNavy]
  at (10.80, 6.48) {(c) $b$-ary tree collar \normalfont\scriptsize\color{figSlate}(Theorem~\ref{th:barrier}, \ref{th:dary-rand})};

\fill[figSoftAmber!80, rounded corners=3pt] (10.80, 3.84) rectangle (15.40, 6.02);
\draw[draw=figAmber!70, dashed, line width=0.75pt]
  (10.80, 3.84) -- (15.40, 3.84);
\node[anchor=west, font=\tiny\bfseries, text=figAmber!85!black]
  at (10.88, 5.84) {Collar};

\coordinate (rt) at (12.82, 5.78);
\coordinate (c1) at (11.68, 4.98);
\coordinate (c2) at (12.82, 4.98);
\coordinate (c3) at (13.96, 4.98);
\coordinate (g1) at (11.18, 4.02);
\coordinate (g2) at (12.00, 4.02);
\coordinate (g3) at (12.82, 4.02);
\coordinate (g4) at (13.64, 4.02);
\coordinate (g5) at (14.46, 4.02);

\draw[draw=figNavy, line width=1.1pt] (rt) -- (c2);
\draw[draw=figSlate!75, line width=0.85pt] (rt) -- (c1) (rt) -- (c3);
\draw[draw=figSlate!65, line width=0.75pt]
  (c1) -- (g1) (c1) -- (g2)
  (c2) -- (g2) (c2) -- (g3) (c2) -- (g4)
  (c3) -- (g4) (c3) -- (g5);

\draw[draw=figCoral, line width=0.9pt, ->] (11.90, 4.98) to[bend left=18] (12.64, 5.04);
\draw[draw=figCoral, line width=0.9pt, ->] (13.74, 4.98) to[bend right=18] (13.00, 5.04);
\node[font=\tiny\bfseries, text=figCoral] at (12.82, 4.52) {sibling erosion};

\foreach \gx in {11.18, 12.00, 12.82, 13.64, 14.46} {
  \draw[draw=figNavy!55, top color=figSoftNavy!95, bottom color=figSoftGray, line width=0.7pt]
    (\gx, 3.96) -- (\gx-0.34, 2.38) -- (\gx+0.34, 2.38) -- cycle;
}
\node[font=\scriptsize\bfseries, text=figNavy, fill=white, fill opacity=0.86, text opacity=1,
      rounded corners=2.5pt, inner xsep=4pt, inner ysep=1.5pt]
  at (12.82, 2.86) {quiet subtrees (height $h_\ell$)};

\node[bit1, minimum size=7.8pt] at (rt) {};
\node[font=\scriptsize\bfseries, text=figNavy, right=4pt] at (rt) {$\rho$};
\node[bit0, minimum size=5.8pt] at (c1) {};
\node[bit1t, minimum size=6.2pt] at (c2) {};
\node[bit0, minimum size=5.8pt] at (c3) {};
\foreach \g in {g1, g2, g3, g4, g5} {
  \node[bit0, minimum size=4.8pt] at (\g) {};
}

\draw[draw=figAmber!90!black, line width=0.8pt, <->] (14.96, 3.88) -- (14.96, 5.80);
\node[font=\tiny\bfseries, text=figAmber!85!black, rotate=90]
  at (15.20, 4.84) {$r = \ell{+}2$};

\draw[draw=figNavy!75, line width=0.8pt, <->] (14.96, 2.38) -- (14.96, 3.80);
\node[font=\tiny\bfseries, text=figNavy, rotate=90]
  at (15.20, 3.09) {$h_\ell$};

\draw[draw=figCoral!65, fill=white, rounded corners=4pt, line width=0.8pt]
  (10.80, 0.22) rectangle (15.40, 2.14);
\node[font=\scriptsize, text=figNavy, align=center, text width=4.36cm] at (13.10, 1.18) {
  {\bfseries\color{figCoral} Collar-doubling recursion}\\[2.5pt]
  Quiet siblings block penetration for $2^\ell$ steps across\\[1pt]
  $\sum_{j=1}^{\ell}(j{+}2) \approx \tfrac{1}{2}\ell^2 \le H$ levels\\[2.5pt]
  $\Longrightarrow\; \mathbf{T \ge \exp\!\big(\Omega(\sqrt{H})\big)}$
};

\end{tikzpicture}
\caption{\textbf{Mechanism of high-degree biased voter erosion.}
(a)~\emph{Biased voter gate rule.} In the backwards support chain, agreeing pairs (\texttt{00}, \texttt{11}) are fixed, whereas any discordant edge expands to \texttt{11} with probability $p = q^2/(q^2+1)$ and erodes to \texttt{00} with probability $1-p = 1/(q^2+1)$.
(b)~\emph{Caterpillar $G_{L,d}$ (Theorem~\ref{th:caterpillar}).} Although the causal lightcone crosses the length-$L$ backbone in $O(EL)$ random edges, the $d$ quiet pendant leaves attached to each backbone site repeatedly erode the active front back to \texttt{0}, slowing voter propagation to $\Theta(EL\ln d)$.
(c)~\emph{Complete $b$-ary tree collar-doubling barrier (Theorem~\ref{th:barrier} and \ref{th:dary-rand}).} For qubit sweeps with fixed $b\ge17$, quiet sibling branches inside a collar of depth $r = \ell + 2$ suppress penetration from the active root $\rho$ into deep quiet subtrees of height $h_\ell$ for $2^\ell$ sweeps; stacking collars of total depth $\sum_{j=1}^\ell (j+2) \approx \ell^2/2 \le H$ forces $T \ge \exp(\Omega(\sqrt{H}))$.}
\label{fig:erosion}
\end{figure}

\begin{theorem}[Caterpillar lightcone separation for random edges]\label{th:caterpillar}
Fix integers $L \ge 2$, $d \ge 1$, and $q \ge 2$, and consider $T$ independent $\mathrm{Haar}(\U(q^2))$ gates on i.i.d.\ uniformly random edges of the caterpillar $G_{L,d}$ ($n = L(d+1)$, $E = n-1$).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Strong $2$-design lower bound.} For any $\delta \in (0,1]$ such that $s_\delta := \ln d - \ln\frac{2q^4(1+\delta)}{\delta(q^2-1)} > 0$ and every $T \ge 0$,
\begin{equation}
 \operatorname{Err}_2(T) \;\ge\; \operatorname{Err}_2^{\rm mix}(T) \;>\; 1 - q^{-2} - \exp\!\left(\frac{(q^2-1)(1+\delta)T}{E} - s_\delta(L-1)\right).
 \label{eq:cat_lower}
\end{equation}
Hence achieving $\operatorname{Err}_2(T) \le \eps < 1 - q^{-2}$ requires $T = \Omega_q(E L \ln d)$ gates as $d \to \infty$.
\item \emph{Matching upper bound.} For every $0 < \eps \le 1$, $\operatorname{Err}_2(T) \le \eps$ holds whenever
\begin{equation}
 T \;\ge\; A_q\, E L(3 + 2\ln d) + 2E\left(\frac{q+1}{q-1}\right)^2\ln\frac{35n}{\eps} \;=\; O_q\big(E(L\ln d + \ln(n/\eps))\big).
 \label{eq:cat_upper}
\end{equation}
\item \emph{Faster causal lightcone.} For every starting site $y \in V(G_{L,d})$, every $0 < \eta \le 1$, and $T \ge \ceil{2EL} + \ceil{E\ln(n/\eta)}$, the causal lightcone $C_T(y)$ satisfies $\Pr[C_T(y) = V(G_{L,d})] \ge 1 - \eta - 2e^{-L/4}$.
\end{enumerate}
In particular, whenever $L \ge \ln n$, the causal lightcone fills $G_{L,d}$ in $\Theta(E L)$ gates, whereas strong $2$-design convergence requires $\Theta_q(E L \ln d)$ gates---strictly slower by a factor $\Theta(\ln d)$.
\end{theorem}

\begin{proof}[Proof sketch]
For~(i), we construct an explicit positive super-eigenfunction $f(x_i) = e^{s_\delta i}$ on backbone vertices and $f(z) = a e^{s_\delta i}$ on leaves for the linearized random-edge biased voter operator $I + A$, showing that the $d$ quiet pendant leaves at each $x_i$ create negative drift offsetting the forward step $2pe^{s_\delta}$; a first-moment branching bound then caps $\Pr[x_{L-1} \in D_T \mid D_0 = \{x_0\}]$ and feeds into the $U \otimes U^*$ pair test.
Part~(ii) computes the exact cut profile of $G_{L,d}$ by decomposing cuts across the $L$ star units and applies Theorem~\ref{th:rand-profile}.
Part~(iii) uses a Chernoff bound along the backbone paths to fill $\{x_0,\dots,x_{L-1}\}$ in $\ceil{2EL}$ gates, followed by a union bound over the leaves in $\ceil{E\ln(n/\eta)}$ gates.
Full details are in Appendix~\ref{app:erosion-rand}.
\end{proof}

Escalating from a single layer of pendant leaves to a recursive hierarchy of quiet subtrees turns the $\Theta(\ln d)$ slowdown on caterpillars into a super-polynomial explosion on complete $b$-ary trees.

\begin{theorem}[A large branching factor delays spreading]\label{th:dary-rand}
Consider independent uniform edges of a complete $b$-ary tree of height $H$, with root $\rho$, $E=n-1$ and $b\ge8q^4$. Put $Q=q^2$, $p=Q/(Q+1)$ and
\[
 h_\ell=\ell(\ell+1)/2,\qquad
 T_\ell=2^\ell\left\lfloor E/(2pQ)\right\rfloor .
\]
Let $\ell\ge0$, $m\ge1$ be integers with $h_\ell+m\le H$. For any vertex $x$ at depth $m$ and any $0\le T\le T_\ell$ the voter process satisfies
\begin{equation}\label{eq:dary_reach}
 \Pr[x\in D_T\mid D_0=\{\rho\}]
 \le \frac{2Q}{b}\left(\frac{2Q}{b+2}\right)^{m-1}.
\end{equation}
For each mixed two-query word, there is a test with bias at least $1-2Q^{-m}$ throughout this range of gate counts.
\end{theorem}

\begin{proof}
A branch is quiet if its root is occupied for at most a small fraction of its parent's total occupation time, in expectation. Write $Y_z(s)=\sum_{t<s}\Pr[z\in D_t]$. For a nonroot vertex $z$ with parent $u$, quietness with factor $\vartheta$ up to $T$ means $Y_z(s)\le\vartheta Y_u(s)$ for every $s\le T$ and every initial set outside that subtree. Set
\[
 \vartheta=\frac1{2Q},\qquad \kappa=\frac{2Q}{b+2}\le\frac{\vartheta}{2},
 \qquad \beta=b\kappa^2\le\frac12 .
\]
At time $T_0$ the entry bound of Lemma~\ref{lem:app-quiet-branch}(i) makes every subtree quiet with factor $\vartheta$.

Suppose all nonroot subtrees of height at least $h$ are quiet with this factor up to $T$. We claim that for $s\le2T$, a subtree of height at least $h+j$ satisfies
\begin{equation}\label{eq:tree-refined}
 Y_z(s)\le a_jY_u(s)+\beta^j(pT/E)Y_u(\min\{s,T\}),
 \qquad a_0=\vartheta,\quad a_j=\kappa\ (j\ge1).
\end{equation}
For $j=0$ split at time $T$ if necessary. Unless the subtree has already been entered, quietness applies again conditional on the state at $T$. The extra occupation is at most $T$ times the probability of entry by $T$, which is at most $(p/E)Y_u(T)$.
For the induction step apply~\eqref{eq:tree-refined} to all $b$ children. The one-site inequality~\eqref{eq:app-onesite} at discount zero gives
\[
 Y_z(s)\le\kappa Y_u(s)+\kappa b\beta^j(pT/E)Y_z(\min\{s,T\}).
\]
On the shorter interval ordinary inheritance gives $Y_z\le\kappa Y_u$. This supplies the second factor of $\kappa$ needed for $\beta^{j+1}$ and proves the claim.

Taking $T=T_\ell$ and $j=\ell+1$ makes the coefficient at most
$\kappa+2^{-\ell-1}2^\ell\vartheta\le\vartheta$.
Thus doubling the time costs only $\ell+1$ additional levels. Summing these increments gives $h_\ell$. Along the path to $x$, all the off-path child subtrees before $x$ now have height at least $h_\ell$. Part~(ii) of Lemma~\ref{lem:app-quiet-branch} gives~\eqref{eq:dary_reach} with initial factor $2Q/b$ and subsequent factors $\kappa$.

There are at least $m$ sites at depth $m$. Test whether the support hits any $m$ of them. Reversal invariance and~\eqref{eq:dary_reach} bound this probability by $m(4Q)^{-m}\le Q^{-m}$ for either query order. Under Haar the probability of missing the entire set is at most $Q^{-m}$. The difference proves the bias bound.
\end{proof}

\begin{corollary}[Error before the tree has mixed]\label{th:forestlower}
For $H\ge2$ put $s=\lfloor\sqrt{2H}\rfloor$. For every mixed word the bias can be at least $1-2q^{-2s}$ through $T_{s-2}$ gates. In particular at any smaller error a strong two-design requires
\begin{equation}\label{eq:dary_lower}
 T>T_{s-2}>\frac{E}{32q^2}\,2^{\sqrt{2H}} .
\end{equation}
\end{corollary}
\begin{proof}
Choose $m=s$ and $\ell=s-2$. Then $h_\ell+m=(s^2-s+2)/2\le H$.
Since $E\ge b\ge8Q^2$, $T_0\ge E/(4pQ)>E/(4Q)$. The stated inequality follows from $s>\sqrt{2H}-1$.
\end{proof}

\begin{theorem}[Uniform random edges on highly branching qubit trees]\label{th:qubit-tree-43}
Fix $b\ge43$ and take $H$ sufficiently large. On a complete $b$-ary tree of height $H$, with $q=2$, there is
$c_b>0$ such that throughout the first $n\exp(c_b\sqrt H)$ independent
uniform edge updates, every prescribed mixed two-query word admits a test
of bias $1-\exp(-\Omega_b(H))$.
\end{theorem}

\begin{proof}[Proof sketch]
The proof passes to rate-$5$ continuous-time Poisson edge clocks (expansion rate $4$, erosion rate $1$, preserving unions of seeds) and proceeds in three stages: infinite-tree supermartingale decay, finite-tree time-doubling across a leaf cut, and reduction to a mixed two-query test.

First, orient the infinite $(b+1)$-regular tree toward an end with vertex weights multiplying by $z > \sqrt{b}$ toward the parent, and put $W = \sum_v w_v X_v$. For $b \ge 62$, $W$ itself is a supermartingale ($\mathcal L W \le 0$). For $43 \le b \le 61$, we construct a supermartingale $F = \sum_u w_u f(s_u, a_u, k_u) - \tau \sum_{u \to v} w_u G$ tracking active-neighbor pairs on each star (with a two-star correction $\tau > 0$ only at $b = 43$), solving a $4(b+1)+3$ rational linear system so that $F \ge W/10$, $F(\{v\}) = w_v$, and $\mathcal L F \le 0$. Exact rational arithmetic (checked in the accompanying \texttt{\%PY} verifier) verifies positivity of the drift margin over all $14\,620$ two-star states at $b = 43$, yielding $\Pr_x[y\text{ ever occupied}] \le 10 z^{-\operatorname{dist}(x,y)}$.

Second, delete all vertices below height $0$ to model leaf returns. Any excursion visiting the height-$h$ cut must traverse $L$ levels down and back; because $b/z_*^2 < 1$ for $z_* = (\sqrt{b}+z)/2$, summing over the $b^s$ branches at depth $s \ge L$ pays a geometric factor $\eta^L$ ($\eta \in (b/z_*^2, 1)$). Splitting a time-$2T$ path at $T$ and counting candidate return arrows across the cut allows us to double the time horizon $T = 2^j$ at the cost of $L = O_b(j+1)$ height levels, proving $p_{2^j}(x,y) \le K \alpha_j^{-d(x,y)}$ whenever both endpoints have height at least $h_j = O_b((j+1)^2)$.

Third, embed the finite tree of height $H$ below a root at height $H$, choose $x$ at depth $\lfloor H/3\rfloor$ and $H$ descendants $S$ at depth $\lfloor 2H/3\rfloor$, and set $j = \lfloor c\sqrt{H}\rfloor$ so $h_j \le H/3$. Reaching $x$ or the root from $S$ by time $2^j$ has probability $\exp(-\Omega_b(H))$; Poissonization transfers this to $(n-1)2^j \ge n\exp(c_b\sqrt{H})$ discrete gates, and support--voter duality with the mixed test hitting $S$ yields bias $1 - \exp(-\Omega_b(H))$. The complete proof (with the exact rational verifier) is given in Appendix~\ref{app:proof-th:qubit-tree-43}.
\end{proof}
\subsection{Propagation on complete trees}
\begin{theorem}[Propagation on complete trees in the moderate branching regime]\label{th:moderate}
On the complete $b$-ary tree of height $H\ge1$, suppose that either $q=2$ and $2\le b\le31$, or $b\ge2$ and $(Q+1+b)^2<bQ^2$. There are constants $a,C$ depending only on $q,b$ such that
\[
 T\ge C n H \big(\log(H+2)\big)^a\log(n/\eps)
\]
uniform random edges suffice for strong measurable two-query error $\eps$.
\end{theorem}
\begin{proof}[Proof sketch]
For $b \le Q$ the result is covered by Theorem~\ref{th:randdiam}, so assume $b > Q$ and pass to rate-$1$ Poisson edge clocks (with independent OR arrows of rate $p$ and AND arrows of rate $1-p$, which is monotone under vertex deletion and independent across disjoint subtrees). The core objective is to establish a strict discounted star-transmission threshold $b g^2 > 1$ for some discount $\mu > 0$, from which survival and full tree mixing follow.

For qubits with $b \le 22$ (or whenever the strict polynomial condition $(Q+1+b)^2 < bQ^2$ holds), retaining only the $b$ other neighbors of a vertex $v$ (each with $b$ frozen children) yields a finite linear system for the discounted transmission probability $G_x(k) = \EE[e^{-\mu\tau}]$ from state $(x,k)$ to a target neighbor $w$. Exact integer elimination at $\mu = 10^{-4}$ verifies $b G_1(1)^2 > 1$ throughout $2 \le b \le 22$.

For the harder qubit regime $23 \le b \le 31$, the one-star truncation no longer suffices and we iterate a finite-height helper-tree recursion. Rescaling arrow rates to $4$ and $1$, we track lower bounds $F_k$ on transmission from an active source with $k$ active helpers, evolving independent one-star dynamics at the $b$ helpers until the source either transmits or receives an incoming AND arrow, and dominating the return continuation by a simpler death-only helper process. Evaluating the resulting monotone integral operator over $s \in [0,12]$ by $8$-point closed Newton--Cotes quadrature with rigorous Taylor and rounding error bounds (reproducible via the integer-only \texttt{\%FAST} script) achieves $b F_1^2 > 1$ in $2$ to $11$ iterations across $b = 23,\dots,31$ (e.g., $b F_1^2 > 1.0016$ after $11$ updates at $b = 31$).

By continuity, $b g^2 > 1$ persists at a small positive discount $\mu > 0$ on a fixed finite helper tree. Along any long path in the tree, interior vertices enjoy this strict branching factor while finitely many steps near the root and leaves pay only a constant prefactor, yielding return-probability and subtree-collection bounds that convert to the stated random-edge gate count. The complete proof (with the integer verifier) is given in Appendix~\ref{app:proof-th:moderate}.
\end{proof}

\section{From two queries to \texorpdfstring{$k$}{k} queries}\label{sec:general}

For forward queries we can count connected blocks without following the path of any one operator. In the strong measurable problem we first isolate two intervals that mix one opposite pair of copies. Strong relative error requires an additional argument because the test may select an exponentially rare outcome. These three arguments correspond to the three columns of Table~\ref{tab:orders}.

\subsection{What changes with the order?}\label{sec:app-all}
For a weak relative design the comparison is with the Haar probabilities
of parallel forward experiments. In a strong relative design the same
multiplicative comparison must hold for every outcome of every allowed
adaptive experiment. In particular a strong relative bound implies
the corresponding additive bound. On a chain the difference already
appears at order two. A weak relative test mixes in logarithmic depth,
whereas a two-query test across its endpoints needs linear depth.

\begin{theorem}[Connected blocks, independent pairs and matchings]\label{th:arbitrary-orders}
Let $q,n,k\ge2$ and $0<\eps\le1$. Set
\[
 B=k\min\{\log(2k),n\}+\log(2k)\log n,\qquad
 H=nk+\log(1/\eps).
\]
On a fixed schedule, $O_q(k+\log(n/\eps))$ disjoint connected blocks suffice for weak relative error $\eps$ and $O_q(H)$ suffice for strong relative error $\eps$. For independent uniform maximum matchings both counts apply in layers, also for odd $n$. For i.i.d.\ pairs with minimum cut probability $c>0$, the corresponding gate counts are $O_q((B+\log(1/\eps))/c)$ and $O_q(H/c)$, respectively.
On the alternating open qubit chain the strong relative count improves
to $O(nk/\log(1+k)+\log(1/\eps))$ layers.
\end{theorem}
\begin{proof}
The weak estimates are proved in Section~\ref{app:weakall}.
The loss in passing from weak relative to strong relative error
is at most $q^{2nk}$ by Theorem~\ref{th:weakstrongrelative}.
Substitute $\eps q^{-2nk}$ in the weak estimates and use $B=O(nk)$.
The chain improvement uses decay separately on each new moment
space, as proved in Theorem~\ref{th:rel-chain}.
\end{proof}

\paragraph{Refinements.}
Table~\ref{tab:orders} gives the general counts from the formal library
and the indicated chain specialization. We distinguish the following
further consequences, whose proofs are given separately.
Theorem~\ref{th:fastmatch} gives $O_q(k+\log n)$ matching layers
and $O_q(n(k+\log n))$ uniform pairs for weak relative error.
On qubits the last column improves to
$O(nk/\log(1+\min\{n,k\}))$ for maximum matchings and
$O_d(nk/L_k)$ for a box with consecutive parity layers along
each axis and $k\le\exp(c_d n^{1/d})$.
See Theorems~\ref{th:rel-match-extra} and~\ref{th:rel-grid-extra}.
Theorems~\ref{th:rel-order} and~\ref{th:rel-cut-extra} specify
the lower bounds. For strong measurable error the two-query costs
are paid only twice by Proposition~\ref{prop:windows-new} and
Theorem~\ref{th:rand-expander-k}. In particular the bounded-degree
sweep row does not require the order of the edges to repeat.

\subsection{Weak relative designs at arbitrary order}\label{app:weakall}

We count disjoint intervals of the gate list whose union of edges is connected on all $n$ sites. We call such an interval a \emph{connected block}. Gates between the blocks are unrestricted two-site Haar gates. All gates are independent conditional on the schedule. For a random schedule we compare the averaged channel with Haar. In this subsection $n,q\ge2$, $k\ge1$ and $0<\eps\le1$. Sufficient counts are rounded up.

\begin{theorem}[Connected blocks and independent edges]\label{th:weakall}
Put
\[
 A_q=k\min\{n\log q,\log(2kq)\}+\log(2kq)\log n+\log(1/\eps).
\]
For fixed $q$, weak relative error at most $\eps$ at order $k$ is attained with $O_q(A_q)$ connected blocks in any fixed list. For independent edges with a common distribution giving every nontrivial cut probability at least $p>0$, $O_q(A_q/p)$ gates suffice. In particular $p=\lambda/E$ works for uniform edges of an $E$-edge graph with minimum cut $\lambda$. The block bound applies to sweeps in any order, even a different order each time, and to grid circuits in which a bounded number of layers covers a connected graph.
\end{theorem}

\begin{theorem}[Uniform matchings and uniform pairs]\label{th:fastmatch}
For fixed $q$, put $B_q=(\log q)(k+\log n)+\log(1/\eps)$. Independent uniform maximum matchings on the complete graph suffice in $O_q(B_q)$ layers. This includes odd $n$ with one idle site per layer. Independent uniform pairs suffice in $O_q(n B_q)$ gates.
\end{theorem}

The constants in both theorems can be taken absolute using the path gap in Proposition~\ref{prop:weakmatchrate} below. For fixed $q$ we prove Theorems~\ref{th:weakall} and~\ref{th:fastmatch} together in the four subsubsections below, using only Proposition~\ref{prop:allq} for the gap. In particular the bound for matchings improves the order dependence of Theorem~\ref{th:weakmatch}. We use Li's partition method~\cite{Li}, with a separate argument for exposure without replacement and a degree reduction on \emph{every} part for general schedules.

\begin{corollary}[Open qubit line and random pairs, Li~\cite{Li}]\label{cor:liweak}
For $q=2$, $n$ sufficiently large, $2\le k\le 2^n$ and $0<\eps<1$, the weak relative design depths of alternating brickwork on the open line and the gate counts of independent uniform pairs are respectively $\Theta(k+\log(n/\eps))$ and $\Theta(n(k+\log(n/\eps)))$.
\end{corollary}
This is the common range obtained from Theorems~1 and~2 of Ref.~\cite{Li} by taking the parameter $\delta=1/2$ in the line bound. The line proof there uses additional representation estimates. For general $q$ the fixed-schedule bound of Theorem~\ref{th:arbitrary-orders} applies to the line.

\subsubsection{Comparison with random partitions}

We prove Theorems~\ref{th:weakall} and~\ref{th:fastmatch} together. Write $N=q^n$. At degree $d$ the moment matrix $M$ is the expectation of $U^{\otimes d}\otimes U^{*,\otimes d}$. Let $P$ denote its global Haar value, and $P_C$ the Haar projection on a region $C$. Define $K_d(M)$ to be the supremum of $\EE|f(U)|^2$ over homogeneous degree-$d$ polynomials of Haar squared norm one. These are precisely the Choi quadratic forms for the upper CP comparison, since $f(U)=\Tr(X^* U^{\otimes d})$ for some $X$. Write $Y_X=X\otimes\bar X$. Then $\EE|f(U)|^2=\Tr(Y_X^*M)$.

For $M\ge0$, Li's positive-test reduction~\cite[Lemmas~3--4 and Proposition~5]{Li} gives the two-sided relative error as $K_d(M)-1$ and allows us to restrict to $X\ge0$ in the span of $U^{\otimes d}$. The results apply in arbitrary dimension. Passing from $\mathrm{SU}(N)$ to $\U(N)$ leaves both the balanced moments and the squared homogeneous tests invariant under scalar phases. Since $X\otimes\bar X\ge0$ for these tests, $K_d$ is increasing in matrix order on positive moment matrices and is convex.

For a partition $\mathcal P$, let $Q_{\mathcal P}$ be the product of the $P_C$ on parts of size at least two, with identity on singletons. Write $P_e$ for a two-site projection. We describe a random update $\mathcal P\mapsto\mathcal P'$ satisfying
\begin{equation}\label{eq:peel-new}
 P_e Q_{\mathcal P} P_e\le\EE[Q_{\mathcal P'}\mid\mathcal P,e].
\end{equation}
Use an integer $m_0\ge10$ with $g=2/m_0\le c_q$ from Proposition~\ref{prop:allq}, and put $a_0=2m_0/(4m_0-3)$. An internal edge leaves the partition unchanged. On a crossing edge from $i\in A$ to $j\in B$, assume $|A|\le|B|$. If both sizes are below $m_0$ or both are at least $m_0$, merge the parts with probability $g$, and otherwise (with probability $1-g$) detach both endpoints into separate singletons. If instead $|A|<m_0\le|B|$, detach $i$ and attach it to $B$ with probability $a_0$, while with the remaining probability keep $i$ separate and detach $j$ as well. Empty parts are discarded.

This is the conditional, single-edge form of Li's branching inequality~\cite[Lemmas~7--8 and proof of Lemma~10]{Li}.
We explain its extension from qubits. The dimension-dependent input in the proof of Lemma~7 is the path gap in Eq.~(14) there, supplied here by Proposition~\ref{prop:allq}.
With $g m_0=2$, the permutation average over $m_0$ sites in that proof gives the same singleton success probability $2m_0/(4m_0-3)$.
Lemma~8 there then bounds $P_eP_AP_BP_e$ by the mixture of the merged projection and $P_{A\setminus\{i\}}P_{B\setminus\{j\}}$ at the indicated rates.
For unequal size classes use $P_A\le P_{A\setminus\{i\}}P_{\{i\}}$ first.
The identity $P_eP_{\{i\}}=P_e$ lets us insert missing singleton projections on the left of~\eqref{eq:peel-new}, and we bound them by identity on the right.

\subsubsection{Two measures of progress}

Let $b$ count all parts, let $r=n-\max_{C\in\mathcal P}|C|$, and put $\Lambda=2m_0$. Set $w(0)=0$ and for $m\ge1$ use
\[
 w(m)=\Lambda^{1-m_0}(\Lambda^{\min(m,m_0)-1}-1)+(m-m_0)_+,
 \qquad
 Y=w(n)-\sum_C w(|C|),\qquad Z=Y+\delta r.
\]
The increments of $w$ increase to one, so $w$ is superadditive and $1$-Lipschitz. On each crossing the expected decrease of $Y$ is at least some $\kappa>0$ depending only on $m_0$. Indeed, if the larger size $j$ is below $m_0$, the gain in total weight is at least $gw(2)$ in expectation for $j=1$ and at least $(g\Lambda-2)w(j)$ otherwise. For two large parts the gain is at least $g(m_0-1)-2(1-g)=g$. In the mixed case it is at least $2a_0-1-1/\Lambda>0$. This is the drift calculation of Ref.~\cite[Eq.~(21)]{Li}. A full merge always gives at least the expected gain, by superadditivity. Telescoping and $0\le m-w(m)\le m_0$ give
\[
 \kappa(b-1)\le Y\le 2m_0(b-1),\qquad
 \delta r\le Z\le(1+\delta)r .
\]
Choose $0<\delta<\min(1,\kappa/2)$. The change of $Y$ is bounded in absolute value by $2m_0$, and $r$ increases by at most one. On crossings the increment of either $V=Y$ or $V=Z$ is thus bounded above by a bounded random variable of mean at most $-\kappa/2$. Taylor expansion at zero gives constants $\alpha,\gamma>0$ depending only on $m_0$ such that
\begin{equation}\label{eq:edge-drift-new}
 \EE[e^{\alpha V'}\mid \mathcal P,e]\le e^{\alpha V-\gamma\one_{\{e\ {\rm crosses}\}}}.
\end{equation}

\paragraph{From edges to a full time step.}
For a deterministic connected block, the number of crossing decisions is at least $b-1$ with $b$ evaluated at its start. The current parts refine the coarsening obtained by joining the initial parts along all edges already exposed. Every edge reducing the component count of this coarsening forces a crossing. Thus \eqref{eq:edge-drift-new}, multiplied at each step by the compensating factor $e^\gamma$ on a crossing, gives
\begin{equation}\label{eq:block-drift-new}
 \EE e^{\alpha V_{\rm end}}\le e^{(\alpha-cs)V_0}
\end{equation}
with $V=Y$, $s=1$ and $0<c<\alpha$. Extra gates do not increase the exponential moment. For an independent edge with cut bound $p$ and $b>1$, summing the cuts of the parts gives crossing probability at least $bp/2$. This gives \eqref{eq:block-drift-new} with $V=Y$ and $s=p$, by $1-u\le e^{-u}$. On the complete graph a uniform pair crosses with probability at least $r/(n-1)$, since $\sum_C |C|^2\le n(n-r)$. Thus we can also use $V=Z$ and $s=1/n$ in this case.

\paragraph{Independent matchings.}
For a matching we prove \eqref{eq:block-drift-new} with $V=Z$ and $s=1$. Expose a uniform permutation in consecutive pairs. Fix an initially largest part $A$, write $r=n-|A|>0$, and put $a=\delta/[2(1+\delta)]$, $\rho=a/16$, $\eta=\rho/(8\mathrm e)$ and $m=\lfloor\eta n\rfloor$. After $i$ pairs let $H_i$ count crossing decisions and $J_i$ count exposed sites outside the original $A$. Stop within the first $m$ exposures if
\[
 Z_i\le Z_0/2,\qquad H_i\ge\rho r,\qquad
 \text{or}\quad J_i\ge\rho r .
\]
Before stopping, the current value of $n$ minus the largest part size is at least $ar$. Among unexposed sites at least $ar/2$ lie outside their largest current part. For $r\ge n/4$ this follows by subtracting at most $2m$ sites. Otherwise the sites of $A$ other than endpoints of crossings have remained together, since the update can split off only endpoints. This part still contains over half the sites unexposed, and at most $J_i+2H_i$ exposed sites lie outside it. Thus the next uniform pair crosses with probability at least $ar/(2n)$, by summing squared remaining part sizes.

The process $e^{\alpha(Z_i-Z_0)+\gamma H_i}$ is a supermartingale even conditional on the ordered matching. In bounding $\EE e^{\alpha(Z_{\rm end}-Z_0)}$, the first two stopping events contribute at most $e^{-\alpha\delta r/2}$ and $e^{-\gamma\rho r}$ respectively, by conditional expectation over the remaining updates. For the third condition first condition on the complete matching order. Its contribution is at most
\[
 \Pr(J_m\ge\rho r)\le
 \binom r{\lceil\rho r\rceil}(2\eta)^{\lceil\rho r\rceil}
 \le4^{-\rho r}
\]
by sampling without replacement. Paths surviving $m$ exposures contribute at most $(1-(1-e^{-\gamma})ar/(2n))^m$ by conditional expectation with stopped paths discarded. The sum is at most $4e^{-c' r}$ for $n\ge2/\eta$, which suffices for large $r$. For bounded positive $r$ (including the finitely many smaller $n$), a vertex in a smallest initial part is matched outside it with probability at least $1/2$, including odd $n$. On that event at least one crossing decision occurs. The conditional supermartingale bound gives ratio at most $(1+e^{-\gamma})/2$, proving the claim after reducing $c$. When $r=0$ equality holds.

\subsubsection{Removing copies}

For an outer circuit with moment matrix $L$, let
\[
 F_d(\mathcal P,L)=K_d(LQ_{\mathcal P}L^*).
\]
Here and below the degree dependence of moment matrices is suppressed. The two outer draws are independent, with the adjoint law on the right. We need two reductions, according to which measure of progress has contracted.

\paragraph{One copy on every part.}
If the partition has $b_*$ nonsingleton parts and $u$ singletons, then
\begin{equation}\label{eq:prod-degree-new}
 F_d(\mathcal P,L)\le d^{2b_*}q^{2u}F_{d-1}(\mathcal P,L).
\end{equation}
To remove one copy simultaneously on all parts, let $D_C$ depolarize just the first copy of part $C$, of dimension $m=q^{|C|}$, and let $A\ge0$ act on the $d$ copies with arbitrary auxiliary space. Always $A\le m^2D_CA$, since depolarization averages conjugation by an orthogonal unitary basis containing identity. If $A$ commutes with the $d$-fold action of $\U(m)$ then
\[
 A\le d^2 D_C A .
\]
It remains to check $m\ge d$. By Schur--Weyl duality, $\sqrt A$ is a linear combination of copy permutations with operator coefficients on the auxiliary space. Grouping by the image of the first copy gives $\sqrt A=\sum_{i=1}^d S_i A_i$, where $S_i$ exchanges copies $1,i$ and $A_i$ acts trivially on the first copy of $C$. Cauchy--Schwarz gives $A\le d\sum_i A_i^* A_i$. For $i\ne j$, the normalized partial trace over copy one of $S_i^*S_j$ is $1/m$ times a unitary, as deleting that copy from the permutation removes it from a nontrivial cycle. Thus
\[
 D_C A\ge(1-(d-1)/m)\sum_i A_i^* A_i\ge d^{-1}\sum_i A_i^* A_i ,
\]
where each pair of off-diagonal terms is bounded below by $-(A_i^*A_i+A_j^*A_j)/m$.

For a positive test $X$, purify it to a vector $\zeta$ with reduced operator $X$, and put $W=|\zeta\rangle\langle\zeta|$. Extend moment channels by the identity on the reference. The test on the law with matrix $LQ_{\mathcal P}L^*$ equals $\|A\|_2^2$ for $A=Q_{\mathcal P} L^* W$, since $|\Tr(XU^{\otimes d})|^2$ is the Hilbert--Schmidt pairing of $W$ with its conjugate under $U^{\otimes d}\otimes I$. The operator $A$ is positive and invariant on every nonsingleton part. Apply the preceding inequalities successively, then pair with $A$. With $D=\prod_C D_C$ we obtain
\[
 \|A\|_2^2\le d^{2b_*}q^{2u}\|DA\|_2^2.
\]
Full first-copy depolarization commutes with each moment channel, reducing its action on $DW$ to degree $d-1$ with a passive reference. The upper CP comparison at degree $d-1$, applied to $DW\ge0$ and tested against $DW$, bounds $\|DA\|_2^2$ by $F_{d-1}(\mathcal P,L)\|DPW\|_2^2$. Finally $\|DPW\|_2^2\le\|PW\|_2^2$ is bounded by the Haar test. This proves~\eqref{eq:prod-degree-new}.

\paragraph{Several copies on a largest part.}
We also use
\begin{equation}\label{eq:many-degree-new}
 F_d(\mathcal P,L)\le
 \binom dh^2(\mathrm e q^{2(r+1)})^h F_{d-h}(\mathcal P,L),\qquad 1\le h\le d .
\end{equation}
This is Li's degree reduction~\cite[Proposition~14]{Li} with two changes, the local dimension and the outer laws.
Absorb the smaller Haar factors into the outer draws and write the circuit as $A(I_R\otimes
V)B$ with $V$ independent Haar on a largest part of dimension $D$ and $R=N/D$.
If all parts are singletons take $D=1$ and insert an independent scalar phase. In both cases $R\le q^{r+1}$.

The restriction estimate of~\cite[Lemma~12]{Li} uses the multiplicity $2^r$ only through the embedding $V\mapsto I_{2^r}\otimes V$.
For general $R$ the reproducing kernel in Eq.~(23) there restricts to
$[z^h]\det(I_D-zVW^*)^{-RN}$.
Thus the squared restriction norm is bounded by the maximum of
$d_\lambda(R^2D)/d_\lambda(D)$ over partitions of $h$ with at most $D$ rows,
where $d_\lambda(p)$ is the dimension of the Schur module on $\mathbb C^p$.
The column bound in the same lemma gives $(\mathrm e R^2)^h$.

Now fix $A,B$ and polarize a degree-$d$ test, using
$f_h(X,Y)=[z^h]f(X+zY)$. The lower inequality of~\cite[Lemma~13]{Li}
allows two independent draws of $V$ in the two arguments.
Replace the second restricted draw by a global Haar unitary at the cost just computed.
After multiplication by $A,B$ this variable is still Haar and independent of the first argument.
The latter has the original circuit law, so its cost is at most $F_{d-h}(\mathcal P,L)$.
The upper inequality of the same lemma gives the remaining factor $\binom dh^2$.
This proves~\eqref{eq:many-degree-new} without any assumption on the architecture of the outer draws.

\subsubsection{Iteration and nonperiodic lists}
Take the supremum over all outer circuits $L$ containing at least $\ell$ disjoint connected blocks for the fixed model, or exactly $\ell$ independent steps in each random model. Define
\[
 b_d(\ell)=\log\max\{1,\sup_{\mathcal P,L}
 F_d(\mathcal P,L)e^{-\alpha V(\mathcal P)}\}.
\]
Thus $b_0=0$ and $b_d(0)\le B_0=2nk\log q$ for $d\le k$ by the dimension bound $N^{2d}$ on the dimension of the homogeneous coefficient space (its reproducing kernel has constant diagonal equal to that dimension). Peel an innermost step from $L$ and the corresponding adjoint. For a deterministic list iterate \eqref{eq:peel-new} in firing order through a complete block, including any preceding gates. For a random step write $P_M$ for the product of the edge projections in one random step and use $(\mathbb E P_M)Q(\mathbb E P_M)\le\mathbb E P_M QP_M$ for $Q\ge0$, then peel the disjoint edges. Positivity, monotonicity and convexity of $K_d$ give
\[
 F_d(\mathcal P,L)e^{-\alpha V(\mathcal P)}
 \le \exp\{b_d(\ell-1)-cs V(\mathcal P)\}.
\]
For $V=Y$ split at $cY=\tau$, $\tau\ge1$. Below the threshold there are $O(\tau)$ parts, so~\eqref{eq:prod-degree-new} gives, with $D_0=C\log(2kq)\ge1$,
\[
 b_d(\ell)\le\max\{b_d(\ell-1)-s\tau,\ b_{d-1}(\ell)+D_0\tau\}.
\]
It follows that $b_d(\ell)\le D_0d+2^d B_0(1+s/(2D_0))^{-\ell}$. Indeed induct first on $\ell$, then on $d$, taking $\tau=1+2^{d-1}B_0(1+s/(2D_0))^{-\ell}/D_0$ in the recurrence. Since $B_0/D_0=O(nk)$, we get $b_k(L_0)=O(kD_0)$ after $L_0=O(s^{-1}D_0(k+\log n))$ steps. When $n\log q<\log(2kq)$ we can take $L_0=0$ and use $B_0$ directly.

For $V=Z$ split at $cZ=\tau$ and take $h=\min(d,\lceil k/\tau\rceil)$. In the small case $r+1=O(\tau)$ and $d/h\le\tau$. Hence~\eqref{eq:many-degree-new} gives, with $D_1=C\log q\ge1$,
\[
 b_d(\ell)\le\max\{b_d(\ell-1)-s\tau,\ b_{d-h}(\ell)+D_1\tau h\}.
\]
Divide this recurrence by $D_1$ and apply Li's dyadic iteration~\cite[Lemma~15]{Li} to $b_d/D_1$.
In that lemma use $C=1$, initial bound $B_0/D_1=O(nk)$ and
time parameter $\lceil D_1/s\rceil$ in place of its $n$.
The decrement $s\tau/D_1$ is at least $\tau/\lceil D_1/s\rceil$, and the degree decrement is the same $h$.
Hence $b_k(L_0)\le D_1 k$ for some $L_0=O(s^{-1}D_1(k+\log n))$.

\paragraph{Precision and arbitrary ordering.}
At $V=0$ one has $F_k=1$ and otherwise $V$ is bounded below by a positive constant depending only on $m_0$. Thus after $L_0$ steps,
$F_k-1\le C e^{b_k(L_0)}(e^{\alpha V}-1)$.
By Jensen, \eqref{eq:block-drift-new} holds at any exponent $0<\beta\le\alpha$ with right exponent $\beta(1-cs/\alpha)$. Starting with the singleton partition, peel a further $w$ innermost steps. The error of the resulting palindrome is bounded by
\[
 C e^{b_k(L_0)}
 \left(\exp[C\alpha n(1-cs/\alpha)^w]-1\right).
\]
Choose $w=\lceil C's^{-1}(b_k(L_0)+\log(2n/\eps))\rceil$. Taking $C'$ sufficiently large makes this error at most $\eps$ for each palindrome.

Finally split the original chronological circuit into halves with moment matrices $A$ then $B$, each containing enough steps. For a polynomial test with coefficient matrix $X$ in the span of $U^{\otimes k}$ put $Y_0=X\otimes\bar X$. By polar decomposition and Hilbert--Schmidt Cauchy--Schwarz,
\begin{align*}
 |\operatorname{Tr}Y_0^*(BA-P)|^2
 &\le\operatorname{Tr}\big[|Y_0^*|(BB^*-P)\big]\\
 &\quad{}\times\operatorname{Tr}\big[|Y_0|(A^*A-P)\big].
\end{align*}
Indeed $BA-P=(B-P)(A-P)$ and the two factors use the left and right absolute values of $Y_0$. These are the tests for $|X^*|$ and $|X|$, with the same Haar norm as $X$ by Lemma 4 of~\cite{Li}. The reversed lists still have the required blocks. Applying the two palindrome estimates proves both assertions.\hfill$\square$

\subsubsection{Comparison with the two-copy time}

\paragraph{Fixed schedules.}
We give the refinement of Theorem~\ref{th:weakall} used in Theorem~\ref{th:arbitrary-orders}. The point is to remove a copy at a cost independent of the order. Absorb intervening gates into the preceding connected block and group $200$ blocks into a step. At the start of each half use one connected block to make the input invariant under single-site twirls.

For $0\le d\le k$ let $M_j$ denote the moment channel of $j$ steps on $d$ copies. For positive, locally invariant $X$ with arbitrary reference and $\|PX\|_2^2\le1$, let $\beta_d(j)$ be the least nonnegative exponent such that, uniformly over these inputs, steps and partitions,
\[
 \|Q_{\mathcal P}M_jX\|_2^2\le\exp\!\bigl(\beta_d(j)+v(|\mathcal P|-1)\bigr),\qquad v=1/4 .
\]
We use the one-step estimate proved in the companion Lean development (Appendix~\ref{sec:lean-map}). For some $D=D_q\ge1$, every $z>0$ and $1\le d\le k$,
\[
 \beta_d(j+1)\le\max\{\beta_d(j)-z,\ \beta_{d-1}(j)+Dz,\ Dd\}.
\]
The second term uses depolarization of one copy, which commutes with the circuit and cannot increase the Haar norm. The same step also halves any weight $0\le w\le v$ in place of $v$ without increasing the exponent.

Since $\beta_0=0$ and $\beta_d(0)\le2nk\log q$ by the dimension bound, induction gives
$\beta_d(j)\le Dk+h_d(j)$ with $h_d(j)=2nk\log q\,\exp(2d-j/(8D))$. Indeed, take $z=h_d(j+1)/(2D)$ in the recursion. After $O_q(k+\log n)$ steps the exponent is at most $Dk+1$. Halving the weight and restoring it to $v$ reduces the exponent by $v/2$ down to zero, since every partition with at least two parts has $|\mathcal P|-1\ge1$ and the one-part average is Haar. A further $O(\log(n/\eps))$ halvings give $\|M_jX\|_2^2\le1+\eps$ on the singleton partition. Apply this to both halves, reversing the second, and use the preceding Cauchy--Schwarz argument.

If each connected block has at most $a n$ gates, Proposition~\ref{prop:countnew} applied at order two gives $\log(n/\eps)\le 8a\log(q^2+1)T_2(\eps)+11$ for $n\ge3$ and $\eps\le1/4$. Here relative error $\eps$ implies weak additive error at most $\eps/2$. This proves~\eqref{eq:fixed-weak-two}, since at most $r$ gates per site give $a=r/2$.

\begin{corollary}[Upgrade from additive error on random edges]\label{cor:weakmatched}
Suppose $T_2$ independent uniform edges of a connected graph give weak additive error at most $0<\eps\le1/4$ at order two. For $k\ge2$, weak relative error $\eps$ on the same graph is attained with either
\[
 O_q\!\left(T_2+\frac{E}{\lambda}(k+\log n)\log(2k)\right)\quad\text{or}\quad
 O_q\!\left(T_2\log(2k)\bigl(k+\log(1+\log n)\bigr)\right)
\]
gates. A relative two-copy guarantee also suffices.
\end{corollary}
\begin{proof}
For $n=2$ one gate gives Haar. Suppose $n\ge3$, and write $X=T_2$. By Proposition~\ref{prop:two-cuts}, $X\gtrsim(E/\lambda)\log(1/\eps)$, so $X\gtrsim n$ since $\lambda\le2E/n$. Theorem~\ref{th:weakall} with $p=\lambda/E$ gives the first count, since the term $(E/\lambda)\log(1/\eps)$ is at most $4X$. This proves~\eqref{eq:edge-weak-two}.

For the second count, if $b$ disjoint nonempty proper sets have boundary at most $u$, then $X\gtrsim (E/u)(\log b-O(1))$. Apply this to the half of the partition with smallest boundaries. For $b$ above an absolute constant the median boundary is at least $c(E/X)\log b$. For bounded $b\ge2$ use $\lambda$ instead. Summing boundaries now gives crossing probability at least $c b\log(2+b)/X$ for $b\ge2$. Hence for a small $c>0$ depending only on $q$,
\begin{equation}\label{eq:weaklogdrift}
 \EE[e^{\alpha Y'}\mid\mathcal P]\le
 \exp\bigl(\alpha Y-cY\log(2+Y)/X\bigr).
\end{equation}
This form of the argument uses the disjoint cuts directly.

Repeat the iteration with $V=Y$ splitting at $Y=\tau\ge1$. With $D=C_q\log(2k)\ge1$ it gives
\[
 b_d(\ell)\le\max\{b_d(\ell-1)-c\tau\log(2+\tau)/X,\ b_{d-1}(\ell)+D\tau\}.
\]
Here is a time bound for this recurrence. Start with $U_0=B_0=2nk\log q$. While $U_j>D$ set
\[
 U_{j+1}=U_j\left(1-\frac{a}{DX}\log(2+U_j/D)\right).
\]
Choose $a>0$ small enough that the decrement fraction is at most $1/2$ and
$U_j-U_{j+1}\le c\tau\log(2+\tau)/X$ for $\tau=1+U_{j+1}/(2D)$. This is possible uniformly since $X\gtrsim n$ and $\log(2+k)/\log(2k)$ is bounded. Once $U_j\le D$ continue the sequence geometrically at the rate $U_{j+1}=U_j(1-a/(DX))$. The same decrement bound then holds. In $J=\lceil C_q DX\rceil$ steps the sequence falls by at least a factor two from any starting value. Induction on degree and then time gives
\[
 b_d(Jd+j)\le Dd+U_j .
\]
Indeed the case $j=0$ uses point evaluation. For the time term take $\tau=1+U_j/(2D)$, and for the degree term use $U_{j+J}\le U_j/2$. While $2^iD<U_j\le2^{i+1}D$ the number of steps is $O_q(1+DX/(1+i))$. Summing these bounds up to $i=O_q(1+\log(nk))$ costs $O_q(DX(k+\log(1+\log n)))$ steps, including the shift $Jk$. At that time $b_k=O(kD)$.

To finish, set $x_t=\log \EE e^{\alpha Y_t}$ for the process starting from singletons. After reducing the constant,~\eqref{eq:weaklogdrift} implies
\[
 x_{t+1}\le x_t-a' x_t\log(2+x_t)/X .
\]
Indeed $z\mapsto\exp(g(\log z))$ with $g(x)=x-a'x\log(2+x)/X$ is concave on $1\le z\le e^{\alpha n}$ since $g''\le0$ and $0\le g'\le1$ there. Apply Jensen's inequality. Summing over dyadic ranges as before costs $O_q(X(1+\log(1+\log n)))$ steps to reach $x_t\le1$. From then on the ordinary cut bound~\eqref{eq:block-drift-new} reduces $x_t$ geometrically at rate $1-c'\lambda/E$. A further $O_q((E/\lambda)(kD+\log(1/\eps)))$ steps suffice to make $C e^{b_k}(e^{x_t}-1)\le\eps$. The single-cut bound absorbs this cost. The same splitting into two halves proves the result.
\end{proof}

\subsubsection{Spectral inputs and numerical bounds}

\begin{prop}[Uniform spectral estimates and matching precision]\label{prop:weakmatchrate}
In every copy sector the path bound of Proposition~\ref{prop:allq} holds with
\[
 c_q=\frac{(q-1)^2}{q^2+1}\ge\frac15 .
\]
On the open chain the two parity projections satisfy $\|P_{\rm even}P_{\rm odd}-P\|\le 2q/(q^2+1)$. For every $2/(q^2+1)<r<1$ and $n\ge n_0(q,r)$ the moment matrix $M$ of an averaged uniform maximum matching satisfies $\|M-P\|\le r$ simultaneously in every order. Consequently
\[
 O\!\big((\log q)(k+\log n)\big)
 +\left\lceil\frac{\log(1/\eps)}{\log(1/r)}\right\rceil
\]
independent matching layers suffice for weak relative error $\eps$.
\end{prop}
We use the path estimate of Theorem~\ref{th:path-exact} and the random-matching norm estimate of Appendix~\ref{sec:iid} (see Appendix~\ref{sec:lean-map} for the corresponding formalization). The matching estimate includes odd $n$ and mixed sectors. We use the first bound to set $m_0=10$ in the preceding arguments. For the last assertion take $t$ layers from Theorem~\ref{th:fastmatch} with error one. Since $M$ is an average of orthogonal projections,
\[
 0\le M^{t+j}-P\le r^j(M^t-P).
\]
The positive-test characterization in the partition argument gives relative error at most $r^j$.

The same argument sharpens the precision term for independent uniform pairs. If $M_1$ is the mean single-edge projection, then $I-M\le\lfloor n/2\rfloor(I-M_1)$ by commutativity on a matching and uniformity of each pair. Consequently $\|M_1-P\|\le1-2(1-r)/n$. After $O(n(\log q)(k+\log n))$ gates for error one, an additional $\lceil n\log(1/\eps)/(2(1-r))\rceil$ gates suffice.

For alternating brickwork use a central segment of $j$ layers between two pieces of moment matrices $A,B$ long enough that $A^*A,BB^*$ have relative error one. Their total length is $O_q(k+\log n)$ by Theorem~\ref{th:arbitrary-orders}. Each layer of the central segment after the first contracts the noninvariant part of the preceding range by $\eta=2q/(q^2+1)$. In the final Cauchy--Schwarz argument for $BA-P$ the central segment therefore contributes a further factor $\eta^{j-1}$ to the error. Thus $1+\lceil\log(1/\eps)/\log(1/\eta)\rceil$ central layers suffice.

The numerical versions in the formal development use
\[
 A=k\min\{\log(2k),n\}+\log(2k)\log n+\log(1/\eps).
\]
In the companion formalization (Appendix~\ref{sec:lean-map}), the general block, random-edge, and matching bounds carry explicit constants $2\cdot10^6(\log q)A$, $2\cdot10^6(\log q)A/p$, and $5\cdot10^6(\log q)A$, respectively, with the sweep specialization obtained by taking repetitions as connected blocks and the matching rate using $5\cdot10^6(\log q) A|_{\eps=1}$ before the precision term. The improved order dependence in Theorem~\ref{th:fastmatch} uses the several-copy argument above.

\subsection{An interval bound for periodic sweeps}\label{sec:weak}

For a bounded-color periodic sweep we also give a direct estimate in terms of intervals along a path. This second proof supplies the explicit Choi bound used in Corollary~\ref{cor:monomial}.

\begin{theorem}[Weak designs in relative error]\label{th:main}
Let $G=(V,\mathcal E)$ be any connected graph on $n\ge 2$ qudits of local dimension $q\ge 2$ with maximum degree $\Delta$. Fix $k\ge2$ and $0<\eps\le1$.
Without any relation between $\Delta$ and $q$, the relative completely positive bound~\eqref{eq:cp} holds in either orientation of any fixed periodic sweep whenever the number of sweeps $t$ obeys
\begin{equation}
 t \;\ge\; C\left[k L_k \log\!\left(1 + \frac{n}{L_k}\right) + \log(1/\eps)\right],
 \label{eq:main}
\end{equation}
where $C = C(q,\Delta)$ depends only on $q$, $\Delta$, and the color bound.
The full trace-norm error for adaptive forward-only tests, including the parallel diamond-norm error, is at most $\eps$. For $n\ge3$, fixed $q,k$, and $0<\eps<1$, the required physical depth is $\Theta_{q,k,\Delta,\chi}(\log(n/\eps))$.
\end{theorem}

\begin{proof}[Proof sketch]
Order the vertices of $G$ along a spanning-tree virtual path of bounded congestion.
Using the uniform-in-$q$ path spectral gap (Appendix~\ref{sec:gap} and Appendix~\ref{sec:allq}, which treats prime dimensions via Weyl tori and combines composite dimensions inductively) together with overlapping Haar gluing (Appendix~\ref{sec:glueproof}), we decompose the $k$-fold operator space orthogonally according to the connected virtual intervals on which local Haar invariance fails (Appendix~\ref{sec:weakproof}).
Each sweep assigns an exponential decay weight to every failing interval; combining a dimension count for fixed failure sets with a fourth-moment bound for interval projections (Appendix~\ref{sec:four}) controls the sum of singular values, and one-sweep Schatten-norm smoothing (Appendix~\ref{sec:smooth}) converts this bound into the relative CP sandwich~\eqref{eq:cp}.
\end{proof}

The matching lower bound follows from Lemma~\ref{lem:swaplower}. For independent uniform maximum matchings the same expression~\eqref{eq:main} bounds the number of physical layers with a constant depending only on $q$. Theorem~\ref{th:weakmatch} and its proof in Appendix~\ref{sec:weakmatch} establish this extension without conditioning on a connected sequence of layers.

\subsection{A two-query bound for higher-order strong designs}\label{sec:k-from-2}

The upper bound uses a short circuit at each end and a segment of fresh gates in between. The end intervals need only mix a single ordinary and a single conjugate copy. The middle length is independent of the graph diameter.

\begin{theorem}[Two-query reduction for periodic sweeps]\label{th:k-from-2}
Let $G=(V,\mathcal E)$ be a connected graph on $n\ge 2$ qudits of local dimension $q\ge 2$ with maximum degree $\Delta$, and consider either orientation of any fixed periodic sweep with $\chi$ colors.
With $c=2^{-23}$ and a sufficiently large $C=C(q,\Delta)>0$, for every integer $k \ge 2$ and every $0 < \eps \le 1$,
\begin{equation}
 T_k(\eps) \;\le\; 2\,T_{2}(c\eps/k^4) + C\chi k L_k L,
 \label{main}
\end{equation}
where $L_k = \log(2k)$ and $L = \log(2nk/\eps)$.
If $\eps \le 1/k$, the right-hand side of~\eqref{main} may be replaced by $C\big(T_{2}(\eps) + \chi k L_k L\big)$.

More generally, suppose that $m$ full sweeps in each orientation give mixed-pair error $b\le c\eps/k^4$ as defined in~\eqref{eq:parallel_err}. Then
\begin{equation}
 T_k(\eps)\le 2\chi m+C\chi k L_k L .
 \label{eq:mixedpairtime}
\end{equation}
For independent uniform maximum matchings the same implication holds with $m$ counting layers, $\chi=1$ and $C=C(q)$. The reversed, adjointed circuit then has the same law.
\end{theorem}

\subsubsection{Proof of the reduction}\label{sec:reduce}
The argument has three inputs. We state them in the order in which the circuit uses them.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item Proposition~\ref{prop:seed} gives $b\le z$ in $R_G(z)$ sweeps in either orientation, with
\[
 R_G(z)\le\min\left\{
 \ceil{\tfrac{128}3 W_G+40\log(n/z)},\
 \ceil{C(\Phi(G)+\log(n/z))}\right\}.
\]
\item Theorem~\ref{th:half} starts with a seed whose opposite-pair marginals have error $z=c_0\theta^2/k^2$. It appends $s=\ceil{C k\log(2k)\log(2nk/\theta)}$ sweeps. For every mixed parallel experiment through order $2k$, one can identify the random draw register of this segment with that of Haar, up to vector error $\theta$, as specified in \eqref{alignwant}. The identification is the same for all the experiments.
\item Theorem~\ref{th:cancel} turns this simultaneous comparison for two independent segments $Y,X^\dagger$ into an adaptive bias at most $(144k^2+4)\theta^2$ for $XY$. The cancellation uses both halves. This is the reason the required seed error is linear in $\eps$.
\end{enumerate}

The arrows below the circuit in Figure~\ref{fig:twohalves} give the two directions of the proof.

\begin{figure}[htbp]
\centering
\definecolor{wire}{HTML}{304454}
\definecolor{inkblue}{HTML}{235486}
\definecolor{inkteal}{HTML}{006D66}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[wire,thin,-{Latex[length=1.6mm]}] (-.25,1.43) --(14.55,1.43) node[midway,above] {Circuit order};
\foreach \x/\y/\cl/\txt in {0/3.15/inkblue/{Two-query bound},3.15/7.15/inkteal/{Mixed moments},7.15/11.15/inkteal/{Mixed moments},11.15/14.3/inkblue/{Two-query bound}}{
 \draw[fill=\cl!6,draw=\cl,line width=.6pt] (\x,.08) rectangle (\y,.84);
 \node[text=\cl] at ({(\x+\y)/2},.46){\txt};
}
\draw[very thick,wire] (7.15,-.05)--(7.15,.97);
\draw[inkblue,-{Latex[length=1.6mm]},line width=.7pt] (0,-.32)--(6.94,-.32) node[midway,below] {Analyze $Y$};
\draw[inkblue,-{Latex[length=1.6mm]},line width=.7pt] (14.3,-.32)--(7.36,-.32) node[midway,below] {Analyze $X^\dagger$};
\end{tikzpicture}
\caption{\label{fig:twohalves}The physical circuit runs from left to right, with $Y$ applied first in $U=XY$. Each outer interval supplies a mixed-pair bound $b\le z$. Each inner interval contains $s$ sweeps for the simultaneous comparison of mixed moments. Reading the right half as $X^\dagger$ puts its seed first in the analysis. The circuit itself uses the prescribed gate order.}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{th:k-from-2} and the sweep estimate]
To pass from (1) to (2), trace out all but one ordinary and one conjugate slot of a harmonic input. Partial trace commutes with the circuit average on the retained slots. The pair is supported off the global Bell vector, where its Haar average is the normalized identity. Thus $b\le z$ gives~\eqref{pair} simultaneously for every such marginal through order $2k$.

Take $\theta=\sqrt\eps/(16k)$, so $z=c\eps/k^4$, $c=c_0/256=2^{-23}$. In chronological order use
\[
  \underbrace{\text{seed}\quad s\text{ sweeps}}_{Y}\qquad
  \underbrace{s\text{ sweeps}\quad\text{seed}}_{X},
  \qquad U=XY .
\]
The right segment, read as $X^\dagger$, starts with an adjointed seed followed by reversed sweeps. Reversal and adjunction preserve independence, and adjoint Haar gates are Haar. Both orientations are covered by (1) and (2). The physical circuit throughout repeats the original list. Its bias is at most $(144k^2+4)\theta^2\le\eps$, at depth $2\chi(R_G(z)+s)$. This proves \eqref{eq:mainstrong}, including the stated coefficient of $W_G$.

More generally one may use any $m$ sweeps meeting the pair hypothesis in both orientations. Substituting $m$ for $R_G(z)$ proves~\eqref{eq:mixedpairtime}. For fresh maximum matchings apply the matching version of (2) in Appendix~\ref{sec:iid} with $\chi=1$. Reversal and adjunction preserve the matching law.

Alternatively use $T_{2}(z)$ layers for each seed, rounded up to a whole sweep. Additional independent gates may be conditioned on and absorbed into the operations around each queried letter. Adjointing the draw permutes the allowed letters. Hence both seeds have the requisite error, yielding \eqref{main}. Finiteness also follows directly from the short-system argument of Theorem~\ref{th:half} at arbitrary $n$.

For the same-accuracy claim and $k\ge3$, concatenate a constant number $j$ of rounded strong measurable seeds of error $\eps$ at each end. On traceless Hermitian differences supported off the global Bell line the averaged pair channel contracts trace norm by $2\eps$, by decomposing into positive and negative parts and subtracting their common Haar output. It fixes the normalized identity on that complement. Thus the marginal error is at most $(2\eps)^j$. Choose $j\ge5$ with $32(2/3)^{j-5}\le c$. Then $(2\eps)^j\le c\eps^5\le c\eps/k^4$. For $k=2$, the same reasoning works if $\eps\le1/3$. For $1/3<\eps\le1/2$ we give the following refinement.

Append a fixed number of fresh sweeps to each rounded seed, including at least one full sweep in the seed itself. Work in the support basis of Section~\ref{sec:support}. Every row $\mu$ from a nonempty support has total variation distance at most $1/2$ from the stationary law $\pi$, by the two-query test measuring the final support. Hence the common submeasure $\nu=\min(\mu,\pi)$ has mass $m\ge1/2$ and $\|\nu/\pi-m\|_{L^2(\pi)}\le1$. On mixtures of normalized sector projections, the squared Hilbert--Schmidt norm of a signed mixture with coefficients $a_S$ is
\[
  (q^{2n}-1)^{-1}\sum_{S\ne\varnothing}a_S^2/\pi(S),
\]
since the dimension of sector $S$ is $(q^{2n}-1)\pi(S)$. Theorem~\ref{th:gap} therefore contracts the centered density of $\nu$ to $L^2(\pi)$ norm at most $1/8$ in a constant number of sweeps, also in $L^1(\pi)$. Any two resulting rows have common mass at least $1/2-2/8=1/4$, by comparison of their submeasures to $\pi/2$. Thus total variation of two probability vectors contracts by $3/4$ per enlarged segment, by applying the row bound to the normalized positive and negative parts of their difference. A constant number of segments gives the required $z$ in this range. For the reversed orientation apply the same analysis to the reversed building blocks, placing the extra sweeps after the rounded seed in the direction analyzed. Each block consists of whole periods. This proves the claim.
\end{proof}

\subsection{Two-factor cascade lift and quadratic cancellation}\label{sec:cascade}

We now give the adaptive comparison used by the reduction. First suppose the only input is a bound on parallel mixed moments. The third part uses the stronger simultaneous comparison obtained in Theorem~\ref{th:half}.

\begin{theorem}[Two-factor cascade lift, amplification, and quadratic cancellation]\label{th:cascade}
Let $N \ge 1$ and $k \ge 1$ be integers, and let $\operatorname{Err}_k^{\rm ctrl}(\nu)$ denote the adaptive coherently controlled strong $k$-design error against $\mathcal O(U) = I \oplus U \oplus U^* \oplus U^T \oplus U^\dagger$ on $\U(N)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Two-factor cascade lift.} Let $U_1 \sim \mu_1$ and $U_2 \sim \mu_2$ be independent random unitaries on $\U(N)$, each invariant under global phase multiplication by $e^{2\pi \ii/(2k+1)}$ (automatic for any non-empty circuit containing at least one independent $\mathrm{Haar}(\U(q^2))$ gate), with parallel mixed-moment errors $a_k^\to(\mu_1) \le \eta_1$ and $a_k^\to(\mu_2) \le \eta_2$. Then
\begin{equation}
 s_k\big(U_1^\dagger U_2\big) \;\le\; (2k+1)\big(\sqrt{2\eta_1} + \sqrt{2\eta_2}\big) \;\le\; 9k\sqrt{\max(\eta_1,\eta_2)}.
 \label{eq:cascade_lift}
\end{equation}
\item \emph{Exponential amplification.} If $\mu$ on $\U(N)$ is invariant under global phase multiplication by $e^{2\pi \ii/(2k+1)}$ and satisfies $a_k^\to(\mu) \le \eta < \frac{1}{2}$, then for every integer $m \ge 1$ and independent $U_1,\dots,U_{2m} \stackrel{\mathrm{i.i.d.}}{\sim} \mu$,
\begin{equation}
 s_k\big((U_1\cdots U_m)^\dagger(U_{m+1}\cdots U_{2m})\big) \;\le\; (4k+2)\,(2\eta)^{m/2}.
 \label{eq:cascade_amp}
\end{equation}
\item \emph{Quadratic two-sided cancellation.} More sharply, if two independent random unitaries $X$ and $Y$ on $\U(N)$ admit simultaneous purifying isometries aligning the draw register of $Y$ and of $X^\dagger$ with Haar across all parallel mixed experiments through order $2k$ up to vector error $\theta$, with exact agreement of the initial draw vectors, then the product $U = X Y$ satisfies
\begin{equation}
 \operatorname{Err}_k^{\rm ctrl}(XY) \;\le\; (144k^2 + 4)\,\theta^2.
 \label{eq:quad_cancel}
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
Define the self-conjugate representation $\sigma(g) = 1 \oplus g \oplus \bar g$; then $\mathcal O(g)$ embeds isometrically into $\sigma(g) \oplus \sigma(g)^{-1}$.
For~(i), global-phase invariance under $C_{2k+1}$ eliminates the cross-terms between distinct charges $p-r$ in $\sigma(g)^{\otimes k}$. Within a charge, inserting invariant Bell pairs embeds every smaller sector into the largest one. Keeping the sector label in a reference register gives the zero-loss phase-decontrolling identity $\frac{1}{2}\|\Phi_{\mu_i}^{\sigma,k} - \Phi_{\mu_H}^{\sigma,k}\|_\diamond = a_k^\to(\mu_i) \le \eta_i$.
Stinespring continuity~\cite{KSW,vomEnde} gives a single isometry for each factor. Schur orthogonality extends the comparison from purified parallel inputs to equivariant functions, with error at most $\sqrt{2\eta_i}$ in norm.
Because the cascade $(h g_1)^{-1}(h g_2) = g_1^{-1} g_2$ is diagonally invariant, every intermediate pure state of a purified $k$-query comb remains diagonally equivariant, allowing us to commute query operators through $J_1 \otimes J_2$ one factor at a time with step error $2(\sqrt{2\eta_1}+\sqrt{2\eta_2})$; summing over $k$ queries gives~\eqref{eq:cascade_lift}.
Part~(ii) follows by applying~(i) to $\mu_1 = \mu_2 = \mu^{*m}$ using the telescoping identity $\Phi_{\mu^{*m}}^{\sigma,k} - \Phi_{\mu_H}^{\sigma,k} = (\Phi_\mu^{\sigma,k} - \Phi_{\mu_H}^{\sigma,k})^m$ and submultiplicativity of the diamond norm.
Part~(iii) refines the hybrid for two aligned halves $U = XY$ by cancelling the first-order cross-terms between the left and right defects, reducing the adaptive bias from $O(k\theta)$ to $O(k^2\theta^2)$ and thereby allowing $\theta = \Theta(\sqrt{\eps}/k)$ and seed error $z \propto \eps/k^4$.
Full proofs are given in Appendix~\ref{app:sandwich-cascade} (Parts~(i)--(ii)) and Section~\ref{adaptive} (Part~(iii), Theorem~\ref{th:cancel}).
\end{proof}

\begin{remark}[Scope of the formal comparison]\label{rem:lean}
The companion formalization proves the two-factor lift for coherent queries to~\eqref{eq:oracle}, hence also for the prescribed words of Definition~\ref{def:measurable}. Its proof for consecutive sweeps controls the overlap of purifications in each half. Appendix~\ref{sec:lean-map} lists the corresponding declarations.
\end{remark}

\subsection{One-sided sandwich and reversal-free interval induction}\label{sec:sandwich}

Forming $U_1^\dagger U_2$ reverses the gate order of the first factor.
For inversion-invariant ensembles (such as i.i.d.\ random edges or fresh uniform matchings) and for palindromic brickwork circuits, $U_1^\dagger U_2$ preserves the unmodified circuit architecture.
If the estimates are available only in chronological order, the last query determines which side of the circuit to analyze. This gives the following alternative for prescribed words.

\begin{theorem}[One-sided sandwich and interval induction]\label{th:sandwich}
Let $A, V, B$ be independent random unitaries on $\U(N)$ ($N \ge 1$), and let $\operatorname{Err}_{j}$ denote the strong measurable $j$-query error.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{One-sided sandwich bound.} For any fixed query word of length at most $j$ calling $U = A V B$, the distinguishing bias against Haar is at most $\eta + 2\delta + 4\sqrt{2\delta}$ if either the final query is in $\{U, U^*\}$ with $\operatorname{Err}_{j-1}(A) \le \delta$ and $a_j^\to(V) \le \eta$, or the final query is in $\{U^\dagger, U^T\}$ with $\operatorname{Err}_{j-1}(B) \le \delta$ and $a_j^\to(V^\dagger) \le \eta$.
\item \emph{Interval induction on $k-1$ two-design seeds.} Let $k \ge 2$, $0 < \eps \le 1$, and define the precision ladder $e_j := 512(\eps/512)^{2^{k-j}}$ ($2 \le j \le k$). Consider a chronological chain $X_1; M_1; X_2; \dots; M_{k-2}; X_{k-1}$ of independent random segments (with $X; M$ denoting unitary product $U_M U_X$) satisfying
\begin{equation}
 \operatorname{Err}_{2}(X_i) \le e_2, \qquad
 a_k^\to(X_i; M_i) \le \frac{e_3}{2}, \qquad
 a_k^\to\big((M_i; X_{i+1})^\dagger\big) \le \frac{e_3}{2}
 \label{eq:sandwich_hyp}
\end{equation}
for every $i$. Then the composite circuit satisfies $\operatorname{Err}_{k}(X_1; M_1; \dots; M_{k-2}; X_{k-1}) \le \eps$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For~(i), if the final query is $U$ or $U^*$, conditioning on $B$ absorbs $B$ into the comb without requiring any design assumption on $B$.
Applying tester-envelope duality~\cite{gut} to the $(j-1)$-query prefix on $A$ replaces the adaptive comb on the first $j-1$ calls by a Haar-invariant normalized effect up to positive perturbation $2\delta + 4\sqrt{\delta}$, turning the remaining expectation over $V$ into a non-adaptive parallel mixed-moment test bounded by $a_j^\to(V) \le \eta$.
When the final query is $U^\dagger$ or $U^T$, reparametrizing $W = AVB \mapsto W^\dagger = B^\dagger V^\dagger A^\dagger$ reduces to the first case with $(A, V)$ replaced by $(B^\dagger, V^\dagger)$.
For~(ii), induction on $j \in \{2,\dots,k\}$ shows that every contiguous subchain $C_{i,j}$ spanning $j-1$ seeds satisfies $\operatorname{Err}_{j}(C_{i,j}) \le e_j$: peel off either $(X_i; M_i)$ on the left (if the last query is $U,U^*$) or $(M_{i+j-3}; X_{i+j-2})$ on the right (if the last query is $U^\dagger, U^T$), leaving a $(j-1)$-seed subchain with error $e_{j-1} = e_j^2/512$, so that $\frac{e_j}{2} + 2e_{j-1} + 4\sqrt{2e_{j-1}} \le \frac{193}{256}e_j \le e_j$.
The full proof appears in Appendix~\ref{app:sandwich-cascade}.
\end{proof}

Figure~\ref{fig:lifting} compares the two arguments.
Theorem~\ref{th:sandwich} requires no gate reversal and uses only $k-1$ two-design seeds (already improving sharply over the $2^{k-2}$ seeds of naive two-sided sandwiching), at the cost of a doubly exponential precision ladder $e_2 = 512(\eps/512)^{2^{k-2}}$ and fixed-word uncontrolled security.
Whenever two independent halves can be cascaded (or aligned in both orientations), Theorem~\ref{th:cascade} drops the seed count to two, eliminates the exponential precision ladder in favor of polynomial (or linear) precision in $\eps$, and upgrades directly to coherent controlled $\mathcal O(U)$ security.

\begin{figure}[t]
\centering
\definecolor{figNavy}{HTML}{1B3A5C}
\definecolor{figTeal}{HTML}{1F6E7A}
\definecolor{figCoral}{HTML}{B83B3B}
\definecolor{figAmber}{HTML}{C67D1E}
\definecolor{figSlate}{HTML}{475569}
\definecolor{figBorder}{HTML}{CBD5E1}
\definecolor{figSoftNavy}{HTML}{EEF4F9}
\definecolor{figSoftTeal}{HTML}{E8F5F3}
\definecolor{figSoftCoral}{HTML}{FCEEEE}
\definecolor{figSoftAmber}{HTML}{FFF6E5}
\definecolor{figSoftGray}{HTML}{F8FAFC}
\begin{tikzpicture}[
  >=Stealth,
  font=\sffamily,
  wire/.style={draw=figSlate!85, line width=0.8pt},
  seedbox/.style={draw=figTeal, top color=figSoftTeal!60, bottom color=figSoftTeal!100,
                  line width=0.95pt, rounded corners=3pt, text=figNavy, font=\small\bfseries},
  seedrev/.style={draw=figCoral, top color=figSoftCoral!55, bottom color=figSoftCoral!95,
                  line width=0.95pt, rounded corners=3pt, text=figCoral!90!black, font=\small\bfseries},
  midbox/.style={draw=figNavy!75, fill=figSoftNavy!85, line width=0.85pt, rounded corners=3pt,
                 text=figNavy, font=\small\bfseries},
  phasebox/.style={draw=figAmber, top color=figSoftAmber!60, bottom color=figSoftAmber!100,
                   line width=1.0pt, rounded corners=3pt, text=figAmber!85!black, font=\small\bfseries},
  strip/.style={rounded corners=3.5pt, inner xsep=6pt, inner ysep=2.8pt, font=\scriptsize}
]

\draw[draw=figBorder, fill=figSoftGray!70, rounded corners=7pt, line width=0.8pt]
  (0, 5.15) rectangle (15.60, 10.05);
\node[anchor=west, font=\sffamily\bfseries\small, text=figNavy]
  at (0.28, 9.72) {(a) One-sided sandwich \& interval induction \normalfont\footnotesize\color{figSlate}(Theorem~\ref{th:sandwich})};

\foreach \y in {6.35, 6.80, 7.25, 7.70} {
  \draw[wire] (0.58, \y) -- (13.48, \y);
}
\node[font=\scriptsize, text=figSlate, anchor=east] at (0.54, 7.025) {$[n]$};

\node[seedbox, minimum width=1.22cm, minimum height=1.78cm] (x1) at (1.65, 7.025) {$X_1$};
\node[midbox,  minimum width=1.36cm, minimum height=1.78cm] (m1) at (3.42, 7.025) {};
\node[seedbox, minimum width=1.22cm, minimum height=1.78cm] (x2) at (5.19, 7.025) {$X_2$};
\node[midbox,  minimum width=1.36cm, minimum height=1.78cm] (m2) at (6.96, 7.025) {};

\fill[figSoftGray!70] (8.10, 6.18) rectangle (9.30, 7.88);
\node[font=\normalsize\bfseries, text=figSlate] at (8.70, 7.025) {$\cdots$};

\node[midbox,  minimum width=1.44cm, minimum height=1.78cm] (mk2) at (10.50, 7.025) {};
\node[seedbox, minimum width=1.32cm, minimum height=1.78cm] (xk1) at (12.40, 7.025) {$X_{k-1}$};

\foreach \cx/\lbl in {3.42/{M_1}, 6.96/{M_2}, 10.50/{M_{k-2}}} {
  \draw[draw=figNavy!40, fill=white, rounded corners=1pt, line width=0.5pt]
    (\cx-0.46, 6.26) rectangle (\cx-0.16, 6.88);
  \draw[draw=figNavy!40, fill=white, rounded corners=1pt, line width=0.5pt]
    (\cx-0.46, 7.16) rectangle (\cx-0.16, 7.78);
  \draw[draw=figNavy!40, fill=white, rounded corners=1pt, line width=0.5pt]
    (\cx+0.16, 6.71) rectangle (\cx+0.46, 7.33);
  \node[font=\footnotesize\bfseries, text=figNavy, fill=figSoftNavy!92, inner sep=1.5pt, rounded corners=1.5pt]
    at (\cx, 7.025) {$\lbl$};
}

\node[font=\footnotesize\bfseries, text=figNavy, anchor=west] at (13.68, 7.22) {$= U$};
\draw[draw=figSlate, line width=0.75pt, ->] (13.72, 6.66) -- (14.95, 6.66);
\node[font=\tiny, text=figSlate] at (14.34, 6.46) {circuit time};

\draw[decorate, decoration={brace, amplitude=5pt}, draw=figCoral, line width=0.95pt]
  (1.04, 8.05) -- (2.26, 8.05);
\draw[draw=figCoral, line width=0.95pt, ->] (1.65, 8.22) -- (1.65, 8.58);
\node[anchor=south west, font=\scriptsize, text=figCoral!90!black, fill=figSoftCoral,
      draw=figCoral!50, rounded corners=3pt, inner xsep=5pt, inner ysep=2pt]
  at (0.45, 8.64) {\textbf{Inverse query ($U^\dagger, U^T$):} peel left via $X_1$};

\draw[decorate, decoration={brace, amplitude=5pt}, draw=figNavy!70, line width=0.85pt]
  (2.74, 8.05) -- (11.22, 8.05);
\node[font=\scriptsize, text=figNavy, fill=white, draw=figBorder, rounded corners=2.5pt,
      inner xsep=5pt, inner ysep=1.8pt]
  at (6.98, 8.48) {Remaining $(k{-}2)$-seed interval (inductive hypothesis)};

\draw[decorate, decoration={brace, amplitude=5pt}, draw=figTeal, line width=0.95pt]
  (11.74, 8.05) -- (13.06, 8.05);
\draw[draw=figTeal, line width=0.95pt, ->] (12.40, 8.22) -- (12.40, 8.58);
\node[anchor=south east, font=\scriptsize, text=figTeal!90!black, fill=figSoftTeal,
      draw=figTeal!50, rounded corners=3pt, inner xsep=5pt, inner ysep=2pt]
  at (15.15, 8.64) {\textbf{Forward query ($U, U^*$):} peel right via $X_{k-1}$};

\node[strip, draw=figNavy!45, fill=white, text=figNavy] at (7.80, 5.56) {
  \textbf{No reversal required} \enspace$\cdot$\enspace $k{-}1$ seeds \enspace$\cdot$\enspace doubly-exponential precision $e_2 \propto (\eps/512)^{2^{k-2}}$
};

\draw[draw=figBorder, fill=figSoftGray!70, rounded corners=7pt, line width=0.8pt]
  (0, 0.05) rectangle (15.60, 4.85);
\node[anchor=west, font=\sffamily\bfseries\small, text=figNavy]
  at (0.28, 4.52) {(b) Two-factor cascade with phase decontrolling \normalfont\footnotesize\color{figSlate}(Theorem~\ref{th:cascade} \& \ref{th:k-from-2})};

\foreach \y in {1.45, 1.90, 2.35, 2.80} {
  \draw[wire] (0.58, \y) -- (14.22, \y);
}
\node[font=\scriptsize, text=figSlate, anchor=east] at (0.54, 2.125) {$[n]$};

\node[seedbox, minimum width=1.64cm, minimum height=1.78cm, align=center] (sy) at (1.88, 2.125)
  {\footnotesize Seed $S_Y$\\[1pt]{\tiny ($2$-design)}};

\draw[draw=figNavy!80, fill=figSoftNavy!85, line width=0.85pt, rounded corners=3pt]
  (3.04, 1.235) rectangle (5.76, 3.015);
\foreach \gx in {3.26, 4.14, 5.02} {
  \draw[draw=figTeal!65, fill=white, rounded corners=1.2pt, line width=0.55pt]
    (\gx, 1.36) rectangle (\gx+0.34, 1.98);
  \draw[draw=figTeal!65, fill=white, rounded corners=1.2pt, line width=0.55pt]
    (\gx, 2.26) rectangle (\gx+0.34, 2.88);
}
\foreach \gx in {3.70, 4.58} {
  \draw[draw=figNavy!55, fill=figSoftTeal!60, rounded corners=1.2pt, line width=0.55pt]
    (\gx, 1.81) rectangle (\gx+0.34, 2.43);
}
\node[font=\scriptsize\bfseries, text=figNavy, fill=white, fill opacity=0.92, text opacity=1,
      rounded corners=2pt, inner xsep=4pt, inner ysep=1.5pt]
  at (4.40, 2.125) {$s$ sweeps};

\draw[draw=figSlate!55, dashed, line width=0.85pt] (6.16, 1.00) -- (6.16, 3.30);

\draw[draw=figNavy!80, fill=figSoftNavy!85, line width=0.85pt, rounded corners=3pt]
  (6.56, 1.235) rectangle (9.28, 3.015);
\foreach \gx in {6.78, 7.66, 8.54} {
  \draw[draw=figCoral!65, fill=white, rounded corners=1.2pt, line width=0.55pt]
    (\gx, 1.36) rectangle (\gx+0.34, 1.98);
  \draw[draw=figCoral!65, fill=white, rounded corners=1.2pt, line width=0.55pt]
    (\gx, 2.26) rectangle (\gx+0.34, 2.88);
}
\foreach \gx in {7.22, 8.10} {
  \draw[draw=figNavy!55, fill=figSoftCoral!60, rounded corners=1.2pt, line width=0.55pt]
    (\gx, 1.81) rectangle (\gx+0.34, 2.43);
}
\node[font=\scriptsize\bfseries, text=figNavy, fill=white, fill opacity=0.92, text opacity=1,
      rounded corners=2pt, inner xsep=4pt, inner ysep=1.5pt]
  at (7.92, 2.125) {$s$ sweeps (rev.)};

\node[seedrev, minimum width=1.64cm, minimum height=1.78cm, align=center] (sx) at (10.44, 2.125)
  {\footnotesize Seed $S_X^{\dagger}$\\[1pt]{\tiny ($2$-design)}};

\node[phasebox, minimum width=1.54cm, minimum height=1.78cm, align=center] (ph) at (12.56, 2.125)
  {\small $e^{i\phi} I$\\[1pt]{\tiny $C_{2k+1}$ phase}};

\node[font=\footnotesize\bfseries, text=figNavy, anchor=west] at (14.34, 2.125) {$= U$};

\draw[decorate, decoration={brace, amplitude=5pt}, draw=figNavy, line width=0.95pt]
  (1.06, 3.16) -- (5.76, 3.16);
\node[font=\scriptsize\bfseries, text=figTeal] at (3.41, 3.48) {Factor $Y$ \normalfont($\text{Seed} + s$ sweeps)};

\draw[decorate, decoration={brace, amplitude=5pt}, draw=figCoral, line width=0.95pt]
  (6.56, 3.16) -- (11.26, 3.16);
\node[font=\scriptsize\bfseries, text=figCoral] at (8.91, 3.48) {Factor $X$ \normalfont($X^\dagger = \text{Seed} + s$ sweeps)};

\draw[draw=figNavy, line width=0.85pt, <->] (3.41, 3.74) -- (3.41, 4.02) -- (8.91, 4.02) -- (8.91, 3.74);
\node[font=\scriptsize\bfseries, text=figNavy, fill=figSoftNavy, draw=figNavy!55,
      rounded corners=3pt, inner xsep=6pt, inner ysep=2pt]
  at (6.16, 4.02) {Two-sided quadratic cancellation ($U = e^{i\phi} XY$)};

\draw[draw=figAmber, line width=0.9pt, ->] (12.56, 3.74) -- (12.56, 3.12);
\node[font=\scriptsize\bfseries, text=figAmber!85!black, fill=figSoftAmber, draw=figAmber!65,
      rounded corners=3pt, inner xsep=5pt, inner ysep=2pt, align=center]
  at (12.56, 4.02) {Global-phase decontrolling};

\node[strip, draw=figTeal!65, fill=figSoftTeal!70, text=figNavy] at (7.80, 0.54) {
  \textbf{Only $2$ seeds} \enspace$\cdot$\enspace linear seed error $z \propto \eps/k^4$ \enspace$\cdot$\enspace full coherent $\mathcal{O}(U)$ security \enspace$\cdot$\enspace quadratic alignment gain $\theta^2 \le \eps$
};

\end{tikzpicture}
\caption{\textbf{Two ways to pass from parallel tests to adaptive queries.}
(a)~\emph{One-sided sandwich and interval induction (Theorem~\ref{th:sandwich}).} Interleaving $k{-}1$ independent two-design seeds $X_1,\dots,X_{k-1}$ with local mixing blocks $M_1,\dots,M_{k-2}$ permits recursive peeling of the final query from the right ($U,U^*$) or left ($U^\dagger, U^T$) without circuit reversal, at the cost of $k{-}1$ seeds and doubly-exponential seed accuracy $e_2 \propto (\eps/512)^{2^{k-2}}$.
(b)~\emph{Two-factor cascade with phase decontrolling (Theorem~\ref{th:cascade} and \ref{th:k-from-2}).} Composing just two independent halves $U = e^{i\phi} XY$---each built from one two-design seed and $s$ mixing sweeps, with $X$ reversed---together with a global $C_{2k+1}$ phase gate achieves full coherent $\mathcal{O}(U)$ security via global-phase decontrolling and two-sided quadratic cancellation, requiring only $2$ seeds and linear seed precision $z \propto \eps/k^4$.}
\label{fig:lifting}
\end{figure}

\subsection{Mixed tensor powers and Bell probabilities}\label{harm}
The two-query estimate controls a marginal on one ordinary and one conjugate copy. To use it at higher order, we first turn these separate marginal bounds into simultaneous bounds on Bell projections. The local entropy argument then propagates those bounds, and the final step restores coherences between the tensor sectors.
Fix $0<\theta\le1/2$ and put $z=c_0\theta^2/k^2$ with $c_0=2^{-15}$. We need all nonnegative integers $p,r$ with $p+r\le2k$ to run a tester forwards and backwards in Theorem~\ref{th:cancel}. Bias is the absolute gap in acceptance probabilities, maximized over binary measurements as $\tfrac12\norm{\rho-\sigma}_1$ for output states $\rho,\sigma$ by Holevo--Helstrom \cite[Thm.~3.4]{Wat}. All tensor powers in this part have total order at most twice the query budget.

\paragraph{Tensors and averages.}
Let $V$ be the vertex set, $\reg=(\mathbb C^q)^{\otimes n}$, and $\K_{p,r}=\reg^{\otimes p}\otimes\bar{\reg}^{\otimes r}$. Write
\[
 R_{p,r}(W)=W^{\otimes p}\otimes\bar W^{\otimes r},\qquad Q=q^2 .
\]
Let $E_A$ twirl by $R=R_{p,r}$ of one Haar draw on $A\subseteq V$, and $F_A$ twirl with independent draws on the two families. Write $E=E_V$. Arbitrary finite references are implicit. The Bures distance $\bu(\rho,\sigma)=(2-2\norm{\sqrt\rho\sqrt\sigma}_1)^{1/2}$ is the minimum Euclidean distance of padded purifications by Uhlmann's theorem \cite[Thm.~3.22]{Wat}.

For opposite slots $i\in[p]\times[r]$, let $\Omega_{i,A}$ project onto the normalized Bell vector on that pair at every site in $A$, with $\Omega_{i,\varnothing}=I$. The adjoint of Bell insertion contracts tensor indices. Thus
$\Q_{p,r}=\bigcap_i\ker\Omega_{i,V}$
is the space of traceless, or harmonic, tensors. It is invariant since $W\otimes\bar W$ fixes the Bell vector.

\paragraph{Seed hypothesis.}
For a harmonic input, let $\rho$ be the state after the seed. We require
\begin{equation}
 \tfrac12\norm{\rho_i-\tau_i}_1\le z,\qquad
 \tau_i=(I-\Omega_{i,V})/(Q^n-1)
 \quad\text{for each opposite pair }i .
 \label{pair}
\end{equation}
A seed of strong two-query bias $z$ suffices. Query $U,U^*$ with memory to get the marginal. The Bell complement is the space of traceless matrices under conjugation, irreducible since $\mathfrak{sl}_{q^n}$ is simple. Thus Haar gives $\tau_i$. Only~\eqref{pair} is needed, as used in Section~\ref{sec:reduce}.

\begin{lemma}[Simultaneous Bell bounds]\label{l:seed}
Suppose $\rho$ is harmonic and satisfies~\eqref{pair}. Put
$\beta=\theta/64,\ \alpha=1-(1-Q^{-1})/(2k),\ D_0=16k^2/\beta^2$.
There is a harmonic state $\sigma$ such that
\begin{equation}
 \bu(\sigma,\rho)\le\beta,\qquad
 \Tr\sigma\Omega_{i,A}\le D_0\alpha^{|A|}\quad\text{for all }i,A .
 \label{tail}
\end{equation}
\end{lemma}
\begin{proof}
If $pr=0$ or $D_0\alpha^n>1$, use $\rho$. Otherwise color slot pair $(u,v)$ by $u+v\bmod d$, $d=\max(p,r)$. Give each site an independent uniform color and let $S_i$ be the sites assigned the color of pair $i$. All single-site Bell tests for these assignments commute, since at a given site the selected pairs are disjoint.

For each coloring let $p_i,\pi_i$ be the laws of the whole bit string on $S_i$ under $\rho,\tau_i$. Their total variation is at most $z$. Reject $p_i>2\pi_i$, of mass at most $2z$, and also the all-Bell string, of additional mass at most $2Q^{-|S_i|}$, since its $\tau_i$-probability is $(Q^{n-|S_i|}-1)/(Q^n-1)$. The joint acceptance projection $P$ kills every global Bell range. As $\EE Q^{-|A\cap S_i|}=(1-(1-Q^{-1})/d)^{|A|}\le\alpha^{|A|}$,
\[
  s_0=\Tr\EE P\rho P\ge1-2k^2(z+\alpha^n)\ge1-\beta^2/2,\qquad
  \sigma=s_0^{-1}\EE P\rho P .
\]
Purifying the coloring coherently and projecting gives overlap $\sqrt{s_0}$, so $\bu^2\le2(1-\sqrt{s_0})\le\beta^2$. Also $\Omega_{i,A}\le\Omega_{i,A\cap S_i}$. The latter commutes with $P$ and has expectation at most $2\alpha^{|A|}/s_0$ after averaging accepted strings and normalizing, proving~\eqref{tail}.
\end{proof}

Let $\rho_s$ denote the average after $s$ sweeps from $\rho_0=\sigma$, in either orientation. Our next goal is Theorem~\ref{th:entropy}, which bounds $D(\rho_s\|E\sigma)$ for any harmonic state obeying~\eqref{tail}.

After the seed, every opposite pair obeys~\eqref{tail}. To see how subsequent gates mix all the slots, we first quantify what can be learned from a binary test. We then relate that quantity to entropy loss on connected sets and show how to transport a Bell test through a gate.

\subsubsection{A distance from binary hypothesis tests}\label{tests}
In this and the following sections all Schatten norms are unnormalized. For positive matrices write $e_t(R,S)=\Tr(R-tS)_+=\max_{0\le P\le I}\Tr P(R-tS)$, $h(R,S)=\norm{\sqrt R-\sqrt S}_2$ and $D(R\|S)=\Tr[R(\log R-\log S)-R+S]$, infinite if support inclusion fails.

\begin{lemma}[A metric from binary tests]\label{l:test}
The integrals
\[
 D(R\|S)=\int_1^\infty\frac{t e_t(R,S)+e_t(S,R)}{t^2}\,dt,\qquad
 \Ltest(R,S)=\int_1^\infty\frac{e_t(R,S)+e_t(S,R)}{t^2}\,dt
\]
give relative entropy and a squared metric, respectively. Both are jointly convex and contract under channels. We have $h^2\le D$ and, for $R\le b_0 S,\ b_0\ge1$,
\begin{equation}
 \Ltest\le D\le\min\{b_0\Ltest,\ \Ltest+(\log b_0) h^2\}.
 \label{metric}
\end{equation}
For $M=(R+S)/2$ we also have
\begin{equation}
 D(R\|M)+D(S\|M)=\int_1^\infty\frac{e_v(R,S)+e_v(S,R)}{v(v+1)}\,dv\le\Ltest(R,S).
 \label{mid}
\end{equation}
\end{lemma}
\begin{proof}
Frenkel's formula \cite[Thm.~6]{Fre} integrates the negative part of $(1-s)R+sS$ against $ds/(|s|(s-1)^2)$. The interval $[0,1]$ contributes zero. On $s>1$ set $t=s/(s-1)$, and on $s<0$ set $t=(s-1)/s$. This gives exactly the first integral above, also stated in \cite[Thm.~1, Eq.~(3)]{YG}. Our $D$ includes their correction $-\Tr(R-S)$, essential for corners of unequal trace. Both integrals are jointly convex as suprema of linear tests integrated with positive weights. They contract because the adjoint of a channel sends effects to effects.

The two-step test inequality \cite{HT} for states splits a threshold $ab$ at an intermediate state $X$. For our unnormalized tests it follows directly from $R-abS=(R-aX)+a(X-bS)$. With $a=t^\lambda,\ b=t^{1-\lambda}$, $0<\lambda<1$, apply it in both directions.
\begin{equation}
 e_t(R,S)\le e_a(R,X)+a e_b(X,S),\qquad
 e_t(S,R)\le e_b(S,X)+b e_a(X,R).
 \label{split}
\end{equation}
Add, bound both $a$-indexed coefficients by $b$, both $b$-indexed ones by $a$, and integrate. Since $b\,dt/t^2=da/(\lambda a^2)$, this gives $\Ltest(R,S)\le\Ltest(R,X)/\lambda+\Ltest(X,S)/(1-\lambda)$. Optimize. Separation follows at $t=1$ by continuity.

In eigenbases $h^2\le D$ follows from $(\sqrt x-1)^2\le x\log x-x+1$. For~\eqref{metric}, $e_t(R,S)=0$ above $b_0$, and $(t-1)(R-tS)\le t(\sqrt R-\sqrt S)^2$ by completing the square. Integrate the difference of the kernels. For~\eqref{mid}, in $e_t(R,M)$ substitute $v=t/(2-t)$ for $1\le t<2$ (the test vanishes for $t\ge2$). In $e_t(M,R)$ use $v=2t-1$. Add the expressions with $R,S$ exchanged.
\end{proof}

Write $d_T(\rho)=D(\rho\|T\rho)$ for a twirl $T$. Tracing the logarithms against fixed matrices gives the conditional-expectation chain rule \cite[Eq.~(6)]{LR}, here for any fixed positive reference $Y$,
\begin{equation}
 D(\rho\|Y)=d_T(\rho)+D(T\rho\|Y)\qquad (TY=Y).
 \label{chain}
\end{equation}

\begin{lemma}[From channel order to entropy]\label{l:cp}
If a channel $\Psi$ satisfies $\Psi T=T$ and $(1-\delta)T\preceq_{\mathrm{CP}}\Psi\preceq_{\mathrm{CP}}(1+\delta)T$ in completely positive order with $\delta=1/100$, then, also with references,
\begin{equation}
 \tfrac34 d_T(\rho)\le D(\rho\|\Psi\rho).
 \label{compare}
\end{equation}
\end{lemma}
\begin{proof}
Apply Gao, Junge, LaRacuente and Li~\cite[Lemma~2.3]{GJLL} to the adjoint $\Psi^*$ in their observable convention. The twirl is a self-adjoint conditional expectation, and $\Psi T=T$ gives $T\Psi^*=T$. In the form \cite[Eq.~(7)]{LR}, the coefficient of $d_T(\rho)$ is at least $1-12\delta=0.88>3/4$. The CP bounds survive tensoring with the identity, so the same argument applies with a reference.
\end{proof}

\subsection{Local entropy estimates}\label{loc}
In this section $\rho$ may have any finite reference. The mixed twirl $E_A$ and the independent twirl $F_A$ are trace-preserving conditional expectations, with $F_AE_A=E_AF_A=F_A$. In particular \eqref{chain} applies to both. The two conjugation actions are trivial on the respective scalar centers, so Theorem~\ref{th:gap} applies.
For $T=E,F$, a set $A$ of size $a$, and $h_0=q^{2ka}$, we will use
\begin{equation}
 \rho\le h_0^2 T_A\rho .
 \label{index}
\end{equation}
We use the Choi comparison of \cite[Eq.~(A3)]{LR} for the representation defining $T_A$. Indeed, Schur orthogonality gives the nonzero unnormalized Choi eigenvalues $m_\lambda/d_\lambda\ge1/h_0$, where $m_\lambda,d_\lambda$ are the multiplicity and dimension of each irreducible summand. The support is the span of the vectorized group elements. It contains the identity Choi support, and the identity Choi matrix has norm at most $h_0$. The Choi criterion \cite[Thm.~2.22]{Wat} gives~\eqref{index}, also with references.
\begin{lemma}[Cost of a connected set]\label{l:local}
For any connected $A$ of size $a\ge2$ and $T=E,F$,
\begin{equation}
 d_{T_A}(\rho)\le Cka\sum_{g\subset A}\Ltest(\rho,T_g\rho)
 \label{local}
\end{equation}
where $g$ ranges over the edges of any chosen connected spanning subgraph on $A$.
\end{lemma}
\begin{proof}
Let $m$ be their number. The constant in this estimate only depends on $q$, since we use the sum in \eqref{eq:gap}. Set $M_g=(\id+T_g)/2,\ P=m^{-1}\sum_g M_g$.
By Theorem~\ref{th:gap}, $\norm{P^\ell-T_A}_{2\to2}\le e^{-c\ell/m}\le1/(100h_0^2)$ for $\ell=\ceil{Cmka}$. The Choi support of $P^\ell$ lies in that of $T_A$. Reshuffling preserves Frobenius norm, so the Choi error is at most $h_0\norm{P^\ell-T_A}_{2\to2}$ in operator norm. The eigenvalue bound above verifies the hypothesis of Lemma~\ref{l:cp}.

To obtain local costs, put $M_g\rho=(\rho+T_g\rho)/2$. Expanding the logarithms gives
\[
 D(\rho\|Y)+D(T_g\rho\|Y)=D(\rho\|M_g\rho)+D(T_g\rho\|M_g\rho)+2D(M_g\rho\|Y).
\]
Use $Y=M_g\sigma$, \eqref{mid} and joint convexity to get
\[
 D(\rho\|M_g\sigma)+D(T_g\rho\|M_g\sigma)
 \le \Ltest(\rho,T_g\rho)+D(\rho\|\sigma)+D(T_g\rho\|T_g\sigma).
\]
Since $T_gM_g=T_g$, data processing on the second term on the left cancels the last term on the right. At $\sigma=P^j\rho\ge2^{-j}\rho$ all terms are finite. Average over $g$ and use convexity to get
\[
 D(\rho\|P^{j+1}\rho)-D(\rho\|P^j\rho)
 \le m^{-1}\sum_g\Ltest(\rho,T_g\rho).
\]
Sum from $j=0$ to $\ell-1$ and use Lemma~\ref{l:cp} with $\Psi=P^\ell,\ T=T_A$, since $PT_A=T_A$.
\end{proof}

Set $B=\ceil{A_0\log(2k)}$, with $A_0$ a sufficiently large constant.

\begin{lemma}[Overlapping Haar averages]\label{l:overlap}
Whenever $|U\cap W|\ge B$,
\begin{equation}
 \tfrac34d_{F_{U\cup W}}(\rho)\le D(\rho\|F_UF_W\rho)\le d_{F_U}(\rho)+d_{F_W}(\rho).
 \label{glue}
\end{equation}
\end{lemma}
\begin{proof}
Complex conjugation preserves Haar measure, so $F_UF_W$ is the tensor product of the two ordinary compositions at orders $t=p,r$. In \eqref{eq:overlapdirect} each incurs error $\eta_t=C_1t^2 q^{-|U\cap W|}$, zero for an empty family. Tensoring the CP inequalities gives total error at most $\eta_p+\eta_r+\eta_p\eta_r\le1/100$ for sufficiently large $A_0$. The product fixes the range of $F_{U\cup W}$, so Lemma~\ref{l:cp} gives the lower bound. For the upper bound apply \eqref{chain} at $F_U$ with $Y=F_UF_W\rho$, then use data processing under $F_U$ on $D(\rho\|F_W\rho)$.
\end{proof}

\begin{lemma}[Block and sweep estimates]\label{l:sweep}
For $n>4B$ there are connected sets $A_i$ covering every edge, with $B\le |A_i|\le 2B(\Delta+1)$, each vertex lying in at most $2(\Delta+1)$ sets. Write $x=d_E(\rho)$, $y=\sum_i d_{F_{A_i}}(\rho)$. Then
\begin{equation}
 x\le d_{F_V}(\rho)\le2y,\qquad y\le Cnk.
 \label{xy}
\end{equation}
Use subscripts for the states $\rho_s$ and put $D_s=x_{s-1}-x_s$. In sweep $s$ there are nonnegative edge weights $L_g$ with $\sum_g L_g\le CB y_{s-1}$ such that, for every intermediate state $\xi$ and every connected $U$ of size at least two,
\begin{align}
 y_s&\le CkB D_s+\sum_i D(E_{A_i}\rho_s\|F_{A_i}\rho_s),\label{balance}\\
 d_{F_U}(\xi)&\le Ck|U|\sum_{g\subset U}L_g .\label{source}
\end{align}
\end{lemma}
\begin{proof}
Use the spanning-tree order in Appendix~\ref{sec:gap}. Split the list into groups $C_i$ of $B$ sites, allowing the last group to be shorter. Put $V_i=\bigcup_{j\le i}C_j$, $W_i=C_{i-1}\cup C_i$ for $i\ge2$, and $b_i=d_{F_{V_i}}(\rho)-d_{F_{V_{i-1}}}(\rho)$, $V_0=\varnothing$.
Apply~\eqref{glue} to $V_{i-1},W_i$ at $F_{V_{i-2}}\rho$ for $i\ge3$. The overlap is $C_{i-1}$, which always has size $B$. Nesting, disjointness and data processing give
\[
 \tfrac34(b_i+b_{i-1})\le b_{i-1}+d_{F_{W_i}}(\rho).
\]
Sum using $b_1+b_2=d_{F_{W_2}}(\rho)$. This proves $d_{F_V}(\rho)\le 2\sum_{i\ge2}d_{F_{W_i}}(\rho)$ for any ordering of the sites.
For the spanning-tree order, take $A_i$ to be the union of the closed neighborhoods of the vertices of $W_i$. Consecutive sites are at distance at most three, so these neighborhoods form a connected set. Every edge is covered, since every vertex belongs to some $W_i$. There are at most $2B$ vertices in $W_i$, and each vertex occurs in at most two such pairs of groups. Counting a site and its neighbors gives both asserted bounds. Nesting gives $x\le d_{F_V}(\rho)\le2y$, and~\eqref{index} gives $y\le Ck\sum_i|A_i|\le Cnk$.

In sweep $s$ put $\ell_e=d_{E_e}(\xi)$ at the state immediately before gate $e$. Then $D_s=x_{s-1}-x_s=\sum_e\ell_e$ by the chain rule. For each edge $g$ put
\[
 L_g=d_{F_g}(\rho_{s-1})+\sum_{e:e\cap g\ne\varnothing}\ell_e,\qquad
 \sum_g L_g\le C B y_{s-1}.
\]
Indeed assign each edge to a containing block, use nesting and $D_s\le2y_{s-1}$. For $T=E,F$, the distance $\sqrt{\Ltest(\xi,T_g\xi)}$ cannot increase at disjoint gates. At an incident gate it grows by at most $2\sqrt{\Ltest(\xi,E_e\xi)}\le2\sqrt{\ell_e}$ by the triangle inequality and contraction. The distance for $T=E$ vanishes just after gate $g$. Squaring these bounds, using bounded degree, gives
\[
 \sum_g \Ltest(\rho_s,E_g\rho_s)\le C D_s,\qquad
 \Ltest(\xi,F_g\xi)\le C L_g \quad\text{throughout the sweep}.
\]
Apply Lemma~\ref{l:local} to $E$ on the blocks and to $F$ on $U$. Bounded overlap and~\eqref{chain} yield~\eqref{balance} and~\eqref{source}.
\end{proof}

\paragraph{What remains after a sweep.}
For a single family ($pr=0$), $E_A=F_A$. Equations~\eqref{xy} and~\eqref{balance} then give $x_s\le 2CkB(x_{s-1}-x_s)$. This yields an entropy contraction on the scale $kB$ for the prescribed sweep. Equation~\eqref{balance} isolates the additional term for $pr>0$. We will bound it by testing one random Bell pair per block.

\subsection{Detection and transport of Bell pairs}\subsubsection{Exact recovery on the harmonic subspace}\label{brauer}
Let $pr>0$. For $a=|A|$, $d=q^a$, put $K_A=(pr)^{-1}\sum_i\Omega_{i,A}$, $P_A=\operatorname{supp}K_A$, $Q_A=I-P_A$, $u_A=d^{-2}$. Write $P=P_A,\ Q'=Q_A,\ K=K_A,\ u=u_A$.

\begin{lemma}[Recovery from the harmonic subspace]\label{l:recover}
For every $A$, $K$ commutes with $\Fix F_A$ and $F_AK=uI$. For $d\ge8k$, $P$ is central in $\Fix E_A$ and
\begin{equation}
 P\le2prK,\qquad 0<T=F_A(P)\le 2pr\,uI\le I/8 .
 \label{cas}
\end{equation}
On $Q'\Fix E_A$ the map $F_A$ is reversible. For $R=E_A\rho,\ Y=F_A\rho$,
\begin{equation}
 D(R\|Y)\le C D(PR\|PY).
 \label{detect}
\end{equation}
\end{lemma}
\begin{proof}
Separate permutations within the two families span $\Fix F_A$ on the active sites, by Schur--Weyl duality \cite[Thm.~7.15]{Wat} applied to each family. They permute the terms in $K$. Independent twirling of a Bell projector gives $I/d^2$ by its trace. These observations include $A=\varnothing$, and all commutants allow arbitrary spectator matrices.

Identify the conjugate representation with the dual. The unitary and general linear groups have the same commutant here by complexification of the Lie algebra. The mixed Schur--Weyl theorem \cite[Thm.~2.3 and Prop.~2.4]{Gon} gives generators for $\Fix E_A$, namely the separate permutations and the contraction followed by insertion $d\Omega_{i,A}$. The harmonic projection $Q'$ is central. Compression by $Q'$ kills every contraction generator, leaving exactly
\[
 Q'\Fix E_A=Q'\Fix F_A.
\]
For $d\ge8k$ we are in the stable range $d\ge p+r$. By \cite[Thm.~2.8, Eq.~(2.49)]{Gon}, every nonzero eigenvalue of $dprK$ is $jd+c(\lambda/\mu)+c(\nu/\xi)$, where each skew diagram consists of $j\ge1$ boxes removed from a partition of $p$ or $r$, respectively. Here $c$ sums column minus row over boxes. Each summand is at least $1-p$ or $1-r$, hence the eigenvalue is at least $j(d-p-r+2)\ge d/2$. Thus $K\le P\le2prK$. Applying $F_A$ proves~\eqref{cas}, and bimodularity makes $T$ central in $\Fix F_A$.
For a trace-preserving conditional expectation $F_A$ and faithful reference $L$, the Petz map on the range is $Z\mapsto L^{1/2}(F_AL)^{-1/2}Z(F_AL)^{-1/2}L^{1/2}$ \cite[\S3.3, Eq.~(10)]{GW}. Use normalized $Q'+tI$ and let $t\downarrow0$. Since $F_AQ'=I-T\ge7I/8$, the limiting channel is $Z\mapsto Q'(I-T)^{-1}Z$. This actually inverts $F_A$ on the harmonic corner, since $F_A(Q'\xi)=(I-T)\xi$ for every $\xi\in\Fix F_A$.

To compare the two corners, put
\[
 X=F_A(Q'R),\quad Z=F_A(Q'Y),\quad A_1=F_A(PR),\quad A_0'=F_A(PY).
\]
Since $X+A_1=Z+A_0'=Y$ and $Z\ge A_0'$, the reflection $X'=2Z-X=A_1+(Z-A_0')$ is positive. Adding a common positive matrix can only decrease $D$ by convexity and homogeneity. Thus $D(X'\|Z)\le D(A_1\|A_0')\le D(PR\|PY)$. Conversely,
\[
 \Ltest(X,Z)\le\tfrac12\Ltest(X,X')\le
 \tfrac12\big(\sqrt{\Ltest(X,Z)}+\sqrt{\Ltest(X',Z)}\big)^2.
\]
Consequently $\sqrt{\Ltest(X,Z)}\le(\sqrt2-1)^{-1}\sqrt{\Ltest(X',Z)}$. Recovery in both directions gives $D(Q'R\|Q'Y)=D(X\|Z)$. Since $X\le2Z$, \eqref{metric} bounds this by $2\Ltest(X,Z)\le C D(X'\|Z)$. Both $R,Y$ commute with $P$, so adding the two corner entropies proves~\eqref{detect}.
\end{proof}

\subsubsection{Moving the test through a gate}\label{transport}
For $W\ge0$ commuting with $Y$, take two weighted divergences
\[
 V_W(R,Y)=\Tr W[R\log R-R\log Y-R+Y],\qquad
 U_W(R,Y)=\norm{(\sqrt R-\sqrt Y)\sqrt W}_2^2 .
\]
Fix a sufficiently large constant $M$, let $a=|A|$, and put
\[
 \ell_a=M k^2(a+Mk),\qquad
 B_A(R,Y)=V_{K_A}(R,Y)+\ell_a U_{K_A}(R,Y),\qquad
 H_A(R)=q^a B_A(R,F_AR).
\]
In particular $H_\varnothing=0$.

\begin{lemma}[Detection by one random Bell pair]\label{l:weighted}
The functionals $V_W,U_W$ are nonnegative, linear in $W$ and jointly convex in $R,Y$ for fixed $W$ on the indicated domain. Moreover
\begin{equation}
 D(E_A\rho\|F_A\rho)\le Cpr\,q^{-a} H_A(\rho) \qquad(q^a\ge8k).
 \label{pairbound}
\end{equation}
\end{lemma}
\begin{proof}
These are Petz quasi-entropies. For $R=\sum_x xP_x$, $Y=\sum_y yQ_y$ and a fixed operator $L$, Hiai \cite[Lem.~2.5, Eq.~(2.7), Prop.~2.11]{Hiai} gives the spectral formula and joint convexity for operator-convex $f$,
\[
 S_f^L(R\|Y)=\sum_{x,y} y f(x/y)\Tr(L^\dagger P_x LQ_y)
\]
with boundary values by limits. Set $L=\sqrt W$. Commutation with $Y$ makes the trace $\Tr(W P_x Q_y)$, a nonnegative coefficient linear in $W$. The nonnegative operator-convex functions $t\log t-t+1$ and $(\sqrt t-1)^2$ give $V_W$ and $U_W$, respectively. This proves the asserted properties.
Since $D(PR\|PY)=V_P(R,Y)$ in Lemma~\ref{l:recover}, the bound $P\le2prK_A$ and linearity give $D(R\|Y)\le Cpr V_{K_A}(R,Y)$. Use convexity under the conjugations defining $E_A$, which fix $K_A,F_A\rho$, to obtain~\eqref{pairbound}.
\end{proof}

\begin{lemma}[Changing the reference state]\label{l:switch}
Let $K=K_A,\ u=Q^{-a},\ X=F_AR,\ F_AY=Y,\ X\le bY,\ b\ge1$. With $\eta=1/(10^4 k)$, assume $\log(b/u)\le\eta\ell_a$. For $S_1,S_2=X,Y$ in either order we have
\begin{equation}
 B_A(R,S_1)\le (1+4\eta) B_A(R,S_2)+C\eta^{-1}\ell_a u D(X\|Y).
 \label{switch}
\end{equation}
\end{lemma}
\begin{proof}
The map $\Psi(Z)=u^{-1}F_A(\sqrt K Z\sqrt K)$ is unital completely positive. Put $Z=\Psi(R)$. For $F_A$-fixed $D_1$, $u\Tr ZD_1=\Tr KRD_1$, so $uZ\le X$ by testing with positive fixed matrices. Jensen's operator inequality \cite[Thm.~2.1(ii)]{HP} gives $f(\Psi R)\le\Psi(f(R))$ for operator-convex $f$ by using the Kraus operators of the unital map. Apply it to $t\log t$ and $-\sqrt t$, tracing the second inequality against $\sqrt S$. For $S=X,Y$ we get
\[
 V_K(R,S)=C_R+uD(Z\|S),\quad C_R=\Tr K R\log R-u\Tr Z\log Z\ge0,
 \quad u h(Z,S)^2\le U_K(R,S).
\]
Replace $D(Z\|S)$ by $\Ltest(Z,S)$. By~\eqref{metric} the resulting expression lies between $(1-\eta)B_A(R,S)$ and $B_A(R,S)$, as $Z\le (b/u)S$. Its square root is the Euclidean norm of the three lengths $\sqrt{C_R},\,\sqrt{u\Ltest(Z,S)},\,\sqrt{\ell_a U_K(R,S)}$. By the reverse triangle inequality its change squared is at most $u\Ltest(X,Y)+\ell_a u h(X,Y)^2\le(1+\ell_a)uD(X\|Y)$, since $F_AK=uI$ against the fixed square. Now $(x+y)^2\le(1+\eta)x^2+(1+1/\eta)y^2$ gives~\eqref{switch}.
\end{proof}

\begin{lemma}[Transport through one gate]\label{l:move}
If $e$ crosses $A$, let $A_-,A_+$ drop the inside endpoint or add the outside one, respectively. Then
\begin{equation}
 H_A(E_e\rho)\le\tfrac\lambda2(H_{A_-}+H_{A_+})(\rho)
       +C k^4(a+1)q^{-a} d_{F_{A_+}}(\rho),\qquad
 \lambda=\left(1+\tfrac1{100k}\right)\frac{2q}{Q+1}<1.
 \label{move}
\end{equation}
If the edge does not cross $A$, then $H_A(E_e\rho)\le H_A(\rho)$.
\end{lemma}
\begin{proof}
Let $S_A$ swap two copies on $A$. The two-copy Haar twirl of $S_A$ on a crossing edge is $q(S_{A_-}+S_{A_+})/(q^2+1)$ \cite[Eq.~(2)]{HSZ}. Partial transpose on the entire second copy sends $S_A$ to $q^a\Omega_{i,A}$ and conjugation by $U\otimes U$ to conjugation by $U\otimes U^*$. Other slots carry the identity. Divide by $q^a$ and average the pairs to get
\begin{equation}
 E_e K_A=(K_{A_-}+Q K_{A_+})/(Q+1).
 \label{cross}
\end{equation}
Use $Y=F_{A_+}\rho$ as common reference for $(A,E_e\rho)$ and $(A_\pm,\rho)$. For each $(S,R)$ the map $\rho\mapsto F_SR$ fixes $Y$, so by~\eqref{index} $F_SR\le q^{4k(a+1)}Y$ and $D(F_SR\|Y)\le d_{F_{A_+}}(\rho)$. Thus $M$ can be fixed uniformly. Apply~\eqref{switch} at output and inputs. Between these changes, convexity moves the gate onto $K_A$ by~\eqref{cross} since every gate unitary fixes $Y$. The coefficients in~\eqref{cross} average $u_{A_\pm}$ to $u_A$. Multiplication by $q^a$ makes the two transport weights equal, and $(1+4\eta)^2\ell_a/\ell_{a-1}\le1+1/(100k)$. The errors from the two changes are bounded by $C\eta^{-1}\ell_{a+1}q^a u_A d_{F_{A_+}}(\rho)$, giving~\eqref{move}. Here the bound follows from $\eta^{-1}\ell_{a+1}\le Ck^4(a+1)$, and $M$ was chosen so $4k(a+1)\log q+2(a+1)\log q\le\eta\ell_{a-1}$ for all $a\ge1$.
At noncrossings $H_A$ cannot increase by convexity since conjugation preserves $K_A$ and commutes with $F_A$.
\end{proof}

\subsection{Entropy decay by a coupled voter process}\label{walk}
Start with a harmonic state $\sigma$ obeying the Bell bounds in~\eqref{tail}. In this section $n\ge C_0\log(2nk/\theta)$, where $C_0$ is chosen large enough that $n>4B$ and the blocks in Lemma~\ref{l:sweep} have size below $n$. Let $P_0$ denote a fixed polynomial in $n,k,1/\theta$ which may increase from line to line.

\begin{lemma}[Coupled voter estimate]\label{l:walk}
For the states $\rho_s$ and the quantities of Lemma~\ref{l:sweep}, there is a constant $0<\gamma<1$ such that, for $s\ge1$,
\begin{equation}
 y_s\le R(x_{s-1}-x_s)+\delta\sum_{j=0}^{s-1}\gamma^j y_{s-1-j}
       +P_0(e^{-cs/k}+q^{-n}),
 \label{convolution}
\end{equation}
where $R=CkB$ and $\delta=Ck^7 B^2 q^{-B}$.
\end{lemma}
\begin{proof}
When $pr=0$,~\eqref{balance} suffices. Otherwise unroll~\eqref{move} backwards from all blocks $A_i$ at sweep $s$. At each edge choose a fair endpoint and copy its entire list of active memberships to both endpoints. Each crossing now chooses $A_-$ or $A_+$ fairly, with discount $\lambda$. For a single label this is the fair walk of \cite[App.~B, Eqs.~(B16), (B22)]{DHB}. Shou--Vikram \cite[Lem.~3.3, Eq.~(3.9)]{SV} give the backwards set update for prescribed matchings, with weight $2q/(q^2+1)$ per crossing. Here we pay the larger weight $\lambda$ from~\eqref{move}, share each coin among all labels, and must sum the additive entropy errors. Stop a label at size $0,n$ or time zero and erase it from the active lists. By iteration, the root value is bounded by the expected discounted terminal value plus all discounted source terms of~\eqref{move}.

\paragraph{Terminal values.}
For a state $\xi$, put $Y=F_A\xi,\ m=\Tr K_A\xi,\ b=q^{4ka},\ u=Q^{-a}$. All inverses are taken on the support. In eigenbases of $\xi$ and $Y,K_A$ apply $\log t\le\log(b/u)+tu/b$ to eigenvalue ratios. Since $K_A\le I$ and $\xi Y^{-1}\xi\le b\xi$,
\[
 V_{K_A}(\xi,Y)\le m\log(b/u)+(u/b)\Tr(\xi Y^{-1}\xi)-m+u,\quad
 U_{K_A}(\xi,Y)\le2(m+u).
\]
Thus $H_A(\xi)\le C k^3(a+1)q^a(m+u)$. At full size $m=0$ by harmonicity at all times. At time zero~\eqref{tail} gives $H_A(\sigma)\le C k^3(n+1)D_0(q\alpha)^a$. The exponential here is a strict supersolution. Per crossing,
\[
 \frac\lambda2[(q\alpha)+(q\alpha)^{-1}]
 =\left(1+\tfrac1{100k}\right)\frac{Q\alpha+\alpha^{-1}}{Q+1}\le1-c/k .
\]
Indeed $1-(Q\alpha+\alpha^{-1})/(Q+1)=(1-\alpha)(Q-\alpha^{-1})/(Q+1)\ge1/(5k)$. Kill the walk at both endpoints for the time-zero term. Each surviving sweep contains a crossing by connectivity. Since initial sizes are $O_\Delta(B)$, the sum of all expected terminal contributions is at most
\[
 P_0(e^{-cs/k}+q^{-n}).
\]

\paragraph{Source terms.}
For each label keep the union $U$ of sites visited, adding the outside endpoint at every crossing even if the set shrinks. It stays connected. At a crossing after $r'$ previous crossings it has size at most $CB+r'+1$. By nesting and~\eqref{source}, the discounted source is at most
\[
 C k^5\lambda^{r'}(B+r'+1)\sum_{g\subset U}L_g ,
\]
since $(a+1)q^{-a}$ is bounded. Consider sweep $s-j$ in the backwards scan, so $r'\ge j$. Use each label's final union in this sweep. The sum of $\lambda^{r'}(B+r'+1)$ over its crossings is at most $CB\nu^j$ for fixed $\sup_{k\ge2}\lambda<\nu<1$.

At each site the number of active labels stays bounded by the initial overlap, since the entire list is copied. Each incident edge therefore adds that site to at most $C$ new unions per sweep. At lag $j$ the unions have overlap $O_\Delta(j+1)$, even counting stopped labels. Summing and using $\sum_g L_g\le CB y_{s-j-1}$ gives a total at most $Ck^5 B^2\gamma^j y_{s-j-1}$ for fixed $\nu<\gamma<1$.

Multiply by the detector factor $Cpr\,q^{-|A_i|}\le Ck^2q^{-B}$ from Lemma~\ref{l:weighted} and use~\eqref{balance}. Absorb the terminal prefactor into $P_0$. This proves~\eqref{convolution}.
\end{proof}

\begin{lemma}[Summing the entropy recursion]\label{l:sum}
Let $0\le x_s\le 2y_s$ and, for $s\ge1$, suppose that
\[
 y_s\le R(x_{s-1}-x_s)+\delta\sum_{j=0}^{s-1}\gamma^j y_{s-1-j}+f_s,
 \qquad f_s\ge0,\quad R\ge1,\quad 0\le\gamma<1,\quad 0\le\delta\le(1-\gamma)/16 .
\]
For $w>1$ such that $w\gamma<1$, $2R(w-1)\le1/4$ and $a=\delta w/(1-w\gamma)\le1/4$, one has
\[
 Rw^N x_N+\tfrac12\sum_{s=1}^N w^s y_s
 \le Rw x_0+a y_0+\sum_{s=1}^N w^s f_s .
\]
\end{lemma}
\begin{proof}
Multiply the recursion by $w^s$ and sum. The differences telescope to
$w x_0-w^N x_N+(w-1)\sum_{j=1}^{N-1} w^j x_j$.
Putting $h=s-1-j$ in the double sum bounds its contribution by $a\sum_{h=0}^{N-1}w^h y_h$. The two sums with positive indices on the right cost at most $2R(w-1)+a\le1/2$ times the weighted sum of the $y_s$. Moving them to the left proves the claim.
\end{proof}

\begin{theorem}[Entropy decay on harmonic tensors]\label{th:entropy}
For any harmonic $\sigma$ with the Bell bounds in~\eqref{tail} and $n\ge C_0\log(2nk/\theta)$, after $N=\ceil{C k\log(2k)\log(2nk/\theta)}$ sweeps in either orientation,
\begin{equation}
 D(\rho_N\|E\sigma)\le\theta^2/256 .
 \label{decay}
\end{equation}
\end{theorem}
\begin{proof}
Choose $A_0$ large so that $\delta\le(1-\gamma)/16$ in~\eqref{convolution}. Apply Lemma~\ref{l:sum} using~\eqref{xy} and $w=1+c_1/R$, with $c_1>0$ sufficiently small. Since $R=CkB$ and $\gamma<1$ is fixed, the three conditions on $w$ hold and $we^{-c/k}\le 1-c'/k$. The weighted transient sums to at most $O(k)P_0$, and $\sum_{s=1}^N w^s\le O(R)w^N$. Absorbing polynomial factors into $P_0$ gives
\[
 D(\rho_N\|E\sigma)=x_N\le P_0\big(e^{-c''N/(kB)}+q^{-n}\big).
\]
Here $E\rho_N=E\sigma$. Take $C_0$ and then $C$ sufficiently large to obtain~\eqref{decay}.
\end{proof}

\subsection{Reassembling the mixed tensor sectors}\label{align}
A state in $\K_{p,r}$ may have components with several different numbers of traces. We now restore these components and their coherences. Recall that $p+r\le2k$.

\begin{lemma}[Harmonic filtration]\label{l:filter}
Let $J_m$ insert global Bell vectors on a partial matching $m$ of ordinary with conjugate slots. The map
\[
  \bigoplus_{j=0}^{\min(p,r)}\Q_{p-j,r-j}\otimes\mathbb C^{\{m:|m|=j\}}
  \ \longrightarrow\ \K_{p,r},\qquad (v_m)_m\longmapsto\sum_m J_m v_m
\]
is a surjective intertwiner. Its adjoint polar factor embeds $\K_{p,r}$ isometrically in the sum. There are no intertwiners between distinct $j$'s.
\end{lemma}
\begin{proof}
Each insertion intertwines since a Bell vector is invariant. The orthogonal complement of the harmonic space is the sum of the one-pair insertion ranges, so induction gives surjectivity and polar decomposition gives the embedding. For the related decomposition by the number of EPR pairs in the stable range, see \cite[Appendix~F]{SMLBH}. We only need an embedding, which allows relations among insertions in smaller dimensions.

To prove disjointness in every dimension, vectorize a putative intertwiner extended by zero. By \cite[Thm.~7.15]{Wat}, invariant vectors are spanned by pairings of ordinary and conjugate indices. For unequal $j$ the larger side must have an internal pair, killed by the harmonic projection.
\end{proof}

\begin{lemma}[Reassembling the sectors]\label{l:glue}
Suppose every nonzero diagonal block in Lemma~\ref{l:filter}, after normalization, is within $\theta/8$ in Bures distance of its Haar output, including multiplicities and references. Then $O(\log(\sqrt k/\theta))$ fresh sweeps bring the full state within $\theta/2$ of its Haar output.
\end{lemma}
\begin{proof}
Write the joint output as $AA^\dagger$ and its Haar average as $\tau=\bigoplus_j\tau_j$, block diagonal by Lemma~\ref{l:filter}. We may work on the whole containing direct sum since the embedding intertwines every gate. With $A_j$ the block rows, apply Uhlmann's overlap formula \cite[Thm.~3.22]{Wat} separately to purifications of the two states in each diagonal block. This gives coisometries $U_j$ such that, stacking them as $U$,
\[
 \norm{A-\sqrt\tau U}_2^2=\sum_j\norm{A_j-\sqrt{\tau_j}U_j}_2^2\le\theta^2/64.
\]
Pad columns as necessary. The block weights sum to one. For $C=UU^\dagger$, the diagonal blocks are identities. Pinching into $h$ blocks dominates $1/h$ times the original positive operator \cite[Lem.~II.2]{MO}. Here $h\le k+1$, so $C\le(k+1)I$. By disjointness $E[\sqrt\tau(C-I)]=0$, and $C^2\le(k+1)C,\ \Tr\tau C=1$ give $\norm{\sqrt\tau(C-I)}_2^2\le k$.

All sectors have the same phase exponent $p-r$, so conjugation descends to the projective group on their direct sum. By Theorem~\ref{th:gap}, $O(\log(\sqrt k/\theta))$ extra sweeps $\Lambda$ contract the orthogonal complement of Haar by $\theta^2/(16\sqrt k)$. Every gate commutes with $\sqrt\tau$, so
\[
 \norm{\Lambda(\sqrt\tau C\sqrt\tau)-\tau}_1
 =\norm{\Lambda(\sqrt\tau(C-I))\sqrt\tau}_1\le\theta^2/16 .
\]
Fidelity increases under channels, and $1-F\le\tfrac12\norm{\rho-\sigma}_1$ for root fidelity $F$ \cite[Thms.~3.27, 3.33]{Wat}. Thus the first comparison still costs at most $\theta/8$ in Bures distance after $\Lambda$, and the last display costs at most $\theta/4$. Add the distances.
\end{proof}

\paragraph{The draw register.}
Store the circuit draw $W$ coherently in its own $L^2$ space. A vector-valued function $W\mapsto v(W)$ has squared norm $\EE\norm{v(W)}^2$. Discarding the register averages the output. The circuit laws used here are phase invariant. A global phase is absorbed into any one Haar gate, also after conditioning on the matching list. This property matters for coherent queries. Write $G$ for a Haar draw.

\begin{lemma}[Simultaneous alignment]\label{l:align}
For phase-invariant laws, suppose that for every $p+r\le2k$ and every input with a reference, applying $R_{p,r}$ under the circuit and Haar laws and discarding the draw gives states within Bures distance $\theta/2$. Then a single unitary $U_0$ on padded draw registers identifies their initial constant functions exactly and satisfies, simultaneously,
\begin{equation}
 \norm{[v\mapsto R_{p,r}(W)v]-U_0[v\mapsto R_{p,r}(G)v]}_\infty\le\theta .
 \label{alignwant}
\end{equation}
\end{lemma}
\begin{proof}
Fix $(p,r)$ and denote the two isometries by $V,H$. Their worst-case root fidelity with a reference is at least $1-\theta^2/8$. The minimax formula of Kretschmann, Schlingemann and Werner \cite[Eq.~(25)]{KSW} gives a single contraction $C$ on the draw spaces with
\[
 \operatorname{Re}\langle Vv,(I\otimes C)Hv\rangle\ge 1-\theta^2/8
 \qquad (\|v\|=1).
\]
Only the finite spans of matrix entries are needed here. Dilating $C$ to a unitary between padded spaces preserves the overlap, giving operator-norm error at most $\theta/2$.
For simultaneity, the charge $p-r$ labels orthogonal Fourier spaces by phase invariance. Align the largest order at each charge and take the direct sum, extending unitarily on unused dimensions. Every smaller order of that charge embeds by inserting invariant Bell vectors. This includes order zero, so the initial vectors differ by at most $\theta/2$. On a two-dimensional space containing them, complete the desired first column to an $\mathrm{SU}(2)$ matrix carrying one vector to the other. Its distance from identity equals the distance of these vectors. Compose with this correction to obtain~\eqref{alignwant} and exact initial agreement.
\end{proof}

\begin{theorem}[Alignment after a seed]\label{th:half}
Let a seed satisfy~\eqref{pair} on every harmonic input through order $2k$. Follow it by $s=\ceil{C k\log(2k)\log(2nk/\theta)}$ independent sweeps in either orientation. The resulting draw admits the alignment~\eqref{alignwant} with exact initial agreement.
\end{theorem}
\begin{proof}
First assume $n\ge C_0\log(2nk/\theta)$. For a normalized harmonic input let $\rho$ be its state after the seed and choose $\sigma$ by Lemma~\ref{l:seed}. Let $\Lambda_N$ denote the sweeps in Theorem~\ref{th:entropy}. Since $\bu^2\le h^2\le D$ by $\Tr\sqrt\rho\sqrt\sigma\le\norm{\sqrt\rho\sqrt\sigma}_1$ and Lemma~\ref{l:test},
\[
 \bu(\Lambda_N\rho,E\rho)\le 2\bu(\rho,\sigma)+\sqrt{D(\Lambda_N\sigma\|E\sigma)}
 \le2\beta+\theta/16<\theta/8 .
\]
Haar averaging erases the seed. Apply this inequality to every normalized diagonal block of Lemma~\ref{l:filter}, with multiplicities as references. The trivial block is exact. Lemma~\ref{l:glue} and then Lemma~\ref{l:align} finish this case.

If $n<C_0\log(2nk/\theta)$, apply Theorem~\ref{th:gap} directly for $O(kn+\log(1/\theta))$ sweeps, within the stated cost. Schmidt decomposition bounds the reference dimension on a pure input by $q^{2kn}$, so Hilbert--Schmidt contraction $\theta^2 q^{-2kn}/4$ gives trace norm error at most $\theta^2/4$. Apply Lemma~\ref{l:align} again.
\end{proof}

\subsection{Adaptive queries and two-sided cancellation}\label{adaptive}
We use the simultaneous comparison of Sec.~\ref{align} on the two halves of the circuit. The error terms linear in either individual defect cancel.
Suppose $X,Y$ are independent, and $X^\dagger,Y$ each admit \eqref{alignwant} through order $2k$ with exact initial agreement. This aligns $R_{p,r}(X)^T$ on the first side by interchanging the two families. Purify the tester, keep its environments and extend its isometries to unitaries on larger registers. The final effect acts as identity on the draw registers.

\paragraph{The four experiments.}
Use a separate draw register for each of the two factors, reused at every call. Conjugate the Haar controls by their alignment unitaries so that all experiments start in the same vector. A coherent call to $\mathcal O(XY)$ splits into three steps. In chronological order the actions on the target, conditional on the orientation register, are
\[
\begin{array}{c|ccccc}
 & I & U &U^* & U^T & U^\dagger\\ \hline
 1 &I&I&I&X^T&X^\dagger\\
 2 &I&Y&\bar Y&Y^T&Y^\dagger\\
 3 &I&X&\bar X&I&I
\end{array}
\]
For example, the transpose branch first applies $X^T$, then $Y^T$. The orientation is preserved within the call. Between calls it may be changed arbitrarily. Denote the vector after $l$ steps by $v_l^{ab}$, with one bit for each side, $1$ actual and $0$ aligned Haar. Put $h_l=v_l^{00}$.

\begin{lemma}[Prefix comparisons]\label{l:prefix}
For prefixes of at most $2k$ calls, including a partially completed call, put $\omega=\sqrt2\,\theta$. Then
\[
 \norm{v_l^{10}-h_l},\ \norm{v_l^{01}-h_l}\le\omega,\qquad
 \norm{v_l^{11}-h_l}\le2l\omega.
\]
Fixed contractions are allowed between calls. The bounds also hold with the reverse adjoint implementation of a call.
\end{lemma}
\begin{proof}
First consider a completed prefix with $Y$ Haar. Its amplitude at fixed draws is $L\ang{R(XY)}$ for a fixed linear map $L$ and $R=\bigoplus_{p+r\le2k}R_{p,r}$. Here $\ang A$ is output-first vectorization. To see the linearity, expand each call in its five branches. Each monomial in entries of $U,U^*$ of bidegree $(p,r)$ is a matrix entry of $R_{p,r}(U)$. Transposition only exchanges indices. All wiring, including coherent sums over branch histories, is absorbed into $L$.

For a matrix $A$ on the direct sum define
\[
 T\ang A=[G\mapsto L\ang{AR(G)}],\quad
 \mathcal R_X\ang A=\ang{AR(X)},\quad (\mathcal S_X f)(G)=f(XG),
\]
using Haar $L^2$ for the function space. Then $T\mathcal R_X=\mathcal S_X T$. Both actions are unitary, so $|T|$ commutes with $\mathcal R_X$. With the polar decomposition $T=J|T|$ this gives
\[
 T\ang{R(X)}=J(I\otimes R(X)^T)|T|\ang I .
\]
The vector $|T|\ang I$ has norm at most one by evaluation of the tester at $X=I$ and Haar $Y$. It and the contraction $J$ are independent of $X$. Therefore \eqref{alignwant}, on the direct sum and with the other registers as reference, gives error at most $\theta$ when the first draw changes. The common unitary identifying the second draw's Haar space preserves this norm. With $X$ Haar use $R(G)A$ instead. Right translation then gives the same assertion with $R(Y)\otimes I$. This is the covariance argument behind the passage to parallel experiments, cf.\ \cite{Bis,cascade}.

At a cut inside one call, separate the orientation branches into two orthogonal groups. In the first the changed side has already acted. Complete those branches with the common remaining factors to bound their joint discrepancy by the completed-prefix error $\theta$, before any subsequent contraction. In the other group undo the common factors already applied and use the preceding completed prefix. The two squared bounds add. The reverse adjoint implementation has the same property, since each active branch uses each side exactly once and the branch labels are preserved.

Finally suppose the last step acts on the first side. Compare $11$ to $10$. The common last step cancels, leaving distance at most $2(l-1)\omega+\omega$ by induction. Add $\omega$ for $10$ versus $00$. For the second side interchange the roles. This proves the final bound.
\end{proof}

\begin{corollary}[Adaptive comparison using alignment through order $k$]\label{cor:linearalign}
Let $X,Y$ be independent. Suppose that $X^\dagger$ and $Y$ each satisfy~\eqref{alignwant} with exact initial agreement for $p+r\le k$. Then
\[
 \operatorname{Err}_k^{\rm ctrl}(XY)\le 2(1+\sqrt2)\,k\theta .
\]
\end{corollary}
\begin{proof}
For at most $k$ calls the proof of Lemma~\ref{l:prefix} uses only the summands $p+r\le k$. At a completed call either single change from $00$ costs at most $\theta$ in vector norm. The bound at an intermediate step is $\sqrt2\,\theta$.

Compare experiment $11$ to $10$ during the first and third steps of each call, and to $01$ during the middle step. At each step the two experiments being compared use the same operation, so their distance does not increase. At either change of comparison, the triangle inequality costs at most
\[
 \norm{v_l^{10}-v_l^{01}}
 \le \norm{v_l^{10}-h_l}+\norm{v_l^{01}-h_l}
 \le (\sqrt2+1)\theta .
\]
Indeed, $01$ and $00$ use the same first and last steps. At the first change undo the first step, and at the second change complete the last step. In either case their distance is bounded by the completed-call estimate. There are two changes per call and none between calls. The initial distance is zero and the final comparison is with $10$, whose product is Haar. The vector distance bounds the trace distance after discarding the draw registers, hence also the bias.
\end{proof}

The next bound uses alignment through order $2k$ because it also runs a suffix of the tester backwards.

\begin{theorem}[Quadratic cancellation]\label{th:cancel}
Under the hypotheses of Lemma~\ref{l:prefix}, with alignment through order $2k$, the strong bias of $XY$ is at most $(144k^2+4)\theta^2$.
\end{theorem}
\begin{proof}
Let $N\le3k$ be the number of steps and $M$ the final tester effect. The experiments $00,10,01$ have identical acceptance because a product with an independent Haar factor is Haar. Let
\[
 w_l=v_l^{11}-v_l^{10}-v_l^{01}+h_l,\qquad
 b_l=H_{l+1}^\dagger\cdots H_N^\dagger M h_N,
\]
where $A_l,H_l$ are the actual and aligned Haar versions of step $l$, absorbing the common intervening unitaries. If it acts on the first side, then
\[
 w_l=H_lw_{l-1}+(A_l-H_l)(v_{l-1}^{11}-v_{l-1}^{10}).
\]
The vector $b_l$ runs the ideal tester forwards, inserts $M$ and runs the suffix backwards. This uses at most $2k$ calls with a fixed contraction, possibly ending in a partial call. Replacing just the first side on both passes gives $b'_l$ within $\omega$ of $b_l$ by Lemma~\ref{l:prefix}. Since $A_l^\dagger b'_l=b'_{l-1}$, we have
\[
 \norm{(A_l-H_l)^\dagger b_l}\le\norm{b_l-b'_l}+\norm{b'_{l-1}-b_{l-1}}\le2\omega .
\]
The other side is identical. Pair the recurrence with $b_l$ and telescope from $w_0=0$. Using $\norm{v_{l-1}^{11}-v_{l-1}^{10}}\le(2l-1)\omega$ and its second-side analogue gives
\[
 |\langle M h_N,w_N\rangle|\le2\omega^2\sum_{l=1}^N(2l-1)=2N^2\omega^2 .
\]
Expand all four acceptance probabilities about $h_N$ with signs $+,-,-,+$. The constants cancel. The linear contribution is twice the real part above, while the quadratic remainder is bounded by
\[
 \norm{v_N^{11}-h_N}^2+\norm{v_N^{10}-h_N}^2+\norm{v_N^{01}-h_N}^2
 \le (4N^2+2)\omega^2 .
\]
The absolute value of the signed sum is precisely the bias, hence at most $(8N^2+2)\omega^2\le(144k^2+4)\theta^2$.
\end{proof}

\subsection{Changing sweeps and independent edges}\label{app:rand-expander-k}
We give the reduction and the cost estimates (see Appendix~\ref{sec:lean-map} for the corresponding declarations in the companion formalization). The estimates in this subsection concern standard fixed-word measurable error (Definition~\ref{def:measurable}). All middle estimates allow a spectator system, which is essential when a register is entangled with the tester.

\subsubsection{The parallel error needed in each half}\label{app:twohalf}
Say a law has sector error $b$ if in every sector
$U^{\otimes p}\otimes U^{*,\otimes r}$ with $p+r\le k$ the output
differs from Haar by at most $b$ in half trace norm, uniformly over spectator systems. Suppose $S,T$
are independent, $S$ has sector error $b_1$, and $T^{-1}$ has sector
error $b_2$. The two-factor estimate for $TS$ is
\begin{equation}\label{eq:halves-word}
 \operatorname{Err}_{k}(TS)\le(2k+1)(\sqrt{2b_1}+\sqrt{2b_2}).
\end{equation}
This is the fixed-word measurable form of the cascade lift (Appendix~\ref{sec:lean-map}). Indeed one purifies the parallel sector
channels, using the common dilation estimate for each sector. The
half trace error $b_i$ gives dilation error at most $\sqrt{2b_i}$.
The forward and inverse identifications in Appendix~\ref{app:sandwich-cascade}
are used alternately along the query word. The initial identification
and the two per call give at most $2k+1$ occurrences of either error.
In particular put
\[
 b=\frac{\eps^2}{8(2k+1)^2},\qquad \delta_q=\frac{(q-1)^2}{q^2+1}.
\]
It suffices to obtain error $b$ twice. A seed with mixed $(1,1)$ error
$\eta=\eps^4/(160000 k^6)$ meets the requirement $b^2/(64k^2)$
since $2k+1\le5k/2$ for $k\ge2$.

\subsubsection{Disjoint windows and consecutive sweeps}\label{app:windows}
\begin{prop}[Two forms of the fixed-circuit reduction]\label{prop:windows-new}
Let $q,n,k\ge2$, $0<\eps\le1$, $g\ge1$. In each window the edges
connect all sites and each gate meets at most $g$ earlier and $g$ later
gates of that window. Suppose any circuit containing $\lceil R_2(u)\rceil$
disjoint windows of the specified class has strong two-query error at most
$u$ for $0<u\le1$. Enough windows for order $k$ are
\[
 2\left\lceil R_2\left(\frac{b^4}{64\cdot4^k k^3 n\log q}\right)\right\rceil
 +2N,\qquad N=O_{q,k,g}(\log^2(2n/\eps)).
\]
The graph may change and there may be intervening gates. For consecutive
blocks covering all and only the edges of a \emph{single} graph (repetitions allowed), assume the two-query bound only for
consecutive sweeps in the class. Different sweeps may use different orders.
Now it suffices to use
\[
 2\lceil R_2(2^{-23}\eps/k^4)\rceil+C_{q,g} k\log(2k)\log(2nk/\eps)
\]
sweeps. In particular for
repetitions of a sweep using each edge once we may take
\[
 48\Delta\Sigma_G+C_{q,\Delta} k\log(2k)\log(2nk/\eps),\qquad
 \Sigma_G=\sum_{s=1}^{\lfloor n/2\rfloor}
 \frac1{\min_{s\le |A|\le n-s}|\partial_E A|}.
\]
\end{prop}
\begin{proof}
Take
 $u=2b^2\,4^{-\lfloor k/2\rfloor}$,
$\ell=\lceil\log_q(64 k^2 n/u)\rceil$ and set
\[
 K=\frac{12k\ell\log q+3}{\delta_q}+4,\qquad
 P=4(5+\tfrac{104}{5}k\log q)g^2 .
\]
Then one may take
\[
 N=\left\lceil(1+132KP)\log\frac{4kn\log q}{u}\right\rceil+
 \left\lceil\frac{\log(3k/b^2)}{\log(1+\delta_q^2/(2g^2))}\right\rceil .
\]
Here is how the two terms arise. In one window order the sites along
a spanning tree, and use overlapping intervals of at most $3\ell$ sites
in the virtual path. The path estimate of Appendix~\ref{sec:allq}
gives the local entropy cost $K$. Comparing each virtual edge with
its path of length at most three in the tree and summing the gate
losses gives the factor $33P$ (via the window comparison indexed in
Appendix~\ref{sec:lean-map}). Gluing the intervals and
passing to the mixed sector give a factor two each. Thus the decaying
part contracts by $132KP/(1+132KP)$ per window. The first count brings
its initial bound $4kn\log q$ below $u$. In this version the seed pays
for all local pairing errors at once. The $4^{\lfloor k/2\rfloor}$
in $2b^2/u$ allows for the successive removals of a forward and a
conjugate copy. The second count reduces squared Hilbert--Schmidt error
by the factor $b^2/(3k)$ by the sweep gap. Reassembly gives sector error
$b$ as in Lemma~\ref{l:glue}.
The partition can be chosen anew each time, since the entropy relative
to the global twirl decreases under every intervening gate.

Equation~\eqref{eq:halves-word} now gives the first count. For consecutive sweeps we use the alignment of Theorem~\ref{th:half} in both orientations. To see why it still applies, fix the blocks of Lemma~\ref{l:sweep} on the graph of distinct pairs. Each site occurs at most $g+1$ times per sweep. Sum the losses $\ell_e$ over gate occurrences and use the last occurrence of each edge to bound its final defect. In Theorem~\ref{th:gap}, repeated projections add positive terms to the sum of defects, and each occurrence meets at most $2g$ others. The resulting contractions multiply for any sequence of orders. In Lemma~\ref{l:walk} every surviving label still encounters a crossing in each sweep, and the bound on gate occurrences per site controls the overlap of the visited sets. These arguments also apply in reverse.

Take $\theta=\sqrt\eps/(16k)$ and $z=2^{-23}\eps/k^4$. Use $\lceil R_2(z)\rceil$ sweeps at each end. Adjointing the right segment permutes the allowed query types, so both seeds satisfy~\eqref{pair} as in Theorem~\ref{th:k-from-2}. Theorems~\ref{th:half} and~\ref{th:cancel} give bias at most $(144k^2+4)\theta^2\le\eps$ with the stated number of intervening sweeps.
Finally the two-query edge-boundary estimate
$24\Delta\Sigma_G+26\log(2n/u')$ at error $u'$ gives the displayed
coefficient $48\Delta$ after substitution. Each sweep has overlap
at most $2\Delta$, independently of the number of layers.
\end{proof}

\begin{corollary}[Periodic circuits with repeated edges]\label{cor:periodic-lean}
Let a fixed ordered period connect the sites and use each site in at most $r$ gates, counting repetitions. Let $R_k^{\rm word}(u)$ be the number of whole periods needed for strong measurable error $u$ with prescribed query types. For $0<\eps\le1$ and $k\ge2$,
\[
 R_k^{\rm word}(\eps)
 \le 2 R_2^{\rm word}(2^{-23}\eps/k^4)
       + C_{q,r} k\log(2k)\log(2nk/\eps).
\]
\end{corollary}
\begin{proof}
Take the graph of distinct pairs in the period and let the allowed class consist of this period alone. A gate has at most $2(r-1)$ other gates meeting one of its endpoints, so $g=\max\{1,2r-2\}$ works. Extra full periods preserve the two-query bound by conditioning on the additional gates. The second part of Proposition~\ref{prop:windows-new} gives~\eqref{eq:fixed-strong-two}.
\end{proof}

\subsubsection{The random-edge comparison}

At higher orders it suffices to pay for a two-query seed at each end
of the circuit. The cost between the seeds is controlled by the minimum
cut, even when the vertex degrees are unbounded.

\begin{theorem}[Uniform random edges on any connected graph]\label{th:rand-expander-k}
Let $q,n,k\ge2$. Write $c$ for the minimum number of edges across a nontrivial
cut of $G$, $m=E/c$, $L_k=\log(2k)$, $A=kL_k\log(2nk/\eps)$ and
$C_q=2\cdot10^9(1+\log q)^2$.
Let $T_2(u)$ be any sufficient gate count for strong measurable two-query
error $u$ on this graph. For $0<\eps\le1/4$ and
$\eta=\eps^4/(160000 k^6)$, the following count suffices for
$\operatorname{Err}_{k}\le\eps$:
\begin{equation}\label{eq:rand-seed-new}
 2T_2(\eta)+C_q\,m A .
\end{equation}
All gate thresholds are rounded up. If the edge expansion is at least $h>0$,
then for every $0<\eps\le1$ it suffices to take
\begin{equation}\label{eq:rand_expander_k}
 T\ge 2 C_q (E/h) k\log(2k)\log(2nk/\eps).
\end{equation}
Thus one may take $C_q(\Delta/h)nA$ on a graph of maximum degree $\Delta$
and $2C_q n A$ on either a star or the complete graph. If $\Delta\le q^2$,
another sufficient count is
\[
 2(1+q^2)(C_q+S_q)\,kL_k E\,[D+\log(2k/\eps)],
\]
where $S_q$ is the two-query diameter constant in Section~\ref{app:rand-expander-k}.
\end{theorem}

For fixed $k,q$ and fixed positive expansion, bounded degree therefore gives
$O(n\log(2n/\eps))$ gates for all $n\ge2$. The proof in
Section~\ref{app:rand-expander-k} uses both mixed parallel sectors and
time reversal. The higher-order statement here concerns adaptive tests
with a prescribed sequence of query types.

\begin{corollary}[Comparisons at a common accuracy]\label{cor:common}
Under the hypotheses of Theorem~\ref{th:rand-expander-k}, let $0<\eps\le1/4$,
let $T_* = T_2^{\rm par}(\eps)$ be any count giving $a_2^\to\le\eps$ in~\eqref{eq:parallel_err}. A strong measurable guarantee suffices. Put $J=1+\log(1+\log n)$ and
$C'_q=10^{13}(1+\log q)^4$. Each line below is a sufficient number of gates:
\begin{align*}
 &25 C_q k L_k^2\,[T_*+m\log n],\\
 &25(16\Delta+226) C_q k L_k^2 T_*,\\
 &625 C_q k L_k^2 T_* \qquad(\eps\le1/n),\\
&50 C'_q k L_k(J+L_k)T_*,\\
 &2T_2(\eta)+C'_q kL_k\,[J T_2(1/4)+m\log(2k/\eps)].
\end{align*}
\end{corollary}
In the last line $T_2(\eta)$ need only control the $(1,1)$ sector, and $T_2(1/4)$ need only control the $(2,0)$ sector. The iterated logarithm multiplies only the cost at constant accuracy. In the fourth line $J+L_k\le 2JL_k$ gives~\eqref{eq:edge-strong-two} for $n\ge3$.

\subsubsection{One random edge at a time}\label{sec:polyedges}
We detail the argument behind Theorem~\ref{th:rand-expander-k}.
Write $x(\rho)=D(\rho\Vert E_V\rho)$ and let
$\mathcal P=E^{-1}\sum_{e}E_e$ average a single gate. Here $E_e$
denotes the edge twirl in the sector under consideration. Convexity
and the chain rule for a conditional expectation give
\begin{equation}\label{eq:app-edge-drop}
 x(\rho)-x(\mathcal P\rho)\ge E^{-1}\sum_e D(\rho\Vert E_e\rho).
\end{equation}
One must control the sum on the right without paying for the maximum
vertex degree. The following two estimates from the formal proof are
useful in stating precisely where the logarithms enter.

\begin{lemma}[Parallel mixing after a mixed seed]\label{lem:middle-new}
Take $b$ as above with $\eps\le1/4$. For independent uniform edges
let the initial segment have $(1,1)$ error at most $b^2/(64k^2)$.
After a further $N$ gates the sector error is at most $b$, where
$2N\le C_q(E/c)kL_k\log(2nk/\eps)$.
For $n\ge3$ define $r_\kappa$ to be the number of equivalence classes
under the relation that every separating cut has at least $\kappa$ edges.
If $X\ge E/c$ and $X\ge(E/\kappa)\log r_\kappa$ for $c\le\kappa\le E$,
the cost of the two middle segments can alternatively be bounded by
\[
 O_q\big(kL_k[JX+(E/c)\log(2k/\eps)]\big).
\]
\end{lemma}

\begin{proof}[Proof sketch]
The main difficulty is controlling the sum of edge entropy defects $\sum_e D(\rho \Vert E_e\rho)$ in~\eqref{eq:app-edge-drop} without paying the maximum vertex degree. By convex duality against cut-weighted edge costs, every graph with minimum cut $c$ admits a probability distribution over spanning trees whose edge marginals are at most $2/c$. Taking a depth-first traversal on each tree (entering at even depth, exiting at odd depth) produces overlapping connected regions of size between $2M$ and $9M+1$ ($M = O_q(\log(2k))$) such that each edge is charged boundedly often; averaging over the tree packing converts the local path-gap cost into $O_q((E/c)kM)$ times the one-step entropy drop.

In mixed sectors, we must also track local Bell-pair defects on the harmonic component. Starting from the simultaneous Bell bounds of Lemma~\ref{l:seed}, every nonempty proper set is crossed with probability at least $c/E$, so the crossing recursion of Lemma~\ref{l:move} absorbs the initial prefactor $D_0$ on all sets up to cutoff size $L = O_q(\log(2nk/b))$ in $\ceil{(25kE/(9c))(\log D_0 + 2L\log q)}$ gates. Unrolling the coupled-walk defect recursion with this cap in force drives the relative entropy below $v = b^2/16$ in $O_q((E/c)kL_k\log(2nk/b))$ additional gates, after which a final Hilbert--Schmidt contraction prepares for sector reassembly.

For the alternative $\log\log n$ estimate, we run the same tree-packing argument across dyadic cut-connectivity scales $\kappa_j = 2^j c$ in decreasing order of $j$ (with class counts $r_{\kappa_j}$ and $\rho_j = \log r_{\kappa_j}$), stopping transported labels when they leave or fill a class. At scale $\kappa_j$, entropy plus weighted defects contracts at rate $\Omega_q(\kappa_j/(k L_k E))$ down to a floor proportional to $r_{\kappa_j}$. Splitting the telescoping sum $\sum_j (E/(2^j c))(\rho_{j+1} - \rho_j)$ at $j_0 = \ceil{\log_2(1+\log n)}$ bounds the total scale-change overhead by $4X[1+\log(1+\log n)] + E/c$, yielding the second bound. The complete proof is given in Appendix~\ref{app:proof-lem:middle-new}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rand-expander-k}]
Split the circuit into the two independent segments of
Lemma~\ref{lem:middle-new}, reading the second backwards with inverse
gates. The i.i.d.\ law is invariant under this operation.
Equation~\eqref{eq:halves-word} gives precisely $\eps$. Extra independent
gates may be absorbed into the tester. For an expansion bound use
$\eps_0=\min(\eps,1/4)$ in the seed and middle estimates.
We have $c\ge h$ and the profile sum of Theorem~\ref{th:rand-profile}
is at most $2(E/h)(1+\log n)$. Inserting the seed error
$\eps_0^4/(160000k^6)$ and absorbing the two seed counts and rounding
gives~\eqref{eq:rand_expander_k} (Appendix~\ref{sec:lean-map}). Use $2E\le n\Delta$,
$h\ge1$ on a star and $h\ge n/2$ on the complete graph.
For $\Delta\le q^2$ use the two-query count
$\lceil S_q E[D+\log(n/u)]\rceil$ at error $u$,
where $S_q$ is the two-query diameter constant indexed in Appendix~\ref{sec:lean-map}.
The volume bound $n\le(1+q^2)^D$ absorbs $\log n$ into $q^2D$.
Substitution gives the stated diameter count.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:common}]
For a parallel sector, if $P$ denotes the averaged channel and $F$ its
Haar projection, $P^r-F=(P-F)^r$. Thus repeating the $T_*$ gates
$r$ times gives sector error at most $(2\eps)^r/2$. Taking
$r=\lceil\log(1/(2\eta))/\log(1/(2\eps))\rceil=O(\log(2k))$
supplies the seed. For $n\ge3$ the one-cut test gives
$m\log(1/\eps)\le24 T_*$ even using just the ordinary two-copy
sector. Substituting these estimates in~\eqref{eq:rand-seed-new}
gives the first line.
The low-degree test gives $E(\log n-9)\le4\Delta T_*$.
Using $c\ge1$ and the preceding one-cut estimate gives the second line.
For $\eps\le1/n$ use $m\log n\le24T_*$ instead, giving the third line.

To remove the degree dependence let $T_0=T_2(1/4)$. For $r$ disjoint proper nonempty sets with boundary at most $d$, Proposition~\ref{prop:two-cuts} gives $T_0\ge E(\log r-9)/(4d)$.
At level $\kappa$, recursively separate distinct classes by cuts of
size below $\kappa$. Each split charges fewer than $\kappa$ previously
uncharged edges, so at least half the classes have boundary at most
$4\kappa$. This yields
$(E/\kappa)\log r_\kappa\le16T_0+10E/\kappa$.
Consequently $X=16T_0+10m=O(T_0)$ works in the second part of the lemma.
Inserting the mixed seed at error $\eta$ proves the last line. The one-cut and many-cut tests use only the ordinary parallel sector, so the same proof uses a $(2,0)$ estimate at $1/4$ for $T_0$.

For the fourth line take $T_0=T_*$ and use $rT_*$ gates for the mixed seed. The displayed choice of $r$ gives $2r\le54+18\log k\le72L_k$, using $\eps\le1/4$. Also
\[
 m\log(2k/\eps)=mL_k+m\log(1/\eps)
 \le 24(L_k+1)T_*\le48 L_kT_*.
\]
Substituting in the last line gives $2rT_*+C'_q kL_k(J+48L_k)T_*$, bounded by the fourth line (retaining the tighter sum form before the product simplification; see Appendix~\ref{sec:lean-map}). At $n=2$ a single gate is Haar.

\end{proof}

\begin{corollary}[Coherent calls for independent uniform edges]\label{cor:control-edges}
The counts in~\eqref{eq:rand-seed-new} and~\eqref{eq:rand_expander_k} also suffice for $\operatorname{Err}_{k}^{\rm ctrl}\le\eps$. The seed in the first estimate may still be a fixed-word strong two-design.
\end{corollary}
\begin{proof}
Use exactly the two segments $S,T$ in the proof of Theorem~\ref{th:rand-expander-k}, with $\eps_0=\min(\eps,1/4)$. Each segment contains an independent Haar gate, so its law is phase invariant. Lemma~\ref{lem:middle-new} applies with an arbitrary spectator. It therefore bounds both $a_k^\to(S)$ and $a_k^\to(T^\dagger)$ by $b=\eps_0^2/[8(2k+1)^2]$. In Theorem~\ref{th:cascade}(i) set $U_1=T^\dagger$ and $U_2=S$. The product is $TS$, and the controlled error is at most $2(2k+1)\sqrt{2b}=\eps_0$. Extra independent gates can be conditioned on and absorbed by a controlled operation on each branch. This deduction uses the phase symmetry of the two segments in addition to the fixed-word theorem.
\end{proof}

\subsection{Strong relative error at arbitrary order}\label{app:strongrelative}

Write $N=q^n$, with $q,n\ge2$. Here relative error at most $\eps$ means that the probability of \emph{each} outcome lies between $1-\eps$ and $1+\eps$ times its Haar value. In particular a Haar-null outcome remains null. We first work with fixed query words of length at most $k$. For phase-invariant laws the conclusions also hold for the controlled oracle~\eqref{eq:oracle}. All circuit statements assume independent Haar gates conditional on a schedule drawn independently of the gates.

\subsubsection{From ordinary moments to adaptive queries}

\begin{theorem}[Conversion of relative errors]\label{th:weakstrongrelative}
For any law on $\U(N)$, weak relative error $\delta$ at order $k$ implies strong relative error at most $N^{2k}\delta$. For a phase-invariant law the same bound holds with coherent control.
\end{theorem}
\begin{proof}
Let $J_\nu^{p,r}=\EE_\nu\ang{R_{p,r}(U)}\ang{R_{p,r}(U)}^\dagger$ use unnormalized vectorization, with $p+r=m\le k$. Purifying a prescribed experiment and resolving its final outcome in an orthonormal basis expresses its probability as a sum of squared moduli of linear functionals of $R_{p,r}(U)$. Transposes only interchange indices. Conversely each such square, up to a constant, is an outcome of a parallel experiment on halves of maximally entangled states. Thus the relevant comparison is in positive semidefinite order on $J_\nu^{p,r}$.

Weak error descends to order $m$ by inserting and tracing out extra copies. For $D=J_\nu^{m,0}-J_{\mu_H}^{m,0}$ we have $-\delta J_{\mu_H}^{m,0}\le D\le\delta J_{\mu_H}^{m,0}$. Tracing against the positive and negative spectral projections of $D$ gives $\|D\|_1\le\delta N^m$. Interchanging ket and bra indices on the conjugated factors preserves the Hilbert--Schmidt norm, so
\[
  \|J_\nu^{p,r}-J_{\mu_H}^{p,r}\|_2=\|D\|_2\le\delta N^m.
\]
Both matrices are supported on the span of the vectorized representation matrices. On that span $J_{\mu_H}^{p,r}\ge N^{-m}I$ by Schur orthogonality, since each nonzero eigenvalue is a multiplicity divided by an irreducible dimension. This gives the asserted comparison.

With coherent control, expand each amplitude in the oracle branches and group by charge $p-r$. Averaging over the scalar phase removes products of unequal charges. Within a charge the smaller bidegrees can be raised to the largest one present by multiplying by powers of $N^{-1}\Tr(U^\dagger U)=1$. Apply the same comparison to each resulting square. The phase hypothesis matters here, as in Proposition~\ref{prop:ctrlsep}.
\end{proof}

\begin{theorem}[Connected windows and independent edges]\label{th:rel-arch}
Put $H=nk+\log(1/\eps)$ for $k\ge1$ and $0<\eps\le1$. For fixed $q$ the following counts suffice for strong relative error $\eps$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $O_q(H)$ disjoint connected windows of a fixed schedule, allowing extra gates between them. The same count applies to complete sweeps. On an open $D$-dimensional box with all $2D$ parity layers per sweep, $O_{q,D}(H)$ layers suffice in any sweep order.
\item $O_q(H/c)$ independent edges if $c>0$ is the least probability of crossing a nontrivial cut. For a uniform edge of a connected graph with $E$ edges and minimum cut $\lambda$, this is $O_q(EH/\lambda)$. It is $O_q(nH)$ on the complete graph and $O_{q,\Delta}(nH)$ for maximum degree $\Delta$.
\item $O_q(H)$ independent uniformly random maximum matching layers.
\end{enumerate}
\end{theorem}
\begin{proof}
Apply Theorem~\ref{th:weakstrongrelative} with $\delta=N^{-2k}\eps$ in Theorems~\ref{th:weakall} and~\ref{th:fastmatch}. Indeed, for $L_k=\log(2k)$,
\[
 B=k\min(L_k,n)+L_k\log n=O(nk),\qquad
 \log(1/\delta)=2nk\log q+\log(1/\eps).
\]
The complete graph has $c=2/n$. For completeness the matching estimate also follows directly by applying Lemma~\ref{lem:iidgap} to the ordinary balanced moment and using the Hilbert--Schmidt comparison above. The dimension factor is at most $N^{2k}$.
\end{proof}

\subsubsection{Degree decay on the open chain}

Let $\mathcal H_j$ be the subspace of $(\mathbb C^N)^{\otimes j}\otimes(\overline{\mathbb C^N})^{\otimes j}$ annihilated by every contraction of one ordinary and one conjugate index. It is invariant under the balanced representation $\rho_j=R_{j,j}$. Write $b_j(\nu)=\|\EE_\nu\rho_j(U)|_{\mathcal H_j}\|$.

\begin{lemma}[Relative error from degree decay]\label{lem:reldegree}
Strong relative error is at most $\sum_{j=1}^k N^{4j} b_j(\nu)$. The same holds for the controlled oracle when $\nu$ is phase invariant.
\end{lemma}
\begin{proof}
An outcome probability $f$ is a nonnegative linear combination of squared amplitudes. After averaging over phase when necessary it belongs to the span of the coefficients of $\rho_j$, $0\le j\le k$. Every irreducible constituent $\pi$ first appearing at degree $j$ occurs inside $\mathcal H_j$, since all contractions intertwine with degree $j-1$. In the finite Fourier expansion of $f$, the matrix $\widehat f(\pi)=\int f(U)\pi(U)^\dagger\,d\mu_H(U)$ has norm at most $\int f\,d\mu_H$. The term $d_\pi\Tr(\widehat f(\pi)\EE_\nu\pi(U))$ has modulus at most $d_\pi^2 b_j(\nu)\int f\,d\mu_H$ for $j>0$, where $d_\pi=\dim\pi$. Sum using $\sum_{\pi\text{ first at }j} d_\pi\le N^{2j}$. The trivial representation supplies the Haar term.
\end{proof}

\begin{theorem}[Qubit brickwork at all orders]\label{th:rel-chain}
On the open qubit chain, alternating brickwork of either initial parity achieves strong relative error $\eps$ in
\[
 O\left(\frac{nk}{\log(1+k)}+\log(1/\eps)\right)
\]
layers for every $k\ge1$.
\end{theorem}
\begin{proof}
Li~\cite[Theorem~19 and Appendix~A]{Li} identifies $\mathcal H_j$ with the sectors of least balanced degree $j$ and bounds the three-layer operator $OEO$ there by $C_0(1+j)^{-a_0}$, where $E,O$ are the even and odd projections. Since $OEO=(EO)^*(EO)$, either two-layer product has norm at most $C(1+j)^{-a}$ with $C=\sqrt{C_0}$ and $a=a_0/2>0$. There are no Haar invariants in $\mathcal H_j$ for $j>0$ by Schur--Weyl duality. Taking the minimum with $4/5$ therefore bounds the norm by $(1+j)^{-b}$ for some $b>0$. As in Theorem~\ref{th:rel-sharp}, $t$ layers give $b_j\le (1+j)^{-b(t-1)}$. Since $j/\log(1+j)$ is increasing, the displayed depth with a sufficiently large constant makes every summand of Lemma~\ref{lem:reldegree} at most $\eps\,2^{-j}$.
\end{proof}

\subsubsection{Two queries across a cut}

\begin{theorem}[Cuts and the endpoint of a chain]\label{th:rel-cut}
Suppose the mixed $(1,1)$ moment channel is at most $C$ times Haar in CP order. This holds with $C=1+\eps$ at strong relative order $k\ge2$. Put $Q=q^2$ and let $t_A$ count gates crossing a nonempty proper cut $A$. For fixed or random schedules,
\[
 \EE (Q+1)^{-t_A}\le C\,\frac{Q^{|A|}-1}{Q^n-1}.
\]
Thus every site sees on average at least $((n-1)\log Q-\log C)/\log(Q+1)$ gates and the expected gate count is at least $n/2$ times this bound. For depth $t$ on the open chain, every integer $h\ge2$ gives
\begin{equation}\label{eq:rel-wall}
 q^{2n}\sin(\pi/h)\left(\frac{2q}{q^2+1}\cos(\pi/h)\right)^t\le C q^h.
\end{equation}
In particular $t\ge(1-o(1))2n\log q/g_q$ for bounded $C$ and fixed $q$, even for nonalternating layers.
\end{theorem}
\begin{proof}
Start with a nonidentity Weyl string supported in $A$ and measure the squared fraction of its conjugate lying on strings supported in $A$. This is a sum of squared amplitudes in the $(1,1)$ sector. The Haar mean is $(Q^{|A|}-1)/(Q^n-1)$ by irreducibility on traceless matrices. Under a two-site twirl a nonempty support on that edge becomes uniform among the $Q^2-1$ nonidentity strings there. Hence the chance to remain inside $A$ at a crossing is at least $1/(Q+1)$, conditionally on remaining inside so far. Average over schedules and apply Jensen's inequality at singletons.

For the last site of the chain, propagate the test for support contained in its suffix backwards through the gates. The indicator for containment in the last $j$ sites is unchanged except at the boundary edge. There it becomes the average of the indicators for lengths $j-1$ and $j+1$ with weights $Q/(Q+1)$ and $1/(Q+1)$, respectively, by the same twirl. Thus starting at $j=1$ the final probability is the chance that the suffix length is positive. Each reversed layer can move this boundary at most once. The function
\[
 u(j)=q^j\sin(\pi j/h)\quad(0\le j<h),\qquad u(j)=0\quad(j\ge h)
\]
has conditional mean at least $(2q/(Q+1))\cos(\pi/h)\,u(j)$ after one layer, by the sine addition formula, including idle or absorbing boundaries. Use $u(1)=q\sin(\pi/h)$ and $u\le q^{h-1}\one_{\{j>0\}}$, then compare with $C(Q-1)/(Q^n-1)\le Cq^{2-2n}$. This proves~\eqref{eq:rel-wall}. Take $h\to\infty$ with $h=o(n)$ for the asymptotic assertion.
\end{proof}

\subsubsection{Lower bounds growing with the number of queries}

\begin{theorem}[Site, pair and cut tests]\label{th:rel-order}
Let $C=1+\eps$ and $1\le j\le\lfloor k/2\rfloor$. Define
\[
 D_j=j\bigl(2(n-1)\log q-\log(4j)\bigr)-\log C,\qquad
 F_j=j\bigl((n-1)\log q-\log(4j)\bigr)-\log C.
\]
For a strong relative $k$-design every site sees at least $D_j/[2(q^4-1)\log(j+1)]$ gates in expectation. This bounds layered depth from below, and multiplying it by $n/2$ bounds the expected gate count. For $T$ independent uniform pairs one has $2T\ge(n-2)D_j$. For independent uniform edges of a connected graph with $E$ edges and minimum cut $\lambda$,
\[
 \lambda T\ge(E-\lambda)F_j.
\]
In particular for $n\ge3$, $2\le k$, $4k^2\le q^{n-1}$ and $0\le\eps\le1$, one has $T\ge (\log q)(E/\lambda)nk/54$. For fixed $q$, bounded $\eps$ and large $n$, the site and uniform-pair bounds give $\Omega_q(nk/\log(1+k))$ layers and $\Omega_q(n^2k)$ gates, respectively, uniformly for $2\le k\le q^n$.
\end{theorem}
\begin{proof}
At a specified site put $X=\ketbra{1}{0}\otimes I$ and $s=N/q$. For any contraction $P$ put $f_P(U)=\Tr(P^\dagger UXU^\dagger)$. Its $2j$-th absolute moment is a squared amplitude in sector $(j,j)$ up to normalization. For Haar $U$,
\begin{equation}\label{eq:rel-haarmoment}
 \EE_{\mu_H}|f_P(U)|^{2j}\le j!.
\end{equation}
Indeed, write $X=J_1J_0^\dagger$ with isometries of disjoint ranges. Multiply $U$ on the right by an independent Haar $W\in\U(s)$ acting on the range of $J_1$ alone. The trace becomes $\Tr(WJ_0^\dagger U^\dagger P^\dagger UJ_1)$. The factor multiplying $W$ is a contraction, hence a convex combination of unitaries by singular value decomposition and diagonal signs. Convexity reduces the estimate to $\EE|\Tr W|^{2j}\le j!$~\cite[Theorem~1.1]{Rains}.

Choose $P=X$. Replacing all gates incident to the site by identities gives $f_X=s$. As a function of one such gate, $f_X^j$ has bidegree $(j,j)$ in the entries and conjugates. The space spanned by these monomials on $\U(q^2)$ has dimension at most $\binom{j+q^4-1}{j}^2\le(j+1)^{2(q^4-1)}=:d_j$. Evaluation at the identity has squared norm at most $d_j$ in Haar $L^2$, since the sum of squared moduli of an orthonormal basis is constant by translations and integrates to the dimension. Iterating this bound over the $t_v$ incident gates gives
\[
 s^{2j}d_j^{-\EE t_v}\le s^{2j}\EE d_j^{-t_v}\le\EE|f_X|^{2j}\le Cj!.
\]
This proves the site bound, even with $\log j$ in place of $\log(4j)$. For independent pairs retain only schedules missing the site, of probability $(1-2/n)^T$. Use $-\log(1-2/n)\le2/(n-2)$ for $n>2$.

For a minimum cut take the smaller side $A$, $a=|A|\le n/2$, containing the specified site. If no gate crosses, $UXU^\dagger$ is supported on $A$. Parseval over the $q^{2a}$ Weyl strings $P$ there, extended by identities, gives
\[
 \EE_P |f_P(U)|^2=Ns/q^{2a}\ge q^{n-1}.
\]
Jensen and~\eqref{eq:rel-haarmoment} give $(1-\lambda/E)^T q^{j(n-1)}\le Cj!$. Taking logarithms proves the cut inequality, with $\lambda=E$ immediate. To see the explicit constant choose $j=\lfloor k/2\rfloor\ge k/3$. With $x=(n-1)\log q$ we have $\log(4j)\le x/2$ and $x\ge4\log2$, so $F_j\ge jx/4$. Use $\lambda/E\le2/n$ and $n-1\ge2n/3$. Finally for $k\le q^n$ the same choice gives $2(n-1)\log q-\log(4j)\ge(n-2)\log q-\log2$, proving the last assertions.
\end{proof}

\subsection{Lower bounds as the order grows}\label{sec:lower}

\subsubsection{Dependence on the order}
\paragraph{Dimension of the circuit span.}
Feed the $k$ calls halves of normalized maximally entangled states and retain their references. A fixed schedule of $M$ two-site gates produces an averaged state of rank at most $R^M$, where
\[
 R=\binom{k+q^4-1}{q^4-1}.
\]
Indeed each gate is a matrix on dimension $q^2$. Its vectorized tensor power lies in the symmetric $k$-tensor space on $q^4$ coordinates. Composition is multilinear in these gate tensors, so the resulting vectors span at most this product dimension.

The normalized Haar Choi state $\omega$ satisfies
\[
 \Tr\omega^2=q^{-2nk}\int_{\U(q^n)}|\Tr U|^{2k}\,dU\le q^{-2nk}k!,
\]
by the Haar trace formula~\cite[Theorem~1.1]{Rains}, which counts a subset of the permutations of $k$ letters even when $k>q^n$. Projection onto the circuit output support accepts the circuit with probability one and accepts Haar with probability at most $\sqrt{R^M k!/q^{2nk}}$ by Hilbert--Schmidt Cauchy--Schwarz. Error at most $\eps$ implies $1-\eps/2\le\sqrt{R^M k!/q^{2nk}}$. Since $M\le t\lfloor n/2\rfloor$, the depth satisfies
\[
 t\ge\frac{2nk\log q-\log(k!)+2\log(1-\eps/2)}
      {\lfloor n/2\rfloor\log\binom{k+q^4-1}{q^4-1}} .
\]
For $2\le k\le q^n$ we have $\log(k!)\le k\log k\le nk\log q$ and $\log R\le(q^4-1)\log(k+1)$ by counting the first $q^4-1$ occupancies. Together these lower bounds give $\Omega_q(\max\{\log n,k/\log(2k)\})$ for $\eps\le1$. For strong acceptance bias at most $\eps<1$, replace $1-\eps/2$ by $1-\eps$ in the rank bound. This gives the same order lower bound at any fixed bias strictly below one.

\subsubsection{Gate counts for hidden schedules}\label{app:counts}
For the rest of this subsection $\eps$ denotes additive error in outcome
probability (half trace distance). We allow any distribution over finite
schedules independent of the Haar gates. Let $M$ and $t$ bound the gate
count and depth on its support, and let $t_v$ count the gates at $v$.

\begin{prop}[Gate count and accuracy]\label{prop:countnew}
Let $q,k\ge2$. For weak additive error $\eps\le1/4$ one needs
\[
 M\ge\frac{n(\log n-9)}{4\log((q^2+1)/2)},\qquad
 t\ge\frac{\log n-9}{2\log((q^2+1)/2)}.
\]
In particular the depth bound holds for fresh maximum matchings. For $n\ge3$
and arbitrary positive error one needs, at each site,
\[
 \EE(q+q^{-1})^{-2t_v}\le6\eps,\qquad
 \EE t_v\ge\frac{\log(1/(6\eps))}{2\log(q+q^{-1})}.
\]
Thus $t$ is at least the latter bound and the mean gate count is at least
$n/2$ times that bound. For $n\ge3$, $\eps\le1/4$ this gives
\[
 M\ge \frac{n(\log(n/\eps)-11)}{8\log(q^2+1)},\qquad
 t\ge \frac{\log(n/\eps)-11}{4\log(q^2+1)}.
\]
For a fixed schedule, $n\ge1$, $\eps<1$ and $2/(1-\eps)\le q^n+1$ one also has
\[
 2t\log(q^2+1)\ge\log n-
 \log\!\left(\frac{2q^2(q+1)^2}{(q-1)^2}\log\frac4{1-\eps}\right).
\]
\end{prop}
\begin{proof}[Proof sketch]
We use the two-copy swap-sign process of Lemma~\ref{lem:swaplower} with $a = q/(q^2+1)$ and establish the accuracy bound and the system-size bound separately.

For the accuracy bound, define the harmonic sequence $u_r = (q^{n-r} - q^{r-n})/(q^{n-1} - q^{1-n})$ ($u_1 = 1$, $u_n = 0$, $a(u_{r-1}+u_{r+1}) = u_r$) and minorize the Haar excess $1 - h_r$ by $u_r/3$ on subsets containing a fixed site $v$ (and $u_{n-r}/3$ on subsets omitting $v$). Crossings away from $v$ preserve this minorant exactly by the recurrence, while crossings at $v$ shrink it by at most $a^2$ (with $u_2/u_{n-1} \ge 1$ handling the exceptional boundary $r = n-1$). Inducting over the $t_v$ gates incident to $v$, averaging over schedules, and applying Jensen's inequality gives the accuracy lower bound.

For the system-size bound, condition on the schedule and consider the total swap-sign sum $X = \sum_v X_v$. Tracking per-site lower bounds $b_i \in [1/q, 1]$ through the swap recursion $b_i, b_j \mapsto a(1 + b_i b_j)$ shows that the product of excesses above $1/q$ shrinks by at most $((q^2+1)/2)^2$ per gate, giving $\EE X \ge n/q + g$ with $g = n(1-1/q)(2/(q^2+1))^{2M/n}$. Pulling $X$ backwards one gate at a time as a nonnegative linear combination of sign products with site load at most $1$, Hoeffding's lemma bounds each gate's log-MGF contribution by $\lambda^2\kappa$ while the total weight drops by $(1-2a)\kappa$; telescoping from $n$ to $\EE X$ gives sub-Gaussian variance proxy $V = n(q^2+1)/(q(q-1))$ uniformly in the schedule. Comparing the threshold test $X \ge n/q + g/2$ against Haar (where signs are product mean-$1/q$ conditioned on positive parity) yields total error at most $3e^{-g^2/(16V)}$, proving the size bounds. The complete proof is given in Appendix~\ref{app:proof-prop:countnew}.
\end{proof}

\begin{corollary}[Order and schedule entropy]\label{cor:countorder}
For $1\le k\le q^n$ and $\eps<1$, put $B=(q^4-1)\log(k+1)$.
Uniform random edges and independent maximum matchings respectively require
\[
 T_{\rm gates}(B+\log(2E))\ge nk\log q+2\log(1-\eps),\qquad
 T_{\rm layers}(B+2\log n)\ge2k\log q+\tfrac4n\log(1-\eps).
\]
A fixed schedule requires $t\ge k\log q/((q^4-1)\log(2k))$
when $(1-\eps)^4 q^{nk}\ge1$.
\end{corollary}
\begin{proof}
In the circuit-span proof above, a union of $N$ schedules multiplies
the rank bound by at most $N$. Use $N\le(2E)^T$ for $T$ gates or
$N\le(n!)^T$ for $T$ layers, $\log(k!)\le nk\log q$ and $\log R\le B$.
For the last assertion take $N=1$ and $M\le nt/2$.
\end{proof}
\paragraph{Very large orders.}
There is also an upper bound of
$O_{q,\Delta}(\log\binom{k+q^{2n}-1}{k}+\log(1/\eps))$
sweeps. In the Schur--Weyl decomposition of $U^{\otimes k}$ into irreducibles of dimensions $d_\lambda$, drop the multiplicities and keep one copy of each representation. The resulting dimension $h'=\sum_\lambda d_\lambda$ is at most $\sum_\lambda d_\lambda^2$, the dimension of the span of the tensor powers by Schur orthogonality. This is at most $\binom{k+q^{2n}-1}{k}$ by symmetric tensors. The compressed space is invariant for every gate, so the gap restricts to its operator space. The small-system argument of Appendix~\ref{sec:finish} applies with $h'$. Restoring the multiplicities applies the same linear map to each vectorized unitary, preserving the Choi comparison by congruence. At fixed $n$ this gives $O_{q,n,\Delta}(\log(2k/\eps))$ sweeps.

\subsubsection{Weak lower bounds from cuts and two-copy signs}\label{app:weaklower}

We assume $n,q\ge2$ and use independent two-site Haar gates conditional on a possibly random schedule. All the tests below are parallel. Unused queries may be discarded, so a lower-order test is valid at every higher order.

\begin{prop}[Order dependence across a cut]\label{prop:weakcut}
Fix a nontrivial cut $A,A^c$, write $a=q^{|A|}$, $b=q^{n-|A|}$ and let $M$ count its crossing gates. If the upper relative comparison at order $k$ holds with factor $C$, then
\[
 (q^4-1)\log(k+1)\,\EE M\ \ge\ -\log(C H_k),\qquad
 H_k=\frac{\binom{a+k-1}{k}\binom{b+k-1}{k}}{\binom{ab+k-1}{k}}.
\]
For $k\le q^n$ the right side is at least $(k-1)\log(16/15)-\log C$. For $T$ independent uniform edges of a graph with $E$ edges and cut size $m$, one also has
\[
 mT\ge(E-m)\big((k-1)\log(16/15)-\log C\big),\qquad k\le q^n.
\]
If $k\le\min(a,b)$ the right side of the first inequality is at least $k\log(k/(4\mathrm e))-\log C$.
\end{prop}
\begin{proof}
Input $k$ copies of a pure product state and test the symmetric subspace on both sides separately. Haar outputs the normalized projector onto the globally symmetric space. The product of the two symmetric spaces is contained in it, giving $H_k$ by dimensions. Each successive ratio is
\[
 H_{j+1}/H_j=1-\frac{j(a-1)(b-1)}{(j+1)(ab+j)}\le 15/16,\quad 1\le j< k\le ab .
\]
For $k\le\min(a,b)$, bounding numerator factors by $2a,2b$ gives $H_k\le4^k/k!\le(4\mathrm e/k)^k$.

With no crossing, acceptance is certain. This gives $(1-m/E)^T\le CH_k$ in the independent model and the stated bound by $-\log(1-x)\le x/(1-x)$, with $m=E$ trivial. For any one crossing the identity channel at order $k$ is below $R=(k+1)^{q^4-1}$ times its Haar twirl in CP order. Indeed, the homogeneous coefficient space on $\U(q^2)$ has dimension at most $R$ by counting the first $q^4-1$ monomial exponents. The squared point-evaluation norm is constant by translations and equals that dimension by integration. Apply the Choi test at identity. Replacing the crossing gates successively by identity therefore bounds acceptance from below by $R^{-M}$ conditional on the schedule. Jensen's inequality proves the claim.
\end{proof}

For $C=1+\eps\le2$ and $k\le q^n$, taking a one-site cut gives an $\Omega_q(k/\log(2k))$ requirement as $k$ grows on the mean incident gate count at \emph{each} site, and hence on matching depth. For a balanced cut and $120\le k\le q^{\lfloor n/2\rfloor}$ we obtain $\EE M\ge(k-1)/(2(q^4-1))$, since $k\log(k/(4\mathrm e))-\log2\ge(k-1)\log(k+1)/2$ at $120$ and the difference is increasing thereafter. On the open alternating line $M\le(T+1)/2$, hence $T\ge(k-1)/(q^4-1)-1$. For independent uniform pairs the one-site cut in the second inequality already yields $\Omega(nk)$ gates for $n\ge3$ and growing $k\le q^n$.

For uniform random edges on a path with $n\ge3$, the middle cut has one crossing edge. Hence $(1-1/(n-1))^T\le(1+\eps)H_k$ gives $T\ge(n-2)[k\log(k/(4\mathrm e))-\log 2]$ for $k\le q^{\lfloor n/2\rfloor}$. Using Proposition~\ref{prop:two-cuts} for the precision term and Theorem~\ref{th:weakall} with $p=1/(n-1)$ for the upper bound gives $T_k(\eps)=\Theta_q(n[k\log k+\log(1/\eps)])$ for $\max\{2,\log n\}\le k\le q^{n/8}$ and $0<\eps\le1/4$.

\section{Sharp constants for standard circuits}\label{supp:other}

\subsection{Three circuits at order two}\label{supp:constants}

The following comparison fixes $q\ge2$ and $0<\eps\le1/8$ and lets $n$ tend to infinity. Put
\[
 Q=q^2,\quad v=\frac{Q-1}{Q+1},\quad m=\frac{2Q}{Q+1},\quad
 a=\log\frac{Q+1}{2},\qquad g=\log\frac{Q+1}{2q}.
\]
Each entry is asymptotic to the minimum count in its column. Count layers for alternating brickwork on the open line and for independent uniform perfect matchings on even $n$. Count individual gates for independent uniform pairs of distinct sites. Random schedules are averaged.

\begin{center}
\small\renewcommand{\arraystretch}{1.35}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Architecture & Weak relative & Strong measurable & Strong relative\\
\midrule
Open line & $\log n/g$ & $n/v$ & $2n\log q/g$\\
Perfect matchings & $\log n/a$ &
 $\bigl(1/\log m+1/(2a)\bigr)\log n$ & $2n\log q/a$\\
Uniform pairs & $n\log n/(2v)$ & $3n\log n/(4v)$ & $n^2\log q/v$\\
\bottomrule
\end{tabular*}
\end{center}

Two parameters have direct dynamical meanings. The front on the open line advances by $v$ sites per layer on average, while a sparse support under perfect matchings multiplies in size by approximately $m$ per layer. Once it is macroscopic, fluctuations still have to fall to the Haar scale. This accounts for the second summand in the matching entry.

We use the finite sharpening estimates from the companion formalization (Appendix~\ref{sec:lean-map}) as inputs where indicated below. We give the arguments identifying their leading coefficients and the matching lower bounds. For higher-dimensional grids we also give a lower bound from the opposite corner.

\paragraph{Speed on the line and the grid.}
For the line, the front-speed estimate (Appendix~\ref{sec:lean-map}) bounds the mixed bias after $T\ge1$ layers by
\[
 2\left(\frac{Q/z+z}{Q+1}\right)^{T-1}\sum_{j=0}^{n-2}z^j,\qquad 1\le z\le Q.
\]
Indeed, every surviving boundary between opposite voter bits meets a gate at the next layer. Equivalently, from a singleton the voter set remains an interval and, unless absorbed, its size takes at least $T-1$ biased steps. For one boundary the exponential weight has the displayed contraction factor. For the leading constant one can also apply Hoeffding to the first $T-1$ crossing signs and take a union bound over the $n$ starts. This gives
$T=n/v+O_q(\sqrt{n\log(n/\eps)}+\log(n/\eps))$, with the other words covered by Theorem~\ref{th:two-run}. The open-chain lower bound in Sec.~\ref{sec:line-lower} gives the reverse leading inequality.

For brickwork on the open $d$-dimensional grid of side $L$, $n=L^d$, repeat any permutation of the $2d$ coordinate and parity layers. Write $\Lambda_j=\log(2nj/\eps)$. The grid front-speed bounds for strong measurable error (Appendix~\ref{sec:lean-map}) are
\begin{align*}
 k=2:\quad &d\bigl(L/v+5\sqrt{L\Lambda_1}+3(24\Lambda_1)^{d+1}\bigr),\\
 k\ge2:\quad &2dL/v+O_{q,d}\bigl(\sqrt{L\Lambda_k}+\Lambda_k^{d+1}
                   +k\log(2k)\Lambda_k\bigr).
\end{align*}
Follow a particle of the support toward a target, choosing the closer output when both are occupied. Its coordinate distances in gate units are reflected walks with drift $v$ toward zero. Reaching boxes of side comparable to $\Lambda_1$ costs the first two terms. Coupling within the boxes costs the last term. The higher-order estimate uses the two-query estimate twice. For $d\ge2$ with the two parities of each coordinate consecutive in pairs, the weak grid estimate (Appendix~\ref{sec:lean-map}) gives weak relative depth $(\log n)/(2g)+O_d(\log(1/\eps)+1+\log(1+\log(n/\eps)))$ once $L\ge1000d(1+\log(n/\eps))^2$. These grid coefficients are upper bounds.

\paragraph{How closely does this locate the transition?}
Let $e_L(t)$ be the strong measurable two-query error, on the grid just described. For $1\le r\le L$, at depth $t\le d(L-1)-r$ a signal from a corner misses the entire ball of radius $r-1$ around the opposite corner. Counting nonnegative coordinate deficits with sum at most $r-1$ gives $\binom{r+d-1}{d}$ missed sites. The mixed test in~\eqref{eq:missedset} therefore gives
\[
 e_L(t)\ \ge\ 1-q^{-2\binom{r+d-1}{d}} .
\]
This is the set version of the grid lightcone lower bound (Appendix~\ref{sec:lean-map}). At fixed $q,d$, choose $r=\lceil\sqrt L\rceil$ and use $\eps=L^{-1}$ in the two-query grid upper bound. It follows that
\begin{equation}\label{eq:grid-limits}
 e_L\big(d(L-1)-\lceil\sqrt L\rceil\big)\longrightarrow1,\qquad
 e_L\big(\lceil dL/v+C_{q,d}\sqrt{L\log L}\rceil\big)\longrightarrow0
\end{equation}
for sufficiently large $C_{q,d}$. For $d>1$ these two times still differ by order $L$. The leading constant on the line uses the additional front estimate in Sec.~\ref{sec:line-lower}.

\paragraph{Weak relative comparison.}
Proposition~\ref{prop:weakline2} gives $\log(n/\eps)/g+30$ on the line. In fact, the sharp 1D bound (Appendix~\ref{sec:lean-map}) gives the same leading coefficient for every fixed $k\ge2$, with remainder $O_{q,k}(1+\log(1+\log(n/\eps)))$. Here is the single-boundary argument for necessity. In the positive parity sector center each prefix character $\chi_{[1,i]}$ by its Haar mean. Form $F$ by summing these centered characters over interior cuts of the parity untouched in the first layer, weighted by $\sin(\pi i/n)$. A layer acting at these cuts maps $F$ to the opposite sum times $\mu=e^{-g}\cos(\pi/n)$, by the character update in Proposition~\ref{prop:two-cuts}. A layer on the other cuts fixes $F$. Extend an even length by one layer, preserving relative comparison. At length $2s+1$ the alternating product of orthogonal projections in the stationary inner product is positive semidefinite by reflection about its central layer. It fixes constants and has eigenfunction $F$ of eigenvalue $\mu^{2s}$. At the string $x$ with exactly the two endpoint signs negative, $|F(x)|\gtrsim n$, while $\mathbb E_{\rm H}F^2=O(n)$ by summing the covariance bound $q^{-|i-j|}+q^{-(n-|i-j|)}$. Spectral expansion of the return probability divided by stationary mass gives at least $1+\mu^{2s}F(x)^2/\mathbb E_{\rm H}F^2$. Thus $\eps\gtrsim n\mu^{2s}$, as required.

For perfect matchings, writing $B=\log(n/\eps)$, the sharp matching estimate (Appendix~\ref{sec:lean-map}) gives
\[
 B/a+36\log(8000QB)+2000QB^2/n
 \qquad(40000QB\le n).
\]
For uniform pairs, the sharp uniform-pair estimate (Appendix~\ref{sec:lean-map}) gives $cnB$ for each $c>1/(2v)$ and all $n\ge n_0(q,c)$. Both estimates control the sign partitions of Section~\ref{sec:weak-two}. The matching proof first isolates a part containing almost all sites. The pair proof bounds an exponential moment of the number of parts, which also pays for untouched sites. Proposition~\ref{prop:weaklognew} matches both leading coefficients.

\paragraph{Weak additive error at half the relative depth.}
For a circuit touching every site on every list, let $K$ be its averaged sign kernel in one parity sector, with Haar law $\pi$. Write $K^*$ for the adjoint in $L^2(\pi)$. If the circuit followed by an independent draw of its reversed schedule has weak relative error $\delta$, then the original circuit has weak additive bias at most $\sqrt\delta/2$. Indeed, each two-site sign update is self-adjoint. Thus the concatenated kernel is $KK^*$, and for each input $x$
\begin{equation}\label{eq:sign-return-tv}
 4d_{\rm TV}(K(x,\cdot),\pi)^2
 \le \sum_y\frac{(K(x,y)-\pi(y))^2}{\pi(y)}
 = \frac{(KK^*)(x,x)}{\pi(x)}-1
 \le\delta .
\end{equation}
The first inequality is Cauchy--Schwarz. The last tests return to the input sign sector. This controls adaptive forward tests as well. In the Choi expansion of Theorem~\ref{th:two-run}, tracing out the second output of a normalized output sign projector leaves $I/q^n$, independently of the output signs. Thus the trace weights of a normalized forward tester on the input sectors form a probability distribution independent of the output signs. Its bias is bounded by the largest row distance over both parities.

\begin{corollary}[Two forward calls with additive error]\label{cor:additive-half}
For fixed $q\ge2$ and $0<\eps\le1/4$, the minimum numbers of layers at order two are
\[
 \begin{aligned}
 \text{alternating open line}\quad &\frac{\log n}{2g}+O_{q,\eps}(1),\\
 \text{fresh uniform perfect matchings, even }n\quad &\frac{\log n}{2a}+O_{q,\eps}(\log\log n).
 \end{aligned}
\]
\end{corollary}
\begin{proof}
Put $\delta=4\eps^2$. On the line take $t\ge2$ layers. In the reflected list the two adjacent copies of the central layer reduce to one, since its sign update is a projection. Thus $2t-1\ge\log(n/\delta)/g+30$ suffices by Proposition~\ref{prop:weakline2} and~\eqref{eq:sign-return-tv}. Proposition~\ref{prop:weakchain} gives the matching lower bound.

For fresh perfect matchings the independent reversed list has the same law, so the concatenation consists of $2t$ independent layers. With $B=\log(n/\delta)$, the sharp matching relative-error bound (Appendix~\ref{sec:lean-map}) gives the sufficient condition
\[
 2t\ge B/a+36\log(8000QB)+2000QB^2/n,\qquad 40000QB\le n .
\]
The lower bound follows from Proposition~\ref{prop:countnew}. The passage from relative to additive error here is an elementary deduction from the formal estimates, using~\eqref{eq:sign-return-tv}.
\end{proof}

\paragraph{Strong measurable comparison for random schedules.}
Put $A=\frac32\log n+\log(1/\eps)+\log(700q)$. The sharp sufficient counts for matchings and uniform pairs (Appendix~\ref{sec:lean-map}), respectively, are
\[
 \frac{(1+\log m/(2a))\log n+\log(1/\eps)+\log(375q^3)}
      {\log m-33/n}\quad(n\ge(20q)^4),\qquad
 \frac{n(A+\log A)}{2v-8/\sqrt n}\quad(n\ge(50q)^2).
\]
Both proofs compare averaged support rows, treating size and the positions of occupied sites separately. For matchings the additional time for fluctuations of order $\sqrt n$ is determined by $e^{-as}\sqrt n\simeq1$. For pairs the size kernel smooths adjacent differences in $O(n)$ steps, after which contraction of the differences gives the factor $n^{3/2}$ in the error estimate. Theorem~\ref{th:two-sharp} matches both $\log n$ terms and the pair coefficient of $\log(1/\eps)$ in its stated range. The matching coefficients of $\log(1/\eps)$ still differ.

\paragraph{Strong relative comparison.}
Use Theorem~\ref{th:rel-sharp} at $k=2$, taking the two free rates to their limiting values after $n\to\infty$. The line lower bound is Theorem~\ref{th:rel-cut}. For the random models the test of Theorem~\ref{th:two-sharp} can accept precisely at support size one. Starting at size one, the probability of never leaving that size is $e^{-aT}$ for matchings and $(1-2v/n)^T$ for pairs. Each must be at most $(1+\eps)n(Q-1)/(Q^n-1)$ by comparison with Haar. Taking logarithms yields the last two entries.

\subsection{Upper and lower bounds on the open line}\label{sec:line-lower}

\paragraph{The open chain.}
For a fixed or random schedule of $t$ nearest-neighbor matching layers, possibly omitting edges, put $p=Q/(Q+1)$ and $v=2p-1=(Q-1)/(Q+1)$. If $\eps<3/4$, then
\[
 vt\ge n-1-\sqrt{2(n-1)v^{-1}\log(1/(3/4-\eps))}.
\]
Indeed the voter from the left endpoint is a prefix, with at most one crossing per layer. Its chance of reaching the far endpoint is at least $3/4-\eps$. The successive crossing increments are independent signs of mean $v$, extended after stopping. If $vt<n-1$ and $t>0$, the maximal exponential inequality for their centered sums gives an upper bound $\exp(-(n-1-vt)^2/(2t))$ on reaching that endpoint. Substituting $t<(n-1)/v$ proves the claim. It applies to either first layer of alternating brickwork.

\subsubsection{The leading coefficient on the open line at order two}

\begin{prop}[Alternating layers at order two]\label{prop:weakline2}
With either starting parity on the open line, relative error $\eps$ at order two is attained in
\[
 T\ge \frac{\log(n/\eps)}{\log((q^2+1)/(2q))}+30
\]
layers of brickwork.
\end{prop}
\begin{proof}
Thabet et al.~\cite[Theorem~1]{Thabet} bound the error by $(1+c\eta^L)^{n/2}-1$ for $2L+1$ physical layers, with $\eta=2q/(q^2+1)\le4/5$ and $c=((q+1)/(q-1))^2$. To obtain the stated coefficient per layer we compare neighboring sign strings directly (see Appendix~\ref{sec:lean-map}). Once all sites have been touched, input and output single-site twirls are absorbed by the first and last incident gates. These twirls measure the local swap signs and prepare normalized sign projectors. Hence entrywise relative control of the sign transitions suffices for relative CP order. Global Haar samples signs with weights $\prod_i(q+x_i)$ conditional on their product, and an edge resamples its two signs by the same rule~\cite[Eqs.~(12) and~(14)]{Thabet}.

Fix an output string and propagate its indicator backwards through the layers. For the resulting nonnegative function $f$ write $x^e$ for the string with the two signs on $e$ reversed. A gate replaces $f(x)$ by
\[
 \frac{f(x)+f(x^e)}2+
 \frac{\eta(x_i+x_j)}{4}\bigl(f(x)-f(x^e)\bigr),\qquad e=\{i,j\}.
\]
It makes $f$ invariant under this pair flip and preserves any comparison $f(x)\ge v f(x^{e'})$ on a disjoint pair. For a pair $e'$ meeting $e$ once it replaces $v$ by at least $v(1-\eta(1-w)/(1+w))$ if $f(x)\ge w f(x^e)$ for all $x$. Indeed the two summands being averaged have absolute difference at most $(1-w)/(1+w)$ times their sum. Flipping $e'$ changes the weighting from uniform to biased, or conversely. In the first direction use $1/(1+a)\ge1-a$ and in the second use the lower weighted mean directly, with $a=\eta(1-w)/(1+w)$.

After one layer every adjacent pair has comparison factor $w_1=0$ and every acted-on pair has factor one. In the next layer each inactive pair had factor one and meets at most two new gates. Thus a common factor satisfies
\[
 w_{t+1}=\left(1-\eta\frac{1-w_t}{1+w_t}\right)^2 .
\]
At $\eta=4/5$ one checks $w_{29}\ge0.7675$ by iterating $w\mapsto((1+9w)/(5+5w))^2$ with downward rounding to four decimals after each step. Smaller $\eta$ only improves the bound. Substitution gives
\[
 1-w_{29+j}\le\frac{\eta^j}{(5/2)\eta^j+9/5}
\]
by induction, since $5\eta/2\le2$. Any two strings of equal total sign differ by at most $n-1$ adjacent pair flips, successively fixing the signs from the left. At the stated depth $n\eta^{T-29}\le(4/5)\eps$, so $w_T^{n-1}\ge1-\eps/2$. Averaging the pairwise comparison with stationary weights bounds every transition ratio within $[1-\eps/2,(1-\eps/2)^{-1}]\subset[1-\eps,1+\eps]$. Both parities have acted, so every site is covered.
\end{proof}

\subsubsection{An additive test on a line}

\begin{prop}[Arbitrary disjoint layers on a line]\label{prop:weakchain}
Suppose every schedule consists of $T$ layers of disjoint nearest-neighbor gates on an open line, with omissions allowed. Weak additive error at most $\eps<1$ at order $k\ge2$ requires
\[
 T\ge \frac{\log n-\log(112/(1-\eps))}{2\log((q^2+1)/(2q))}.
\]
This includes either starting parity of brickwork.
\end{prop}
\begin{proof}
Prepare two copies of a pure product state, put $\beta=q/(q^2+1)$, $\eta=2\beta$, and let $X_i$ be the product of the first $i$ swap signs, with $X_0=X_n=1$. Conditional on a fixed list, a gate at cut $i$ replaces the mean of $X_i$ by $\beta$ times the sum of its neighbors' means. All other means are unchanged. Disjoint gates in a layer do not update adjacent cuts, so $\EE X_i\ge\eta^T$. For $j\ne i$ the product $X_i X_j$ obeys the same update in $i$, since the extra swap commutes with the gate. Hence the covariance with $X_j$ follows the same rule. Starting from zero covariance, using variance at most one on the diagonal and $\beta(2+1/2)\le1$, we obtain $\Cov(X_i,X_j)\le2^{-|i-j|}$. The Haar covariance also satisfies this inequality by substituting the Haar means for prefixes and their symmetric difference.

The statistic $S=\sum_{i=1}^{n-1} X_i$ thus has variance at most $3(n-1)$ under Haar and conditional on any schedule. Its Haar mean is at most two, and every conditional mean is at least $A=(n-1)\eta^T$. If $A\ge4$, threshold halfway between two and $A$. Chebyshev's inequality bounds the sum of the two testing errors by $96/((n-1)\eta^{2T})$, also after averaging over schedules. This sum must be at least $1-\eps$. For $n\ge7$ this yields $(1-\eps)n\eta^{2T}\le112$. For $n<7$ or $A<4$ the same conclusion is immediate. Taking logarithms proves the claim.
\end{proof}

\subsection{The all-positive outcome}

Put
\[
 \beta=\frac{q}{q^2+1},\quad \eta=2\beta,\quad
 \theta=\frac{q-1}{q+1},\quad \rho=\sqrt{1-\theta^4},\qquad
 G=\frac{2(q^2-1)}{q^2+1}.
\]
\begin{prop}[Relative error from the all-positive outcome]\label{prop:weaklognew}
Let $k\ge2$ and $\rho^n\le\eps\le1$. For weak relative error at most $\eps$, if every schedule of positive probability touches every site and $M$ is its total number of gates, then
\[
 \theta n\left(\frac{2}{q^2+1}\right)^{2\EE M/n}\le3\eps .
\]
In particular a depth-$T$ circuit of disjoint layers satisfies
\[
 T\ge\frac{\log(n/\eps)-\log(3/\theta)}{\log((q^2+1)/2)} .
\]
This covers fixed schedules with full coverage and nonempty lists of perfect matching layers on even $n$. For $T$ independent uniform pairs with $n\ge8q$, without a coverage assumption,
\[
 \theta n(1-G/n)^T\le3\eps,\qquad
 T\ge(n/G-1)\big(\log(n/\eps)-\log(3/\theta)\big).
\]
\end{prop}
\begin{proof}
Measure all local swaps on two copies of the output from a pure product input. Conditional on the schedule let $F(A)$ be the expectation of the product of swap signs in $A$. Purity gives $F(A)=F(A^c)$. The Haar expectation is
\[
 F_{\mu_H}(A)=\frac{q^{-|A|}+q^{-(n-|A|)}}{1+q^{-n}} .
\]
Initially $F(A)=1$. A gate crossing from $i\in A$ to $j\notin A$ replaces $F(A)$ by $\beta(F(A\setminus\{i\})+F(A\cup\{j\}))$, by the two-copy Haar twirl. Other gates leave it unchanged.

Start with $y_i=1$ and at a gate update both endpoints to $\beta(1+y_i y_j)$. Then $1/q\le y_i\le1$, with $y_i\le\eta$ once touched. The squared updated value is at most $y_i y_j$, since $\sqrt{y_i y_j}\in[1/q,1]$. Thus induction gives $F(A)\ge\prod_{i\in A} y_i$, using the last inequality when both endpoints belong to $A$. Also use the complementary product and bound the smaller product by their geometric mean. Summing over $A$ gives
\[
 \sum_A F(A)\ge 2\prod_i(1+y_i)-2^n\prod_i\sqrt{y_i}
 \ge 2(1-\rho^n/2)\prod_i(1+y_i)
\]
because $2\sqrt\eta/(1+\eta)=\rho$. The sum divided by $2^n$ is the probability of the all-positive outcome. The Haar sum is $2(1+1/q)^n/(1+q^{-n})$. Therefore, with $z_i=y_i-1/q$,
\[
 (1-\rho^n/2)\left(1+\EE\sum_i\frac{z_i}{1+1/q}\right)\le 1+\eps,
 \qquad
 \EE\sum_i\frac{z_i}{1+1/q}\le3\eps .
\]
The two new $z$ values at an edge are each at least $(z_i+z_j)/(q^2+1)$. Their product is at least $(2/(q^2+1))^2 z_i z_j$. Multiply over gates, apply the arithmetic--geometric mean inequality to the final $z_i$, and use Jensen in $M$. This gives the first assertion. The second follows from $2M\le nT$.

For uniform independent pairs average $F$ over the schedule first. It is at least $x^{|A|}$ with $x$ starting at one and updated by
\[
 x'=x-\frac2n\big(x-\beta(1+x^2)\big).
\]
Indeed $1/q\le x\le1$. Write $m=|A|$ and $u=1-\beta(1+x^2)/x\in[0,1]$. A pair crosses with probability $2m(n-m)/(n(n-1))$, and
\[
 (1-2u/n)^m\le1-2mu/n+2m(m-1)u^2/n^2
 \le 1-\frac{2m(n-m)}{n(n-1)}u
\]
by Taylor's inequality. This proves the induction. Repeat the all-positive test with all $y_i=\min(x,\eta)$. Truncation cannot be active since $n(\eta-1/q)/(1+1/q)=n(q-1)/(q^2+1)>3$ for $n\ge8q$. Finally $x'-1/q\ge(1-G/n)(x-1/q)$. This gives the pair bound, and taking logarithms proves the last assertion.
\end{proof}

The coverage hypothesis in the depth bound can be removed at the cost of subtracting two layers from the right side. Append two fixed layers covering every site, which preserve the relative comparison with Haar. This also handles odd maximum matchings. The condition on $\eps$ remains in force.

\subsection{The cost of growth and equilibration}
\begin{theorem}[Sharp two-query constants for standard circuits]\label{th:two-sharp}
Let $k\ge2$, $0<\eps\le1/8$, $L_\eps=\log(2/\eps)$, $m=2Q/(Q+1)$, $a=\log((Q+1)/2)$, $v=(Q-1)/(Q+1)$. For even $n\ge n_0(q)$ and $L_\eps\le c_q n$, independent uniform perfect matchings giving strong measurable error $\eps$ require at least
\[
 \frac{\log n}{\log m}+\frac{\log n}{2a}
 +\frac{\log(1/\eps)-\frac12\log L_\eps}{a}-C_q
\]
layers. For independent uniform pairs of distinct sites and $L_\eps\le n/432$ the corresponding number of gates is at least
\[
 \frac{n}{2v}\left(\frac32\log n+\log(1/\eps)-\frac12\log L_\eps-8\right).
\]
\end{theorem}
\begin{proof}
Test the size $X$ of the support of an evolved one-site Weyl as in Theorem~\ref{th:influence}. Both schedule laws are reversal invariant. Put
\[
 x_*=1+(1-Q^{-1})(n-1),\qquad h_0=2/(Q+1).
\]
One active edge produces size two with probability $v$ and otherwise size one. Counting the mixed and doubly occupied pairs, with $d=n-1$ for matchings and $d=\binom n2$ for pairs, gives
\[
 \mathbb E[X'-X\mid X=x]=\frac{v x(n-x)-h_0 x(x-1)/2}{d}
 =\frac{p x(x_*-x)}d.
\]
Write $\kappa$ for the probability of remaining at size one, $\mu$ for an upper bound on the mean growth factor, and $\rho=1-px_*/d$. For $Y=x_*-X$ this formula gives $\mathbb E[Y'\mid X]\ge\rho Y$ on both sides of $x_*$. With $G=2v$ and $z=(Gn+h_0)/(n(n-1))$ we may take
\[
\begin{array}{c|ccc}
 &\kappa&\mu&\rho\\\hline
 \text{matchings}&h_0&m&h_0-p/(n-1)\\
 \text{pairs}&1-G/n&1+z&1-z .
\end{array}
\]
In each case $\operatorname{Var}(X'\mid X)\le Bn(1-\rho^2)$ with $B=1$ for pairs in the stated range and $B=4$ for matchings at sufficiently large $n$. For pairs the increment has magnitude at most one. For matchings, expose partners successively. Switching two pairs changes the number of active edges by at most two, so each martingale increment for its conditional mean has range at most two. The variance of that number is at most $n/2$. Multiply by $m^2$ and add at most $n/8$ for the independent outputs.

Put $\theta=\sqrt{(8+4B)n L_\eps}$. We claim that the number of steps is at least
\[
 \frac{\log(1/(8\eps))}{-\log\kappa}
 +\frac{\log(n/6)}{\log\mu}
 +\frac{\log(n/(6\theta))}{-\log\rho}-3 .
\]
All three terms are nonnegative in the indicated ranges, taking $c_q$ small. Below this bound the steps split into lengths $g,s,r$ at most the corresponding three terms, by rounding down. With probability at least $8\eps$ the first $g$ steps stay at one. Over the next $s$ steps the mean size is then at most $n/6$, so with probability at least $1/2$ we have $Y\ge n/3$. During the last $r$ steps the centered innovations $Y_j-\mathbb E[Y_j\mid X_{j-1}]$, weighted by $\rho^{r-j}$, sum to a random variable of variance at most $Bn$ by orthogonality. Since $\rho^r n/3\ge2\theta$, the final $Y$ is at least $\theta$ with conditional probability at least $3/4$. Thus $X\le x_*-\theta$ occurs with probability at least $3\eps$. Under Haar the size is $\mathrm{Bin}(n,1-1/Q)$ conditioned to be positive. Hoeffding's inequality bounds the same event by $2e^{-\theta^2/(8n)}\le\eps$, a contradiction.

For matchings use $-\log\rho=a+O_q(1/n)$. For pairs the assumptions imply $n\ge1190$. Each reciprocal logarithm is at least $n/G-3$ by $\log(1+x)\le x$ and $-\log(1-x)\le x/(1-x)$. The three numerators sum to
$A=\frac32\log n+\log(1/\eps)-\frac12\log L_\eps-\log(48\cdot6\sqrt{12})$.
Here $\log(48\cdot6\sqrt{12})<7$ and $3G(A+1)/n\le6(\frac32\log n+n/432+1)/n<1$. Substitution proves the second claim.
\end{proof}

\subsection{Strong relative error and rare events}

\begin{theorem}[Leading terms after a weak design]\label{th:rel-sharp}
Write $A=nk\log q+\log(1/\eps)$, $B=k\min(\log(2k),n)+\log(2k)\log n$, and $g_q=\log((q^2+1)/(2q))$. Sufficient counts, rounded up, are
\begin{align*}
 \text{alternating open-chain layers}\quad & A/g_q+O_q(B),\\
 \text{independent uniform maximum matchings}\quad & A/\log(1/r)+O_{q,r}(B),
 &2/(q^2+1)<r<1,\\
 \text{independent uniform pairs}\quad & n\bigl(A/(2\gamma)+O_{q,\gamma}(B)\bigr),
 &0<\gamma<(q^2-1)/(q^2+1).
\end{align*}
The last two assertions hold for all sufficiently large $n$ depending only on $q$ and the chosen rate. In particular $B=o(nk)$ if $\log k=o(n)$.
\end{theorem}
\begin{proof}
Use an independent prefix $\mu$ of weak relative error one. Its cost by Theorems~\ref{th:weakall} and~\ref{th:fastmatch} is $O_q(B)$ layers or $O_q(nB)$ gates, respectively. For $p+r=m\le k$,
\[
 \|J_\mu^{p,r}\|_2^2
  =\EE_{U,V\sim\mu}|\Tr(V^\dagger U)|^{2m}
  \le 2\EE_{W\sim\mu_H}|\Tr W|^{2m}\le2m!.
\]
Here $U,V$ are independent. Compare the $U$ integral at fixed $V$ and then use the Haar trace bound~\cite[Theorem~1.1]{Rains}. The trivial bound $\|J_\mu^{p,r}\|_2\le N^m$ also holds. Averaging the output indices over Haar is an orthogonal projection sending $J_\mu^{p,r}$ to $J_{\mu_H}^{p,r}$. Hence a suffix contracting the complement of Haar by $\eta$ leaves relative error at most
\[
 N^k\min\{\sqrt{2k!},N^k\}\eta.
\]
The logarithm of the minimum is $O_q(B)$.

For the chain use the two-parity norm bound $2q/(q^2+1)$ off Haar. Each layer after the first acts on the range of the preceding projection, so $t$ layers give $\eta\le e^{-(t-1)g_q}$. For matchings use the one-layer bound $r$ of Proposition~\ref{prop:weakmatchrate}. These balanced moment estimates apply equally to mixed sectors by reordering the tensor factors. For a matching $M$ the disjoint projections commute, giving $I-\prod_{e\in M}P_e\le\sum_{e\in M}(I-P_e)$. Taking expectations with $r=1-\gamma$ shows that one uniform pair has gap at least $\gamma/\lfloor n/2\rfloor\ge2\gamma/n$. These three choices of $\eta$ prove the counts.
\end{proof}

\section{The fastest and slowest circuits}\label{sec:extremes}

There are two different optimization problems. One can choose a graph and sample its edges independently, or one can prescribe a sequence of matchings on a given graph. In the first problem the natural unit is a gate. In the second it is a layer. We first ask how few layers can suffice even when there is no restriction on the pairs.

\subsection{Optimal depths for two queries}

\begin{corollary}[Weak additive error, optimal depth and gate count]\label{cor:weak-opt}
Fix $q\ge2$ and $0<\eps\le1/4$. Among all schedules of independent two-site Haar gates on even $n$ sites without ancillas, the optimal depth and optimal gate count for two forward calls are respectively
\[
 (1+o(1))\frac{\log n}{2\log((q^2+1)/2)}
 \quad\text{and}\quad
 (1+o(1))\frac{n\log n}{4\log((q^2+1)/2)} .
\]
For random schedules we bound the largest depth or gate count in their support. The tester sees the draw only through its calls.
\end{corollary}
\begin{proof}
The gate lower bound in Proposition~\ref{prop:countnew} applies to any schedule law. Each layer has at most $n/2$ gates, giving the depth lower bound. Corollary~\ref{cor:additive-half} attains both leading coefficients with independent perfect matchings, each with exactly $n/2$ gates.
\end{proof}
For qubits these coefficients are approximately $0.546$ and $0.273$. For strong measurable error the gate lower bound is still attainable. The optimal depth is larger because a local operator must first reach a macroscopic number of sites.

\begin{corollary}[Optimal weak relative-error depth]\label{cor:optimal-relative-depth}
Fix $q\ge2$ and $0<\eps\le1/8$. Among depth-$T$ circuits on even $n$ sites with no ancillary sites, each layer consisting of independent two-site Haar gates on disjoint pairs, independent uniform perfect matchings attain the optimal leading depth at order two. For weak and strong relative error, respectively, the minima are
\[
  (1+o(1))\frac{\log n}{a}
  \qquad\text{and}\qquad
  (1+o(1))\frac{2n\log q}{a},
  \qquad a=\log\frac{q^2+1}{2}.
\]
The lower bounds allow any random schedule independent of the gates, with arbitrary dependence between layers.
\end{corollary}
\begin{proof}
For weak relative error use Proposition~\ref{prop:weaklognew}, appending a covering layer if necessary. For strong relative error start the support test at one site and accept when the final support consists of one site. Conditional on the list and on survival at size one, the next layer either misses that site or acts on it once. In the latter case the chance of keeping size one is $2/(q^2+1)=e^{-a}$ by~\eqref{eq:mark}. Thus the final acceptance probability is at least $e^{-aT}$, even after averaging over lists. The Haar probability is $n(q^2-1)/(q^{2n}-1)$, so
\[
 aT\ge\log\frac{q^{2n}-1}{(1+\eps)n(q^2-1)} .
\]
The two matching upper bounds are those of Sec.~\ref{supp:constants}.
\end{proof}

\begin{theorem}[Optimal strong measurable depth and gate count]\label{th:optimal-strong-add}
In the model of Corollary~\ref{cor:weak-opt}, fix $0<\eps\le1/8$ and allow all prescribed two-query words. Put $p=Q/(Q+1)$, $Q=q^2$, $m=2p$, $a=\log((Q+1)/2)$. The optimal depth and the optimal number of gates are respectively
\[
 (1+o(1))\left(\frac1{\log m}+\frac1{2a}\right)\log n,
 \qquad
 (1+o(1))\frac{n\log n}{4a}.
\]
Fresh uniform perfect matchings attain the first bound. For the second, it suffices to add two stages of spreading through a random subset of order $n/\log n$ to a circuit of perfect matchings.
\end{theorem}

\begin{proof}
\emph{Independent thinning.}
Put $s=1-1/Q$. Given a voter set $D$, retain each of its sites independently with probability $s$. Applying one support update to the thinned set has the same distribution as applying the voter update to $D$ and then thinning. Indeed, if the edge has exactly one voter site, it produces a nonempty support with probability $s=p(1-Q^{-2})$. Conditional on this event the support is a Bernoulli-$s$ pair conditioned to be nonempty under either construction. The cases of zero and two voter sites are immediate. Iteration works for any prescribed list. In particular, from a singleton the final thinned law is the mixture of the empty support with weight $1-s$ and the true singleton-start support law with weight $s$.

\paragraph{A lower bound for every schedule.}
Start a voter at one site. Every matching multiplies its expected size by at most $m$. After $\lfloor(1/\log m-\xi)\log n\rfloor$ layers it therefore still has at least $n/2$ holes with probability $1-o(1)$, for every fixed sufficiently small $\xi>0$. When a hole is paired with an occupied site, it leaves two holes with probability $1-p$ and none otherwise. Two paired holes remain two. The following generating function handles both cases.

Let $Z$ and $Z'$ count holes before and after a layer. For $0\le x\le1$ set $f(x)=p+(1-p)x^2$. Since $x\le f(x)$, an idle hole contributes $x\le f(x)$ and paired holes contribute $x^2\le f(x)^2$. Crossing edges are independent, so
\[
 \mathbb E[x^{Z'}\mid D]\le f(x)^Z .
\]
After $l$ more layers this gives $f^{\circ l}(x)^Z$. Put $h=2(1-p)=e^{-a}$ and $u_j=1-f^{\circ j}(x)$. Then $u_{j+1}=hu_j(1-u_j/2)$, so $u_l\ge c_q h^l(1-x)$ by the positive product $\prod_{j\ge0}(1-h^j/2)$. Take $l=\lfloor(1/(2a)-\xi)\log n\rfloor$, $B=n^{1/2+a\xi/2}$, and $x=e^{-1/B}$. Conditional on $Z\ge n/2$, the probability of at most $B$ holes at the end is at most $\exp(1-c'_q n h^l/B)=o(1)$. Shorter circuits can be padded with idle layers.

By thinning, the support from a singleton has size at most $sn-sB/2$ with probability $1-o(1)$. Indeed the binomial tail on the thinned set is $o(1)$, and conditioning on the initial singleton being retained costs only $1/s$. Under Haar this event has probability $o(1)$. The support test is independent of the schedule. Letting $\xi\downarrow0$ proves the depth lower bound. The matching upper bound is in Sec.~\ref{supp:constants}, and the gate lower bound follows from Corollary~\ref{cor:weak-opt}.

\paragraph{Mixing from a large support.}
We prove a uniform estimate for the middle of the construction. Start with any set $A$ of at least $n/(4\log n)$ sites. After
\[
 t=\left\lceil(1/(2a)+\xi)\log n\right\rceil
\]
fresh perfect matchings, the support distribution is within $o(1)$ in total variation of the Haar law. Throughout, the matching list is hidden.

First run the voter from $A$. With $x$ occupied sites the expected increment is $v x(n-x)/(n-1)$, $v=2p-1$. Deviations of size $n^{2/3}$ have probability at most $C e^{-c n^{1/3}}$, by exposing the pairs successively and then the independent crossing marks. A partner switch changes the number of crossings by at most two. Hence for any sufficiently small fixed $\zeta>0$ the size reaches $(1-\zeta)n$ in $O_{q,\zeta}(\log\log n)$ layers and stays above it through layer $t$, except with probability $O(t e^{-c n^{1/3}})$. Indeed below the threshold the gain is at least $v\zeta x/2$, and above it the mean after one step is minimized at the threshold for large $n$. If at most $\zeta n$ holes remain, the chance that any specified site is a hole after one more layer is bounded by
\[
 (1-p)\big[\Pr(\text{site is a hole})+\Pr(\text{partner is a hole})\big]
 +v\Pr(\text{both are holes}).
\]
The two marginal probabilities are bounded by the maximum hole probability, and the last probability is at most $2\zeta$ times that maximum, up to the exceptional probability just estimated. Thus by choosing $\zeta$ small in terms of $\xi$, the maximum hole probability after $t-1$ layers is $O(n^{-1/2-\gamma})$ for some $0<\gamma<1/2$, since $(1/(2a)+\xi)\log(1/(h+2v\zeta))>1/2$.

Couple supports started from the full set, from $A$, from its independent thinning and from a stationary Bernoulli-$s$ set on all sites, using the same update marks. The full set gives an upper process and the thinning a lower one for both middle processes, using common initial Bernoulli bits. Thinning gives a lower marginal $s-O(n^{-1/2-\gamma})$. For the upper process, the conditional mean size update in Theorem~\ref{th:two-sharp} is concave, with fixed point $x_*=sn+1/Q$ and derivative there at most $h$. Its tangent bounds the mean from above. By permutation symmetry the upper marginal is at most $s+O(1/n+h^{t-1})$. Thus the probability of a discrepancy between the two middle processes at each site is $O(n^{-1/2-\gamma})$.

\paragraph{The last matching.}
It remains to pass from few discrepancies to total variation. Both laws are invariant under permutations within $A$ and its complement, so it suffices to compare the two counts in these classes. Call their sizes $k\le n/2$ and $n-k$, interchanging the classes if necessary. Use the same final matching. A pair is active if it meets the current support. The expected number of pairs active in only one process is $O(n^{1/2-\gamma})$. Among pairs meeting the smaller class this expectation is $O(k n^{-1/2-\gamma})$, by independence of the last matching. In particular the latter number is $o_{\Pr}(\sqrt k)$ when $k\to\infty$, and vanishes with high probability for bounded $k$.

With probability tending to one there are $\Omega(n)$ common active pairs internal to the larger class and, if $k\to\infty$, $\Omega(k)$ common active pairs across the classes. Indeed, the numbers of such pairs before imposing activity have the stated orders by the matching law. The cross count has mean $k(n-k)/(n-1)$ and variance $O(k)$ by exposing partners of the smaller class, and the internal count follows by subtraction. For the stationary process activity on disjoint pairs is independent with probability $1-Q^{-2}$. Discard pairs active on only one side using the preceding expectation bounds.

Condition on the two prefinal sets and the matching. Common active pairs have identical independent output laws in the two distributions. Each internal pair in the larger class contributes one plus a Bernoulli-$v$ bit. A cross pair contributes $(1,0),(0,1),(1,1)$ with fixed positive probabilities. A sum of $j$ such cross contributions changes in total variation by $O_q(j^{-1/2})$ under a unit translation in the smaller coordinate. To see this, condition on which pairs contain the larger endpoint in their output. On those pairs the smaller bits are independent nondegenerate Bernoulli variables, and their number of trials is of order $j$ except with exponentially small probability. Use the largest atom bound for a binomial law and unimodality. The same translation bound in the larger coordinate follows from the internal pairs. The unmatched contributions shift the counts by $o_{\Pr}(\sqrt{k})$ and $o_{\Pr}(\sqrt n)$, respectively, with zero shift in a bounded smaller class with high probability. Telescoping the unit translations and averaging proves the stated total variation estimate. Conditioning the stationary law to be nonempty costs only $Q^{-n}$.

\paragraph{Reaching the required size in both orientations.}
Use $C_q\log\log n$ independent uniform perfect matching layers on all sites, then $C'_q\log n$ independent perfect matching layers on a uniformly chosen subset of fixed even size $r\sim n/\log n$. Follow this by the $t$ full layers and append an independent copy of the first two stages in reverse order. Round all counts up. From any singleton the first stage reaches at least $\log^3 n$ sites with high probability. Indeed the size is at most $2^{C_q\log\log n+1}$ and the chance of any pairing of two occupied sites in this stage is $o(1)$. Until such a pairing the size follows a branching process with offspring $1+\mathrm{Bernoulli}(v)$. At every size $j\ge1$ the probability of increasing by at least $vj/2$ is bounded below by a positive constant, by the binomial tail bound for large $j$ and the finitely many remaining cases. Binomial domination gives the claim for sufficiently large $C_q$.

The random subset therefore meets the support with probability $1-o(1)$. On it the ordinary perfect matching estimate of Sec.~\ref{supp:constants} at any fixed accuracy gives at least $r/2$ occupied sites with probability tending to one. Here $C'_q$ can be fixed strictly above the leading coefficient, so the estimate applies eventually at every fixed accuracy. Monotonicity extends the argument from a singleton to every nonempty input. The middle estimate now applies, and the final stages preserve stationarity. The schedule law is symmetric under reversal. The Choi calculation in Theorem~\ref{th:influence} therefore controls both adaptive mixed query orders by the averaged row estimates. For same-type words the middle layers already suffice by Corollary~\ref{cor:additive-half}, and the outside gates can be conditioned on. The extra stages cost $O_q(n\log\log n+r\log n)=o(n\log n)$ gates. Letting $\xi\downarrow0$ proves the gate claim.
\end{proof}

\subsection{Uniform edges and the cost of a long path}\label{sec:lollipop}

\begin{prop}[Extremal orders for uniform random edges]\label{prop:extremal}
Fix $q\ge2$ and $0<\eps\le1/8$. Over connected simple graphs on $n$ vertices, let $T_{\min}$ and $T_{\max}$ be the smallest and largest required gate counts. At order two, with the schedule hidden, we have
\[
\begin{array}{lccc}
 &\text{Weak relative}&\text{Strong measurable}&\text{Strong relative}\\[2pt]
 T_{\min}&\Theta_q(n\log n)&\Theta_q(n\log n)&\Theta_q(n^2)\\
 T_{\max}&\Theta_q(n^2\log n)&\Theta_q(n^3)&\Theta_q(n^3).
\end{array}
\]
The complete graph attains all three minimum orders. A clique on $\lfloor 2n/3\rfloor$ vertices with a path on the remaining vertices joined to it by a single edge attains all three maximum orders.
\end{prop}
\begin{proof}
At least $n/2$ vertices have degree at most $4E/n$. Apply Proposition~\ref{prop:two-cuts} to their singletons. The forward additive lower bound $\Omega(n\log n)$ applies to both of the first two columns. For the third, $E/\lambda\ge n/2$ and Theorem~\ref{th:rel-order} give $\Omega_q(n^2)$. The complete-graph upper bounds follow from Theorems~\ref{th:two-run}, \ref{th:rand-profile} and \ref{th:rel-arch}.

For all graphs $E/\lambda\le\binom n2$ and the profile sum satisfies $S\le(n-1)E/\lambda$. The same three theorems now give the upper bounds in the second row. On the stated graph, often called a lollipop, there are $\Theta(n)$ singleton cuts of size at most two, $E=\Theta(n^2)$, and $\lambda=1$. This proves the matching weak and strong relative lower bounds. A signal traveling from the free end of the path to the clique must use $\Theta(n)$ specified edges in order. With $T$ draws the expected number of successive required edges obtained, stopped upon arrival, is at most $T/E$. Theorem~\ref{th:influence} requires arrival with probability at least $1/2$, so $T=\Omega(nE)$.
\end{proof}

\begin{theorem}[Sharp gate counts over connected graphs]\label{th:ext-sharp}
Sample a uniform edge independently at each gate. Fix $q\ge2$ and $0<\eps\le1/8$. Write $v=(q^2-1)/(q^2+1)$ and $\eta=2q/(q^2+1)$. As $n\to\infty$, the following entries give the optimal counts to relative precision $1+o(1)$.
\[
\begin{array}{lccc}
 &\text{Weak relative}&\text{Strong measurable}&\text{Strong relative}\\[2pt]
 T_{\min}& n\log n/(2v)&\text{---}& n^2\log q/v\\
 T_{\max}&\text{---}&2n^3/(27v)&n^3\log q/(1-\eta)
\end{array}
\]
The complete graph attains both displayed minima. The additive lower bound $n\log n/(4v)$ is also proved below. Theorem~\ref{th:split} gives the corresponding construction. For the weak relative maximum, Proposition~\ref{prop:weak-uniform-upper} and Corollary~\ref{cor:weak-bridge-tree} give the bounds. A clique with a path of $r$ additional vertices attached at one end attains the strong measurable maximum for $r\sim n/3$, and the strong relative maximum for $1\ll r\ll n$.
\end{theorem}
\begin{proof}[Proof sketch]
The upper bounds for the minima come from the uniform-pair constants of Section~\ref{supp:constants}; the proof establishes the matching lower bounds for all minima and both upper and lower bounds for the maxima.

For the weak relative and weak additive minima, take the positive-parity sign kernel $P$ and the sum of centered singleton characters $F = \sum_i f_{\{i\}}$. Permutation symmetry makes the Dirichlet form $\langle F, (I-P)F\rangle$ graph-independent, giving $\langle F, P^t F\rangle \ge \|F\|_2^2(1 - 2v/n + O_q(q^{-n}))^t$ by spectral Jensen. Nonnegativity of the character expansion converts this into $P^t F(+) \ge c_q \langle F, P^t F\rangle$, yielding both the return-probability lower bound $(P^{2t}(+,+)/\pi_+(+)) - 1 \ge c'_q n e^{-4vt/n}$ (weak relative) and, via a Doob martingale bounded-difference bound on $F(X_T)$ (increment $\le 4$), a $1 - o(1)$ distinguishing bias below $(1-\xi)n\log n/(4v)$ gates (weak additive). For the strong relative minimum, restricting the support kernel to singletons gives Rayleigh quotient $1 - 2v/n$, forcing $(1-2v/n)^T$ survival at size one versus Haar mass $n(q^2-1)/(q^{2n}-1)$.

For the strong relative maximum, the averaged two-copy projection off Haar has norm at most $1 - (1-\eta)/E$ on every connected graph (giving the upper bound via $E \le n(n-1)/2$), while on a lollipop graph the sine-weighted path test $G = \sum_{i=1}^{r-1}\sin(\pi i/r) q^{-i}\one\{S \subseteq [i]\}$ is a sub-eigenfunction with eigenvalue $1 - (1 - \eta\cos(\pi/r))/E$, matching the leading constant.

Finally, for the strong measurable maximum, a naive wait of $E$ gates per biased-voter crossing gives $En/v$, which misses a factor of $1/3$. Partitioning $V$ recursively along sparse cuts into at most $1/\delta$ dense parts of total size $M \ge \sqrt{2E} - O(\delta^{1/4}n)$, every crossing inside a large part while it fills from $\delta n$ to $m - \delta n$ is \emph{fast} (cut size $\ge a n^2$, mean wait $O(1/a)$). Thus at least $(\sqrt{2E} - o(n))/v$ of the $n/v$ crossings take negligible time, bounding the total time by $\frac{E}{v}(n - \sqrt{2E}) + o(n^3)$, whose maximum over $E$ at $\sqrt{2E}/n = 2/3$ gives $(2/(27v))n^3$. On the lollipop graph with path length $r \sim n/3$, Kolmogorov's maximal inequality shows that a voter started at the free endpoint needs $(1-o(1))Er/v \sim (2/(27v))n^3$ gates to reach the clique. The complete proof is given in Appendix~\ref{app:proof-th:ext-sharp}.
\end{proof}
\paragraph{A long path and weak relative error.} Let $r$ be the number of path vertices outside the clique and put $\eta=2q/(q^2+1)$.

For weak relative error write $f_i$ for the product of the first $i$ swap signs centered under the positive-parity Haar law. Thus $f_0=0$. The averaged one-gate operator $P$ satisfies
\[
 Pf_i=(1-1/E)f_i+\frac{\eta}{2E}(f_{i-1}+f_{i+1}),\qquad 1\le i<r.
\]
Every list preserves nonnegative coefficients in the expansion in centered characters, by the update in Proposition~\ref{prop:two-cuts}. At the all-positive input $x_+$, all these characters are nonnegative. Put
$F=\sum_{i=1}^{r-1}\sin(\pi i/r) f_i$ and $\mu=1-(1-\eta\cos(\pi/r))/E$.
Dropping the nonnegative boundary contribution at $r$ at each step gives
$P^t F(x_+)\ge\mu^t F(x_+)$.
Here $F(x_+)\gtrsim_q r$, and $\mathbb E_{\rm H} F^2=O_q(r)$ when $r\le n/2$, by the prefix covariance bound in Sec.~\ref{supp:constants}.
Reversibility and Cauchy--Schwarz give
\[
 \frac{P^{2t}(x_+,x_+)}{\pi_+(x_+)}-1
 \ \ge\ \frac{(P^t F(x_+))^2}{\mathbb E_{\rm H}F^2}
 \ \gtrsim_q\ r\mu^{2t}.
\]
The left side is tested by preparing the all-positive sector and measuring all swaps. Rounding the length up to an even integer can only improve relative error. Thus for $r=\lfloor n/\log n\rfloor$ we obtain the lower bound
$(1/(2(1-\eta))-o(1))n^2\log n$, or $(2.5-o(1))n^2\log n$ gates for qubits. We next prove that this coefficient is exact for these graphs and give a universal estimate within a factor $195/193$ of it for qubits.

\begin{prop}[A uniform upper bound for weak relative error]\label{prop:weak-uniform-upper}
Fix $q\ge2$ and $0<\eps\le1$. On any connected simple graph with
$n$ vertices and $E$ edges, independent uniform edges give a weak
relative two-design after at most
\[
 \frac{E}{(1-\eta)(1-\delta_q)}
       \big(\log n+O_{q,\eps}(\log\log n)\big)
 \quad\text{gates},\qquad \eta=\frac{2q}{q^2+1},
\]
\[
 \delta_q=\max_{i\ge1}
   \frac{(b i-2q/(q+1))_+}{q^i+b i-1},\quad b=\frac{q-1}{q+1}.
\]
Here $\delta_q\le 2/195$, with equality for qubits. Thus, for qubits,
the leading coefficient of $n^2\log n$ in the worst case lies between
$5/2$ and $(5/2)(195/193)<2.526$.
\end{prop}

\begin{proof}[Proof sketch]
In the tilted sign-partition process of Theorem~\ref{th:two-run}, assign each nonempty component of size $i$ and sign $s \in \{\pm 1\}$ the bounded weight
\[
 f(i,s) = \frac{g_i}{1 + s u^i}, \qquad g_i = 1 + u^i(b i - 1), \qquad u = 1/q,
\]
and set $Y = \sum f(i,s)$ (with $1/3 \le f(i,s) \le 3$). For any crossing edge joining parts $(i,s)$ and $(j,t)$, a direct algebraic check of the tilted merge-and-transfer transition shows that the conditional expected decrease of $Y$ is at least $a(1-\delta_q) f(i,s)$ with $a = 1 - \eta$ and explicit small $\delta_q$ (attained at $i=6$ for $q=2$ and $i \le 4$ for $q \ge 3$).

Rooting a spanning tree of the contracted component graph and charging each tree edge to its child (while all remaining edges have nonnegative expected decrease) yields a one-step exponential-moment contraction $\widetilde{\EE}[e^{\theta Y'} \mid X] \le \exp(\theta(1-\alpha/E)Y + 3\theta\alpha/E)$ for $\theta \le \theta_0 = 1/\log n$, where $\alpha = a(1-\delta_q) - O(\theta_0)$. Iterating over $L = \ceil{E\log n/\alpha}$ steps from $Y_0 \le 3n$ reduces the small exponential moment to $\widetilde{\EE}[e^{\theta_0 Y_L}] \le e^{6\theta_0}$.

To upgrade from $\theta_0 = 1/\log n$ to the full Choi-comparison parameter $z = 16q^8$, let $r$ be the number of nonempty parts minus one. Because $r$ decreases by $1$ with probability at least $b^2 r/E$ per step, the factorial moments $\binom{r}{j}$ contract by $(1 - jb^2/E)$, so $M = O_q(E\log\log n)$ additional steps yield $\widetilde{\EE}[z^{r_{L+M}} \mid X_L] \le e^{\theta_0 Y_L}$. Substituting into the upper and lower Choi comparisons of Theorem~\ref{th:two-run} gives relative error $e^{6\theta_0} - 1 = o(1)$. The complete proof is given in Appendix~\ref{app:proof-prop:weak-uniform-upper}.
\end{proof}

\begin{corollary}[Graphs with few terminal branches]\label{cor:weak-bridge-tree}
Delete all bridges and contract each remaining connected component to
one vertex. Let $L$ count the leaves of the resulting tree, with $L=0$
when the graph has no bridges. For fixed $q,\eps$ the sufficient number
of gates in Proposition~\ref{prop:weak-uniform-upper} improves to
\[
 \frac{E}{1-\eta}
 \big(\log n+O_{q,\eps}(\log\log n+\log(1+L))\big).
\]
Thus the leading upper coefficient relative to $E\log n$ is
$1/(1-\eta)$ whenever $1+L=n^{o(1)}$. In particular, the lollipop
with $r=\lfloor n/\log n\rfloor$ path vertices has $L=2$ and
$E\sim n^2/2$. Its weak relative design time is asymptotic to
$n^2\log n/(2(1-\eta))$ by the matching lower bound above.
\end{corollary}

\begin{proof}
Use the preceding proof with
\[
 f(i,s)=\frac{1-s u^i}{1+s u^i},\qquad u=1/q.
\]
These weights lie in $[1/3,3]$ on nonempty parts. Now a crossing
decreases the expected weight by at least
$a(f(i,s)+f(j,t))/2$, where $a=1-\eta$. Indeed, after multiplication
by $(1+s x)(1+t y)$, the sum of the two weights is $2(1-stxy)$,
with $x=u^i$, $y=u^j$. A move preserves $xy$, whereas a merger
contributes just $1-stxy$ before multiplication by its untilted
probability $a$. A move leaving an empty negative part has zero
tilted probability, which can only improve the bound.

Summing over edges counts each part with multiplicity equal to its
boundary size. If there are at least two parts, every boundary has size
at least two except for parts separated from their complements by a
single bridge. Each such part is one entire side of that bridge and
contains a leaf of the tree. The parts are disjoint, hence there are
at most $L$ exceptions. Consequently half the sum of weights counted
with these multiplicities is at least $Y-3(1+L)$, also when there
is just one part.

Take $\theta_0=1/((1+L)\log n)$. As each crossing has
$(f(i,s)+f(j,t))/2\ge1/3$, the same Taylor estimate gives
\[
 \widetilde{\mathbb E}[e^{\theta Y'}\mid X]
 \le\exp\!\left(\theta(1-\alpha/E)Y+
                     3(1+L)\theta\alpha/E\right),\qquad
 \alpha=a-3C\theta_0,\quad 0<\theta\le\theta_0.
\]
After $\lceil E\log n/\alpha\rceil$ steps the moment at
$\theta_0$ is at most $\exp(6/\log n)$. The final factorial
moment estimate now costs $O_q(E(\log\log n+\log(1+L)))$ more
steps. This proves the claim.
\end{proof}

\subsection{The fastest graph for strong measurable error}
\begin{theorem}[Uniform edges can save a factor of three]\label{th:split}
For each fixed $q\ge2$ and $0<\eps\le1/8$, the minimum strong measurable two-query gate count over connected simple graphs, for independent uniform edges, is
\[
 (1+o(1))\frac{n\log n}{4v},\qquad v=\frac{q^2-1}{q^2+1}.
\]
\end{theorem}
\begin{proof}[Proof sketch]
The lower bound follows from Theorem~\ref{th:ext-sharp}. To achieve $(1+2\xi)nL/(4v) + o(nL)$ gates ($L = \log n$), we build a hierarchical clique graph: a central clique of size $k = \lfloor n L^{-4/5}\rfloor$ partitioned into $\ceil{L}$ blocks of size $d \sim n L^{-9/5}$, and $\ceil{L^{6/5}}$ peripheral cliques of size $r \sim n L^{-6/5}$, each fully joined to one central block. Almost all edges ($E \sim nr/2$) lie inside peripheral cliques, allowing activity to multiply rapidly in the center while almost all gates relax the periphery.

Because at time $\sim nL/(4v)$ a random schedule still misses a diverging set $J$ of sites (with $|J| \le n^{1/2-\nu}$ whp), we first condition on $J$ and analyze the covering-conditioned uniform schedule on $H = G \setminus J$ by coupling it to independent uniform proposals with rare exceptional substitutions ($O(n^{-1/2-\nu})$ expected substitutions per vertex). In $O(n L^{4/5})$ initial gates, the support reaches the center, grows to $\Omega(\beta k)$ via supermartingale escape bounds, and broadcasts at least $n/L^2$ occupied sites to every central block and peripheral clique. In $O(n(\log L)^2)$ further gates, all clique averages approach their equilibrium densities ($s = 1 - 1/Q$ for supports, $1/q$ for signs).

Next, we partition each central block and peripheral clique by initial values into symmetry classes of sizes $m_i$ and couple $X$ to a stationary comparison chain $Y$ by realigning labels within each class before each shared proposal. Using the weighted quadratic discrepancy $V = \sum_i D_i^2/\max(m_i, n^\kappa)$ and $R = (V + n^{-\kappa/2})^{1/2}$, the linear drift contracts at rate $(v - O_q(\delta))d_*/E'$, driving $R$ to $O(n^{-\gamma})$ in $\ceil{(1+\xi)nL/(4v)}$ gates. An additional $\ceil{\xi nL/(4v)}$ gates clear all small classes ($m_i < n^\kappa$), and $M = \lfloor n/L\rfloor$ final draws supply $\Omega(j/L^2)$ isolated agreeing pairs per large class (plus spanning-tree pairs for sign parity), whose binomial smoothing drives conditional total variation to $o(1)$ uniformly in $J$.

Finally, hiding the untouched set $J$ from the distinguisher reduces the ensemble to $I_J \otimes U_{J^c}$. Because independent copies $J, J'$ obey $\EE Q^{a|J\cap J'|} - 1 = o(1)$, replacing up to six restricted Weyl operators on $J^c$ by full Weyl operators in the two-copy Choi matrix changes any adaptive two-query output by $o(1)$ in trace norm, completing the proof for both same-type and mixed words. The complete proof is given in Appendix~\ref{app:proof-th:split}.
\end{proof}

\subsection{Changing the order on a star}
The number of gates can also change substantially when we keep the graph fixed. On a star the first unsuccessful update with a new leaf can halt the spread for the rest of the sweep. Under independent sampling, an old leaf can reactivate the center (Fig.~\ref{fig:randomness}).

\begin{theorem}[Cycling through a star and sampling its edges independently]\label{th:star-sep}
Let $G = S_n$ be the star graph on $n \ge 3$ qudits of local dimension $q \ge 2$, with central hub $c$ and $m := n - 1 \ge 2$ leaves $\{1,\dots,m\}$.
Let $S^{(R)}$ denote $R \ge 1$ repetitions of the fixed cyclic sweep $((c,1),(c,2),\dots,(c,m))$ (total gate count $Rm$).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Fast lightcone and weak $2$-design.} $S_n$ has diameter $2$, full causal connectivity holds by $R = 2$ sweeps, and $S^{(R)}$ forms a weak relative-error $\eps$-approximate $2$-design once $R \ge \frac{2}{\ln((q+1)^2/(4q))}\ln(n/\eps) = O_q(\log(n/\eps))$.
\item \emph{Linear-sweep barrier for fixed sweeps.} For every $R \ge 1$, the strong two-query error obeys
\begin{equation}
 \operatorname{Err}_2\big(S^{(R)}\big) \;>\; 1 - q^{-2} - \frac{R\,q^2}{n-2},
 \label{eq:star_fixed}
\end{equation}
so achieving $\operatorname{Err}_2(S^{(R)}) \le \eps < 1 - q^{-2}$ requires $R > \frac{(1-q^{-2}-\eps)(n-2)}{q^2} = \Omega_q(n)$ sweeps ($\Omega_q(n^2)$ gates).
\item \emph{Logarithmic effective sweeps for random edges.} On the same graph $S_n$, $T$ i.i.d.\ uniformly random-edge gates achieve $\operatorname{Err}_2 \le \eps$ ($0 < \eps \le 1$) whenever
\begin{equation}
 T \;\ge\; 2A_q(n-1)(1+\ln n) + 2(n-1)\left(\frac{q+1}{q-1}\right)^2\ln\frac{35n}{\eps} \;=\; O_q\big(n\log(n/\eps)\big),
 \label{eq:star_rand}
\end{equation}
which corresponds to only $T/m = O_q(\log(n/\eps))$ effective sweeps.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:star-sep}]
We first verify the causal lightcone and weak relative-error $2$-design speed~(1).
Every pair of leaves $(i, j)$ is joined by $(i, c), (c, j)$, so $\mathrm{diam}(S_n) = 2$; sweep~$1$ propagates causality from leaf $i$ to $c$ and sweep~$2$ from $c$ to every leaf $j$, giving full causal connectivity at $R = 2$.

For the weak relative-error $2$-design bound, let $\Phi$ be the two-copy channel of $S^{(R)}$ (which contains $R$ disjoint connected spanning windows) and recall from Appendix~\ref{app:rand-profile} (Step~4 of Theorem~\ref{th:rand-profile}) that $\Phi(X) = \sum_{x, y} \Tr(\Pi_x X) P_{S^{(R)}}(x, y)\frac{\Pi_y}{\Tr(\Pi_y)}$ and $\Phi_{\mu_H}(X) = \sum_{x, y} \Tr(\Pi_x X)\pi_{\chi(x)}(y)\frac{\Pi_y}{\Tr(\Pi_y)}$.
Because each $\Pi_y/\Tr(\Pi_y) \otimes \Pi_x \ge 0$, completely positive order $(1-\delta)\Phi_{\mu_H} \preceq_{\mathrm{CP}} \Phi \preceq_{\mathrm{CP}} (1-\delta)^{-1}\Phi_{\mu_H}$ follows once $(1-\delta)\pi_{\chi(\sigma)}(\tau) \le P_{S^{(R)}}(\sigma, \tau) \le (1-\delta)^{-1}\pi_{\chi(\sigma)}(\tau)$ for all $\sigma, \tau \in \{\pm 1\}^n$ with $\chi(\sigma) = \chi(\tau) =: s$.
Fix $\tau$ and run the reversed gate sequence $(f_1, \dots, f_{Rm})$ on the clustered configurations $\mathcal C_n(s)$ of Lemma~\ref{lem:app-red-rel} (starting at $X_0 = ((\{1\},\tau_1), \dots, (\{n\}, \tau_n))$ with weights $1-\eta, \frac{\eta}{2}, \frac{\eta}{2}$ at crossing edges).
For any initial probability law $\nu_0$ on $\{\pm 1\}^n$, the space-time harmonic function $H_t(X) := \sum_{\sigma'}(\nu_0 P_{e_1\cdots e_{Rm-t}})(\sigma') g_X(\sigma')$ obeys $H_0(X_0) = 2^n(\nu_0 P_{S^{(R)}})(\tau)$ and $H_t(X) = \sum_{X'}\prob_t(X\to X') H_{t+1}(X')$ by \eqref{eq:app-onegate-red}, while the pointwise domination $g_{X^{i\to l}}, g_{X^{j\to k}} \le 2 g_{X^\vee}$ gives tilted merge probability $\widetilde{\prob}_t(X\to X^\vee) = (1-\eta)H_{t+1}(X^\vee)/H_t(X) \ge \frac{1-\eta}{1+\eta} = 1 - \theta_q$, where $\theta_q := \frac{4q}{(q+1)^2} \in (0, 1)$.
Let $\varpi(X)$ be the partition of $[n]$ into nonempty clusters ($|\varpi(X)| = c(X)$) and $\varpi \vee U$ the coarsening by edges $U$.
Induction on block length gives, on any block $U$ of gates, $\widetilde{\EE}[|\varpi(\widetilde X_b)| - 1 \mid \widetilde X_a = X] \le \theta_q(|\varpi(X)| - 1) + (1-\theta_q)(|\varpi(X)\vee U| - 1)$ (after a merge $|\varpi|$ drops by $1$ and $|\varpi\vee U|$ is unchanged; after a move $|\varpi|$ does not increase and $|\varpi\vee U|$ rises by at most $1$).
Since the first gate deterministically drops $c(X)$ from $n$ to $n-1$ and each of the $R$ sweeps is a connected spanning graph ($\varpi \vee B = \{[n]\}$), iterating across all $R$ sweeps yields $\widetilde{\EE}[c(\widetilde X_{Rm}) - 1] \le (n-2)\theta_q^R =: \delta$.
Whenever $c(X) = 1$ and $\chi(\sigma') = s$, we have $g_X(\sigma') = \frac{\pi_s(\tau)}{\pi(\tau)} W(X)$.
Taking $\nu_0 = \pi_s$ (so $H_0(X_0) = 2^n \pi_s(\tau)$ and $H_{Rm}(X) = \frac{\pi_s(\tau)}{\pi(\tau)} W(X)$ on $c = 1$) gives $\EE[\frac{\pi_s(\tau)}{\pi(\tau)} W(X_{Rm})\one[c(X_{Rm})=1]] \ge (1-\delta) 2^n \pi_s(\tau)$, hence at $\nu_0 = \delta_\sigma$:
\[
 2^n P_{S^{(R)}}(\sigma, \tau) = \EE[g_{X_{Rm}}(\sigma)] \ge \EE\big[g_{X_{Rm}}(\sigma)\one[c(X_{Rm})=1]\big] = \frac{\pi_s(\tau)}{\pi(\tau)}\EE[W(X_{Rm})\one[c=1]] \ge (1-\delta) 2^n \pi_s(\tau).
\]
Conversely, applying Markov's inequality at $\nu_0 = \delta_\sigma$ gives $(1-\delta) 2^n P_{S^{(R)}}(\sigma, \tau) \le \EE[g_{X_{Rm}}(\sigma)\one[c=1]] = \frac{\pi_s(\tau)}{\pi(\tau)}\EE[W(X_{Rm})\one[c=1]] \le \frac{\pi_s(\tau)}{\pi(\tau)} W(X_0) = 2^n \pi_s(\tau)$.
Thus $(1-\delta)\Phi_{\mu_H} \preceq_{\mathrm{CP}} \Phi \preceq_{\mathrm{CP}} (1-\delta)^{-1}\Phi_{\mu_H}$; taking $\delta \le \eps/2$ ($R \ge \frac{2}{\ln((q+1)^2/(4q))}(\ln n + \ln(1/\eps))$) yields $(1-\eps)\Phi_{\mu_H} \preceq_{\mathrm{CP}} \Phi \preceq_{\mathrm{CP}} (1+\eps)\Phi_{\mu_H}$.

Next, we prove the linear-sweep lower bound~(2) for strong $2$-designs under $S^{(R)}$.
Apply Lemma~\ref{lem:app-pair-test} (Appendix~\ref{app:erosion-rand}) to the deterministic schedule $S^{(R)}$ with $y = 1$ and $x = m = n - 1$:
\[
 \operatorname{Err}_2(S^{(R)}) \;>\; 1 - q^{-2} - \Pr\big[m \in D_{Rm}^{(1)}\big],
\]
where $(D_t)_{t=0}^{Rm}$ is the biased voter chain started at $D_0 = \{1\}$ and run in firing order through $S^{(R)}$.
For $0 \le r \le R$, let $\mathcal F_r$ be the $\sigma$-algebra of the first $r$ sweeps and define the active-leaf frontier $M_r := \max(\{0\} \cup (D_{rm} \cap \{1, \dots, m\}))$, so $M_0 = 1$.
Condition on $D_{(r-1)m}$ with $k := M_{r-1}$ and consider the advance $\Delta_r := M_r - M_{r-1}$ during sweep~$r$. If $k = m$, then $\Delta_r \le 0$. If $k < m$, then after the first $k$ gates $(c,1), \dots, (c,k)$ finish, every leaf $j \in \{k+1, \dots, m\}$ is still inactive. Let $H_r := \one[c \in D_{(r-1)m + k}]$. If $H_r = 0$, every subsequent gate $(c, k+1), \dots, (c, m)$ sees two inactive endpoints and leaves $D$ unchanged, so $\Delta_r \le 0$. If $H_r = 1$, gate $(c, k+1)$ is discordant: it activates $k+1$ and keeps $c$ active with probability $p$, or deactivates both $c$ and $k+1$ with probability $1 - p$ (after which every remaining gate $(c, j)$ sees two inactive endpoints). Inductively, $\{\Delta_r \ge \ell\}$ occurs if and only if $H_r = 1$, $k + \ell \le m$, and all $\ell$ consecutive gates $(c, k+1), \dots, (c, k+\ell)$ choose expansion. Hence $\Pr[\Delta_r \ge \ell \mid \mathcal F_{r-1}] \le p^\ell$ for every integer $\ell \ge 1$, giving $\EE[\max(\Delta_r, 0) \mid \mathcal F_{r-1}] \le \sum_{\ell=1}^\infty p^\ell = \frac{p}{1-p} = q^2$.
Defining $\widetilde M_0 := 1$ and $\widetilde M_r := \widetilde M_{r-1} + \max(\Delta_r, 0)$ gives $M_R \le \widetilde M_R$ almost surely and $\EE[\widetilde M_R - 1] \le R q^2$.
By Markov's inequality,
\[
 \Pr\big[m \in D_{Rm}^{(1)}\big] \;\le\; \Pr[M_R \ge m] \;\le\; \Pr[\widetilde M_R - 1 \ge m - 1] \;\le\; \frac{R q^2}{m - 1} = \frac{R q^2}{n - 2},
\]
yielding $\operatorname{Err}_2(S^{(R)}) > 1 - q^{-2} - \frac{R q^2}{n - 2}$.

Finally, the gate count under i.i.d.\ random edges~(3) is Proposition~\ref{prop:app-profile-examples}(i): $S_n$ has $\phi(s) = \frac{\min(s, n-s)}{n-1}$, $\phi_{\min} = \frac{1}{n-1}$, and $S \le 2(n-1)(1+\ln n)$, so Theorem~\ref{th:rand-profile} yields $\operatorname{Err}_2 \le \eps$ in $T \ge 2 A_q(n-1)(1+\ln n) + 2(n-1)\big(\frac{q+1}{q-1}\big)^2\ln\frac{35n}{\eps} = O_q(n\log(n/\eps))$ gates, i.e.\ $O_q(\log(n/\eps))$ effective sweeps.
\end{proof}

\subsection{What if the sampled schedule is revealed?}
Let $G_m = (V_m, \mathcal E_m)$ ($m \ge 4$) be the graph on $n = 2m$ vertices $V_m = C \sqcup L$ consisting of a complete graph $K_m$ on core $C = \{1,\dots,m\}$ together with one pendant leaf $\ell_i$ attached to each core vertex $i \in C$ ($E = \abs{\mathcal E_m} = \frac{m(m+1)}{2}$).
To eliminate trivial single-site non-twirling on untouched leaves, we prepend a depth-$1$ layer $U_0 = \bigotimes_{v\in V_m} u_v$ of independent $\mathrm{Haar}(\U(q))$ gates before applying $T$ i.i.d.\ uniformly random-edge $\mathrm{Haar}(\U(q^2))$ gates, writing $\eps_{\rm quench}(\nu_T; U_0)$ and $\eps_{\rm ann}(\nu_T; U_0)$ for the resulting quenched and annealed strong two-query errors.

\begin{theorem}[Sharp quenched-vs.-annealed strong $2$-design cutoff on $G_m$]\label{th:quenched-annealed}
Fix $q \ge 2$ and set $c_{\rm ann}^*(q) := \frac{1}{2p} = \frac{q^2+1}{2q^2} \in (\frac{1}{2}, \frac{5}{8}]$.
Consider the single-site-initialized i.i.d.\ uniform random-edge circuit on $G_m$ of gate count $T = \lfloor c\, E \ln m \rfloor$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Exact classical reduction.} For every $T \ge 0$ and every schedule $S \in \mathcal E_m^T$ (covering or not), $\operatorname{Err}_2(S; U_0)$ equals the maximum of the Pauli support-chain and sign-chain total variation distances along $S$ and $S^{\rm rev}$, and $\eps_{\rm ann}(\nu_T; U_0)$ equals the maximum of the averaged-kernel support-chain and sign-chain distances.
\item \emph{Quenched failure below $c = 1$.} For every fixed $c \in (0, 1)$,
\begin{equation}
 \Pr_{S\sim\nu_T}\!\left[\operatorname{Err}_2(S; U_0) \ge 1 - \frac{q^2-1}{q^{4m}-1}\right] \xrightarrow{m\to\infty} 1,
 \qquad \lim_{m\to\infty} \eps_{\rm quench}(\nu_T; U_0) = 1.
 \label{eq:gm_quench}
\end{equation}
\item \emph{Annealed failure below $c_{\rm ann}^*(q)$.} For every fixed $c \in \big(0, \frac{q^2+1}{2q^2}\big)$,
\begin{equation}
 \lim_{m\to\infty} \eps_{\rm ann,mix}(\nu_T; U_0) = \lim_{m\to\infty} \eps_{\rm ann,same}(\nu_T; U_0) = \lim_{m\to\infty} \eps_{\rm ann}(\nu_T; U_0) = 1.
 \label{eq:gm_ann_fail}
\end{equation}
\item \emph{Annealed mixing above $c_{\rm ann}^*(q)$.} For every fixed $c > \frac{q^2+1}{2q^2}$,
\begin{equation}
 \lim_{m\to\infty} \eps_{\rm ann}(\nu_T; U_0) = 0.
 \label{eq:gm_ann_mix}
\end{equation}
\end{enumerate}
Consequently, throughout the open interval $c \in \big(\frac{q^2+1}{2q^2}, 1\big)$ of width $\frac{q^2-1}{2q^2} \in [\frac{3}{8}, \frac{1}{2})$, the random-edge ensemble on $G_m$ exhibits a sharp quenched-versus-annealed strong $2$-design separation: $\eps_{\rm ann}(\nu_T; U_0) \to 0$ while $\eps_{\rm quench}(\nu_T; U_0) \to 1$.
\end{theorem}

\begin{proof}[Proof sketch]
For~(i), the initial single-site twirl $U_0$ enforces diagonal Weyl and sign-projector forms even on non-covering schedules.
For~(ii), at $T = \lfloor c E \ln m\rfloor$ with $c < 1$, a second-moment coupon-collector bound shows that with probability tending to $1$ some pendant leaf edge $\{i,\ell_i\}$ never fires; a test tailored to $S$ queries $\{\ell_i\}$ and sees zero spreading, forcing error $1 - O(q^{-4m})$.
For~(iii) and~(iv), because $G_m$ is symmetric under permutations of $(i, \ell_i)$ within each of the four initial pair classes, exact orbit sufficiency reduces both averaged chains to $16$-entry pair-count histograms.
Each pendant leaf retains its initial state with effective probability $\sim m^{-pc}$ (combining never firing with firing and immediately eroding back out of the core), leaving $\sim m^{1-pc}$ anomalous leaves in expectation.
Below $c_{\rm ann}^*(q) = \frac{1}{2p}$, we have $m^{1-pc} \gg \sqrt{m}$, so the active-leaf count (for mixed queries) and sign-pair count (for same-type queries) deviate by far more than their stationary $\Theta(\sqrt{m})$ fluctuations, driving $\eps_{\rm ann} \to 1$.
Above $c_{\rm ann}^*(q)$, $m^{1-pc} = o(\sqrt{m})$, and a self-contained Binomial shift bound (with parity conditioning for the sign chain) shows that the anomalous-leaf shift disappears inside the stationary $\sqrt{m}$ noise, driving $\eps_{\rm ann} \to 0$.
The detailed histogram estimates are given in Appendix~\ref{app:star-quenched}.
\end{proof}

\begin{figure}[t]
\centering
\definecolor{figNavy}{HTML}{1B3A5C}
\definecolor{figTeal}{HTML}{1F6E7A}
\definecolor{figCoral}{HTML}{B83B3B}
\definecolor{figAmber}{HTML}{C67D1E}
\definecolor{figSlate}{HTML}{475569}
\definecolor{figBorder}{HTML}{CBD5E1}
\definecolor{figSoftNavy}{HTML}{EEF4F9}
\definecolor{figSoftTeal}{HTML}{E8F5F3}
\definecolor{figSoftCoral}{HTML}{FCEEEE}
\definecolor{figSoftAmber}{HTML}{FFF6E5}
\definecolor{figSoftGray}{HTML}{F8FAFC}
\begin{tikzpicture}[
  >=Stealth,
  font=\sffamily,
  bit1/.style={circle, draw=figNavy, fill=figNavy, inner sep=0pt, minimum size=5.8pt},
  bit1t/.style={circle, draw=figTeal, fill=figTeal, inner sep=0pt, minimum size=5.8pt},
  bit0/.style={circle, draw=figSlate, fill=white, line width=0.8pt, inner sep=0pt, minimum size=5.8pt}
]

\node[anchor=west, font=\sffamily\bfseries\small, text=figNavy]
  at (0, 7.65) {(a) Star graph $S_n$ \normalfont\footnotesize\color{figSlate}(Theorem~\ref{th:star-sep})};

\draw[draw=figCoral!55, fill=figSoftGray!80, rounded corners=6pt, line width=0.8pt]
  (0, 4.02) rectangle (6.88, 7.36);
\node[anchor=west, font=\sffamily\bfseries\footnotesize, text=figCoral]
  at (0.22, 7.08) {Fixed cyclic sweep $(c,1),\dots,(c,m)$};

\coordinate (sc1) at (1.76, 5.56);
\foreach \ang in {125, 80, 35, -10, -55, -105, -155, 168} {
  \coordinate (L\ang) at ($(sc1)+(\ang:0.98cm)$);
}

\foreach \ang in {125, 80, 35} {
  \draw[draw=figNavy, line width=1.0pt] (sc1) -- (L\ang);
  \node[bit1] at (L\ang) {};
}
\draw[draw=figCoral, line width=1.3pt] (sc1) -- (L-10);
\node[bit0, draw=figCoral] at (L-10) {};
\foreach \ang in {-55, -105, -155, 168} {
  \draw[draw=figSlate!60, dashed, line width=0.8pt] (sc1) -- (L\ang);
  \node[bit0] at (L\ang) {};
}
\node[bit0, draw=figCoral, minimum size=8.8pt, line width=1.1pt] at (sc1) {};
\node[font=\scriptsize\bfseries, text=figCoral] at (sc1) {$\times$};
\node[font=\tiny\bfseries, text=figCoral, fill=figSoftGray!80, inner sep=0.8pt]
  at ($(sc1)+(-0.24, -0.22)$) {$c$};

\node[font=\tiny\bfseries, text=figNavy]  at ($(sc1)+(125:1.22cm)$) {$1$};
\node[font=\tiny\bfseries, text=figNavy]  at ($(sc1)+(80:1.22cm)$)  {$2$};
\node[font=\tiny\bfseries, text=figNavy]  at ($(sc1)+(35:1.24cm)$)  {$k$};
\node[font=\tiny\bfseries, text=figCoral] at ($(sc1)+(-10:1.30cm)$) {$k{+}1$};
\node[font=\tiny, text=figSlate]          at ($(sc1)+(-55:1.26cm)$) {$k{+}2$};
\node[font=\tiny, text=figSlate]          at ($(sc1)+(-130:1.12cm)$) {$\ddots$};
\node[font=\tiny, text=figSlate]          at ($(sc1)+(168:1.22cm)$) {$m$};

\draw[draw=figSlate!75, line width=0.75pt, ->] ($(sc1)+(145:1.34cm)$) arc[start angle=145, end angle=52, radius=1.34cm];

\node[anchor=north west, text width=3.18cm, align=left, font=\scriptsize, text=figNavy]
  at (3.44, 6.72) {\raggedright
  {\bfseries\color{figCoral} Hub erodes at $k{+}1$:}\\
  $c \to \texttt{0}$, leaving edges $(c,k{+}2),\dots,(c,m)$ stuck at \texttt{00} for the rest of the sweep.
};
\node[anchor=west, draw=figCoral!60, fill=figSoftCoral, rounded corners=3pt,
      inner xsep=5pt, inner ysep=2.5pt, font=\scriptsize\bfseries, text=figCoral!90!black]
  at (3.44, 4.46) {Requires $\Omega_q(n)$ sweeps};

\draw[draw=figTeal!55, fill=figSoftGray!80, rounded corners=6pt, line width=0.8pt]
  (0, 0.25) rectangle (6.88, 3.74);
\node[anchor=west, font=\sffamily\bfseries\footnotesize, text=figTeal]
  at (0.22, 3.46) {i.i.d.\ random edges};

\coordinate (sc2) at (1.76, 1.88);
\foreach \ang in {125, 80, 35, -10, -55, -105, -155, 168} {
  \coordinate (R\ang) at ($(sc2)+(\ang:0.98cm)$);
}
\foreach \ang in {125, 35, -55, -155} {
  \draw[draw=figTeal, line width=1.0pt] (sc2) -- (R\ang);
  \node[bit1t] at (R\ang) {};
}
\foreach \ang in {80, -10, -105, 168} {
  \draw[draw=figSlate!70, line width=0.8pt] (sc2) -- (R\ang);
  \node[bit0] at (R\ang) {};
}
\draw[draw=figTeal, line width=1.0pt, ->] ($(R125)+(-0.07,-0.20)$) to[bend right=25] ($(sc2)+(-0.17,0.13)$);
\draw[draw=figTeal, line width=1.0pt, ->] ($(R35)+(-0.20,-0.02)$) to[bend left=25] ($(sc2)+(0.17,0.13)$);
\draw[draw=figTeal, line width=1.0pt, ->] ($(R-55)+(-0.03,0.20)$) to[bend right=25] ($(sc2)+(0.15,-0.15)$);

\node[bit1, minimum size=8.8pt] at (sc2) {};
\node[font=\tiny\bfseries, text=white] at (sc2) {$c$};

\node[anchor=north west, text width=3.18cm, align=left, font=\scriptsize, text=figNavy]
  at (3.44, 3.06) {\raggedright
  {\bfseries\color{figTeal} Random re-activation:}\\
  Active leaves fire in random order and immediately restore hub $c \to \texttt{1}$.
};
\node[anchor=west, draw=figTeal!60, fill=figSoftTeal, rounded corners=3pt,
      inner xsep=4pt, inner ysep=2.5pt, font=\scriptsize\bfseries, text=figTeal!90!black]
  at (3.14, 0.72) {$O_q(\log(n/\eps))$ eff.\ sweeps};

\node[anchor=west, font=\sffamily\bfseries\small, text=figNavy]
  at (7.38, 7.65) {(b) Clique with pendant leaves $G_m$ \normalfont\footnotesize\color{figSlate}(Theorem~\ref{th:quenched-annealed}, $q=2$)};

\begin{axis}[
  at={(8.12cm, 1.05cm)},
  anchor=south west,
  width=7.55cm,
  height=6.25cm,
  xmin=0, xmax=1.42,
  ymin=-0.04, ymax=1.18,
  axis lines=left,
  axis line style={draw=figNavy, line width=0.85pt, -Stealth},
  xlabel={Rescaled gate count $c = T / (E \ln m)$},
  ylabel={Strong $2$-design error},
  xlabel style={font=\sffamily\footnotesize\bfseries, text=figNavy, yshift=-3pt},
  ylabel style={font=\sffamily\footnotesize\bfseries, text=figNavy, yshift=-2pt},
  xtick={0, 0.25, 0.625, 1.0, 1.25},
  xticklabels={$0$, $0.25$, $\frac{5}{8}$, $1$, $1.25$},
  ytick={0, 0.5, 1},
  yticklabels={$0$, $0.5$, $1$},
  tick label style={font=\scriptsize, text=figSlate},
  ymajorgrids=true,
  grid style={draw=figBorder!60, densely dotted},
  clip=true
]

  \fill[figSoftAmber!95] (axis cs:0.625, 0) rectangle (axis cs:1.0, 1.12);
  \draw[draw=figTeal!85, dashed, line width=0.85pt] (axis cs:0.625, 0) -- (axis cs:0.625, 1.12);
  \draw[draw=figCoral!85, dashed, line width=0.85pt] (axis cs:1.0, 0) -- (axis cs:1.0, 1.12);

  \node[font=\sffamily\tiny\bfseries, text=figAmber!85!black, align=center,
        fill=white, fill opacity=0.86, text opacity=1, rounded corners=2.5pt,
        draw=figAmber!60, inner xsep=3pt, inner ysep=2.2pt]
    at (axis cs:0.8125, 0.56) {Quenched--\\annealed\\separation\\[1.5pt]
      $\eps_{\mathrm{ann}}\!\to 0$\\$\eps_{\mathrm{quench}}\!\to 1$};

  \addplot[draw=figTeal, line width=1.8pt, domain=0:1.38, samples=160]
    {1 / (1 + exp(48*(x - 0.625)))};

  \addplot[draw=figCoral, line width=1.8pt, domain=0:0.999, samples=2] {1};

  \node[font=\sffamily\scriptsize\bfseries, text=figTeal, anchor=west]
    at (axis cs:0.675, 0.14) {$\eps_{\mathrm{ann}}$};
  \node[font=\sffamily\scriptsize\bfseries, text=figCoral, anchor=west]
    at (axis cs:1.045, 0.86) {$\eps_{\mathrm{quench}}$};

  \node[font=\tiny\bfseries, text=figTeal, anchor=south east]
    at (axis cs:0.62, 1.03) {$c_{\mathrm{ann}}^*(2)=\tfrac{5}{8}$};
  \node[font=\tiny\bfseries, text=figCoral, anchor=south west]
    at (axis cs:1.01, 1.03) {$c=1$};

  \draw[draw=figBorder, fill=white, rounded corners=4pt, line width=0.65pt]
    (axis cs:0.04, 0.08) rectangle (axis cs:0.56, 0.90);
  \node[font=\sffamily\tiny\bfseries, text=figNavy, anchor=north, align=center]
    at (axis cs:0.30, 0.88) {Graph $G_m$\\[-1.5pt]\normalfont $K_m$ + leaves $\ell_i$};
  \coordinate (insetcenter) at (axis cs:0.30, 0.37);

\end{axis}

\begin{scope}[shift={(insetcenter)}]
  \foreach \k in {0,1,2,3,4} {
    \pgfmathsetmacro{\ang}{90 + 72*\k}
    \coordinate (K\k) at (\ang:0.36cm);
    \coordinate (P\k) at (\ang:0.75cm);
  }
  \foreach \i in {0,1,2,3,4} {
    \foreach \j in {\i,...,4} {
      \ifnum\i<\j
        \draw[draw=figNavy!55, line width=0.6pt] (K\i) -- (K\j);
      \fi
    }
  }
  \foreach \k in {0,1,2,3,4} {
    \draw[draw=figCoral!80, line width=0.75pt] (K\k) -- (P\k);
  }
  \foreach \k in {0,1,2,3,4} {
    \node[bit1, minimum size=4.2pt] at (K\k) {};
    \node[bit0, minimum size=4.2pt] at (P\k) {};
  }
  \node[font=\tiny\bfseries, text=figNavy, fill=white, fill opacity=0.88, text opacity=1, inner sep=0.6pt]
    at (0, 0) {$K_m$};
  \node[font=\tiny\bfseries, text=figCoral] at (18:0.93cm) {$\ell_i$};
\end{scope}

\end{tikzpicture}
\caption{\textbf{Architectural randomness: fixed sweeps versus random edges and the quenched--annealed cutoff.}
(a)~\emph{Star graph $S_n$ (Theorem~\ref{th:star-sep}).} Under a fixed cyclic sweep (top), once the hub $c$ erodes to \texttt{0} at step $k{+}1$, all remaining leaves $k{+}2,\dots,m$ encounter \texttt{00} for the rest of the sweep, forcing $\Omega_q(n)$ sweeps. Under i.i.d.\ random edges (bottom), already-active leaves fire in random order and immediately re-activate $c$, mixing in $O_q(\log(n/\eps))$ effective sweeps.
(b)~\emph{Clique with pendant leaves $G_m$ (Theorem~\ref{th:quenched-annealed}, qubits $q=2$).} Schematic strong $2$-design error versus rescaled gate count $c = T/(E\ln m)$. The annealed error $\eps_{\mathrm{ann}}$ drops sharply at $c_{\mathrm{ann}}^*(2) = (q^2+1)/(2q^2) = 5/8$, whereas the quenched error $\eps_{\mathrm{quench}}$ stays near $1$ until $c = 1$, creating a macroscopic quenched--annealed separation across $c \in (5/8, 1)$ (shaded). The red curve ends at the boundary of the proved failure range. The inset shows $G_m$ (clique core $K_m$ with one pendant leaf $\ell_i$ per vertex).}
\label{fig:randomness}
\end{figure}

\subsection{Designed matching schedules and all-to-all matchings}\label{sec:designed}

The tree barriers of Theorems~\ref{th:barrier} and~\ref{th:dary-rand} show that neither fixed periodic sweeps nor uniform random edges can achieve diameter-depth strong designs on high-branching trees.
We now allow the schedule to repeat local updates before proceeding to neighboring regions. This restores diameter depth on every bounded-degree graph.

\begin{theorem}[Designed matching schedules and all-to-all matchings]\label{th:other}Fix $k\ge2$ and $0<\eps<1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Designed schedules on arbitrary bounded-degree graphs.} On every connected bounded-degree graph $G=(V,\mathcal E)$ of diameter $D$ and maximum degree $\Delta$, with no restriction relating $q$ and $\Delta$, there exists a predetermined matching schedule of physical depth
\begin{equation}
 C_{q,\Delta}\,\big[D + k\log(2nk/\eps)\big]
 \label{eq:designed}
\end{equation}
achieving coherently controlled strong $k$-design error $s_k \le \eps$.
Only the original sites and independent two-site $\mathrm{Haar}(\U(q^2))$ gates are used; the schedule may depend on $G, k, \eps$.
This yields depth $O_{q,\Delta,h}(kL)$ on expanders, $O_{q,\Delta}(H + kL)$ on every bounded-degree tree of height $H$ (overcoming Theorem~\ref{th:barrier}), and $O_q(kL)$ on the complete graph $K_n$ by routing along a balanced binary spanning tree.
\item \emph{All-to-all fresh uniform matchings.} On the complete graph $K_n$, choose an independent uniform maximum matching at each physical layer (leaving one uniformly random site idle when $n$ is odd) and apply independent $\mathrm{Haar}(\U(q^2))$ gates on its edges. Then
\begin{equation}
 T_k(\eps) \;\le\; C_q\, k\log(2k)\log(2nk/\eps).
 \label{eq:randomstrong}
\end{equation}
In particular, both all-to-all constructions achieve physical depth $\Theta(\log n)$ at fixed order $k$ and fixed $0 < \eps < 1$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For~(i), we cover $G$ by overlapping connected tiles of bounded size and schedule repeated local sweeps inside each tile before advancing to neighboring tiles (Section~\ref{sec:tiles}).
Because a tile locally thermalizes its internal biased voter before exposing its boundary to adjacent tiles, quiet neighboring branches cannot erode the front; moreover, gluing overlapping local Haar blocks directly removes the $\log(2k)$ factor from the order-dependent term (Appendix~\ref{sec:blocksched}).
For~(ii), fresh uniform maximum matchings on $K_n$ generate a two-copy seed in $O_q(\log(n/z))$ layers (Lemma~\ref{lem:iidseed}, Section~\ref{sec:base}); exposing the last one or two gates of a matching layer drives relative-entropy decay in $O_q(k L_k L)$ layers, which lifts to~\eqref{eq:randomstrong} via Theorem~\ref{th:cascade}(iii) (Appendix~\ref{sec:iid}).
\end{proof}

A sweep through all edges of $K_n$ requires at least $n-1$ layers. A fresh matching can already use the full set of possible partners in a single layer, without having to visit each of them.

\subsection{Optimal depths at fixed order}\label{sec:sharp}

We collect the accuracy dependence in physical layers. Write $T^{\rm w}_k(\eps)$ for the least depth achieving relative CP error $\eps$, and $T_k^{\min}(G,\eps)$ for the least strong depth over predetermined matching schedules on $G$. A sweep uses a bounded number of layers throughout this subsection.

\begin{corollary}[Depth as a function of size and accuracy]\label{cor:sharp}
Let $n\ge3$ and fix $q,k\ge2$. For $0<\eps<1$,
\begin{equation}
 T^{\rm w}_k(\eps)=\Theta(\log(n/\eps))
 \label{eq:weaksharp}
\end{equation}
for every fixed periodic sweep on a connected bounded-degree graph and for independent uniform maximum matchings on $K_n$. In the latter ensemble the pairs are hidden and all estimates average over both the matchings and the gates.
For $0<\eps\le1/2$,
\begin{align}
 T_k^{\min}(G,\eps)&=\Theta_{q,k,\Delta}\big(D+\log(1/\eps)\big)
 &&\text{for every connected bounded-degree graph},\label{eq:diamsharp}\\
 T_k(\eps)&=\Theta(\log(n/\eps))
 &&\text{for expander sweeps or fresh matchings on $K_n$}.
 \label{eq:matchsharp}
\end{align}
The constants for sweeps may depend on the degree and color bounds, and for expanders on the expansion bound. For fixed $0<\eps<1$ the strong depths in~\eqref{eq:diamsharp} and~\eqref{eq:matchsharp} are respectively $\Theta(D)$ and $\Theta(\log n)$.
\end{corollary}

\begin{proof}
The weak upper bounds follow from Theorems~\ref{th:main} and~\ref{th:weakmatch}.
For the matching ensemble, three fresh layers form a multigraph whose number of components has uniformly bounded exponential moments (Lemma~\ref{lem:colors}).
Appendix~\ref{sec:weakmatch} uses this to control the average of the three-layer channel before taking powers. This gives a relative bound even for outcomes of exponentially small probability.
For the lower bound we measure all single-site swaps on two copies of $U\ket{0^n}$.
The test uses the same decision rule for every schedule. Equations~\eqref{eq:weaklog} and~\eqref{eq:purprecision} of Lemma~\ref{lem:swaplower} yield $\Omega_q(\log n)$ and $\Omega_q(\log(1/\eps))$, respectively. Their maximum is at least half their sum.

Theorem~\ref{th:other}(i) and $\log n=O_\Delta(D)$ give the upper bound in~\eqref{eq:diamsharp}. The diametral path test applies to every admissible schedule. Combining it with~\eqref{eq:purprecision} gives the lower bound even after minimizing over schedules.
For expanders use Theorem~\ref{th:result}, Corollary~\ref{cor:graphs} and $D=\Theta(\log n)$.
For fresh matchings use Theorem~\ref{th:other}(ii), the support-size test in Section~\ref{sec:main}, and~\eqref{eq:purprecision}.
The exclusion of $n=2$ is essential for the accuracy term, since one two-site Haar gate is exact.
\end{proof}

\subsection{A choice of schedule at arbitrary bounded degree}\label{sec:tiles}

\begin{prop}[Two-copy mixing with a predetermined schedule]\label{prop:tiles}
On every connected graph of maximum degree at most $\Delta$, for every
fixed $q\ge2$ and $0<z\le1$, there is a predetermined matching
schedule of depth $O_{q,\Delta}(D+\log(n/z))$ with $b\le z$.
The same estimate holds in reverse order. All gates are independent
two-site Haar draws on graph edges.
\end{prop}

\begin{proof}
We group vertices into connected tiles. Repeated sweeps on a pair of adjacent tiles make the probability of losing a full tile exponentially small in its size, while the number of neighboring tiles grows at most linearly.

\emph{The schedule.}
Choose an integer $r\ge2$ depending only on $q,\Delta$ such that
\[
 d=\Delta(\Delta+1)r,\qquad \delta=Q^{-r},\qquad
 p_0=1-2\delta,\qquad d-1\le p_0/(1-p_0).
\]
For $n\ge r$, partition a rooted spanning tree into connected tiles of sizes between $r$ and $(\Delta+1)r$. Process vertices from the leaves upwards, joining each vertex to the unassigned remainders of its children. Output the resulting set as a tile when it reaches size at least $r$. Its size is then at most $1+\Delta(r-1)$. Attach any remainder at the root to an adjacent tile. Contract the tiles in $G$ and remove loops and duplicate edges. The resulting graph $H$ has maximum degree at most $d$ and diameter at most $D$.

Fix an ordered proper edge coloring of $H$ with at most $2d-1$ colors. For each edge, take a spanning tree of the union $B$ of its two tiles. Run a fixed number of sweeps on this tree, in parallel for all edges of one color, padding with idle layers as needed. One pass through the colors is a round of physical depth bounded in terms of $q,\Delta$ alone.

\emph{The local update.}
Read the gates on $B$ backwards, starting with a nonempty set $S\subseteq B$. At each crossing the number $i$ of ancestors in $B$ increases by one with probability $p=Q/(Q+1)$, and decreases by one otherwise. Thus $Q^{-i}$ is a bounded martingale. Each sweep before absorption contains a crossing by connectivity. With probability at least $p^{|B|}$, the next $|B|$ crossings up to absorption all increase $i$. Hence absorption occurs almost surely, and its tail in sweeps is uniformly geometric because $|B|\le2(\Delta+1)r$. Stopping at $0$ or $|B|$ gives probability $(1-Q^{-|S|})/(1-Q^{-|B|})$ of reaching $|B|$ first. Take enough sweeps to make the probability of nonabsorption at most $\delta$. Then
\begin{equation}
 \Pr\bigl(\text{ancestors of }S\text{ fill }B\bigr)
 \ge 1-Q^{-|S|}-\delta .
 \label{eq:tilehit}
\end{equation}
This estimate holds conditionally on the previous backwards history, in either order. If $n<r$ or there is just one tile, use the same absorption estimate on a spanning tree of the whole graph. In $O_{q,\Delta}(\log(n/z))$ sweeps the failure probability is at most $z/n$, as required by Section~\ref{sec:support}.

\emph{Contraction on tiles.}
Let $A$ be the current ancestor set, and let $x(A)$ mark a tile by one precisely when all its sites belong to $A$. Apply Lemma~\ref{lem:diamdrift} to $H$ with $p_*=p_0\ge4/5$. For its potential $F$ define
\[
 \Psi(A)=\one_{\{A\ne\varnothing\}}F(x(A)).
\]
Write $A'$ for the set after two rounds. When at least one tile is full, start an auxiliary voter process at $x(A)$ and couple it so that each auxiliary one certifies a full tile. Two full tiles stay full. If the auxiliary bits disagree, at least $r$ sites in their union are present, so the conditional probability $u$ that the update fills the union is at least $p_0$ by \eqref{eq:tilehit}. On this event set both bits to one with probability $p_0/u$ using an independent coin. In every other case of a disagreement set both to zero. Equal auxiliary bits stay unchanged. These conditional transitions give exactly the process of Lemma~\ref{lem:diamdrift}. Since $F$ is nonincreasing, $\Psi(A')$ is at most the auxiliary potential, and
$\Exp[\Psi(A')\mid A]\le\rho\Psi(A)$.

If $A\ne\varnothing$ but no tile is full, then $\Psi(A)=1$. Choose a site of $A$. It is still present at the first update of its tile. That update fills the tile with probability at least $1-Q^{-1}-\delta$, and each subsequent incident update keeps it full with conditional probability at least $p_0$. Thus after two rounds it is full with probability at least $\eta=(1-Q^{-1}-\delta)p_0^{2d}>0$. On this event $F(x(A'))\le1-c$. The empty set is absorbing, so in all cases
\[
 \Exp[\Psi(A')\mid A]\le \rho_0\Psi(A),\qquad
 \rho_0=\max\{\rho,1-c\eta\}<1 .
\]
On nonempty proper sets $\Psi(A)\ge c\,a^{-D}$ by \eqref{eq:diamfloor}. After $2j$ rounds the probability of nonconsensus is therefore at most $c^{-1}a^D\rho_0^j$. Choose $j=O_{q,\Delta}(D+\log(n/z))$ to make this at most $z/n$. Each round touches every site, so the coupling and union bound of Section~\ref{sec:support} give $b\le z$. The circuit repeats the same round, and the argument applies unchanged to the reversed schedule.
\end{proof}

\subsection{Revealing fresh matchings}
The weak logarithmic bound survives disclosure of the matching list with high probability. To see this it suffices to find connected blocks of constant length.
\begin{corollary}[Weak relative designs for revealed random matchings]\label{cor:revealed-weak}
For fixed $q,k\ge2$ and fixed $0<\eps<1$, a list of $C_{q,k,\eps}\log n$ independent uniform maximum matchings, drawn once and revealed to the experimenter, gives weak relative error at most $\eps$ with probability tending to one over the list. Only the gates are resampled.
\end{corollary}
\begin{proof}
Group the layers into disjoint runs of six. For a fixed set of size $s\le n/2$, the probability of missing its cut in a single layer is at most $(s/n)^{s/2}$. For even $n$, expose the partners of vertices inside the set successively. Every required internal pairing has probability at most $s/n$. For odd $n$, add a dummy vertex and delete its incident edge. If $s$ is even, all vertices in the set must still be paired internally. If $s$ is odd, the dummy must first be paired into the set, with probability $s/n$, and the remaining $(s-1)/2$ required pairings each have probability at most $s/n$. The chance that one run is disconnected is at most
\[
 \sum_{1\le s\le n/2}\binom ns(s/n)^{3s}
 \le\sum_{1\le s\le n/2}\bigl[\mathrm e(s/n)^2\bigr]^s
 =O(1/n).
\]
Split at $\sqrt n$ and use $\mathrm e/4<1$ for the upper tail. With probability $1-o(1)$ every run is connected. Apply Theorem~\ref{th:weakall} to this fixed list.
\end{proof}

Table~\ref{tab:depths} collects the dependence on precision and on the graph when the time unit is a physical layer or a single edge update.

\begin{table}[tbp]
\caption{\label{tab:depths}Design depth in physical layers, except where sweeps or sequential gates are indicated. Put $D=\diam(G)$, $E=|\mathcal E|$, $L_k=\log(2k)$, $L=\log(2nk/\eps)$, $A=kL_kL$, $M_G=\min\{W_G,\Phi(G)\}$ and $A_q=2(q^2+1)/(q^2-2)$.
The last group gives two-sided bounds at fixed $q,k$ for $n\ge3$, with $u=\log(1/\eps)$.
All other fixed-accuracy entries take $k,q,\eps$ fixed. For bounded-degree periodic sweeps we use a bounded number of colors.}
\centering
\begingroup\scriptsize
\setlength{\tabcolsep}{3.3pt}
\renewcommand{\arraystretch}{1.19}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lllr@{}}
\toprule
\textbf{Architecture and hypotheses} & \textbf{Depth or gate bound} & \textbf{Fixed $k,q,\eps$} & \textbf{Reference}\\
\midrule
\multicolumn{4}{@{}l}{\color{sea}\bfseries Strong designs from periodic sweeps}\\[2pt]
General bounded-degree graph & $O(\chi(M_G+A))$ & $O(M_G)$ & Thm.~\ref{th:result}\\
$\Delta-1\le q^2$ or $W_G=O(D)$ & $O(\chi(D+A))$ & $\Theta(D)$ & Cor.~\ref{cor:graphs}\\
Path or cycle & $O(n+A)$ & $\Theta(n)$ & Cor.~\ref{cor:graphs}\\
Open cubic lattice, fixed $d$, all $q$ & $O(n^{1/d}+A)$ & $\Theta(n^{1/d})$ & Cor.~\ref{cor:graphs}\\
Tree of height $H$, $\Delta\le q^2+1$ & $O(H+A)$ & $\Theta(H)$ & Cor.~\ref{cor:graphs}\\
Complete $b$-ary tree, $2\le b\le q^2$ & $O(A)$ & $\Theta(\log n)$ & Cor.~\ref{cor:graphs}\\
Edge expander, uniform $h>0$ & $O(A)$ & $\Theta(\log n)$ & Cor.~\ref{cor:graphs}\\
Complete $b$-ary qubit tree, $b\ge17$ & Lower bound in~\eqref{eq:barrier} & $\ge e^{\Omega(\sqrt{\log n})}$ & Thm.~\ref{th:barrier}\\
Star, fixed cyclic sweep & $\Omega_q(n)$ sweeps & $\Omega_q(n^2)$ gates & Thm.~\ref{th:star-sep}\\
\midrule
\multicolumn{4}{@{}l}{\color{sea}\bfseries Strong designs from independent random edges, counted in sequential gates}\\[2pt]
Arbitrary connected graph, $k=2$ & $A_q S+\frac{2}{\phi_{\min}}(\frac{q+1}{q-1})^2\ln\frac{35n}{\eps}$ & $O_q(S+\phi_{\min}^{-1}\ln n)$ & Thm.~\ref{th:rand-profile}\\
Star or complete graph, $k=2$ & $O_q(n\log(n/\eps))$ & $O_q(n\log n)$ & Thm.~\ref{th:rand-profile}\\
Path, $k=2$ & $O_q(n^2+n\log(n/\eps))$ & $O(n^2)$ & Prop.~\ref{prop:app-profile-examples}\\
$d$-dimensional grid, $k=2$ & $O_{q,d}(En^{1/d}+\phi_{\min}^{-1}\ln\frac{n}{\eps})$ & $O(En^{1/d})$ & Prop.~\ref{prop:app-profile-examples}\\
Expansion $h$, $k\ge2$, strong measurable & $O_q((E/h) A)$ & $O((E/h)\log n)$ & Thm.~\ref{th:rand-expander-k}\\
Caterpillar $G_{L,d}$, $k=2$, $L\ge\ln n$, $d\ge2$ & $\Theta_q(EL\ln d)$ & $\Theta_q(EL\ln d)$ & Thm.~\ref{th:caterpillar}\\
Complete $d$-ary tree, $d\ge8q^4$, $H\ge2$ & $>\frac{E}{32q^2}2^{\sqrt{2H}}$ for fixed small $\eps$ & $\ge E e^{\Omega(\sqrt H)}$ & Cor.~\ref{th:forestlower}\\
Complete qubit tree, $b\ge43$ & $\ge n e^{\Omega_b(\sqrt H)}$ for fixed small $\eps$ & $\ge n e^{\Omega_b(\sqrt H)}$ & Thm.~\ref{th:qubit-tree-43}\\
Clique with leaves, $T=\lfloor cE\ln m\rfloor$ & Revealed $\to1$, hidden $\to0$ & $\frac{q^2+1}{2q^2}<c<1$ & Thm.~\ref{th:quenched-annealed}\\
\midrule
\multicolumn{4}{@{}l}{\color{sea}\bfseries Strong designs from chosen schedules and fresh matchings}\\[2pt]
Bounded-degree graph, designed & $O_{q,\Delta}(D+kL)$ & $\Theta(D)$ & Thm.~\ref{th:other}(i)\\
Bounded-degree tree, designed & $O_{q,\Delta}(H+kL)$ & $\Theta(H)$ & Thm.~\ref{th:other}(i)\\
Complete graph, designed & $O_q(kL)$ & $\Theta(\log n)$ & Thm.~\ref{th:other}(i)\\
Complete graph, fresh matchings & $O_q(A)$ & $\Theta(\log n)$ & Thm.~\ref{th:other}(ii)\\
\midrule
\multicolumn{4}{@{}l}{\color{sea}\bfseries Weak designs in relative CP order}\\[2pt]
Bounded-degree graph, fixed sweep & $O_q(k+\log n+u)$ sweeps & $\Theta(\log n)$ & Thm.~\ref{th:arbitrary-orders}\\
Complete graph, fresh matchings & $O_q(k+\log n+u)$ layers & $\Theta(\log n)$ & Thm.~\ref{th:fastmatch}\\
\midrule
\multicolumn{2}{@{}l}{\color{sea}\bfseries Optimal physical depth at fixed order} & \color{sea}\bfseries Accuracy range & \\[2pt]
Strong, fixed sweep as in Cor.~\ref{cor:graphs} & $\Theta(D+u)$ & $0<\eps\le1/2$ & Eq.~\eqref{eq:graphsharp}\\
Strong, bounded degree, best schedule & $\Theta(D+u)$ & $0<\eps\le1/2$ & Eq.~\eqref{eq:diamsharp}\\
Strong, expander or fresh matchings & $\Theta(\log n+u)$ & $0<\eps\le1/2$ & Eq.~\eqref{eq:matchsharp}\\
Weak, fixed sweep or fresh matchings & $\Theta(\log n+u)$ & $0<\eps<1$ & Eq.~\eqref{eq:weaksharp}\\
\bottomrule
\end{tabular*}
\endgroup
\end{table}

\section{Discussion and open questions}\label{sec:discussion}

The collision experiment measures one entry of the sign transition matrix. At order two the other forward experiments can be controlled by merging clusters of signs. Allowing an inverse adds a different test, the transport of a local operator. The star and the highly branching tree show why the causal path of a signal and the typical weight it carries can lead to different time scales. At higher order the two ends of the circuit supply the spreading estimate, and the intervening gates control the remaining mixed moments.

\paragraph{From collisions to all forward tests.}
Proposition~\ref{prop:ac-restricted} bounds the additional time after anticoncentration by $O_q((1+d)\ell)$ when the input contains at most $d$ antisymmetric factors. Can one remove the dependence on $d$ and thus compare the full relative two-design time to the same collision experiment?

\paragraph{Order dependence.}
For a periodic sweep the local term in~\eqref{main} is $O_{q,\Delta}(\chi k\log(2k)\log(2nk/\eps))$. A designed schedule removes one logarithm. Can a fixed sweep achieve the same order dependence? The obstruction in Appendix~\ref{sec:obstruction} explains why improving the local entropy estimate alone is insufficient.

\paragraph{Which trees spread quickly?}
For fixed qubit sweeps the diameter bound covers branching up to four and the obstruction begins at seventeen. For independent uniform edges Theorems~\ref{th:moderate} and~\ref{th:qubit-tree-43} give fast spreading through $31$ and a superpolynomial delay in the height, measured in gates per edge, from $43$ onward. The cases $32$ through $42$ remain open here. The proofs do not establish monotonicity in the branching number.

\paragraph{Random schedules.}
Corollary~\ref{cor:revealed-weak} controls a typical revealed matching list for forward queries. Can one prove logarithmic depth for all fixed orders of coherent strong queries on such lists? For independent edges, Corollary~\ref{cor:control-edges} gives a coherent bound from two parallel estimates. On arbitrary graphs, can one remove the iterated logarithm in Corollary~\ref{cor:common} at the same accuracy?

\paragraph{Sharp times.}
The grid limits in~\eqref{eq:grid-limits} leave an interval of order $L$ in dimensions $d>1$. Does the strong two-query error fall from near one to near zero in a window of width $o(L)$? For uniform edges Theorems~\ref{th:ext-sharp} and~\ref{th:split} identify both extremes for strong measurable and strong relative error. For weak relative error, can the factor $195/193$ between the universal upper bound and the qubit lollipop example be removed?

\paragraph{Scope of the formal results.}
Appendix~\ref{sec:lean-map} distinguishes results stated in the companion Lean development from deductions in this paper. In particular we use phase symmetry to pass to the controlled oracle~\eqref{eq:oracle} in Corollary~\ref{cor:control-edges}. The formal development also proves the coherent bound. The qubit transmission estimate for $23\le b\le31$, Theorem~\ref{th:qubit-tree-43}, the restricted-input comparison and the new extremal arguments in Sec.~\ref{sec:extremes} are mathematical arguments in this paper.

\clearpage
\appendix

\section{A spectral estimate and an overlap estimate}\label{sec:gap}
Two estimates will be used in both design proofs. The first is a bound uniform in the number of copies. The second compares two successive ordinary Haar averages with Haar on their union. Here and below a twirl on a subsystem acts as the identity on the remaining registers.

\begin{theorem}[Contraction in one sweep]\label{th:gap}
In any finite-dimensional unitary representation of the projective unitary group on the system, denote the edge and global Haar projections by $P_g,P_*$. For any connected graph,
\begin{equation}
 \sum_{g\in\mathcal E}(I-P_g)\ \ge\ \gamma_q (I-P_*).
 \label{eq:gap}
\end{equation}
For an ordered sweep $S$ of these projections we have
\begin{equation}
 \|S^t-P_*\|_{2\to2}\le\kappa^t,\qquad
 \kappa=(1+\gamma_q/(2\Delta)^2)^{-1/2}<1.
 \label{eq:sweepgap}
\end{equation}
For a product of two independent groups, with both edge twirls applied at a gate, the same estimates hold after replacing $\gamma_q$ by $\gamma_q/2$. Arbitrary multiplicities are allowed.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:allq} gives the path gap $c_q$ for the representation in question.
We pass from paths to graphs using the comparison in \cite[Lemma~18, Eq.~(A2)]{LR}.

\emph{Ordering the vertices.}\label{tour}
In a depth-first tour of a rooted spanning tree, record each even-depth vertex on arrival and each odd-depth vertex on its last visit. Consecutive records are at distance at most three, and their connecting paths traverse each tree edge at most twice in total. We call this ordering the virtual path.

The comparison in \cite{LR} applies unchanged to any unitary representation. Indeed, the only estimates for a gate on $g$ are
\[
 \|(\pi(W_g)-I)v\|\le2\|(I-P_g)v\|,\qquad
 \int\|(\pi(W_g)-I)v\|^2\,dW_g=2\|(I-P_g)v\|^2.
\]
Routing a virtual gate and undoing the swaps takes at most five gates. Each tree edge occurs at most four times over all routes. Telescoping and Cauchy--Schwarz therefore give the comparison factor $5\cdot4\cdot 2=40$, proving \eqref{eq:gap} with $\gamma_q=c_q/40$.
For two independent groups, apply the single-group bound to each factor and use
\[
 I-P_g^+P_g^-\ge\tfrac12(2I-P_g^+-P_g^-),\qquad
 2I-P_*^+-P_*^-\ge I-P_*^+P_*^-.
\]

\emph{The sweep.}
Apply the detectability lemma \cite[Lemma~2 and Corollary~3]{AAV} to the defects $I-P_g$ in the prescribed order. By \eqref{eq:gap} their common kernel is the Haar range. Each defect commutes with all but at most $2\Delta$ others, so one sweep contracts the orthogonal complement by at most $\kappa$. Every factor fixes the Haar range, giving \eqref{eq:sweepgap} by iteration.
\end{proof}

\subsection{Ordinary Haar averages on overlapping sets}\label{sec:glueproof}
For the ordinary $k$-copy action write $E_A$ for the Haar twirl on a set $A$. Let $d=q^{|A\cap C|}$. If $d$ exceeds a sufficiently large constant times $k^2$, then for $\delta=C_1 k^2/d$
\begin{equation}
 (1-\delta)E_{A\cup C}\preceq_{\mathrm{CP}} E_A E_C\preceq_{\mathrm{CP}}(1+\delta)E_{A\cup C},\qquad \|E_A E_C-E_{A\cup C}\|_{2\to2}\le\delta .
 \label{eq:overlapdirect}
\end{equation}
The CP comparison is the gluing lemma of Schuster, Haferkamp and Huang~\cite[Lemma~8, Eq.~(B.25)]{SHH} with both local errors zero. For clarity, write $L=A\setminus C$, $B=A\cap C$, $R=C\setminus A$. With $D_X=q^{|X|}$, the bound in that lemma is
\[
 \left(1-\frac{k^2}{2D_{LB}}\right)^{-1}
 \left(1-\frac{k^2}{2D_{BR}}\right)^{-1}
 e^{k^2/(2d)}\left(1+\frac{k^2}{D_{LBR}}\right)-1.
\]
The dimension dependence comes from the trace $D_X^{\#\mathrm{cycles}(\pi)}$ of a replica permutation. The qudit specialization is explicit in \cite[Fact~2, Eq.~(8)]{LR}. For $d>24k^2$ it gives $C_1=2$. Nested sets give equality of the channels. We treat the different problem of several overlapping blocks used in arbitrary order in Lemma~\ref{lem:blockgluing}.

For the norm estimate, the lower comparison makes $R=(E_A E_C-(1-\delta)E_{A\cup C})/\delta$ a unital trace-preserving channel. Schwarz gives $\Tr|RX|^2\le\Tr R(X^\dagger X)=\Tr|X|^2$. On the range of $E_{A\cup C}$ both twirls act as the identity. On its orthogonal complement their product is $\delta R$, which proves the bound.

\section{A uniform path gap in every local dimension}\label{sec:allq}
We prove the result used in Appendix~\ref{sec:gap}, independently of Theorem~\ref{th:main}. We follow the strategy of Baer and Haah \cite{BH} and Dong and Fan \cite{DF}. We give the additional arguments, including the three-site angle, the uniform single-site estimate, and a way to combine different primes.

\begin{prop}[Uniform path spectral gap in every local dimension]\label{prop:allq}
Let $q\ge2$ and $m\ge2$. In any finite-dimensional unitary representation $\pi$ of $\mathrm{SU}(q^m)$ trivial on its center, let $K$ be the Haar projection and $K_i$ the Haar projection for the group $\mathrm{SU}(q^2)$ on sites $i,i+1$. There is $c_q>0$, independent of $m$ and $\pi$, such that
\[
  \sum_{i=1}^{m-1}(I-K_i)\ \ge\ c_q(I-K).
\]
In particular this holds on the Hilbert--Schmidt space of every mixed moment channel, with any reference system.
\end{prop}

The center acts trivially, so we may work projectively. On qubits the uniform gap of Baer and Haah~\cite[Thm.~4.18]{BH} was sharpened by Dong and Fan~\cite[Thm.~1.1 and Cor.~8.2]{DF}. With unit edge rates their result gives $c_2=1/5$. We shall also use the two-projection comparison \cite[Lemma~5.1]{DF}. For the odd and even projections $P_o,P_e$ with common range projection $K$,
\[
  \sum_i(I-K_i)\ge 2I-P_o-P_e
  \ge (1-\|P_oP_e-K\|)(I-K).
\]
The first inequality uses commutativity within each layer. We next prove the proposition for each odd prime $p$, then show that the set of admissible dimensions is closed under multiplication.

\subsection{The finite group at odd prime dimension}
Let $V=\mathbb F_p^{2m}$ with the standard symplectic form $[\,\cdot\,,\,\cdot\,]$, one symplectic plane per site. For $a=(x,z)$ write $W_a|y\rangle=\omega^{z\cdot(y+x/2)}|y+x\rangle$ with $\omega=\exp(2\pi i/p)$ and division by two in $\mathbb F_p$. Taking $[a,b]=z\cdot x'-x\cdot z'$ for $b=(x',z')$ gives
\[
 W_aW_b=\omega^{[a,b]/2}W_{a+b},\qquad W_a^*=W_{-a}.
\]
The $W_a$ form an orthogonal matrix basis. Thus any symplectic relabeling $W_a\mapsto W_{Sa}$ defines a star automorphism of the full matrix algebra, implemented by a unitary unique up to phase. These implementers and the projective Weyl operators give the finite subgroup $V\rtimes\mathrm{Sp}(V)$. The construction respects restriction to sites. Write $C_i$ for the adjacent finite-group averages and $C$ for the full average in $\pi$. As the kernel of the projective action is scalar, these are well-defined projections.

Adjacent symplectic groups generate $\mathrm{Sp}(V)$. Indeed one can sweep a nonzero vector to the first plane by successive two-site operations, since each two-site symplectic group is transitive on its nonzero vectors by symplectic basis extension. Conjugation of the first-site transvections therefore gives the transvections
$x\mapsto x+t[x,v]v$
in all directions. For completeness, these can match a symplectic basis one pair at a time. Two vectors with nonzero pairing are matched using their difference as direction, and otherwise one uses an intermediate vector paired nontrivially with both. Once a first vector is fixed, choose the partner in the affine hyperplane pairing to one with it. Differences there fix the first vector under the corresponding transvections. The intermediate partner exists since two proper affine hyperplanes cannot cover this space for $p>2$. Continue on the symplectic complement. The Weyl translations are already generated locally.

\paragraph{The three-site angle.}
On three sites, the product $C_1C_2$ vanishes outside the global Weyl-fixed space. The second projection gives invariance on sites 2 and 3, and the first then gives invariance on 1 and 2 while preserving invariance on 3. Both commute with the global Weyl projection by normality. On the fixed space the action factors through $\mathrm{Sp}(6,p)$. It suffices to bound the nonconstant norm in the right regular representation, which contains every irreducible.

The two $\mathrm{Sp}(4,p)$ subgroups stabilize ordered symplectic frames on the opposite end sites. In the regular representation their averages condition on the respective images of these frames. By symplectic basis extension, the two image planes form a uniform ordered pair of orthogonal nondegenerate two-planes. Given the planes, their frames are independent and uniform. Thus the conditional expectation from one frame to the other factors through the normalized adjacency operator of the orthogonality graph of nondegenerate two-planes in $\mathbb F_p^6$.

Piterman's spectrum \cite[Thm.~1.2]{Pit} at symplectic rank three gives degree $p^2(p^2+1)$ and largest absolute nonconstant adjacency eigenvalue $p^3$. Dividing by the degree gives
\[
 \|C_1 C_2-C\|\le\beta_p=\frac{p}{p^2+1}<\frac12
 \qquad(m=3).
\]
On a longer path put $h_i=I-C_i$. The three-site estimate and the two-projection inequality at the start imply $(h_i+h_{i+1})^2\ge(1-\beta_p)(h_i+h_{i+1})$. Disjoint terms commute. Expanding the square of the sum therefore gives
\[
 \left(\sum_i h_i\right)^2\ge(1-2\beta_p)\sum_i h_i,\qquad
 \sum_i h_i\ge(1-2\beta_p)(I-C),
\]
where the kernel follows from generation.

\subsection{A uniform bound for the Weyl tori}
For a line $\ell=\langle a\rangle$ of $V$, let $T_\ell$ consist of phases on the $p$ eigenspaces of $W_a$, with the product of those $p$ phases equal to one. Each eigenspace has dimension $p^{m-1}$, by the vanishing traces of nonidentity powers. Write $P_\ell$ for the corresponding Haar projection and $H_\ell=I-P_\ell$. For any symplectic plane $B$ the $p+1$ tori for $\ell\subset B$ act on a single $p$-dimensional tensor factor after symplectic conjugation. We claim that for some $\delta_p>0$ independent of the representation,
\begin{equation}
 H_B^2\ge (1+\delta_p) H_B,\qquad H_B=\sum_{\ell\subset B} H_\ell .
 \label{eq:allq_torus}
\end{equation}

On that factor the Lie algebras of the tori are mutually orthogonal and sum to $\mathfrak{su}(p)$, since their complexifications are spanned by disjoint sets of nonidentity Weyl matrices. Any two generate the full Lie algebra. For directions $u,v$ on distinct lines of $B$, the bracket
\[
 [W_{su},W_{tv}]=(\omega^{st[u,v]/2}-\omega^{-st[u,v]/2})W_{su+tv}
\]
has nonzero coefficient for $s,t\ne0$. These brackets give all other Weyl directions in the complexification.

In a nontrivial irreducible representation of $\mathrm{SU}(p)$, take the negative sum of squares of infinitesimal generators over an orthonormal basis for the invariant trace inner product. The sum is a scalar $cI$ by invariance and irreducibility, with $c>0$. Split the basis by tori and denote the corresponding nonnegative partial sums by $B_\ell$. We have $B_\ell\le c H_\ell$ because $B_\ell$ vanishes on the invariant space of $T_\ell$. In fact $\|B_\ell\|<c$, since a vector in the kernel of $cI-B_\ell$ would be fixed by all other tori, hence by the full group. Put $b=\max_{\ell}\norm{B_\ell}<c$. Since $B_\ell\le b H_\ell$, summing gives $H_B\ge(c/b)I>I$ on this irreducible.

For uniformity, apply Yuncken's essential orthogonality theorem \cite[Def.~6.1 and Thm.~6.4]{Yun} to each pair of distinct tori. These are closed subgroups generating $\mathrm{SU}(p)$ by the Lie algebra computation above and connectedness. Taking the trivial type on both tori shows that $\|P_\ell P_{\ell'}\|$ tends to zero outside finite sets of irreducibles. There are finitely many pairs. The Gram matrix of the row of all $P_\ell$ gives
\[
 \left\|\sum_{\ell\subset B}P_\ell\right\|
 \le 1+p\max_{\ell\ne \ell'}\|P_\ell P_{\ell'}\|.
\]
Thus $H_B\ge(p-o(1))I$ outside finite sets. Combining with the strict estimate on the finitely many exceptions and zero on the trivial representation proves \eqref{eq:allq_torus}.

\paragraph{From planes to the path.}
Set $H=\sum_{\ell\subset V} H_\ell$, summing over lines. Orthogonal lines give commuting terms. Each nonorthogonal pair belongs to exactly one symplectic plane, and each line belongs to $p^{2m-2}$ such planes by counting partners. Consequently
\[
 H^2\ge H+\sum_{B}(H_B^2-H_B)\ge (1+\delta_p p^{2m-2})H,
 \qquad
 \frac{H}{(p^{2m}-1)/(p-1)}\ge\frac{\delta_p(p-1)}{p^2}(I-K).
\]
Here the kernel is the full invariant space since the Lie algebras span by the Weyl basis. Write $D(v)=\sum_i\|(I-K_i)v\|^2$. The finite-group gap and $K_i\le C_i$ imply $\|(I-C)v\|^2\le D(v)/(1-2\beta_p)$. On $Cv$ every line has the same defect by transitivity. Using a line supported on site one gives
\[
 \frac{\delta_p(p-1)}{p^2}\|(C-K)v\|^2
 \le\|(I-K_1)Cv\|^2\le 2D(v)+2\|(I-C)v\|^2 .
\]
Put $a=1-2\beta_p>0$ and $b=\delta_p(p-1)/p^2>0$. Since $K\le C$, orthogonality gives
\[
 \|(I-K)v\|^2=\|(I-C)v\|^2+\|(C-K)v\|^2
 \le [a^{-1}+2b^{-1}(1+a^{-1})]D(v).
\]
This proves Proposition~\ref{prop:allq} for odd primes.

\subsection{Combining local dimensions}
Assume the proposition holds for dimensions $a,b\ge2$ and set $q=ab$. Group the $a$-dimensional factors into a register of dimension $A=a^m$ and the $b$-dimensional factors into one of dimension $B=b^m$. Keep $D(v)$ for the actual $q$-site edge energy. We say a family of operations has a bounded comparison if
\[
 \|(\pi(U)-I)v\|\le C_{a,b}\sqrt{D(v)}
\]
for each member, with the constant independent of $m,\pi,v$. Products of bounded length preserve this estimate by telescoping using unitary prefixes. Every local gate has the estimate, since it fixes the corresponding projected vector. So does every special unitary on either entire register by the induction hypothesis. Indeed a register edge group is contained in the physical edge group and the register center acts as a global scalar.

\paragraph{Controlled operations.}
We show that applying any $\mathrm{SU}(A)$ unitary conditioned on a subspace of the $B$ register has a bounded comparison. Begin with the rank $B/b$ control given by a specified first digit. The controlled gate
\[
 W=\operatorname{diag}(i,-i,1,\ldots,1)\otimes I_{A/a}
\]
on the first register is then local. Its commutator with an uncontrolled $V\in\mathrm{SU}(A)$ applies $WVW^{-1}V^{-1}$ on the selected subspace. Choose $V$ to be independent real rotations on $A/a$ disjoint pairs, each pairing an $i$ eigenvector with a $-i$ eigenvector. The result is $V^{-2}$. By conjugating on the first register this realizes arbitrary opposite phases on up to $A/a$ disjoint pairs.

Any determinant-one diagonal with phase angles $\phi_j$ summing to zero can be formed by putting opposite angles $\pm\sum_{s\le j}\phi_s$ on consecutive positions $j,j+1$. Split these edges by parity and into batches of at most $A/a$ pairs. This uses $O(a)$ batches. Conjugation on each register now gives every target unitary and every control of rank $B/b$. For a smaller rank choose two commuting projections of rank $B/b$ intersecting in the desired subspace. They exist since $2B/b\le B$. Take the commutator of two separately controlled unitaries. On the intersection this applies their commutator, and elsewhere it acts trivially. Every special unitary is such a commutator, by diagonalizing and using the successive ratios of a diagonal matrix against a cyclic permutation, with scalar adjustments to both determinants. Larger controls split into at most $b$ subspaces. This proves the estimate, and interchanging the registers gives the reverse controls.

\paragraph{A rectangular subspace.}
Let $A',B'$ be the largest powers of two at most $A,B$, respectively. On the product of arbitrary subspaces of dimensions $A',B'$, use the logical qubit ordering with the first register followed by the second. Extend all operations by identity on the orthogonal complement. Each entire parity layer of logical $\mathrm{SU}(4)$ gates has a bounded comparison. Indeed the internal gates of each register form one special unitary on its selected subspace, controlled on the other subspace. There is at most one gate across the register boundary. Such a gate factors into a bounded number of controlled $\mathrm{SU}(2)$ rotations, by two-level elimination of a four-by-four special unitary in a Gray ordering, followed by opposite phases on consecutive positions. Each rotation acts on one selected register subspace controlled by the prescribed bit in the other selected subspace, so is among the operations just proved.

Write $P_o,P_e$ for the two encoded parity projections and $K_{\rm rect}$ for the Haar projection of the encoded special unitary group. Its center need not act by global scalars. Here we use explicitly the bound for \emph{all} representations of the special unitary group in \cite[Thm.~1.1]{DF}. Indeed the restricted representation is unitary and the logical path has at least four qubits. With $d\mu_\ell$ the Haar law of parity layer $\ell$, the two-projection bound gives
\[
 \tfrac15\|(I-K_{\rm rect})v\|^2\le
 \sum_{\ell=o,e}\|(I-P_\ell)v\|^2
 =\tfrac12\sum_{\ell=o,e}\int\|(\pi(g)-I)v\|^2d\mu_\ell(g)\le C_{a,b}D(v).
\]
Every encoded $U$ fixes $K_{\rm rect}v$. Thus $\|(\pi(U)-I)v\|\le 2\|(I-K_{\rm rect})v\|$.

\paragraph{Covering the whole register.}
Partition the first register into at most four orthogonal subspaces of dimensions at most $A'/2$, and similarly the second with $B'/2$. Any two product cells fit together in a rectangle of the preceding size. Every special unitary is a product of a bounded number of special unitaries on pairs of cells. To see this, perform block elimination column by column. Rotate the diagonal block row with each lower block row to move the column space into the diagonal rows. This works for unequal block sizes because the number of columns equals the size of the diagonal block. Adjust the determinant by a row phase. The resulting block triangular unitary is block diagonal. Clear each diagonal block against one reserved block that compensates the determinant, then clear the reserved block. At most $\binom{16}{2}$ block eliminations and $16$ diagonal corrections suffice. The product estimate therefore holds for every global special unitary. Since
\[
 2\|(I-K)v\|^2=\int\|(\pi(U)-I)v\|^2\,dU\le C_{a,b}^2D(v),
\]
we may take $c_{ab}=2/C_{a,b}^2$ after enlarging the constant. This completes the induction.\hfill$\square$

\subsection{The optimal constant and the finite path}\label{app:path-exact}
For the moment representations the constant in Proposition~\ref{prop:allq}
can be chosen independently of $q$ as well. The finite-size correction
matters for short chains.

\begin{theorem}[Path gap and two-layer norm]\label{th:path-exact}
On $n\ge2$ sites of local dimension $q\ge2$, take the order-$t$ moment
representation, $t\ge2$. Let $P_o,P_e$ be the two parity layers,
$K$ the global twirl, and $H=\sum_{i=1}^{n-1}(I-K_i)$. Then
\[
 \|P_e P_o-K\|_{2\to2}=1-\operatorname{gap}(H)
 =\begin{cases}
  1/2,&q=2,\ n=3,\ t\ge4,\\
  \dfrac{2q}{q^2+1}\cos(\pi/n),&\text{otherwise}.
 \end{cases}
\]
The largest simultaneous lower bound for all lengths and $1\le t\le k$,
$k\ge2$, is $\delta_q=(q-1)^2/(q^2+1)\ge1/5$.
For four qubits one also has $\|K_{01}K_{123}-K\|^2\le4/21$,
where $K_A$ denotes a Haar twirl on the entire indicated set.
\end{theorem}
\begin{proof}
First, the gap cannot be larger than the generic expression. Let $F_i$
swap the first $i$ sites between two replicas and write $v_i=(I-K)F_i$.
Then $v_0=v_n=0$ and $H v_i=v_i-a(v_{i-1}+v_{i+1})$,
where $a=q/(q^2+1)$. The sine combination with coefficients
$\sin(\pi i/n)$ is a nonzero eigenvector. The single-site swaps and
identities are independent, so projection off the two global invariants
does not kill it. Tensoring by identities gives the witness for every
$t$. Also $H\ge(I-P_e)+(I-P_o)$, and the two-projection formula gives
$\operatorname{gap}(H)\ge1-\|P_eP_o-K\|$.

For $q\ge3$, the local input is \texttt{PathGap.threeSiteTheorem} in the accompanying formal proof. It bounds the cosine between the ranges of adjacent edge twirls off their common range by $a$. Apply \cite[Thm.~5.3]{DF} to the kernels of the edge twirls, grouped by parity. Taking orthogonal complements preserves the cosine, and the projections commute within each group. Nonadjacent edges have cosine zero. The comparison matrix is therefore $a$ times the bipartite adjacency matrix between odd and even vertices of a path on $n-1$ vertices. Its operator norm is $2a\cos(\pi/n)$ by the sine basis. This closes both inequalities.

The key order reduction in the three-site theorem is worth recording.
At a first failure every contraction of a violating eigenvector must
vanish, since contraction intertwines all the twirls. On this subspace
the Casimir lower bound at threshold $t_0$ is
$2t_0 q^3-2t_0(t_0-1)$. The large-Casimir estimate excludes a squared
cosine strictly between $a^2$ and $1$ there. Thus the finite trace
test at $t_0-1$ suffices, with $t_0=4$ for $q\ge4$ and $t_0=6$ for
$q=3$. The inputs are \texttt{reductionTheorem},
\texttt{traceCriterion\_three}, \texttt{traceCriterion\_five} and
the sector bounds in \texttt{HigherMoment/PathGap}.

For $n=2$ a single edge already gives Haar. On $n\ge3$ qubits, Dong and Fan~\cite[Cor.~6.8 and Cor.~8.2]{DF} give the two-layer norm and the Hamiltonian gap at every balanced order by setting both parity rates to one. In particular, at $n=3$ the norm increases from $2/5$ to $1/2$ at order four. The separate four-qubit bound uses \texttt{PathGap.fourSiteTheorem} in the accompanying formal proof. Its two projections average over $\{0,1\}$ and $\{1,2,3\}$, respectively, and its coefficient $4/21$ bounds the squared Hilbert--Schmidt contraction.
Finally the one-copy gap is at least one, since the edge twirls
commute at that order. Taking $n\to\infty$ at order two gives sharpness
of $\delta_q$. The same lower bound applies to mixed moments by
permuting factors in their vectorized conjugation action.
\end{proof}

\section{The logarithm in the local comparison}\label{sec:obstruction}
The factor $\log(2k)$ multiplying $k$ enters through the block length in \eqref{local}. There is an obstruction to removing it by tightening just that inequality. Consider the ordinary $k$-copy representation on a path of
\[
 m=\lfloor(3/4)\log_q k\rfloor
\]
sites, for sufficiently large $k$. Make a maximally entangled vector between the whole $k$-copy system and a reference. Split the path into two nearly equal intervals, and apply independent Haar twirls to the two intervals on the system side. Call the resulting state $\rho$. Every internal edge fixes it. Thus
\[
 \sum_g \Ltest(\rho,E_g\rho)\le 2 ,
\]
since only the middle edge contributes and the integrand in $\Ltest$ is at most $2/t^2$ for two states.

Write $\mathsf H$ for the von Neumann entropy and use unnormalized trace on states. For an interval of dimension $d$, the normalized Haar Choi state has rank at most $\binom{d^2+k-1}{k}$. Its constituent vectors are tensor powers of a vector in dimension $d^2$. For each half $d^2\le q k^{3/4}$. Consequently
\[
 \mathsf H(\rho)= O_q(k^{3/4}\log(2k))=o(k).
\]
The state $E\rho$ is the normalized global Haar Choi state. With $D=q^m$ its purity is
\[
 \Tr (E\rho)^2=D^{-2k}\int_{\U(D)}|\Tr U|^{2k}\,dU\le D^{-2k}k!.
\]
The bound holds at every $k$ by~\cite[Theorem~1.1]{Rains}. Hence
\[
 d_E(\rho)=\mathsf H(E\rho)-\mathsf H(\rho)
 \ge 2km\log q-\log(k!)-o(k)=\Omega(k\log k).
\]
For a longer path pad the rest with maximally mixed sites. Nesting preserves this lower bound, and at most one more edge contributes. For a bounded-degree tree one can likewise take a connected region of $m$ sites, partition it into a bounded number of connected pieces of size at most $m/2$ by deleting a centroid for large $m$, and use independent Haar twirls on the pieces, including the singleton centroid. Use the induced tree on that region as the whole block.

Thus a bound of the form $d_E\le C k\sum_g \Ltest(\rho,E_g\rho)$ with uniform $C$ is impossible at these scales. The example concerns the comparison used by the proof. It gives no $k\log k$ circuit-depth lower bound. A linear coefficient could still follow from a method using the full entropy gained by gates or by complete sweeps.

\section{One-sided comparison and the two-factor cascade}\label{app:sandwich-cascade}
We prove Theorem~\ref{th:sandwich} and parts (i) and (ii) of Theorem~\ref{th:cascade}. The quadratic estimate in part (iii) is proved in Sec.~\ref{adaptive}.

Throughout this appendix, $D \ge 1$ denotes the system Hilbert-space dimension ($\reg \cong \mathbb C^D$), and for a Borel probability law $\nu$ on $\U(D)$ we denote the mixed parallel $k$-copy channels and their half diamond-norm error by
\begin{equation}
 \Phi_\nu^{p,r}(X) := \EE_{U\sim\nu}\!\big[R_{p,r}(U)\,X\,R_{p,r}(U)^\dagger\big],
 \quad R_{p,r}(U) := U^{\otimes p} \otimes U^{*,\otimes r},
 \qquad a_k^\to(\nu) := \frac{1}{2}\max_{\substack{p,r\ge 0\\ 1\le p+r\le k}}\big\|\Phi_\nu^{p,r} - \Phi_{\mu_H}^{p,r}\big\|_\diamond.
 \label{eq:app-ak-def}
\end{equation}
We use output-first unnormalized vectorization $\ang{A} := \sum_{a,b} A_{ba}|b\rangle\otimes|a\rangle$, so $\ang{R(U)} = (R(U)\otimes I)\ang{I}$.
For a fixed-word adaptive experiment querying $\{U,U^*,U^T,U^\dagger\}$ at most $k$ times, $\operatorname{Err}_{k}(\nu)$ denotes the supremum binary acceptance bias (half trace distance of averaged outputs); for coherently controlled adaptive experiments querying $\mathcal O(U) = 1 \oplus U \oplus U^\dagger \oplus U^* \oplus U^T$, $s_k(\nu)$ denotes the corresponding half trace-distance strong error.

\subsection{Matrix-analytic perturbation and invariant normalization}
We first establish two elementary operator inequalities that convert an adaptive comb tester with an approximately invariant upper envelope into a parallel diamond-norm test.

\begin{lemma}[Uniform positive perturbation bound]\label{lem:app-perturb}
Let $H, E \ge 0$ be positive semidefinite operators on a finite-dimensional Hilbert space $\mathcal K$, and suppose $0 \le T \le H + E$.
Then there exists a single operator $T_0$ with $0 \le T_0 \le H$ such that for every positive semidefinite $J \ge 0$ on $\mathcal K$,
\begin{equation}
 \big|\Tr[(T - T_0)J]\big| \;\le\; \Tr(EJ) + 2\sqrt{\Tr(HJ)\,\Tr(EJ)}.
 \label{eq:app-perturb}
\end{equation}
\end{lemma}
\begin{proof}
Put $A=[H^{1/2},E^{1/2}]$. Since $T\le AA^\dagger$, Douglas's factorization theorem~\cite[Theorem~1]{Douglas} gives
\[
 T^{1/2}=H^{1/2}C_1+E^{1/2}C_2=:B_1+B_2,\qquad
 \left\|\binom{C_1}{C_2}\right\|_\infty\le1 .
\]
Thus $T_0=B_1B_1^\dagger\le H$ and $B_2B_2^\dagger\le E$, independently of $J$. Expanding $T$ and applying Hilbert--Schmidt Cauchy--Schwarz bounds each cross term against $J$ by
$\|J^{1/2}B_1\|_2\|J^{1/2}B_2\|_2\le\sqrt{\Tr(HJ)\Tr(EJ)}$, proving~\eqref{eq:app-perturb}.
\end{proof}

\begin{lemma}[Parallel-test reduction via invariant normalization]\label{lem:app-invnorm}
Let $R$ be a finite-dimensional unitary representation of $\U(D)$ on $\mathcal K$, let $J_\mu^R := \EE_{U\sim\mu}\ang{R(U)}\langle\!\langle R(U)|$, and let $\Phi_\mu^R(X) := \EE_{U\sim\mu}[R(U) X R(U)^\dagger]$.
If $H \ge 0$ on $\mathcal K\otimes\mathcal K$ commutes with $R(g)\otimes I$ for every $g \in \U(D)$ and satisfies $\langle\!\langle I|H|I\rangle\!\rangle = 1$, then every operator $0 \le T_0 \le H$ satisfies
\begin{equation}
 \big|\Tr[T_0(J_\mu^R - J_{\mu_H}^R)]\big| \;\le\; \frac{1}{2}\big\|\Phi_\mu^R - \Phi_{\mu_H}^R\big\|_\diamond.
 \label{eq:app-invnorm}
\end{equation}
\end{lemma}
\begin{proof}
Define $\rho_0 := H^{1/2}\ang{I}\langle\!\langle I|H^{1/2}$ and $F := H^{-1/2} T_0 H^{-1/2}$, where $H^{-1/2}$ denotes the Moore--Penrose pseudoinverse of $H^{1/2}$.
Then $\rho_0 \ge 0$ with $\Tr(\rho_0) = \langle\!\langle I|H|I\rangle\!\rangle = 1$, so $\rho_0$ is a valid density operator on $\mathcal K\otimes\mathcal K$.
Since $0 \le T_0 \le H$, we have $\operatorname{supp}(T_0) \subseteq \operatorname{supp}(H)$, $0 \le F \le I$, and $H^{1/2} F H^{1/2} = T_0$.
Because $H$ commutes with $R(g)\otimes I$ for every $g \in \U(D)$, its positive square root $H^{1/2}$ (a polynomial in $H$) does as well.
Hence for any Borel probability law $\nu$ on $\U(D)$,
\[
 H^{1/2} J_\nu^R H^{1/2} = \EE_{U\sim\nu}\!\big[(R(U)\otimes I)\,\rho_0\,(R(U)^\dagger\otimes I)\big] = (\Phi_\nu^R \otimes \id)(\rho_0),
\]
and by cyclicity of the trace, $\Tr(T_0 J_\nu^R) = \Tr(F H^{1/2} J_\nu^R H^{1/2}) = \Tr\big(F(\Phi_\nu^R\otimes\id)(\rho_0)\big)$.
Subtracting $\nu = \mu_H$ from $\nu = \mu$ gives
\[
 \big|\Tr[T_0(J_\mu^R - J_{\mu_H}^R)]\big| = \big|\Tr\big(F\,[(\Phi_\mu^R - \Phi_{\mu_H}^R)\otimes\id](\rho_0)\big)\big| \le \frac{1}{2}\big\|[(\Phi_\mu^R - \Phi_{\mu_H}^R)\otimes\id](\rho_0)\big\|_1 \le \frac{1}{2}\big\|\Phi_\mu^R - \Phi_{\mu_H}^R\big\|_\diamond,
\]
since $0 \le F \le I$ and $[(\Phi_\mu^R - \Phi_{\mu_H}^R)\otimes\id](\rho_0)$ is Hermitian and traceless.
\end{proof}

\subsection{Proof of Theorem~\ref{th:sandwich}: one-sided sandwich and interval induction}
We now combine Lemmas~\ref{lem:app-perturb} and~\ref{lem:app-invnorm} with the comb (co-strategy) representation of fixed-word adaptive testers to prove the one-sided sandwich bound and the resulting $(k-1)$-seed interval induction of Theorem~\ref{th:sandwich}.

\begin{proof}[Proof of Theorem~\ref{th:sandwich}]
We prove first the one-sided sandwich bound for independent random unitaries $A, V, B$ on $\U(D)$ and then the interval induction on a chronological chain $X_1; M_1; \dots; M_{k-2}; X_{k-1}$.

We first prove the one-sided sandwich bound.
Fix an integer $j \ge 2$ and a query word $w = (w_1, \dots, w_r) \in \{f, i, c, t\}^r$ of length $r \le j$, where $U^f = U$, $U^c = U^*$, $U^i = U^\dagger$, and $U^t = U^T$.
If $r = 0$, the acceptance bias is $0$.
If $r = 1$, conditioning on $A$ and $B$ and absorbing them into the input state and final measurement bounds the bias by $a_1^\to(V) \le \eta$ (for $w_1 \in \{f, c\}$) or $a_1^\to(V^\dagger) \le \eta$ (for $w_1 \in \{i, t\}$).
Assume therefore that $2 \le r \le j$.

Suppose first that $w_r \in \{f, c\}$, with $\operatorname{Err}_{j-1}(A) \le \delta$ and $a_j^\to(V) \le \eta$.
If $w_r = c$, replacing $(A, V, B)$ by $(\bar A, \bar V, \bar B)$ swaps $(p, r) \leftrightarrow (r, p)$ in $\Phi_V^{p,r}$ (leaving $a_j^\to(V)$ invariant), preserves $\operatorname{Err}_{j-1}(A)$, and maps the final letter to $f$.
Thus we may assume without loss of generality that $w_r = f$, and note that $\operatorname{Err}_{r-1}(A) \le \operatorname{Err}_{j-1}(A) \le \delta$ by padding unused queries.

Condition on a fixed realization $B = b$ and absorb $b$ into the intermediate channels of the experiment.
In the quantum comb formalism~\cite[Theorem~6 and Corollary~7]{gut}, a binary $r$-round adaptive tester corresponds to an effect $0 \le T \le N_r$ acting on the physical query wires $\bigotimes_{l=1}^r (\mathcal O_l \otimes \mathcal I_l)$, where $N_r = I_{\mathcal O_r} \otimes \Xi_r$, $\Tr_{\mathcal I_r}\Xi_r = N_{r-1}$, $\dots$, $N_0 = 1$, and $\Tr(N_r S) = 1$ for every deterministic $r$-round strategy $S$.
The strategy Choi matrix of the word $w$ on $W \in \U(D)$ is $J_w(W) := \bigotimes_{l=1}^r \ang{W^{w_l}}\langle\!\langle W^{w_l}|$.
Let $\Pi_r$ be the unitary wire permutation that swaps $\mathcal O_l \leftrightarrow \mathcal I_l$ in every slot with $w_l \in \{t, i\}$ and then places all resulting output wires $(b_1,\dots,b_r)$ ahead of all input wires $(a_1,\dots,a_r)$, and let $\Pi_{r-1}$ be its restriction to the first $r-1$ slots.
Using $\ang{W^T} = \mathrm{SWAP}\ang{W}$ and $\ang{W^\dagger} = \mathrm{SWAP}\ang{\bar W}$, we obtain
\[
 \Pi_r \bigotimes_{l=1}^r \ang{W^{w_l}} = \ang{R_w(W)}, \qquad R_w(W) := \bigotimes_{l=1}^r W^{\sigma_l},
\]
where $W^+ = W$ for $w_l \in \{f, t\}$ and $W^- = \bar W$ for $w_l \in \{c, i\}$.
After sorting the signs, $R_w$ is unitarily equivalent to $R_{p,r'}$ with $p + r' = r \le j$.
Set $J_w^c(W) := \Pi_r J_w(W) \Pi_r^\dagger = \ang{R_w(W)}\langle\!\langle R_w(W)|$.

Put $m := r - 1$, $w' := (w_1, \dots, w_m)$, and write $\Xi_c$ for $\Xi_r$ in the canonical wire ordering $(b_{[m]}, a_{[m]}, a_r)$ (since $w_r = f$, the final output wire $\mathcal O_r = b_r$ is untouched).
For any positive operator $X$ on the physical $m$-round Choi space, let $\Gamma_X$ be the completely positive map with Choi matrix $J(\Gamma_X) = \Pi_m X \Pi_m^\dagger$, and define the positive linear map
\[
 L_N(X) := I_{b_r} \otimes (\Gamma_X^\dagger \otimes \id_{a_{[m]} a_r})(\Xi_c) \ge 0,
\]
where $\Gamma_X^\dagger$ is the Hilbert--Schmidt adjoint acting on $b_{[m]}$.
For any fixed $W \in \U(D)$, put $V_W := R_{w'}(W)$, $N_c' := \Pi_m N_m \Pi_m^\dagger = \Tr_{a_r}\Xi_c$, and $L_W := I_{b_{[m]}} \otimes (V_W^T)_{a_{[m]}}$.
Tracing out $b_r$ from $\ang{W}\langle\!\langle W|$ yields $I_{a_r}$, and $\ang{V_W} = L_W \ang{I}$ gives
\[
 \Tr\big[L_N(X)\, J_w^c(W)\big]
 = \Tr\big[N_c' (\Gamma_X \otimes \id)(\ang{V_W}\langle\!\langle V_W|)\big]
 = \Tr\big[N_c' L_W (\Pi_m X \Pi_m^\dagger) L_W^\dagger\big]
 = \Tr(X N_W'),
\]
where $N_W' := K_W^\dagger N_m K_W$ with $K_W := \Pi_m^\dagger L_W \Pi_m$.
On each physical slot $\mathcal O_l \otimes \mathcal I_l$ ($1 \le l \le m$), $K_W$ acts as a product of a unitary on $\mathcal O_l$ and a unitary on $\mathcal I_l$ ($I\otimes W^T$, $I\otimes W^\dagger$, $W^T\otimes I$, or $W^\dagger\otimes I$ according to $w_l = f, c, t, i$).
Conjugating by such local slot unitaries preserves the co-strategy normalization equations, so $N_W'$ is a valid deterministic $m$-round co-strategy for every $W \in \U(D)$.

Retaining $T, N_r$ for their $\Pi_r$-conjugated forms, $R_w(AV) = R_w(A) R_w(V)$ gives $\Tr[T J_w^c(AV)] = \Tr[(R_w(A)^\dagger \otimes I) T (R_w(A) \otimes I) J_w^c(V)]$.
Averaging over $A$ yields
\[
 T_{\rm av} := \EE_A\big[(R_w(A)^\dagger \otimes I) T (R_w(A) \otimes I)\big] \;\le\; N_{\rm av} := \EE_A\big[(R_w(A)^\dagger \otimes I) N_r (R_w(A) \otimes I)\big].
\]
Because $N_r = I_{b_r} \otimes \Xi_c$, the final factor $A$ on $b_r$ cancels ($A^\dagger I_{b_r} A = I_{b_r}$), leaving $N_{\rm av} = L_N(S_A)$ where $S_A := \EE_A J_{w'}(A)$ is the $m$-round strategy of $A$.
Similarly, $H := L_N(S_{\mu_H}) = \int_{\U(D)} (R_w(g)^\dagger \otimes I) N_r (R_w(g) \otimes I)\,d\mu_H(g) \ge 0$ commutes with $R_w(g) \otimes I$ for all $g \in \U(D)$, and obeys $\Tr[H J_w^c(W)] = \Tr(S_{\mu_H} N_W') = 1$ for every $W \in \U(D)$ (in particular $\langle\!\langle I|H|I\rangle\!\rangle = 1$).

Because $\operatorname{Err}_{m}(A) \le \delta$, the full trace-norm strategy $m$-norm satisfies $\|S_A - S_{\mu_H}\|_{\diamond m} \le 2\delta$.
By strong semidefinite-programming duality for the strategy $m$-norm \cite[Sec.~4, Eqs.~(1)--(2)]{Gutoski}, there exists a deterministic $m$-round strategy $S \ge 0$ such that $-2\delta S \le S_A - S_{\mu_H} \le 2\delta S$.
Setting $X_\pm := \frac{1}{2}(2\delta S \pm (S_A - S_{\mu_H})) \ge 0$ gives $S_A - S_{\mu_H} = X_+ - X_-$ and $\Tr(N' X_\pm) = \delta$ for every deterministic $m$-round co-strategy $N'$.
Put $E_\pm := L_N(X_\pm) \ge 0$; then $0 \le T_{\rm av} \le N_{\rm av} = H + E_+ - E_- \le H + E_+$, and $\Tr[E_+ J_w^c(W)] = \Tr(X_+ N_W') = \delta$ for every $W \in \U(D)$.

Applying Lemma~\ref{lem:app-perturb} to $0 \le T_{\rm av} \le H + E_+$ yields a single operator $0 \le T_0 \le H$ such that for every $W \in \U(D)$,
\[
 \big|\Tr[(T_{\rm av} - T_0) J_w^c(W)]\big| \;\le\; \Tr(E_+ J_w^c(W)) + 2\sqrt{\Tr(H J_w^c(W))\,\Tr(E_+ J_w^c(W))} = \delta + 2\sqrt{\delta}.
\]
Averaging this estimate over $W \sim V$ and over $W \sim \mu_H$ and applying Lemma~\ref{lem:app-invnorm} to $0 \le T_0 \le H$ gives
\[
 \big|\Tr[T_{\rm av}(J_w^c(V) - J_w^c(\mu_H))]\big| \;\le\; \frac{1}{2}\big\|\Phi_V^{R_w} - \Phi_{\mu_H}^{R_w}\big\|_\diamond + 2(\delta + 2\sqrt{\delta}) \;\le\; \eta + 2\delta + 4\sqrt{\delta} \;\le\; \eta + 2\delta + 4\sqrt{2\delta}.
\]
Since $AVb \sim \mu_H$ whenever $V \sim \mu_H$ for any fixed $A$ and $b$, averaging over $B = b$ bounds the binary acceptance bias against Haar by $\eta + 2\delta + 4\sqrt{2\delta}$ (note that no design hypothesis on $B$ was used).

If instead $w_r \in \{i, t\}$ with $\operatorname{Err}_{j-1}(B) \le \delta$ and $a_j^\to(V^\dagger) \le \eta$, reparametrize $W = AVB \mapsto W^\dagger = B^\dagger V^\dagger A^\dagger$.
This maps the final letter $i \mapsto f$ and $t \mapsto c$, preserves $\operatorname{Err}_{j-1}(B^\dagger) = \operatorname{Err}_{j-1}(B) \le \delta$, and replaces the middle law by $V^\dagger$ with $a_j^\to(V^\dagger) \le \eta$; the preceding case then yields the identical bias bound $\eta + 2\delta + 4\sqrt{2\delta}$.

We now apply this one-sided bound inductively along a chain of $k-1$ two-design seeds.
Let $0 < \eps \le 1$ and set $e_j := 512(\eps/512)^{2^{k-j}}$ for $2 \le j \le k$.
Then $0 < e_2 \le e_3 \le \dots \le e_k = \eps \le 1$, $e_{j-1} = e_j^2/512$, and $e_3/2 \le e_j/2$ for all $3 \le j \le k$.
In chronological order $X; M$, the composed unitary is $U_M U_X$.
We prove by induction on $j \in \{2, \dots, k\}$ that every contiguous subchain $C_{i,j} := X_i; M_i; \dots; M_{i+j-3}; X_{i+j-2}$ containing $j-1$ seeds ($1 \le i \le k - j + 1$) satisfies $\operatorname{Err}_{j}(C_{i,j}) \le e_j$.
The base case $j = 2$ ($C_{i,2} = X_i$) holds by the seed assumption $\operatorname{Err}_{2}(X_i) \le e_2$.
For $3 \le j \le k$, fix a query word of length at most $j$ to $C_{i,j}$. If the final query is $U$ or $U^*$, factor $C_{i,j} = (X_i; M_i); C_{i+1, j-1}$, corresponding to $U_{C_{i,j}} = A V B$ with independent $A := C_{i+1, j-1}$, $V := X_i; M_i$, and $B := I$; by the induction hypothesis $\operatorname{Err}_{j-1}(A) \le e_{j-1}$, and by hypothesis $a_j^\to(V) \le a_k^\to(X_i; M_i) \le e_3/2 \le e_j/2$. If instead the final query is $U^\dagger$ or $U^T$, factor $C_{i,j} = C_{i, j-1}; (M_{i+j-3}; X_{i+j-2})$, corresponding to $U_{C_{i,j}} = A V B$ with $A := I$, $V := M_{i+j-3}; X_{i+j-2}$, and independent $B := C_{i, j-1}$; here $\operatorname{Err}_{j-1}(B) \le e_{j-1}$ and $a_j^\to(V^\dagger) \le a_k^\to((M_{i+j-3}; X_{i+j-2})^\dagger) \le e_3/2 \le e_j/2$. In either case, Part~1 bounds the acceptance bias by
\[
 \frac{e_j}{2} + 2 e_{j-1} + 4\sqrt{2 e_{j-1}}
 = \frac{e_j}{2} + \frac{2 e_j^2}{512} + 4\sqrt{\frac{2 e_j^2}{512}}
 \le e_j\!\left(\frac{1}{2} + \frac{1}{256} + \frac{4}{16}\right)
 = \frac{193}{256}\,e_j \le e_j.
\]
Taking the supremum over all words of length at most $j$ gives $\operatorname{Err}_{j}(C_{i,j}) \le e_j$.
Setting $j = k$ and $i = 1$ yields $\operatorname{Err}_{k}(X_1; M_1; \dots; M_{k-2}; X_{k-1}) \le e_k = \eps$.
\end{proof}

\subsection{Coherently controlled queries and equivalence under phase randomization}\label{app:controlled-equiv}
To upgrade strong measurable-error security from fixed-word uncontrolled queries (Definition~\ref{def:measurable}) to coherently controlled access, consider the direct-sum oracle
\begin{equation}
 \mathcal O(U) := I \oplus U \oplus U^* \oplus U^T \oplus U^\dagger
 \quad \text{on } \mathbb C \oplus \reg^{\oplus 4},
 \label{eq:oracle}
\end{equation}
where the one-dimensional identity branch permits superposed query orientations and unused calls.
Write $s_k(\mathcal E) := \operatorname{Err}_k^{\rm ctrl}(\mathcal E)$ for the supremum, over all $k$-query adaptive quantum combs calling $\mathcal O(U)$ and ending in a binary measurement, of the distinguishing bias $\frac{1}{2}\|\EE_{\mathcal E}[\mathcal T(U)] - \EE_{\mu_H}[\mathcal T(U)]\|_1$.

An uncontrolled call sees only the conjugation channel of a gate, whereas the identity branch of $\mathcal O(U)$ supplies a phase reference.
Without global-phase invariance, uncontrolled and controlled strong security therefore separate, as the next example makes exact.

\begin{prop}[Separation between uncontrolled and controlled strong security]\label{prop:ctrlsep}
Let $d \ge 1$, and let $\mathcal F$ be the law of $V = \theta(U)\,U$ on $\U(d)$, where $U \sim \mu_H$ is Haar-random on $\U(d)$, $\theta(U) := u^*/\abs{u}$ for $u := \bra{0}U\ket{0}$, and $\theta(U) := 1$ if $u = 0$.
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every adaptive quantum experiment querying only uncontrolled $V, V^\dagger, V^*, V^T$ produces the exact same average output state under $\mathcal F$ as under Haar measure $\mu_H$.
\item There exists a one-query experiment calling the controlled unitary $cV = \ketbra{0}{0}_{\mathsf C}\otimes I_{\mathsf Q} + \ketbra{1}{1}_{\mathsf C}\otimes V$ whose average outputs under $\mathcal F$ and $\mu_H$ differ in trace norm by at least
\begin{equation}
 \EE_{U\sim\mu_H}\abs{u} = \frac{\Gamma(3/2)\,\Gamma(d)}{\Gamma(d+1/2)} > 0.
 \label{eq:ctrlgap}
\end{equation}
\end{enumerate}
\end{prop}
\begin{proof}
The choice of $\theta$ is measurable. A scalar phase cancels in each of the four uncontrolled conjugation channels, so the two experiments agree for each draw. For the controlled call use the input $\ket{+}\ket{0}$. After tracing out the system, the control state has diagonal entries $1/2$ and lower off-diagonal entry $\bra{0}V\ket{0}/2=|u|/2$. The corresponding Haar mean is zero by phase invariance. The reduced states therefore differ in trace norm by $\EE |u|$, a lower bound for the joint states.
For $d>1$, the squared moduli of a Haar column are uniform on the simplex~\cite[Appendix~A, Eq.~(A5)]{ZS}. Thus $|u|^2\sim{\rm Beta}(1,d-1)$ and its half moment is $(d-1)B(3/2,d-1)$, giving~\eqref{eq:ctrlgap}. For $d=1$ the modulus is one.
\end{proof}

Proposition~\ref{prop:ctrlsep} explains why global-phase randomization---automatic in any circuit containing even one independent $\mathrm{Haar}(\U(q^2))$ gate---plays an explicit structural role in Theorem~\ref{th:cascade}.
The next lemma establishes the converse equivalence for parallel mixed moments: under $C_{2k+1}$ global-phase invariance, parallel diamond-norm access to $\sigma(U) := 1 \oplus U \oplus U^*$ has zero loss relative to the uncontrolled parallel mixed-moment error $a_k^\to(\mu)$ of~\eqref{eq:parallel_err}.

\begin{lemma}[Parallel phase decontrolling for the direct-sum oracle]\label{lem:app-decontrol}
Let $D \ge 1$, $k \ge 1$, and $q_0 \ge 2k + 1$ be integers, and define the unitary representation $\sigma(U) := 1 \oplus U \oplus U^*$ on $\reg_\sigma := \mathbb C \oplus \mathbb C^D \oplus \mathbb C^D$ for $U \in \U(D)$.
Let $\Phi_\nu^{\sigma,k}(X) := \EE_{U\sim\nu}[\sigma(U)^{\otimes k} X (\sigma(U)^\dagger)^{\otimes k}]$.
Given a Borel probability law $\mu$ on $\U(D)$, let $\mu_{q_0}$ be the law of $\phi U$ where $U \sim \mu$ and $\phi \sim \mathrm{Unif}(C_{q_0})$ ($C_{q_0} := \{e^{2\pi\ii j/q_0} : 0 \le j < q_0\}$) are independent.
Then
\begin{equation}
 \frac{1}{2}\big\|\Phi_{\mu_{q_0}}^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k}\big\|_\diamond \;=\; a_k^\to(\mu).
 \label{eq:app-decontrol}
\end{equation}
In particular, if $\mu$ is already invariant under global phase multiplication $U \mapsto e^{2\pi\ii/q_0} U$ (which holds automatically for every non-empty circuit on $(\mathbb C^q)^{\otimes n}$ containing at least one independent Haar $\U(q^2)$ gate), then $\frac{1}{2}\|\Phi_\mu^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k}\|_\diamond = a_k^\to(\mu)$.
\end{lemma}
\begin{proof}
We first block-diagonalize the direct-sum channel into net phase-charge sectors.
Decompose $\reg_\sigma^{\otimes k} = \bigoplus_{c \in \{0, +, -\}^k} \reg_c$, where $\reg_c \cong (\mathbb C^D)^{\otimes(p(c)+r(c))}$ carries $\mathbb C$ on slots with $c_j = 0$, the first copy of $\mathbb C^D$ on slots with $c_j = +$, and the second copy on slots with $c_j = -$; put $p(c) := |\{j : c_j = +\}|$ and $r(c) := |\{j : c_j = -\}|$.
Let $\Pi_c$ project onto $\reg_c$, write $R_c(U) := \sigma(U)^{\otimes k}|_{\reg_c}$, and define the net phase charge $\Delta(c) := p(c) - r(c) \in \{-k, \dots, k\}$, $\Pi_\Delta := \sum_{c : \Delta(c) = \Delta} \Pi_c$, and $\reg_{\sigma, \Delta} := \ran\,\Pi_\Delta$.
Since $\overline{\phi U} = \phi^{-1}U^*$, we have $R_c(\phi U) = \phi^{\Delta(c)} R_c(U)$, so expanding $X = \sum_{c, c'} \Pi_c X \Pi_{c'}$ yields
\[
 \sigma(\phi U)^{\otimes k} X (\sigma(\phi U)^\dagger)^{\otimes k}
 = \sum_{c, c' \in \{0, +, -\}^k} \phi^{\Delta(c) - \Delta(c')}\, R_c(U)(\Pi_c X \Pi_{c'}) R_{c'}(U)^\dagger.
\]
Because $|\Delta(c) - \Delta(c')| \le 2k < q_0$, averaging over $\phi \sim \mathrm{Unif}(C_{q_0})$ annihilates every pair with $\Delta(c) \ne \Delta(c')$ and leaves $\Delta(c) = \Delta(c')$ unchanged.
By phase invariance of Haar measure, both $\Phi_{\mu_{q_0}}^{\sigma, k}$ and $\Phi_{\mu_H}^{\sigma, k}$ are block-diagonal across the $2k+1$ orthogonal charge sectors $\reg_{\sigma, \Delta}$:
\[
 \Phi_\nu^{\sigma, k}(X) = \sum_{\Delta = -k}^{k} \Phi_\nu^{\sigma, k}\big|_\Delta(\Pi_\Delta X \Pi_\Delta) \qquad (\nu \in \{\mu_{q_0}, \mu_H\}),
\]
with $\Phi_{\mu_{q_0}}^{\sigma, k}|_\Delta = \Phi_\mu^{\sigma, k}|_\Delta$ on every sector $\Delta$.

Next, we embed each charge sector into a single uncontrolled mixed moment via Bell-state padding.
Fix $\Delta \in \{-k, \dots, k\}$.
Every $c \in \{0, +, -\}^k$ with $\Delta(c) = \Delta$ satisfies $p(c) + r(c) = \Delta + 2r(c) \equiv \Delta \pmod 2$ and $p(c) + r(c) \le k$.
Let $M_\Delta \in \{k-1, k\}$ be the largest integer at most $k$ with $M_\Delta \equiv \Delta \pmod 2$, and set $P_\Delta := (M_\Delta + \Delta)/2$ and $R_\Delta := (M_\Delta - \Delta)/2$.
Then $P_\Delta, R_\Delta \in \mathbb Z_{\ge 0}$, $P_\Delta - R_\Delta = \Delta$, $P_\Delta + R_\Delta = M_\Delta \le k$, and for every $c$ with $\Delta(c) = \Delta$ the forward and conjugate deficits are identical:
\[
 d(c) := P_\Delta - p(c) = R_\Delta - r(c) = \frac{M_\Delta - (p(c) + r(c))}{2} \in \mathbb Z_{\ge 0}.
\]
The maximally entangled state $|\Omega_D\rangle := D^{-1/2}\sum_{x=1}^D |x\rangle|x\rangle \in \mathbb C^D \otimes \mathbb C^D$ satisfies $(U \otimes U^*)|\Omega_D\rangle = |\Omega_D\rangle$ for every $U \in \U(D)$.
Introduce a label register $\reg_{{\rm tag}, \Delta} := \operatorname{span}\{|c\rangle : \Delta(c) = \Delta\}$ with orthonormal basis $\{|c\rangle\}$, and define the linear map
\[
 V_\Delta : \reg_{\sigma, \Delta} \longrightarrow (\mathbb C^D)^{\otimes P_\Delta} \otimes (\mathbb C^D)^{\otimes R_\Delta} \otimes \reg_{{\rm tag}, \Delta}
\]
on each summand $\reg_c$ by routing the $p(c)$ forward registers into the first $p(c)$ slots of $(\mathbb C^D)^{\otimes P_\Delta}$ (in order), routing the $r(c)$ conjugate registers into the first $r(c)$ slots of $(\mathbb C^D)^{\otimes R_\Delta}$ (in order), inserting $d(c)$ copies of $|\Omega_D\rangle$ across the paired remaining slots $(p(c)+j, r(c)+j)$ ($1 \le j \le d(c)$), and tensoring with $|c\rangle \in \reg_{{\rm tag}, \Delta}$.
Distinct $c \ne c'$ have orthogonal images because of $|c\rangle$, so $V_\Delta^\dagger V_\Delta = I_{\reg_{\sigma,\Delta}}$.
Moreover, by $(U \otimes U^*)|\Omega_D\rangle = |\Omega_D\rangle$, $V_\Delta$ intertwines the group actions exactly:
\[
 \big(R_{P_\Delta, R_\Delta}(U) \otimes I_{{\rm tag}, \Delta}\big)\, V_\Delta = V_\Delta\,\big(\sigma(U)^{\otimes k}\big|_{\reg_{\sigma,\Delta}}\big) \qquad \forall\, U \in \U(D).
\]
Choosing an arbitrary density matrix $\tau_\Delta$ on $\reg_{\sigma,\Delta}$, the $U$-independent channels $\mathcal V_\Delta(X) := V_\Delta X V_\Delta^\dagger$ and $\mathcal R_\Delta(Y) := V_\Delta^\dagger Y V_\Delta + \Tr((I - V_\Delta V_\Delta^\dagger)Y)\tau_\Delta$ therefore satisfy
\[
 \Phi_\nu^{\sigma, k}\big|_\Delta = \mathcal R_\Delta \circ \big(\Phi_\nu^{P_\Delta, R_\Delta} \otimes \id_{{\rm tag}, \Delta}\big) \circ \mathcal V_\Delta \qquad (\nu \in \{\mu, \mu_H\}).
\]

We now deduce the diamond-norm equality \eqref{eq:app-decontrol}.
Because $\Phi_{\mu_{q_0}}^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k}$ is Hermitian-preserving, its diamond norm is attained on normalized states~\cite{Wat}.
For any finite-dimensional reference $\reg_R$ and any density operator $\rho$ on $\reg_\sigma^{\otimes k} \otimes \reg_R$, set $w_\Delta := \Tr((\Pi_\Delta \otimes I_R)\rho)$ and $\rho_\Delta := w_\Delta^{-1}(\Pi_\Delta \otimes I_R)\rho(\Pi_\Delta \otimes I_R)$ (for $w_\Delta > 0$).
By orthogonality of the charge sectors,
\[
 \frac{1}{2}\big\|\big((\Phi_{\mu_{q_0}}^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k}) \otimes \id_R\big)(\rho)\big\|_1
 = \sum_{\Delta : w_\Delta > 0} w_\Delta \cdot \frac{1}{2}\big\|\big((\Phi_\mu^{\sigma, k}|_\Delta - \Phi_{\mu_H}^{\sigma, k}|_\Delta) \otimes \id_R\big)(\rho_\Delta)\big\|_1.
\]
If $M_\Delta = 0$ (which occurs only when $k = 1, \Delta = 0$), both channels equal $\id$ and the summand vanishes; otherwise $1 \le P_\Delta + R_\Delta = M_\Delta \le k$, so trace-norm contractivity of $\mathcal R_\Delta \otimes \id_R$ gives
\[
 \frac{1}{2}\big\|\big((\Phi_\mu^{\sigma, k}|_\Delta - \Phi_{\mu_H}^{\sigma, k}|_\Delta) \otimes \id_R\big)(\rho_\Delta)\big\|_1
 \;\le\; \frac{1}{2}\big\|\Phi_\mu^{P_\Delta, R_\Delta} - \Phi_{\mu_H}^{P_\Delta, R_\Delta}\big\|_\diamond \;\le\; a_k^\to(\mu).
\]
Summing over $\Delta$ gives $\frac{1}{2}\|\Phi_{\mu_{q_0}}^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k}\|_\diamond \le a_k^\to(\mu)$.
Conversely, for any $(p, r)$ with $1 \le p + r \le k$, embedding states into a single block $\reg_c \otimes \reg_R$ with $p(c) = p$ and $r(c) = r$ (where global phases cancel identically) yields $\frac{1}{2}\|\Phi_{\mu_{q_0}}^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k}\|_\diamond \ge \frac{1}{2}\|\Phi_\mu^{p,r} - \Phi_{\mu_H}^{p,r}\|_\diamond$, proving \eqref{eq:app-decontrol}.
Finally, if a circuit contains at least one independent Haar gate $g_e \sim \mathrm{Haar}(\U(q^2))$, multiplying $g_e$ by $e^{2\pi\ii/q_0}$ preserves the gate law while multiplying the full unitary $U$ by $e^{2\pi\ii/q_0}$, so $\mu_{q_0} = \mu$.
\end{proof}

\subsection{Proof of Theorem~\ref{th:cascade}}
When circuit reversal $U = U_1^\dagger U_2$ is admissible, the two-factor cascade eliminates both the $k-1$ seeds and the doubly exponential precision ladder $e_2 = 512(\eps/512)^{2^{k-2}}$, while upgrading security via Lemma~\ref{lem:app-decontrol} directly to coherently controlled queries $\mathcal O(U)$ in~\eqref{eq:oracle}.
We now prove Theorem~\ref{th:cascade}: if $U_1 \sim \mu_1$ and $U_2 \sim \mu_2$ are independent random unitaries on $\U(D)$, each invariant under global phase multiplication by $e^{2\pi\ii/(2k+1)}$, with $a_k^\to(\mu_1) \le \eta_1$ and $a_k^\to(\mu_2) \le \eta_2$, then the cascade $U = U_1^\dagger U_2$ satisfies
\begin{equation}
 \operatorname{Err}_k^{\rm ctrl}(U_1^\dagger U_2) \;\le\; (2k + 1)\big(\sqrt{2\eta_1} + \sqrt{2\eta_2}\big) \;\le\; 9k\sqrt{\max(\eta_1, \eta_2)},
 \label{eq:app-cascade-lift}
\end{equation}
and if $U_1, \dots, U_{2m} \stackrel{\rm i.i.d.}{\sim} \mu$ are global-phase invariant with $a_k^\to(\mu) \le \eta < 1/2$, then
\begin{equation}
 s_k\big((U_1\cdots U_m)^\dagger(U_{m+1}\cdots U_{2m})\big) \;\le\; (4k + 2)(2\eta)^{m/2}.
 \label{eq:app-cascade-amp}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:cascade}]
Write $G := \U(D)$ with normalized Haar measure $\mu_H$, and let $\sigma(g) := 1 \oplus g \oplus \bar g$ on $\reg_\sigma := \mathbb C \oplus \mathbb C^D \oplus \mathbb C^D$.
Because $\sigma(g)^{-1} = \sigma(g)^\dagger = 1 \oplus g^\dagger \oplus g^T$, the coherently controlled oracle $\mathcal O(g) = 1 \oplus g \oplus g^\dagger \oplus \bar g \oplus g^T$ embeds isometrically as a subrepresentation of $\sigma(g) \oplus \sigma(g)^{-1}$.

We begin by purifying the adaptive tester and invoking Lemma~\ref{lem:app-decontrol}.
Fix any finite-memory $k$-query adaptive experiment calling $\mathcal O(U)$ and ending in a binary measurement $\{T, I-T\}$.
Purifying the initial state and taking Stinespring unitary dilations of all intermediate channels (absorbing all environments into a finite-dimensional memory register $\mathsf M$) realizes the acceptance probability identically for every $U \in G$ by a pure unitary query algorithm on $\mathcal K := (\reg_\sigma \oplus \reg_\sigma)\otimes\mathsf M$: starting from a unit vector $|\psi_0\rangle \in \mathcal K$, it alternates $k$ applications of $\widetilde{\mathcal O}(U) := (\sigma(U) \oplus \sigma(U)^{-1})\otimes I_{\mathsf M}$ with fixed unitaries $W_1, \dots, W_k \in \U(\mathcal K)$, producing unit states $|\psi_j(g)\rangle \in \mathcal K$ after $j$ queries ($0 \le j \le k$).
By Lemma~\ref{lem:app-decontrol} (with $q_0 = 2k+1$), global-phase invariance of $\mu_1, \mu_2$ gives
\[
 \frac{1}{2}\big\|\Phi_{\mu_i}^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k}\big\|_\diamond = a_k^\to(\mu_i) \le \eta_i \qquad (i \in \{1, 2\}).
\]

We next construct a single universal isometry approximating each factor on all equivariant functions simultaneously.
For $0 \le j \le k$, let $\mathcal V_j \subseteq L^2(G, \mu_H)$ be the linear span of the matrix coefficients $g \mapsto \langle u|\sigma(g)^{\otimes j}|v\rangle$ ($u, v \in \reg_\sigma^{\otimes j}$), and put $\mathcal V := \mathcal V_k$.
Because $\sigma$ contains the trivial representation $1$ and is self-conjugate ($\bar\sigma \cong \sigma$), the subspaces $\mathcal V_j$ are finite-dimensional, nested ($\mathcal V_0 \subseteq \mathcal V_1 \subseteq \dots \subseteq \mathcal V_k = \mathcal V$), invariant under left and right group translations, and satisfy $\mathcal V_1 \cdot \mathcal V_j \subseteq \mathcal V_{j+1}$; moreover every entry of $\sigma(g)^{-1} = \sigma(g)^\dagger$ lies in $\mathcal V_1$.
For any Borel probability measure $\mu$ on $G$, restricting continuous functions in $\mathcal V$ defines a bounded operator $R_\mu : \mathcal V \to L^2(G, \mu)$ with finite-dimensional range $\mathcal W_\mu := R_\mu(\mathcal V)$.
For any finite-dimensional Hilbert space $\mathcal K'$, identify $\mathcal V \otimes \mathcal K'$ with functions $\phi : G \to \mathcal K'$ having coordinates in $\mathcal V$ and norm $\|\phi\|^2 = \int_G \|\phi(g)\|^2\,d\mu_H(g)$, writing $R_\mu$ for $R_\mu \otimes I_{\mathcal K'}$.
Call $\phi \in \mathcal V \otimes \mathcal K'$ \emph{equivariant} if $\phi(hg) = S(h)\phi(g)$ for some continuous unitary representation $S : G \to \U(\mathcal K')$.

We claim that whenever $\frac{1}{2}\|\Phi_\mu^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k}\|_\diamond \le \eta$, there exists an isometry $J : \mathcal V \to \mathcal K_\mu := L^2(G, \mu) \oplus \mathcal V$ (identifying $R_\mu v$ with $(R_\mu v, 0)$) such that
\begin{equation}
 \big\|(R_\mu - J)\phi\big\| \;\le\; \sqrt{2\eta}\,\|\phi\|
 \label{eq:app-equiv-iso}
\end{equation}
for every finite-dimensional $\mathcal K'$ and every equivariant $\phi \in \mathcal V \otimes \mathcal K'$.
To see this, put $\mathcal X := \reg_\sigma^{\otimes k}$.
For any finite-dimensional $\mathcal Y$ and unit vector $\psi \in \mathcal X \otimes \mathcal Y$, the function $\phi_\psi(g) := (\sigma(g)^{\otimes k}\otimes I_{\mathcal Y})\psi \in \mathcal V \otimes \mathcal X \otimes \mathcal Y$ purifies $\rho_{\mu_H}(\psi) := (\Phi_{\mu_H}^{\sigma, k}\otimes\id_{\mathcal Y})(|\psi\rangle\langle\psi|)$, while $R_\mu \phi_\psi$ purifies $\rho_\mu(\psi) := (\Phi_\mu^{\sigma, k}\otimes\id_{\mathcal Y})(|\psi\rangle\langle\psi|)$.
Use the common environment $\mathcal W_\mu\oplus\mathcal V$, placing the two dilations in the respective summands. Its dimension is at least the sum of the two Kraus ranks. Stinespring continuity~\cite{KSW}, in the form of Ref.~\cite[Proposition~1, Eq.~(5)]{vomEnde}, gives a unitary on this environment aligning the Haar dilation with the other to operator-norm error at most
$\|\Phi_\mu^{\sigma,k}-\Phi_{\mu_H}^{\sigma,k}\|_\diamond^{1/2}\le\sqrt{2\eta}$.
Restrict that unitary to the Haar summand and include its range in $\mathcal K_\mu$ to obtain $J$. Tensoring with $I_{\mathcal Y}$ preserves the norm, so
$\|(R_\mu-J)\phi_\psi\|\le\sqrt{2\eta}\|\psi\|$
for every reference and every $\psi$.
Now let $\phi \in \mathcal V \otimes \mathcal K'$ be any nonzero equivariant function with representation $S : G \to \U(\mathcal K')$, and pass to the $S$-invariant subspace $\mathcal K_0 := \operatorname{span}\{\phi(g) : g \in G\}$.
Every matrix coefficient $g \mapsto \langle v|S(g)\phi(h)\rangle = \langle v|\phi(gh)\rangle$ lies in $\mathcal V$ by right-translation invariance of $\mathcal V$.
By Peter--Weyl / Schur orthogonality on the compact group $G$, every irreducible subrepresentation of $S|_{\mathcal K_0}$ must occur in $\sigma^{\otimes k}$, so there exist a finite-dimensional multiplicity space $\mathcal Y$ and an $S$-intertwining isometry $T : \mathcal K_0 \to \mathcal X \otimes \mathcal Y$ with $T S(g) = (\sigma(g)^{\otimes k}\otimes I_{\mathcal Y}) T$.
Setting $\psi := T\phi(I_D)$ gives $\|\psi\| = \|\phi(I_D)\| = \|\phi\|$ and $(I_{\mathcal V}\otimes T)\phi = \phi_\psi$, whence $\|(R_\mu - J)\phi\| = \|(R_\mu - J)\phi_\psi\| \le \sqrt{2\eta}\,\|\phi\|$, establishing \eqref{eq:app-equiv-iso}.

These isometries commute approximately with pointwise multiplication on diagonally equivariant functions.
Applying the preceding bound to $\mu_1, \mu_2$ yields isometries $J_i : \mathcal V \to \mathcal K_i := L^2(G, \mu_i) \oplus \mathcal V$ satisfying $\|(R_i - J_i)\phi\| \le \delta_i\|\phi\|$ on equivariant functions, where $R_i := R_{\mu_i}$ and $\delta_i := \sqrt{2\eta_i}$ ($i = 1, 2$).
Put $J := J_1 \otimes J_2 : \mathcal V \otimes \mathcal V \to \mathcal K_1 \otimes \mathcal K_2$ and $R := R_1 \otimes R_2$.
Call $u \in \mathcal V \otimes \mathcal V \otimes \mathcal K'$ \emph{diagonally equivariant} if $u(h g_1, h g_2) = S(h) u(g_1, g_2)$ for a continuous unitary representation $S$.
For a continuous map $M : G \to \U(\mathcal K')$, put $(M_i u)(g_1, g_2) := M(g_i) u(g_1, g_2)$ ($i = 1, 2$), and let $\widehat M_i$ be the unitary on $\mathcal K_1 \otimes \mathcal K_2 \otimes \mathcal K'$ acting as pointwise multiplication by $M(g_i)$ on the $L^2(G, \mu_i)$ summand of $\mathcal K_i$ and as identity on the $\mathcal V$ summand.
If $u$ and $M_1 u$ lie in $\mathcal V \otimes \mathcal V \otimes \mathcal K'$ and are diagonally equivariant, then viewing $u$ as $\tilde u : g_1 \mapsto u(g_1, \cdot) \in \mathcal V \otimes \mathcal K'$ gives $\tilde u(h g_1) = (L_h \otimes S(h))\tilde u(g_1)$, where $(L_h f)(g_2) := f(h^{-1} g_2)$ is unitary on $\mathcal V$.
Hence $\tilde u$ is equivariant, and since $J_2$ is an isometry, \eqref{eq:app-equiv-iso} gives $\|(R_1 \otimes J_2)u - Ju\| = \|(R_1 - J_1)\tilde u\| \le \delta_1\|u\|$, and similarly for $M_1 u$.
Since $\widehat M_1$ is unitary and obeys $\widehat M_1(R_1 \otimes J_2)u = (R_1 \otimes J_2) M_1 u$, the triangle inequality gives
\begin{equation}
 \big\|\widehat M_1 J u - J M_1 u\big\| \;\le\; \big\|\widehat M_1\big(Ju - (R_1 \otimes J_2)u\big)\big\| + \big\|(R_1 \otimes J_2) M_1 u - J M_1 u\big\| \;\le\; 2\delta_1\|u\|,
 \label{eq:app-halfstep}
\end{equation}
and symmetrically $\|\widehat M_2 J u - J M_2 u\| \le 2\delta_2\|u\|$ when $u, M_2 u$ are diagonally equivariant.

We now run a hybrid argument across the $k$ adaptive queries to $U = U_1^\dagger U_2$.
Set $u_j(g_1, g_2) := |\psi_j(g_1^{-1} g_2)\rangle \in \mathcal K$ ($0 \le j \le k$).
By induction, $u_j \in \mathcal V_j \otimes \mathcal V_j \otimes \mathcal K$ and $u_j(h g_1, h g_2) = u_j(g_1, g_2)$ (trivially diagonally equivariant).
Put $d_j := \|R u_j - J u_j\|$.
At $j = 0$, $u_0 = \one \otimes \one \otimes |\psi_0\rangle$ with constant $\one \in \mathcal V_0$, so \eqref{eq:app-equiv-iso} gives $d_0 \le \|((R_1 - J_1)\otimes R_2) u_0\| + \|(J_1\otimes(R_2 - J_2)) u_0\| \le \delta_1 + \delta_2$.
For $0 \le j < k$, split $\mathcal K = \mathcal K_+ \oplus \mathcal K_-$ according to $\sigma(g) \oplus \sigma(g)^{-1}$ and write $u_j = u_+ + u_-$.
On $\mathcal K_+$, the query factors as $u_+ \mapsto v_+ := (\sigma(g_2)\otimes I_{\mathsf M})u_+ \mapsto (\sigma(g_1)^{-1}\otimes I_{\mathsf M})v_+ =: u'_+$, with $u_+, v_+, u'_+ \in \mathcal V\otimes\mathcal V\otimes\mathcal K_+$ and $v_+(h g_1, h g_2) = (\sigma(h)\otimes I_{\mathsf M})v_+(g_1, g_2)$ diagonally equivariant; applying \eqref{eq:app-halfstep} twice gives $\|\widehat O_+ J u_+ - J u'_+\| \le (2\delta_1 + 2\delta_2)\|u_+\|$ for $\widehat O_+ := \widehat{\sigma_1^{-1}}\widehat{\sigma_2}$.
On $\mathcal K_-$, factoring $\sigma(g_1^{-1} g_2)^{-1} = \sigma(g_2)^{-1}\sigma(g_1)$ gives $\|\widehat O_- J u_- - J u'_-\| \le (2\delta_1 + 2\delta_2)\|u_-\|$ for $\widehat O_- := \widehat{\sigma_2^{-1}}\widehat{\sigma_1}$.
Putting $\widehat O := \widehat O_+ \oplus \widehat O_-$ (unitary, satisfying $\widehat O R u_j = R(u'_+ + u'_-)$), orthogonality of $\mathcal K_\pm$ yields $\|\widehat O J u_j - J(u'_+ + u'_-)\| \le 2\delta_1 + 2\delta_2$.
Since $W_{j+1}$ acts on $\mathcal K$ and commutes with $R$ and $J$,
\[
 d_{j+1} = \big\|\widehat O R u_j - J(u'_+ + u'_-)\big\| \;\le\; \big\|\widehat O(R u_j - J u_j)\big\| + \big\|\widehat O J u_j - J(u'_+ + u'_-)\big\| \;\le\; d_j + 2\delta_1 + 2\delta_2.
\]
Inducting from $j = 0$ to $j = k$ yields $d_k \le (2k+1)(\delta_1 + \delta_2) = (2k+1)(\sqrt{2\eta_1} + \sqrt{2\eta_2})$.
Finally, $R u_k$ purifies $\rho_{\rm real} := \EE_{U_1\sim\mu_1, U_2\sim\mu_2}[|\psi_k(U_1^\dagger U_2)\rangle\langle\psi_k(U_1^\dagger U_2)|]$ and $J u_k$ purifies $\rho_{\rm ideal} := \EE_{g\sim\mu_H}[|\psi_k(g)\rangle\langle\psi_k(g)|]$ (by Haar invariance of $g_1^{-1} g_2$), so monotonicity of trace distance under partial trace gives
\[
 \frac{1}{2}\|\rho_{\rm real} - \rho_{\rm ideal}\|_1 \;\le\; \sqrt{1 - |\langle R u_k | J u_k\rangle|^2} \;\le\; \|R u_k - J u_k\| = d_k \;\le\; (2k+1)\big(\sqrt{2\eta_1} + \sqrt{2\eta_2}\big),
\]
and $(2k+1)\cdot 2\sqrt{2\eta} \le 6\sqrt{2}\,k\sqrt{\eta} \le 9k\sqrt{\eta}$ for all $k \ge 1$, proving \eqref{eq:app-cascade-lift}.

Finally, we deduce the $2m$-factor exponential amplification bound \eqref{eq:app-cascade-amp}.
Let $\mu^{*m}$ be the law of $U_1\cdots U_m$ for $U_1, \dots, U_m \stackrel{\rm i.i.d.}{\sim} \mu$.
Then $\mu^{*m}$ inherits global-phase invariance under $C_{2k+1}$, and by Haar bi-invariance $\Phi_\mu^{\sigma, k}\Phi_{\mu_H}^{\sigma, k} = \Phi_{\mu_H}^{\sigma, k}\Phi_\mu^{\sigma, k} = (\Phi_{\mu_H}^{\sigma, k})^2 = \Phi_{\mu_H}^{\sigma, k}$, giving $\Phi_{\mu^{*m}}^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k} = (\Phi_\mu^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k})^m$.
Submultiplicativity of the diamond norm and Lemma~\ref{lem:app-decontrol} yield
\[
 \frac{1}{2}\big\|\Phi_{\mu^{*m}}^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k}\big\|_\diamond \;\le\; \frac{1}{2}\big\|\Phi_\mu^{\sigma, k} - \Phi_{\mu_H}^{\sigma, k}\big\|_\diamond^m \;\le\; \frac{1}{2}(2\eta)^m.
\]
Applying \eqref{eq:app-cascade-lift} with $\mu_1 = \mu_2 = \mu^{*m}$ and $\eta_1 = \eta_2 = \frac{1}{2}(2\eta)^m$ gives \eqref{eq:app-cascade-amp}.
\end{proof}

\begin{remark}[The two uses of the comparison]\label{rem:app-cascade-compare}
Lemma~\ref{lem:app-decontrol} explains the role of phase symmetry in passing to controlled calls. Remark~\ref{rem:lean} specifies the query model of the formal circuit theorem.

Theorem~\ref{th:cascade} and Section~\ref{adaptive} play complementary roles in the paper: Theorem~\ref{th:cascade} accepts arbitrary black-box parallel diamond-norm bounds $a_k^\to(\mu_i) \le \eta_i$ with no assumption on how the parallel ensemble was constructed (yielding square-root error $O(k\sqrt\eta)$ and exponential amplification from constant $\eta < 1/2$), whereas Theorem~\ref{th:cancel} in Section~\ref{adaptive} exploits simultaneous draw-register alignment to sharpen the two-factor cancellation to quadratic error $(144k^2+4)\theta^2$, enabling a two-query seed precision linear in $\eps$ for fixed periodic sweeps.
The one-sided argument uses estimates in a single chronological order. For periodic sweeps the two-sided argument can analyze both orientations without changing the physical schedule.
\end{remark}

\section{Independent random matchings on the complete graph}\label{sec:iid}

In each layer choose a uniform matching of size $m=\lfloor n/2\rfloor$ on the complete graph, independently of the past. Thus one uniformly chosen site is idle when $n$ is odd. Place independent Haar gates on all matched pairs. We prove Theorem~\ref{th:other}(ii), namely
\begin{equation}
 T_k(\eps)\le C_q k\log(2k)\log(2nk/\eps)
 \qquad(k\ge2,\ 0<\eps\le1).
 \label{eq:iiddepth}
\end{equation}
The two-query input is Lemma~\ref{lem:iidseed}. The main issue for the remaining layers is that a single matching is disconnected. We compare its output with an independent edge by leaving the gates at the endpoints of that edge until last.

\subsection{Exposing the last two gates}

Let $M$ denote a fresh matching. Give its edges an independent uniform order $e_1,\ldots,e_m$. Consider either of the following updates at an edge $e$, writing $w$ for the value immediately before the update:
\[
\begin{array}{c|c|c|c}
  w & T_ew & d_e(w) & \mathrm{dist}(w,w')\\ \hline
  \text{state }\xi & E_e\xi & D(\xi\|E_e\xi)& \sqrt{\Ltest(\xi,\xi')}\\
  \text{vector }v & P_ev & \|(I-P_e)v\|^2& \|v-v'\|
\end{array}
\]
Here $P_e$ is the edge Haar projection in any of the representations covered by the uniform path gap, and $P_*$ is the full Haar projection. In either row $T_e$ is idempotent and contractive for the indicated metric, and $\mathrm{dist}(w,T_ew)^2\le d_e(w)$. At a disjoint edge $f$, $d_e(T_fw)\le d_e(w)$ by commutation and contraction. Write $w_j=T_{e_j}w_{j-1}$, with $w_0$ fixed, and let
\[
 a_j=\EE d_{e_j}(w_{j-1}),\qquad \mathcal D=\sum_{j=1}^m a_j .
\]
The chain rule~\eqref{chain} and orthogonal projection, respectively, identify $\mathcal D$ with the mean decrease in $d_E$ or in squared norm.

\begin{lemma}[An independent edge]\label{lem:iidedge}
For an independent uniform edge $g$ of the complete graph,
\begin{equation}
 \EE\,\mathrm{dist}(w_m,T_gw_m)^2\le C\mathcal D/n .
 \label{eq:iidedge}
\end{equation}
\end{lemma}
\begin{proof}
The numbers $a_j$ are nonincreasing. Indeed, omit the update at $e_j$ when estimating the next defect and then exchange $e_j,e_{j+1}$ in law. Consequently $a_j\le\mathcal D/j$.

Let $t$ count the edges of $M$ meeting $g$. Then $1\le t\le2$, since at most one vertex is unmatched. Order the $m-t$ other edges first and the $t$ incident edges last, uniformly within each group. This leaves $w_m$ unchanged. Conditional on $t$, the resulting list has the ordinary uniform law on ordered matchings by permutation symmetry. Given also its first $m-t$ edges, $g$ is uniform among pairs of the remaining vertices, again by permutation symmetry. No conditioning on the last $t$ edges is needed.

Let $w'$ be the value after this prefix. Conditional on $t$, the expected defect $d_g(w')$ equals $a_{m-t+1}$. The expected sum of the defects incurred on the last $t$ edges is $\sum_{i=m-t+1}^m a_i$. Both bounds are $O(\mathcal D/n)$, since $m-t+1\ge m/2$. The triangle inequality and contraction give
\[
 \mathrm{dist}(w_m,T_gw_m)\le
 2\,\mathrm{dist}(w_m,w')+\mathrm{dist}(w',T_gw').
\]
The first distance on the right is bounded by the sum of at most two step lengths. Squaring and averaging proves~\eqref{eq:iidedge}.
\end{proof}

The next lemma upgrades the representation-uniform path gap (extended to all $q\ge 2$ in Appendix~\ref{sec:allq} from Refs.~\cite{BH,DF}) from fixed one-dimensional brickwork~\cite[Theorem~4.18]{BH} and $\Theta(1/n)$ single-pair all-to-all steps~\cite[Theorem~4.1]{BH} to a constant $\Omega_q(1)$ gap for a single disconnected uniform random matching layer.

\begin{lemma}[Gap for a random layer]\label{lem:iidgap}
Write $P_M=\prod_{e\in M}P_e$. There is $\kappa_q<1$, independent of $n$ and of the representation, such that
\[
 \|\EE_M P_M-P_*\|\le\kappa_q .
\]
\end{lemma}
\begin{proof}
Take $P_*v=0$. Since $P_*P_M=P_*$, the path gap applied along an independent uniform ordering of all the vertices gives
\[
 c_q\EE\|P_Mv\|^2
 \le (n-1)\EE\|(I-P_g)P_Mv\|^2
 \le C\big(\|v\|^2-\EE\|P_Mv\|^2\big).
\]
Here each path edge has uniform marginal, and the last bound is~\eqref{eq:iidedge}. The mean of the projections is positive and its quadratic form at $v$ is $\EE\|P_Mv\|^2$, as required.
\end{proof}

\subsection{Entropy on a uniform set of sites}

Suppose $n\ge C_0\log(2nk/\theta)$, where $C_0$ is sufficiently large that $n>4B$, with $B=\lceil A_0\log(2k)\rceil$ as in the localization argument. Start from a harmonic state $\rho_0=\sigma$ satisfying~\eqref{tail}. Conditional on the matchings through layer $s$, average over the gates to obtain the random state $\rho_s$. In this section define
\[
 x_s=\EE d_E(\rho_s),\qquad D_s=x_{s-1}-x_s,\qquad
 y_s=\frac nB\,\EE d_{F_A}(\rho_s),
\]
where $A$ is an independent uniform set of $2B$ sites. In particular $E\rho_s=E\sigma$ for every history. We first show
\begin{align}
 x_s&\le 2y_s,\qquad y_s\le Cnk, \label{eq:iidxy}\\
 y_s&\le C kB D_s+\frac nB\,\EE D(E_A\rho_s\|F_A\rho_s). \label{eq:iidbalance}
\end{align}
For the first inequality order the sites uniformly, split them into blocks of $B$ with a possibly shorter last block, and apply the overlapping-block argument of Lemma~\ref{l:sweep} before enlarging the adjacent pairs of blocks. Every overlap used in~\eqref{glue} still has $B$ sites. There are at most $n/B$ adjacent pairs and each can be padded uniformly to $2B$ sites. Use nesting and average over the order. The upper bound on $y_s$ follows from~\eqref{index}.

Apply~\eqref{local} to $E_A$ on a uniform path through $A$. Each edge is marginally uniform on the complete graph and independent of the layers. By Lemma~\ref{lem:iidedge} for states, conditional first on $\rho_{s-1}$,
\[
 \EE d_{E_A}(\rho_s)\le Ck B(2B-1)\EE\Ltest(\rho_s,E_g\rho_s)
 \le CkB^2D_s/n .
\]
Splitting $d_{F_A}$ at $E_A$ gives~\eqref{eq:iidbalance}. We will also use the following estimate for a uniform set $U$ of $u\ge2$ sites independent of $\rho_h$:
\begin{equation}
 \EE d_{F_U}(\rho_h)
 \le Cku^2\,\EE d_{F_g}(\rho_h)
 \le Cku^2(B/n)y_h .
 \label{eq:iidsource}
\end{equation}
Indeed, apply~\eqref{local} to $F_U$ on a uniform path, use~\eqref{metric}, and extend its uniform edge to a uniform $2B$-set.

\subsection{Transport through independent layers}

For $pr>0$, use~\eqref{pairbound} and unfold~\eqref{move} backwards starting from the single random set $A$ at layer $s$. Traverse each matching in independent uniform order. At a crossing choose either endpoint fairly and copy its membership to both endpoints. Stop at size zero, at size $n$, or at time zero. We claim that, with $\gamma<1$ independent of $k,n$ and a polynomial $P_0$ in $n,k,1/\theta$,
\begin{equation}
 y_s\le CkB D_s+
 Ck^7q^{-2B}\sum_{j=0}^{s-1}\gamma^j y_{s-j-1}
 +P_0\big(e^{-cs/k}+q^{-n}\big).
 \label{eq:iidconv}
\end{equation}
For $pr=0$ the last term of~\eqref{eq:iidbalance} vanishes and this inequality already holds.

\paragraph{Crossings and terminal terms.}
Conditional on any nonempty proper set at the entrance to a fresh layer, there is a crossing with probability at least $1/2$. A specified vertex of the smaller side is matched across the cut with probability equal to the size of the opposite side divided by $n-1$ for even $n$, or by $n$ for odd $n$. Disjointness guarantees that the number of crossing gates is determined by the entering set and the matching. Thus for the discount $\lambda$ of~\eqref{move} the expected surviving weight after $j$ layers is at most $\gamma^j$, where $\gamma=(1+\sup_{k\ge2}\lambda)/2<1$.

The terminal bounds in Lemma~\ref{l:walk} hold pointwise in the matching history. Full size contributes at most $P_0 q^{-n}$ by harmonicity. For the time-zero term, the function $a\mapsto(q\alpha)^a$, killed at sizes zero and $n$, contracts with the discount by a factor at most $1-c/k$ per crossing. The preceding crossing probability gives a factor at most $1-c/(2k)$ per layer. Its starting value $(q\alpha)^{2B}$ is polynomial in $k$. This proves the terminal contribution in~\eqref{eq:iidconv}, including the prefactor from~\eqref{eq:iidbalance}.

\paragraph{Source terms.}
Consider a crossing at layer $h=s-j$, after $r'$ crossings in the reverse traversal. Let $S$ be the current set of size $a$, let $S_+$ add the outside endpoint, and write $\xi$ for the state just before this gate in chronological order. Enlarge $S_+$ to $U$ by including the other endpoint of each earlier gate in this layer that meets $S_+$. Since this is a matching, $2\le |U|\le 2(a+1)$, and every earlier gate is internal or disjoint from $U$. Consequently
\[
 d_{F_{S_+}}(\xi)\le d_{F_U}(\xi)\le d_{F_U}(\rho_{h-1}).
\]
The first inequality is nesting. For the second, the earlier gates commute with $F_U$, since $F_U$ absorbs every internal $E_e$, and data processing applies.

The root set, the matchings from $h$ through $s$, their orders and the fair coins are independent of $\rho_{h-1}$. Their joint law is invariant under every permutation of the sites. Thus at any specified reverse gate position, conditional on a crossing, the sizes $a,|U|$ and the count $r'$, the set $U$ is uniform and still independent of $\rho_{h-1}$. Apply~\eqref{eq:iidsource} under this conditioning. The mean discounted source in~\eqref{move} at that position is bounded by
\[
 C k^5\lambda^{r'}(a+1)^3q^{-a}(B/n)y_{h-1}
 \le C k^5\lambda^{r'}(B/n)y_{h-1}.
\]
If $r_0$ crossings precede this layer, the sum of the weights over its crossings is at most $\lambda^{r_0}/(1-\lambda)$ while the walk is active. Its expectation is at most $C\gamma^j$. Multiplication by the initial factor $(n/B)Cpr\,q^{-2B}$ in~\eqref{eq:iidbalance} and~\eqref{pairbound} proves~\eqref{eq:iidconv}.

\subsection{Completing the depth estimate}

Taking $A_0$ sufficiently large makes the convolution coefficient in~\eqref{eq:iidconv} uniformly small. Lemma~\ref{l:sum} applied to~\eqref{eq:iidconv} with~\eqref{eq:iidxy} and the weight used in Theorem~\ref{th:entropy} gives $x_N\le\theta^2/256$ for $N=\lceil C_qk\log(2k)\log(2nk/\theta)\rceil$. Since the reference $E\sigma$ is common to all histories, convexity gives
\[
 D(\EE\rho_N\|E\sigma)\le x_N .
\]
This is the harmonic estimate for the actual averaged circuit. Lemma~\ref{lem:iidgap} supplies the contraction for reassembling the sectors and also the direct $O_q(kn+\log(1/\theta))$ bound when $n<C_0\log(2nk/\theta)$. The proof of Theorem~\ref{th:half} therefore applies with independent matching layers in place of sweeps.

The adjoint of a sequence of independent matching layers has the same distribution, since inversion preserves each Haar gate law and the layers are identically distributed. Choose $\theta=\sqrt{\eps}/(16k)$. Lemma~\ref{lem:iidseed} gives each required pair estimate at precision $c_0\theta^2/k^2$ in $O_q(\log(nk/\eps))$ layers. Using two independent halves and Theorem~\ref{th:cancel} proves~\eqref{eq:iiddepth}.

\section{Choosing the matching schedule}\label{sec:blocksched}

We prove Theorem~\ref{th:other}(i). Proposition~\ref{prop:tiles} supplies the
two-copy estimate at arbitrary bounded degree. To obtain the dependence
on $k$ in~\eqref{eq:designed}, we will mix connected regions of
logarithmic size in parallel. The regions may intersect in a more
complicated pattern than consecutive intervals. The following estimate
allows us to choose their temporal order for the convenience of the
physical implementation.

\subsection{Overlapping blocks in arbitrary order}

Let $A_1,\ldots,A_m$ cover $V$, with $|A_i|\ge\ell$. Suppose
there are pairwise disjoint sets $C_2,\ldots,C_m$ with
\[
 C_{i+1}\subseteq A_i\cap A_{i+1},\qquad |C_{i+1}|\ge\ell
 \quad (1\le i<m).
\]
The indices refer to this spatial ordering. Other intersections are
unrestricted. For $t\ge1$, let $T_A^{(t)}$ be the ordinary Haar
twirl on $t$ copies of the sites in $A$.

Whereas existing gluing lemmas for two-layer brickwork circuits~\cite[Theorem~1, Lemma~8, and Appendix~D.2 Theorem~6]{SHH} and two-layer crosstwirl schedules~\cite[Theorem~4.7 and Theorem~5.2]{ll} proceed inductively using within-layer disjointness, the following single-shot Gram-matrix bound handles arbitrary temporal order and unrestricted multi-block intersections.

\begin{lemma}[Gluing in arbitrary temporal order]\label{lem:blockgluing}
If $t^2q^{-\ell/2}$ is sufficiently small, the composition
$\Psi_t$ of the $m$ twirls $T_{A_i}^{(t)}$, each used once in
any order, satisfies
\begin{equation}
 \Psi_t\preceq_{\mathrm{CP}}\exp(Cmt^2q^{-\ell/2})\,T_V^{(t)} .
 \label{eq:blockgluing}
\end{equation}
\end{lemma}

\begin{proof}
Write $d(\sigma,\tau)$ for transposition distance on the symmetric
group $S_t$, equal to $t$ minus the number of cycles of
$\sigma^{-1}\tau$. Let $P_\sigma^A$ permute the copies on $A$.
The normalized Gram matrix of these permutations on $u$ sites is
\[
 G_u(\sigma,\tau)=q^{-tu}\Tr[(P_\sigma^A)^\dagger P_\tau^A]
                 =q^{-u d(\sigma,\tau)},\qquad |A|=u.
\]
Use the weighted row norm
$\|H\|_{(u)}=\max_\sigma\sum_\tau |H(\sigma,\tau)|
q^{u d(\sigma,\tau)/2}$. It is submultiplicative by the triangle
inequality. At most $t^{2j}$ permutations lie at distance $j$
from any fixed one. For $u\ge\ell$, therefore,
\[
 \|G_u-I\|_{(u)}\le\sum_{j\ge1}(t^2q^{-u/2})^j,\qquad
 \|G_u^{-1}-I\|_{(u)}\le Ct^2q^{-u/2},
\]
where the second estimate follows by the Neumann series.
Schur--Weyl duality identifies $T_A^{(t)}$ with orthogonal projection
onto the span of the permutations. On the active sites its formula is
\[
 X\longmapsto q^{-tu}\sum_{\sigma,\tau}
 G_u^{-1}(\sigma,\tau)P_\sigma^A
 \Tr[(P_\tau^A)^\dagger X].
\]

Assign to block $i$ an output permutation $\sigma_i$ and an input
permutation $\tau_i$, and set $u_i=|A_i|$.
At each site list the blocks containing it in their temporal order.
For every consecutive pair $i,j$ on this list, contracting the
output of $i$ with the input of $j$ gives the factor
$q^{t-d(\sigma_i,\tau_j)}$. Let $R$ be the sum of these distances
over all lists. The number of contractions is $\sum_i u_i-n$.
The first input and last output permutations at each site give
unitaries on the two Choi registers, with the input permutation
complex conjugated. Thus the contribution of the assignment to the
unnormalized Choi matrix $J(\Psi_t)$ has operator norm
\begin{equation}
 q^{-tn}q^{-R}\prod_{i=1}^m |G_{u_i}^{-1}(\sigma_i,\tau_i)|.
 \label{eq:blockweight}
\end{equation}

For each site of $C_{i+1}$, travel along its temporal list between
the outputs of $i$ and $i+1$, in whichever direction is necessary.
Charge the distance between the two permutations to the intervening
contractions and the changes from input to output within blocks.
The sets $C_{i+1}$ are disjoint, so no site is charged twice. This
gives
\[
 \ell\sum_{i<m}d(\sigma_i,\sigma_{i+1})
 \le R+\sum_i u_i d(\sigma_i,\tau_i).
\]
Since $R\ge0$, it follows that
\[
 q^{-R}\le
 \prod_{i<m}q^{-\ell d(\sigma_i,\sigma_{i+1})/2}
 \prod_i q^{u_i d(\sigma_i,\tau_i)/2}.
\]
Sum~\eqref{eq:blockweight} first over the input labels using the
weighted row norms, then over the output labels in spatial order.
There are $t!$ choices for the first output and at each subsequent
step the row sum is at most $1+Ct^2q^{-\ell/2}$. Hence
\[
 \|J(\Psi_t)\|_\infty\le q^{-tn}t!\exp(Cmt^2q^{-\ell/2}).
\]

Both Choi matrices are supported on the range of
$\Pi=(t!)^{-1}\sum_\sigma P_\sigma^V\otimes\overline{P_\sigma^V}$,
since the vectorization of every $U^{\otimes t}$ is fixed by these
simultaneous permutations. In the single-block formula for
$J(T_V^{(t)})$, replacing $G_n^{-1}$ by $I$ gives
$q^{-tn}t!\Pi$. The discarded sum has norm at most
$q^{-tn}t!\,Ct^2q^{-n/2}$ by the same row estimate. Thus
\[
 J(T_V^{(t)})\ge q^{-tn}t!(1-Ct^2q^{-n/2})\Pi .
\]
Comparing on this common support proves~\eqref{eq:blockgluing} by
the Choi criterion.
\end{proof}

\subsection{Geometry and implementation}

Set
\[
 \theta=\frac{\sqrt\eps}{16k},\qquad
 \ell=\ceil{A\log_q(2nk/\theta)},\qquad
 \delta=\frac{c\theta^2}{n},\qquad z=\frac{\delta}{k^2},
\]
with $c>0$ sufficiently small and $A$ sufficiently large.
If $n<2\ell$, the direct gap argument of Theorem~\ref{th:half} costs
$O(kn+\log(1/\theta))=O(k\log(2nk/\eps))$ layers for each half.
Suppose henceforth that $n\ge2\ell$.

Use the \hyperref[tour]{spanning-tree ordering} with consecutive
distances at most three and edge congestion at most two. Split it
into $m+1$ successive tiles $C_1,\ldots,C_{m+1}$ of size $\ell$,
appending the remainder to the last. For $1\le i\le m$, join
consecutive sites of $C_i\cup C_{i+1}$ by their tree paths and let
$A_i$ be the resulting subtree. The sets meet the hypotheses of
Lemma~\ref{lem:blockgluing} and have size at most $9\ell$.
Each vertex belongs to at most $2+4\Delta$ subtrees. Indeed it
occurs in at most two original pairs of tiles, and each incident tree
edge is on at most two paths, each used by at most two pairs.

These subtrees admit a coloring with at most $2+4\Delta$ colors
in which intersecting subtrees have different colors. Root the tree
and process the subtrees by increasing depth of their highest vertex.
Any earlier subtree meeting the current one contains its highest
vertex, as is seen on the path from the root to a point of intersection.
Greedy coloring therefore suffices. Apply the colors successively,
running disjoint blocks of the same color in parallel.

On $u$ sites a sweep of the block tree contracts the complement of
the mixed Haar twirl by a factor $\kappa<1$ in Hilbert--Schmidt norm,
uniformly over $p+r\le2k$, by Theorem~\ref{th:gap}. For a pure input the
reference can be compressed to dimension at most $q^{(p+r)u}$ by
Schmidt decomposition. The trace-norm error after $s$ sweeps is
therefore at most $q^{(p+r)u}\kappa^s$, also for mixed inputs by
convexity. Thus a depth $O(k\ell+\log(1/\delta))$ suffices for
trace-norm error at most $\delta$ on each block, including arbitrary
references. The number of colors is bounded, so the entire block
schedule has the same depth order.

\subsection{From ordinary to mixed moments}

One circuit half starts with the seed of Proposition~\ref{prop:tiles}
at accuracy $z$. Consider first exact mixed block twirls $E_{A_i}$
in the chosen order. Fix a normalized harmonic input of order
$p+r\le2k$ and let $\rho$ be its state after the seed. At every
prefix of the exact circuit, each opposite pair has marginal within
trace distance $z$ of the uniform state on the global traceless
subspace. Indeed this holds after the seed and the comparison state
is invariant under every subsequent gate. Thus for the state $\xi$
at any such prefix, any opposite pair $i$ and any set $A'$ of
$u$ sites,
\[
 \Tr(\Omega_{i,A'}\xi)\le
 z+\frac{Q^{n-u}-1}{Q^n-1}\le z+q^{-2u}.
\]

We compare $E_{A'}$ with the independent-family twirl $F_{A'}$
for $A'$ a block or the whole system. The case $pr=0$ is exact.
Otherwise take $P,Q'=I-P,T=F_{A'}P$ from Lemma~\ref{l:recover}, with
$q^u\ge8k$, and put $R=E_{A'}\xi$. Then
\[
 \Tr(PR)\le2pr(z+q^{-2u}),\qquad
 T\le 2pr\,q^{-2u}I.
\]
By the harmonic corner identity in that lemma,
$Q'R=Q'B$ with $B=(I-T)^{-1}F_{A'}(Q'R)\ge0$ in the independent
fixed algebra. The factors $B,T,P$ commute. The two orthogonal
corners give
\[
 \|Q'B-(I-T)B\|_1
 =2\Tr[T(I-T)B]\le 2\|T\|_\infty .
\]
Here the positive part is $Q'TB$, the negative part is
$P(I-T)B$, and their traces agree by preservation of trace.
The paired corner costs at most $2\Tr(PR)$. Using
$F_{A'}E_{A'}=F_{A'}$ yields
\begin{equation}
 \|E_{A'}\xi-F_{A'}\xi\|_1\le 4pr(z+2q^{-2u}).
 \label{eq:schedpair}
\end{equation}

Replace the mixed twirls by the independent ones from last to first,
so that every replacement sees a true mixed prefix. The resulting
composition is the tensor product of the ordinary compositions at
orders $p,r$, since conjugating Haar preserves its law. An empty
family contributes the identity. Tensoring the completely positive
comparisons of Lemma~\ref{lem:blockgluing} gives an upper bound
$e^\nu F_V$, where $\nu=Cnk^2q^{-\ell/2}$.
The positive difference from this upper bound has trace $e^\nu-1$
on states, even with a reference. Thus the trace-norm error relative
to $F_V$ is at most $2(e^\nu-1)$.

Apply~\eqref{eq:schedpair} once more to $A'=V$ at $\rho$.
The target $E\rho$ is the Haar output of the original input.
Implementing the mixed blocks by physical gates costs at most
$m\delta$ by telescoping. The total trace-norm error is at most
\[
 m\delta+4(m+1)k^2(z+2q^{-2\ell})+2(e^\nu-1)
 \ \le\ \theta^2/64
\]
by our choices of $c,A$ and $pr\le k^2$. This gives Bures error
at most $\theta/8$ on every harmonic input.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:other}(i)]
Apply the last estimate to the normalized diagonal blocks of
Lemma~\ref{l:filter}. Append $O(\log(\sqrt k/\theta))$ ordinary sweeps
of a fixed spanning tree. By Lemma~\ref{l:glue} and Lemma~\ref{l:align}, the
resulting half admits simultaneous alignment through order $2k$.
Its law is phase invariant since it contains a Haar gate.
Use this schedule for $Y$ and its reverse with independent fresh
gates for $X$. Then $X^\dagger$ and $Y$ have the same law, so
Theorem~\ref{th:cancel} gives strong error at most $\eps$ for $XY$.
The two seeds and the two block schedules together cost
\[
 O_{q,\Delta}\big(D+\log(n/z)+k\ell+\log(1/\delta)\big)
 = O_{q,\Delta}\big(D+k\log(2nk/\eps)\big).
\]
This proves~\eqref{eq:designed}. A binary spanning tree obtained by
filling the levels from the root down has degree at most three and
height at most $\lfloor\log_2 n\rfloor$. Using it on $K_n$ gives
the stated all-to-all consequence.
\end{proof}

\section{Weak designs by interval projections}\label{sec:weakproof}
We give a second proof of Theorem~\ref{th:main} based on a decomposition along a virtual path. The estimate on each set of intervals also enters the matching argument of Appendix~\ref{sec:weakmatch}.
The rest of the proof uses only the spectral and overlap estimates of Appendix~\ref{sec:gap}. Consider the ordinary $k$-copy action, let $h=q^{nk}$, and use normalized Schatten norms $\|X\|_p=(h^{-1}\Tr|X|^p)^{1/p}$ also on subsystems with their respective dimensions. Write $\swe$ for the product of the edge twirls $E_e$ in one sweep and $E$ for the global Haar projection. In this part put $B=\log(2k)$ and $K=kB$.

The gap alone costs order $nk$ to reach relative error at constant accuracy. Our aim is to suppress the high-dimensional part of the operator space much faster. We first keep track of the intervals on which Haar invariance fails. We then bound both the singular values and the fourth moments of operators with a prescribed number of failures.

\subsection{An orthogonal decomposition by intervals}\label{sec:blocks}
\paragraph{Choice of blocks.}
Use the virtual path of Appendix~\ref{sec:gap}, in the recorded order. Set
$b=\lceil C_0\log_2(2k)\rceil$
for a sufficiently large absolute constant. If $n\ge b$, partition the path into $m=\lfloor n/b\rfloor$ consecutive blocks of between $b$ and $2b$ sites. If $n<b$, put $m=1$ and use one block. The one-block convention will be used for smoothing only. The global gap always refers to $E$, even in this case. Write $H_{i,j}$ for the Haar projection on blocks $i,\ldots,j$ when $i<j$. Our convention is
\[
 H_{i,i}=I,\qquad H_{i,i-1}=I .
\]
Thus a single block is unconstrained. Every operator in the Haar range on an interval is fixed by all Haar projections on smaller intervals. In particular nested projections multiply to the projection for the larger interval.

\paragraph{An angle estimate.}
For two overlapping intervals $A,C$ each containing at least two blocks and sharing $l\ge1$ full blocks, ordinary moment gluing gives
\begin{equation}
 \|E_A E_C-E_{A\cup C}\|_{2\to2}
 \le C_1 k^2 q^{-bl}\le C_1 k^2 2^{-bl}\le \theta\,2^{-(l-1)},\qquad \theta=1/5 .
 \label{eq:glue}
\end{equation}
Indeed, apply~\eqref{eq:overlapdirect} with $d=q^{|A\cap C|}\ge q^{bl}$, where the exponent counts sites. Increasing $C_0$ gives the last inequality.

\paragraph{The first failure.}
On the suffix starting at block $i$, resolve the identity as
\begin{equation}
 I=H_{i,m}+\sum_{u=i+1}^m D_{i,u},\qquad
 D_{i,u}=H_{i,u-1}-H_{i,u}.
 \label{eq:split}
\end{equation}
These are mutually orthogonal projections. A term $D_{i,u}$ records a first failure at $u$. It requires invariance through block $u-1$ and removes the invariant part through block $u$. After that failure repeat the resolution on the disjoint suffix starting at $u+1$. The term $H_{i,m}$ ends the procedure.

Starting from $i=1$, every resulting projection has a set $S\subseteq\{2,\ldots,m\}$ of failure positions, no two consecutive. Denote it by $\Pi_S$. For $S=\{u_1<\cdots<u_r\}$ and $u_0=0$,
\[
 \Pi_S=\left(\prod_{\ell=1}^r D_{u_{\ell-1}+1,u_\ell}\right) H_{u_r+1,m}.
\]
The product is on disjoint blocks. Use $H_{1,m}$ for $S=\varnothing$. The projections sum to $I$ and are orthogonal by the first place at which their choices differ. Write
$\Pi_r=\sum_{|S|=r}\Pi_S$
for their sum at fixed count. The subscript $r$ is an integer and $S$ is a set. No projection in this decomposition is added to the circuit.

\paragraph{Example.}
With $m=8$ blocks and failures at $3,6$, the projection is
$(H_{1,2}-H_{1,3})(H_{4,5}-H_{4,6})H_{7,8}$.
Its range is invariant on blocks $1,2$ and orthogonal to the invariant space on $1,2,3$. The next test starts at $4$. The failure count is two, regardless of how many sites each block contains.

\subsection{Dimension bounds for a fixed set of failures}\label{sec:dimension}
On an interval of at least two blocks the Haar range has dimension at most $k!$. Moreover each element $V$ of this algebra satisfies $\|V\|_\infty\le e^{CK}\|V\|_2$ in normalized norms. To see the latter, its physical Hilbert dimension $z$ before taking copies satisfies $z\ge q^b\ge2^b$. In $V=\sum_\pi c_\pi V_\pi$, the Gram bound implies $\sum_\pi|c_\pi|^2\le2\|V\|_2^2$. Use $\|V\|_\infty\le\sum_\pi|c_\pi|$. A single arbitrary block has operator-space dimension at most $q^{4bk}=e^{O_q(K)}$, and each matrix unit of its normalized orthonormal basis has operator norm at most $q^{bk}$.

The range of $\Pi_S$ lies in a tensor product of at most $2r+1$ such spaces. Indeed each failure uses a Haar-invariant prefix and one unconstrained final block. There can also be one terminal prefix. Taking products of permutation bases and normalized matrix-unit bases gives
\begin{equation}
 \operatorname{rank}\Pi_r\le \binom{m}{r}e^{CK(r+1)},\qquad
 \|V\|_\infty\le e^{CK(r+1)}\|V\|_2\quad(V\in\ran\Pi_S).
 \label{eq:dim}
\end{equation}
The Gram lower bound for a tensor product loses at most $2^{2r+1}$ and the number of basis vectors is at most $e^{CK(r+1)}$. Indeed, for a product basis $(B_i)$ and coefficients $c_i$, the Gram lower bound gives $\sum_i|c_i|^2\le2^{2r+1}\|V\|_2^2$. Thus
\[
 \left\|\sum_i c_iB_i\right\|_\infty
 \le\left(\sum_i|c_i|^2\right)^{1/2}
      \left(\sum_i\|B_i\|_\infty^2\right)^{1/2}\le e^{CK(r+1)}\|V\|_2 .
\]
This proof works for any partition into $O(r+1)$ intervals of these two types.

\Needspace{8\baselineskip}\subsection{An exponential weight for one sweep}\label{sec:weight}
\begin{lemma}[Weighted overlap decay across intervals]\label{lem:weight}
There is a constant $\beta>1$ depending only on $q,\Delta$ such that, in either sweep orientation,
\begin{equation}
 \swe^* W\swe\le I,\qquad W=\sum_{r\ge0}\beta^r\Pi_r .
 \label{eq:weight}
\end{equation}
In this section the inequalities are in positive semidefinite order on the Hilbert space of operators.
\end{lemma}

\subsection{Accounting for earlier failures}
On the suffix starting at $i$, let $M_{i,u}$ be the sum of all history projections with a failure at $u$, allowing any earlier and later failures. Set $M_{i,i}=0$. For $u\ge i+1$, put $P_u=H_{u-1,u}$, $Q_u=I-P_u$. We first prove
\begin{equation}
 M_{i,u}\le C\sum_{v=i+1}^u \rho^{u-v}Q_v,\qquad 0<\rho<1 .
 \label{eq:mart}
\end{equation}
Group the histories by the starting block $a$ of the interval ending with this failure. Let $R_{i,a}$ denote the sum of all prefix projections ending with a failure at $a-1$, or the empty prefix for $a=i$. An impossible prefix has projection zero. The suffix beyond $u$ sums to identity, giving the orthogonal sum
\[
 M_{i,u}=\sum_{a=i}^{u-1}R_{i,a}D_{a,u}.
\]
Each prefix acts before $a$, so commutes with $P_u$. The term $a=u-1$ annihilates $P_u$. For $a\le u-2$, \eqref{eq:glue} gives
\[
 \|D_{a,u}P_u\|_{2\to2}=\|H_{a,u-1}P_u-H_{a,u}\|_{2\to2}\le\theta.
\]
This operator vanishes off the range of
$H_{a,u-2}-H_{a,u}=D_{a,u-1}+D_{a,u}$ because
the first projection commutes with $P_u$ and contains the range of $D_{a,u}$, and the range of the second is fixed by $P_u$. Hence for every $x$, by orthogonality at each of the two possible endpoints,
\[
 \|M_{i,u}P_u x\|_2^2\le
 \theta^2\left(\|M_{i,u}x\|_2^2+\|M_{i,u-1}x\|_2^2\right).
\]
Split $x=P_u x+Q_u x$ and use $\|a+b\|^2\le2\|a\|^2+2\|b\|^2$. Rearranging gives
\[
 M_{i,u}\le\frac{2}{1-2\theta^2}Q_u+
 \frac{2\theta^2}{1-2\theta^2}M_{i,u-1}.
\]
The second coefficient is below one, proving \eqref{eq:mart}. Accounting for earlier failures here is important because only a subset of the failures will be marked.

\subsection{From marked failures to disjoint edges}
Expand $\beta^r=(1+\alpha)^r$, with $\alpha>0$ small. Each term marks a subset of the $r$ failures. For prescribed marked positions $u_1<\cdots<u_l$ and $u_0=0$, the sum over all histories containing these marks is exactly
\[
 \prod_{j=1}^l M_{u_{j-1}+1,u_j}.
\]
Each mark ends an interval and restarts the rule on the untouched suffix. Thus these are tensor factors on disjoint ranges, even when unmarked failures occur between the marks. Consecutive marks contribute zero.

Apply \eqref{eq:mart} on each range. The selected adjacent block pairs ending at $v_j$ are disjoint, since $u_{j-1}+2\le v_j\le u_j$. Conversely, for fixed $v_j$ the sum over possible $u_j\ge v_j$ of $\rho^{u_j-v_j}$ costs at most $(1-\rho)^{-1}$, after dropping the additional restrictions. It follows that
\[
 W\le\sum_{L}(C\alpha)^{|L|}\prod_{v\in L}Q_v
\]
where $L$ ranges over matchings of adjacent block pairs, including the empty matching. Use the path gap \eqref{eq:gap} inside each pair to replace $Q_v$ by a constant times the sum of $q_e=I-E_e$ over virtual edges within that pair. Products preserve order here because the pairs are disjoint. A virtual edge is internal to at most two such pairs. We obtain
\begin{equation}
 W\le \sum_{F}(C'\alpha)^{|F|}\prod_{e\in F} q_e ,
 \label{eq:polynomial}
\end{equation}
now over matchings of the virtual path. In particular a marked subset has been counted once by the expansion, regardless of how many earlier failures were left unmarked.

\subsection{A random matching for the comparison}
Flip independent fair coins on the virtual edges. Keep each head whose incident neighbors are tails. The resulting matching $T$ contains any specified matching $F$ with probability at least $8^{-|F|}$, because each desired edge prescribes at most three compatible coin values. Expanding a product of commuting projections shows that, for $z=8C'\alpha$,
\begin{equation}
 W\le \Exp_T\prod_{e\in T}(I+zq_e).
 \label{eq:random}
\end{equation}
This auxiliary matching is used only to compare positive operators. The physical circuit still fires every edge once per sweep.

\subsection{The physical gates that influence one virtual edge}
For a virtual edge $e$, fix the physical path of at most three edges given by the spanning-tree tour. Start from all vertices of this path and scan the sweep backwards. Retain each gate touching the current set and add both of its endpoints. Write $C_e$ for the final vertex set and $L_e$ for the chronological product of the retained gate projections.

Every path edge is retained. The retained graph is connected, since every extra gate attaches to a vertex already present in the backwards scan. It has degree at most $\Delta$, and each of its edges occurs just once. Applying \eqref{eq:sweepgap} on that graph gives
\[
 \|L_e-E_{C_e}\|_{2\to2}\le\kappa .
\]
Further $q_e E_{C_e}=0$, since the virtual edge is supported within $C_e$. Splitting the input into the range of $E_{C_e}$ and its orthogonal complement proves
\begin{equation}
 L_e^*(I+\zeta q_e)L_e\le I\qquad
 \text{if } (1+\zeta)\kappa^2\le1 .
 \label{eq:cone}
\end{equation}

\paragraph{Several disjoint sets.}
If the sets $C_e$ for $e\in T'$ are disjoint, their retained products act on disjoint tensor factors. All omitted gates can be moved to the end of the sweep. Indeed an omitted gate preceding a retained one must be disjoint from it, or the backwards scan would have retained it. Each omitted gate is also disjoint from every initial path, and so commutes with every corresponding $q_e$. Their product is contractive. Tensorizing \eqref{eq:cone} therefore gives
\begin{equation}
 \swe^*\Big(\prod_{e\in T'}(I+\zeta q_e)\Big)\swe\le I .
 \label{eq:many}
\end{equation}

\paragraph{Removing the disjointness restriction.}
In one layer the scan adds at most one graph step. Consequently each $C_e$ lies in the ball of radius $3+\chi$ around an endpoint of $e$. Two intersecting sets have their chosen endpoints at distance at most $2(3+\chi)$. The degree and color bounds, and the fact that each site is in at most two virtual edges, give a uniform bound on the intersection degree. Color into $L=O_{q,\Delta}(1)$ classes with sets disjoint in each class.

For the matching $T$ of \eqref{eq:random}, let $T_l$ be its members in class $l$. All $q_e$ for $e\in T$ commute. In a joint eigenbasis the arithmetic--geometric mean inequality yields
\[
 \prod_{e\in T}(I+zq_e)\le
 \frac1L\sum_{l=1}^L\prod_{e\in T_l}(I+zq_e)^L .
\]
Choose $\alpha>0$ sufficiently small that $\zeta=(1+8C'\alpha)^L-1$ satisfies \eqref{eq:cone}. Each powered factor is $I+\zeta q_e$. Applying \eqref{eq:many} and then averaging proves Lemma~\ref{lem:weight} with $\beta=1+\alpha$.\hfill$\square$

\clearpage\section{A fourth-moment bound for interval projections}\label{sec:four}
\begin{lemma}[Fourth-moment estimate on interval projections]\label{lem:four}
For every $v\in\ran\Pi_r$, in normalized Schatten norms,
\begin{equation}
 \|v\|_4\le \exp(CK(r+1))\|v\|_2 .
 \label{eq:four}
\end{equation}
The constant is uniform in the number of blocks.
\end{lemma}
Write $v=\sum_{|S|=r}v_S$ with $v_S=\Pi_S v$, and set $a_S=\|v_S\|_2$. Thus $\sum_S a_S^2=\|v\|_2^2$. The dimension argument in \eqref{eq:dim} handles one $S$ but summing that bound directly loses a power of $m$. We instead expand $\tau(v^*vv^*v)$ with $\tau=h^{-1}\Tr$.

\subsection{Positions appearing only once}
Fix four sets $S_1,\ldots,S_4$ in the expansion. List their distinct failure positions $u_1<\cdots<u_s$ with $u_0=0$. Call $u_j$ a singleton if it occurs in exactly one of the four sets. Define $g_j=u_j-u_{j-1}$ and $I_j=[u_{j-1}+1,u_j]$ in blocks. These intervals are disjoint.

Suppose $u_j$ is a singleton in $S_d$ and $g_j\ge2$. The other three factors have no failure in $I_j$, so each is invariant under the Haar action on that interval. Indeed $I_j$ lies inside a single invariant prefix or the terminal interval in each of their histories. In the trace we may therefore average the $d$-th factor over that action, replacing $v_{S_d}$ by $E_{I_j}v_{S_d}$, with the adjoint taken when required. For $g_j=1$ use the identity. All these replacements are simultaneous because the intervals are disjoint.

For example, the singleton in Figure~\ref{fig:failures} has $g_j=3$ and $I_j=[3,5]$. The averaging replaces $v_{S_3}^*$ by $(E_{[3,5]}v_{S_3})^*$.

\begin{figure}[htbp]
\centering
\definecolor{wire}{HTML}{304454}
\definecolor{inkblue}{HTML}{235486}
\definecolor{inkteal}{HTML}{006D66}
\definecolor{inkred}{HTML}{993F30}
\begin{tikzpicture}[x=0.86cm,y=.56cm,font=\small]
 \fill[inkteal!8] (2.5,-4.42) rectangle (5.5,-.58);
 \foreach \x in {1,...,10}{
    \node at (\x,.02) {$\x$};
    \draw[wire!24,line width=.35pt] (\x,-.55)--(\x,-4.42);
 }
 \foreach \y/\u/\v in {1/2/7,2/2/10,3/5/10,4/7/10}{
   \node[anchor=east] at (.2,-\y) {$S_{\y}$};
   \draw[wire!65] (.55,-\y)--(10.45,-\y);
   \node[anchor=west] at (10.72,-\y) {$\{\u,\v\}$};
 }
 \foreach \x/\y in {2/1,7/1,2/2,10/2,10/3,7/4,10/4}
   \fill[inkblue] (\x,-\y) circle[radius=3.0pt];
 \node[rectangle,draw=inkred,fill=inkred,inner sep=0pt,minimum size=6pt] at (5,-3){};
 \draw[decorate,decoration={brace,mirror,amplitude=3pt},inkteal,line width=.6pt]
 (2.5,-4.55)--(5.5,-4.55) node[midway,below=4pt]{\color{inkteal}Blocks $3$ to $5$};
\end{tikzpicture}
\caption{\label{fig:failures}A term of $\tau(v^*vv^*v)$ with ten blocks and two failures per factor. The square marks position $5$, which occurs only in $S_3$. The preceding failure in the union is at $2$. The other three factors are invariant under the Haar twirl on blocks $3$ through $5$, so applying this twirl to the third factor preserves the trace.}
\end{figure}

Let $a$ be the start of the failure interval of $S_d$ ending at $u_j$. Then $a\le u_{j-1}+1$. If $g_j\ge3$, the sets $[a,u_j-1]$ and $I_j$ overlap in $g_j-1$ blocks. Thus
\[
 \|E_{I_j}D_{a,u_j}\|_{2\to2}
 =\|E_{I_j}H_{a,u_j-1}-H_{a,u_j}\|_{2\to2}
 \le\theta\,2^{-(g_j-2)}
\]
by \eqref{eq:glue}. For $g_j=1,2$ use the bound one. In all cases a bound is $b(g_j)=\min\{1,4\cdot 2^{-g_j}\}$, with $\sum_{g\ge1} b(g)<\infty$.

For a given factor these projections act in distinct failure intervals, so their norm bounds multiply by the tensor product rule. More explicitly, put
\[
 A_d=\{j:u_j\text{ occurs only in }S_d\},\qquad
 \widetilde v_d=\prod_{j\in A_d:\,g_j\ge2}E_{I_j}v_{S_d}.
\]
Applying the product to $v_{S_d}=\Pi_{S_d}v_{S_d}$ and using the formula for $\Pi_{S_d}$ from Appendix~\ref{sec:blocks} yields
\[
 \|\widetilde v_d\|_2\le a_{S_d}\prod_{j\in A_d}b(g_j),\qquad
 \tau(v_{S_1}^*v_{S_2}v_{S_3}^*v_{S_4})
 =\tau(\widetilde v_1^*\widetilde v_2\widetilde v_3^*\widetilde v_4).
\]
No independence of the four matrices is assumed. The point of considering singleton positions is that a large gap before a singleton now carries a summable factor. Positions shared by two or more sets will instead be summed by Cauchy--Schwarz and H\"older.

\subsection{Controlling the modified matrices}
After projecting on $I_j$, the affected failure interval $[a,u_j]$ can be divided into $[a,u_{j-1}]$ and $I_j$. Ignore any empty part. The first is a subinterval of the old invariant prefix and is disjoint from the averaging. The second has just been averaged. Each part of length at least two blocks is therefore invariant, with single blocks left unrestricted. This argument also covers $g_j=1$ using the original prefix. Each modified matrix still belongs to a tensor product with $O(r+1)$ factors of the types in Appendix~\ref{sec:dimension}.

By \eqref{eq:dim} on this refined partition and the Hilbert--Schmidt bounds just proved, the absolute value of the trace summand is bounded by
\begin{equation}
 e^{CK(r+1)}
 \left(\prod_{d=1}^4 a_{S_d}\right)
 \prod_{j:\,u_j\ \mathrm{singleton}} b(g_j).
 \label{eq:fourterm}
\end{equation}
Here we simply bounded the normalized trace of a product by the product of operator norms after the replacements.

\subsection{Summing over the free positions}
For each ordered union position record its nonempty membership subset of $\{1,2,3,4\}$. There are at most $\sum_{s=0}^{4r}15^s$ patterns. Fix one such pattern. Also fix all positive gaps $g_j$ for singleton positions.

The remaining coordinates are the positions of the nonsingletons. Each singleton position is now its most recent nonsingleton predecessor plus a known offset, or a known offset from zero. Consequently for factor $d$ the list of positions of $S_d$ is a function of just those coordinates that occur in the list, either directly or with an offset.

For a fixed factor this function is injective on its own coordinates when the list is valid. Each coordinate can be recovered by subtracting a known offset from a prescribed entry of the ordered list. Set the corresponding array equal to $a_{S_d}$ for a valid list and zero otherwise. Its counting-measure $\ell^2$ norm is at most $(\sum_S a_S^2)^{1/2}$. The same statement holds for a constant array on no coordinates.

For example, consider the pattern $\{1,2\},\{3\},\{1,4\},\{2,3,4\}$. If the singleton gap is $g$ and the free coordinates are $x,y,z$, the four arrays are
\[
 a_{\{x,y\}},\quad a_{\{x,z\}},\quad
 a_{\{x+g,z\}},\quad a_{\{y,z\}} .
\]
The third array depends on $x$ through the offset $g$, and its $\ell^2$ norm is still bounded by $\|v\|_2$.

Every free coordinate occurs in at least two arrays, because its position was a nonsingleton. Drop any remaining joint order constraints, increasing the nonnegative sum. Sum one coordinate at a time. For $j\ge2$ arrays depending on it, use H\"older with exponent $j$ and bound each $\ell^j$ norm by its $\ell^2$ norm. This replaces each participating array by its partial $\ell^2$ norm and preserves the same assertion for the remaining coordinates. The final bound on the sum of products is $(\sum_S a_S^2)^2$.

Summing the fixed singleton gaps now costs at most $\max(1,\sum_g b(g))^{4r}$. Summing the patterns costs another $\exp(O(r+1))$. Both are absorbed into \eqref{eq:fourterm}, proving $\|v\|_4^4\le e^{CK(r+1)}\|v\|_2^4$ and hence Lemma~\ref{lem:four}.\hfill$\square$

\section{Smoothing and the sum of singular values}\label{sec:smooth}
\subsection{One sweep improves the Schatten exponent}
Interpolate \eqref{eq:four} with the identity bound in $L_2$. Choose $p=2+c_0/K$, with $c_0>0$ sufficiently small depending on $\beta$ and the constant in \eqref{eq:four}. The interpolation weight at 4 is $2-4/p\le c_0/K$. Therefore
\[
 \|\Pi_r x\|_p\le C\beta^{r/4}\|\Pi_r x\|_2.
\]
By the triangle inequality, Cauchy--Schwarz and Lemma~\ref{lem:weight},
\[
 \|\swe x\|_p
 \le C\Big(\sum_r\beta^{-r/2}\Big)^{1/2}
       \Big(\sum_r\beta^r\|\Pi_r\swe x\|_2^2\Big)^{1/2}
 \le C_{q,\Delta}\|x\|_2 .
\]
This bound is dimension independent in the normalized norms. It is also valid for $\swe^*$, the reversed sweep.

\paragraph{Raising the exponent.}
For positive $x$ and $s\ge1$,
\[
 \|\swe x\|_{ps}^{s}\le\|\swe(x^s)\|_p\le C_{q,\Delta}\|x\|_{2s}^{s}.
\]
Apply scalar Jensen to the diagonal states in an eigenbasis of $\swe x$ and use contractivity of diagonal pinching. This suffices for arbitrary inputs by Watrous's theorem~\cite[Theorem~1]{WatNorms}. For a completely positive map the induced Schatten $2s\to ps$ norm is attained on a positive input, and normalization rescales this norm by a fixed scalar.

Let $a=p/2>1$. Iterate with $s=1,a,a^2,\ldots,a^{l-1}$. Taking $s$-th roots at each step gives
\[
 \|\swe^l x\|_{2a^l}
 \le C_{q,\Delta}^{\sum_{j=0}^{l-1}a^{-j}}\|x\|_2
 \le C_{q,\Delta}^{1+2K/c_0}\|x\|_2 ,
\]
since $a=1+c_0/(2K)$ and $a/(a-1)=1+2K/c_0$. Stop at the first $l$ with $2a^l\ge n/B$. Then $h^{1/(2a^l)}\le q^{kB}=e^{K\log q}$, so using $\|x\|_\infty\le h^{1/u}\|x\|_u$ gives
\begin{equation}
 \|\swe^l\|_{2\to\infty},\ \|(\swe^*)^l\|_{2\to\infty}\le e^{CK},
 \qquad l\le C K\log(1+n/B).
 \label{eq:smooth}
\end{equation}
For $n\le2B$ take $l=0$. Otherwise $l=\ceil{\log(n/(2B))/\log a}$, and $\log a\ge(a-1)/a$ gives the displayed bound. We use this estimate only for $n\ge B$. The choice $n/B$ lets the residual cost be absorbed by $O(K)$ additional gap sweeps.

\subsection{A bound on the sum of singular values}
Here $\|\cdot\|_{\mathfrak S_p}$ denotes the ordinary, \emph{unnormalized} Schatten norm of a superoperator acting on Hilbert--Schmidt space. Its singular values do not depend on the common normalization of the input and output inner products. Let $\operatorname{Tr}_{\rm op}$ be the trace on this space. By \eqref{eq:weight}, $W^{1/2}\swe$ is a contraction. Therefore
\[
 \swe\swe^*\le W^{-1}=\sum_r\beta^{-r}\Pi_r .
\]
Schatten H\"older for an integer $j\ge1$, followed by eigenvalue monotonicity and \eqref{eq:dim}, yields
\begin{align*}
 \|\swe^j\|_{\mathfrak S_1}
 &\le\|\swe\|_{\mathfrak S_j}^{j}
   =\operatorname{Tr}_{\rm op}[(\swe\swe^*)^{j/2}]\\
 &\le\sum_{r=0}^{m}\beta^{-jr/2}\operatorname{rank}\Pi_r\\
 &\le e^{CK}\big(1+e^{CK}\beta^{-j/2}\big)^m .
\end{align*}
The trace inequality uses ordered eigenvalues and does not require the operators to commute. Choose $j=\lceil C_{q,\Delta}(K+\log(2m))\rceil$ so that $e^{CK}\beta^{-j/2}\le1/m$. The result is
\begin{equation}
 \|\swe^j\|_{\mathfrak S_1}\le e^{C'K}.
 \label{eq:nuclear}
\end{equation}
A further $s$ sweeps now damp every nonconstant singular contribution. More precisely, $E\swe^j=E$, so
\begin{equation}
 \|\swe^{j+s}-E\|_{\mathfrak S_1}
 \le \|\swe^s-E\|_{2\to2}\|\swe^j\|_{\mathfrak S_1}
 \le \kappa^s e^{C'K}.
 \label{eq:middle}
\end{equation}
This multiplication does not assume that $\swe$ is normal.

\paragraph{Roles of the estimates.}
Equation~\eqref{eq:middle} bounds the sum of the singular values in the middle of the circuit. Equation~\eqref{eq:smooth} controls the operator norms of their left and right singular vectors after averaging over the two ends. Using both estimates will give a relative bound on the Choi matrix without multiplying the accuracy logarithm by $K$. No estimate on a reference-amplified $2\to\infty$ norm is needed.

\subsection{Relative error and the adaptive guarantee}\label{sec:finish}
Use unnormalized Choi matrices $J$, with output before input. In the notation of
Brand\~ao, Harrow and Horodecki~\cite[Appendix~A, Lemma~30 and Eq.~(A2)]{BHH},
the Choi states here are $J(\swe^t)/h$ and $J(E)/h$, with $h=(q^n)^k$.
Their lemma bounds the relative CP error by $h^2$ times the operator norm
of the difference of these states. Hence it suffices to show
\begin{equation}
 \|J(\swe^t-E)\|_\infty\le\eps/h.
 \label{eq:choi}
\end{equation}
The factor $h^2$ uses the lower bound $h^{-2}$ on the Haar state
on the symmetric subspace containing both supports.

\paragraph{The two ends of the circuit.}
Assume $n\ge B$. Take a singular value decomposition in \emph{unnormalized} Hilbert--Schmidt inner product,
\[
 (\swe^{j+s}-E)(x)=\sum_d \sigma_d A_d\Tr(B_d^*x),
 \qquad \Tr(A_d^*A_d)=\Tr(B_d^*B_d)=1.
\]
Sandwich this difference between $\swe^l$ on both sides. Since $\swe E=E\swe=E$, the result is $\swe^{2l+j+s}-E$. The Choi matrix of $x\mapsto A\Tr(B^*x)$ is $A\otimes\bar B$. Both $A_d,B_d$ have normalized $2$-norm $h^{-1/2}$. Thus \eqref{eq:smooth} and \eqref{eq:middle} give
\[
 \|J(\swe^{2l+j+s}-E)\|_\infty
 \le\sum_d\sigma_d\|\swe^l A_d\|_\infty\|(\swe^*)^l B_d\|_\infty
 \le h^{-1}\exp(CK)\kappa^s .
\]
Choose $s=\ceil{(CK+\log(1/\eps))/\log(1/\kappa)}$, where $C$ is the preceding exponent. Then $e^{CK}\kappa^s\le\eps$, as required in \eqref{eq:choi}. Together $2l+j+s$ obey \eqref{eq:main}, as $m\le n$, $n\ge B$ and $\log(2n)\le C K\log(1+n/B)$.

\paragraph{Small systems.}
If $n<B$, the unnormalized Hilbert--Schmidt norm of the Choi difference equals that of the superoperator by reshuffling entries. By \eqref{eq:sweepgap} it is at most $h\kappa^t$. Hence $O_{q,\Delta}(nk+\log(1/\eps))$ sweeps suffice for \eqref{eq:choi}. Here $kB\log(1+n/B)\ge kn/2$.

\paragraph{Adaptive forward queries.}
After pairing the wires chronologically, $J(\swe^t)$ represents the strategy that uses the same draw in all $k$ slots. Each outcome pairs it with a positive co-strategy operator~\cite[Theorem~5]{gut}, with unused outputs discarded. Thus \eqref{eq:cp} gives $|p-p_{\mu_H}|\le\eps p_{\mu_H}$ for each outcome. Summing and optimizing the final measurement gives full trace-norm error at most $\eps$, including arbitrary references. Further independent layers preserve \eqref{eq:cp} by composition and Haar invariance. This proves the upper bound in Theorem~\ref{th:main}.\hfill$\square$

\section{Weak designs from independent random matchings}\label{sec:weakmatch}

In the all-to-all model of Appendix~\ref{sec:iid}, let
$P_M=\prod_{e\in M}E_e$ be the ordinary $k$-copy twirl for a fixed matching $M$.
Write $T=\EE_M P_M$ and let $E$ be the global Haar twirl.
The moment channel after $t$ independent layers is $T^t$.

\begin{theorem}[Relative error for fresh uniform matchings]\label{th:weakmatch}
Let $q,k,n\ge2$ be integers. On $n$ qudits of local dimension $q$, draw a uniform matching of size
$\lfloor n/2\rfloor$ on the complete graph independently at each layer and apply
independent Haar gates in $\U(q^2)$ on its edges. For odd $n$ the idle site is uniform.
There is a constant $C_q$ depending only on $q$ such that, for $0<\eps<1$
and every integer
\begin{equation}
 t\ge C_q\left[kL_k\log\!\left(1+\frac{n}{L_k}\right)+\log(1/\eps)\right],
 \qquad L_k=\log(2k),
 \label{eq:weakmatchdepth}
\end{equation}
the average over the matchings and the gates satisfies
\begin{equation}
 \|J(T^t-E)\|_\infty\le \frac{\eps}{h},\qquad h=q^{nk},
 \qquad
 (1-\eps)E\preceq_{\mathrm{CP}}T^t\preceq_{\mathrm{CP}}(1+\eps)E .
 \label{eq:weakmatch}
\end{equation}
\end{theorem}

A fixed number of layers can leave a pair of sites isolated from the rest.
For example, when $n$ is even a prescribed pair occurs in three successive
layers with probability $(n-1)^{-3}$. Such probabilities can exceed the
Haar probabilities of the outcomes we wish to approximate.
We keep every realization and bound its contribution in terms of the number of
connected components.

\subsection{The union of three matchings}

Let $G$ be the multigraph formed by three independent matchings $M_1,M_2,M_3$,
with each edge labeled by its layer. Let $c(G)$ count all components,
including isolated vertices. Conditional on the three matchings the channel is
$\swe_G=P_{M_3}P_{M_2}P_{M_1}$, so $\EE_G\swe_G=T^3$.

\begin{figure}[htbp]
\centering
\definecolor{wire}{HTML}{304454}
\definecolor{inkblue}{HTML}{235486}
\definecolor{inkteal}{HTML}{006D66}
\definecolor{inkred}{HTML}{993F30}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 bond/.style={line width=1.35pt,line cap=round},
 site/.style={circle,draw=wire!70,fill=white,inner sep=0pt,minimum size=10pt,font=\scriptsize}]
\node[anchor=west] at (-1.24,1.58) {\textbf{(a)}\quad Three independent matching layers};
\node[anchor=west] at (8.35,1.58) {\textbf{(b)}\quad Two connected components};
\foreach \c/\clr/\edges in {0/inkblue/{1/2,3/4,5/6,7/8},1/inkteal/{1/2,3/5,4/7,6/8},2/inkred/{1/2,3/6,4/8,5/7}}{
 \begin{scope}[shift={({3.20*\c},0)}]
 \foreach \i in {1,...,8}\coordinate (v\i) at ({157.5-45*\i}:.97);
 \foreach \i/\j in \edges \draw[bond,\clr] (v\i)--(v\j);
 \foreach \i in {1,...,8}\node[site] at (v\i){\i};
 \node[\clr] at (0,-1.47) {$M_{\the\numexpr\c+1\relax}$};
 \end{scope}
}
\draw[wire!55,-{Latex[length=2mm]}] (7.85,0)--(8.55,0);
\begin{scope}[shift={(9.55,0)}]
 \coordinate (v1) at (0,.74);
 \coordinate (v2) at (0,-.74);
 \draw[inkblue,bond] (v1) to[bend right=34] (v2);
 \draw[inkteal,bond] (v1)--(v2);
 \draw[inkred,bond] (v1) to[bend left=34] (v2);
 \foreach \i in {1,2}\node[site] at (v\i){\i};
 \node at (0,-1.47) {$r$ choices};
\end{scope}
\begin{scope}[shift={(12.53,-.18)}]
 \coordinate (v3) at (-1.28,-.73);
 \coordinate (v5) at (0,1.35);
 \coordinate (v6) at (1.28,-.73);
 \coordinate (v4) at (-.475,-.265);
 \coordinate (v7) at (0,.495);
 \coordinate (v8) at (.475,-.265);
 \foreach \i/\j/\clr in {3/4/inkblue,5/6/inkblue,7/8/inkblue,3/5/inkteal,4/7/inkteal,6/8/inkteal,3/6/inkred,4/8/inkred,5/7/inkred}
    \draw[bond,\clr] (v\i)--(v\j);
 \foreach \i in {3,...,8}\node[site] at (v\i){\i};
 \node at (0,-1.29) {$r$ choices};
\end{scope}
\end{tikzpicture}
\caption{\label{fig:triple}Counting the colorings in Lemma~\ref{lem:colors}.
\textbf{(a)} Sites $1$ and $2$ are paired in all three layers. The edge colors identify the layers.
\textbf{(b)} The same edges form two components. A compatible coloring assigns one of $r$ labels to each component. The two labels may agree, giving $r^2$ choices in total.}
\end{figure}

\begin{lemma}[Exponential moments of the component count]\label{lem:colors}
For every positive integer $r$,
\begin{equation}
 \EE_G r^{c(G)}\le r\,3^{r-1}.
 \label{eq:matchcolors}
\end{equation}
\end{lemma}
\begin{proof}
The quantity $r^{c(G)}$ counts the colorings of the vertices with $r$ colors
in which the ends of every edge have the same color (Fig.~\ref{fig:triple}).
Suppose first that $n=2m$.
A coloring compatible with a perfect matching has color classes of sizes
$2a_1,\ldots,2a_r$ with $\sum_i a_i=m$. Set
\[
 D=\binom{2m}{2a_1,\ldots,2a_r},\qquad d=\binom{m}{a_1,\ldots,a_r}.
\]
Of the $D$ colorings of this type, exactly $d$ are compatible with any given
matching, since one can color its edges. Permutation symmetry gives probability
$d/D$ for any one such coloring to be compatible with a uniform matching.
Independence gives
\[
 \EE_G r^{c(G)}
 =\sum_{a_1+\cdots+a_r=m}D(d/D)^3
 \le \sum_{a_1+\cdots+a_r=m}\frac1d
 \le 3^{r-1}.
\]
Indeed $D\ge d^2$ by assigning each color to $a_i$ vertices in each of two
fixed halves. For the last inequality, factor the multinomial successively
into binomials and use $\sum_{a=0}^m\binom ma^{-1}\le3$.
For $m\ge2$ each interior term is at most $1/m$, and the cases $m=0,1$
are immediate.

If $n=2m+1$, exactly one class has odd size in a compatible coloring.
Fix its color $i$. The idle vertex must have color $i$, so a fixed matching
still permits exactly $d$ colorings of the specified sizes. Now $D$ counts
colorings with one extra vertex of color $i$. Fixing such a vertex and
splitting the remaining vertices into two halves still gives $D\ge d^2$.
Summing over the $r$ choices of $i$ proves the bound.
\end{proof}

\noindent\emph{Why three layers suffice.}
For two independent perfect matchings on $2m$ vertices, let $c_2$ count the
components of their union. With two colors the same calculation gives
\begin{equation}
 \EE 2^{c_2}
 =\sum_{a=0}^m\frac{\binom ma^2}{\binom{2m}{2a}}
 =\frac{\sum_{a=0}^m\binom{2a}a\binom{2m-2a}{m-a}}{\binom{2m}m}
 =\frac{4^m}{\binom{2m}m}\sim\sqrt{\pi m}.
 \label{eq:matchtwo}
\end{equation}
The numerator is the coefficient of $x^m$ in
$\big(\sum_{a\ge0}\binom{2a}a x^a\big)^2=(1-4x)^{-1}$.
Thus the uniform exponential moment in Lemma~\ref{lem:colors} is
already lost at two layers.

\subsection{Two estimates for a fixed triple}

Put $B=L_k$ and $K=kB$ as in Appendix~\ref{sec:weakproof}.
We use the normalized Schatten norms on matrices and the unnormalized
Schatten norm $\|\cdot\|_{\mathfrak S_j}$ on superoperators from Appendix~\ref{sec:smooth}.
All constants in what follows may depend on $q$ alone.

\begin{lemma}[Dependence on the number of components]\label{lem:matchtriple}
There are constants $C_0,C_1,C_2,c_0>0$ such that, for $p=2+c_0/K$
and every integer $j\ge C_0(K+\log(2n))$,
\begin{equation}
 \|\swe_G\|_{\mathfrak S_j}^{j}\le \exp\!\big(C_1 K c(G)\big),
 \qquad
 \|\swe_G\|_{2\to p}\le C_2\,2^{(c(G)-1)/2}.
 \label{eq:matchtriple}
\end{equation}
\end{lemma}
\begin{proof}
\noindent\emph{Components and repeated edges.}
Each connected component with at least two vertices carries a sweep of at most
three layers, with degree at most three counting multiplicity.
The proof of Theorem~\ref{th:gap} applies to this multigraph.
Indeed each repeated edge adds a positive defect to \eqref{eq:gap}, and in the
proof of \eqref{eq:sweepgap} each gate occurrence meets at most six other
occurrences. The same observations apply to the connected subgraphs retained
by the backwards scan in Appendix~\ref{sec:weight}. We may therefore take
a common contraction factor $\kappa<1$ and a common weight $\beta>1$
in Lemma~\ref{lem:weight} for all such components.

\noindent\emph{Singular values.}
Write $\swe_H$ for the channel on a component $H$.
For a component with at least two blocks, the estimate preceding
\eqref{eq:nuclear}, with $m_H$ blocks, gives
\[
 \|\swe_H\|_{\mathfrak S_j}^{j}
 \le e^{CK}\big(1+e^{CK}\beta^{-j/2}\big)^{m_H}\le e^{CK+1}
\]
as soon as $e^{CK}\beta^{-j/2}\le1/n$, since $m_H\le n$.
For any component of size below $2b$, where $b$ is the block size
in Appendix~\ref{sec:blocks}, the channel is a contraction on an operator
space of dimension $q^{2k|H|}\le q^{4kb}=e^{O_q(K)}$. This handles
one-block components and isolated vertices at every $j\ge1$.
The channel $\swe_G$ is a tensor product over the components. Its
singular values are the products of the component singular values,
which gives the first bound of \eqref{eq:matchtriple}.

\noindent\emph{Smoothing across the components.}
The input of $\swe_G$ may correlate different components. Order the sites
within each component by the spanning-tree tour of Appendix~\ref{sec:gap}
and concatenate the resulting lists. Form one partition into blocks along
this entire ordering and use its projections $\Pi_r$ and weight
$W=\sum_r\beta^r\Pi_r$.
The derivation of \eqref{eq:random} uses only the ordered list, with the
path gap applied to abstract adjacent pairs. It therefore gives
\[
 W\le\EE_F\prod_{e\in F}(I+zq_e),\qquad q_e=I-E_e,
\]
where $F$ is the auxiliary matching on the virtual path.
Choose $\beta=1+\alpha$ sufficiently close to one that $z=8C'\alpha\le1$
and the comparison below holds, decreasing the common weight above if necessary.

At most $c(G)-1$ virtual edges cross
between components. Their factors
commute with the others and are bounded by $(1+z)I$ each.
Every remaining virtual edge has a
physical path of length at most three.
The backwards scan through three layers stays within radius six, so
the intersection graph of the resulting sets has bounded degree.
We can therefore apply the coloring
argument of Lemma~\ref{lem:weight}
unchanged to the remaining factors.
In detail, for $L$ colors take
$\alpha$ small enough that $(1+z)^L\kappa^2\le1$.
The arithmetic--geometric mean
inequality reduces the product to the
average of the $L$-th powers of its
color classes. Equation~\eqref{eq:many}
bounds each of these powers between
$\swe_G^*$ and $\swe_G$ by $I$.
Restoring the crossing factors gives
\begin{equation}
 \swe_G^* W\swe_G\le(1+z)^{c(G)-1}I .
 \label{eq:matchcuts}
\end{equation}
The fourth-moment estimate of Lemma~\ref{lem:four} also uses only
the ordered list. Interpolation as in Appendix~\ref{sec:smooth}
gives $\|\Pi_r x\|_p\le C\beta^{r/4}\|\Pi_r x\|_2$ for
$p=2+c_0/K$ and sufficiently small $c_0>0$.
Cauchy--Schwarz and \eqref{eq:matchcuts} then give
\[
 \|\swe_G x\|_p
 \le C\Big(\sum_{r\ge0}\beta^{-r/2}\Big)^{1/2}
      \langle x,\swe_G^*W\swe_G x\rangle^{1/2}
 \le C_2\,2^{(c(G)-1)/2}\|x\|_2 .
\]
\end{proof}

\subsection{Averaging and composing the layers}

\begin{proof}[Proof of Theorem~\ref{th:weakmatch}]
Write $R=T^3=\EE_G\swe_G$. The average $T$ of orthogonal projections
is self-adjoint, and $TE=ET=E$. In the ordinary $k$-copy action
Lemma~\ref{lem:iidgap} gives
$\|T^u-E\|_{2\to2}\le\kappa_q^u$ for $u\ge1$, where we take $0<\kappa_q<1$.

\noindent\emph{Small systems.}
If $n<B$, reshuffling the entries of the superoperator into its Choi
matrix preserves the unnormalized Hilbert--Schmidt norm. Hence
\[
 \|J(T^t-E)\|_\infty\le \|T^t-E\|_{\mathfrak S_2}
 \le h\kappa_q^t .
\]
This is at most $\eps/h$ once $t\ge(2nk\log q+\log(1/\eps))/\log(1/\kappa_q)$.
The threshold is covered by \eqref{eq:weakmatchdepth} since
$K\log(1+n/B)\ge kn/2$ in this range.

\noindent\emph{Singular values of the average.}
Assume $n\ge B$. Take $j=\ceil{C(K+\log(2n))}$ large enough for
Lemma~\ref{lem:matchtriple} and for $\theta=C_1K/(j\log 2)\le1$.
We average the Schatten norm before raising it to the $j$-th power.
By the triangle inequality, concavity of $x^\theta$, and
Lemma~\ref{lem:colors} with two colors,
\[
 \|R\|_{\mathfrak S_j}
 \le \EE_G\|\swe_G\|_{\mathfrak S_j}
 \le \EE_G\big(2^{c(G)}\big)^\theta
 \le \big(\EE_G 2^{c(G)}\big)^\theta
 \le 6^\theta .
\]
In particular a fixed exponential moment suffices for every order $k$.
By Schatten H\"older and the gap, for any integer $s\ge1$,
\begin{equation}
 \|R^{j+s}-E\|_{\mathfrak S_1}
 \le \|R^s-E\|_{2\to2}\|R^j\|_{\mathfrak S_1}
 \le \kappa_q^{3s}\|R\|_{\mathfrak S_j}^j
 \le \kappa_q^{3s}\exp\!\left(\frac{C_1K\log 6}{\log 2}\right).
 \label{eq:matchmiddle}
\end{equation}

\noindent\emph{Smoothing the average.}
By the second bound of \eqref{eq:matchtriple} and Cauchy--Schwarz,
\[
 \|R\|_{2\to p}
 \le C_2\,\EE_G 2^{(c(G)-1)/2}\le C_2\sqrt{3}.
\]
This estimate is independent of the orderings used for the different triples.
The iteration leading
to \eqref{eq:smooth}
needs only a unital completely
positive map with
the preceding $2\to
p$ bound in both orientations.
Here $R^*=R$. It follows that
\[
 \|R^\ell\|_{2\to\infty}\le e^{C'K}
 \quad\text{for some}\quad \ell\le C''K\log(1+n/B).
\]

\noindent\emph{Choi comparison.}
Apply the singular value estimate
of Appendix~\ref{sec:finish}
to the
middle map $R^{j+s}-E$
with $R^\ell$
on each side. By
\eqref{eq:matchmiddle},
\[
 \|J(T^{3(2\ell+j+s)}-E)\|_\infty
 \le h^{-1}\|R^\ell\|_{2\to\infty}^2\|R^{j+s}-E\|_{\mathfrak S_1}
 \le h^{-1}\exp(CK)\kappa_q^{3s}.
\]
Choose $s=\ceil{(CK+\log(1/\eps))/(3\log(1/\kappa_q))}$.
This gives the desired bound at depth $3(2\ell+j+s)$, which satisfies
the claimed scaling because $K+\log(2n)=O(K\log(1+n/B))$ for $n\ge B$.
Each additional layer applies the unital positive map $T\otimes\id$
to the Hermitian Choi difference and hence preserves its operator norm bound.

Finally, in both size regimes the support and eigenvalue comparison of
Appendix~\ref{sec:finish} turns $\|J(T^t-E)\|_\infty\le\eps/h$
into the relative CP inequalities in \eqref{eq:weakmatch}. These give
the same multiplicative control of adaptive forward-query probabilities
as for fixed sweeps. The argument averages over the sampled pairs before
composing triples, so it makes no assertion for a revealed matching schedule.
\end{proof}

\section{A counterexample to lightcone-depth convergence}\label{sec:treebarrier}
Here the support process from Section~\ref{sec:support} is used in the forward direction. Harrow et al.\ \cite[App.~E]{harrow} discuss a heuristic slowdown on high-degree trees for random edge updates. We give a lower bound for deterministic repeated color sweeps. The witness needs only the forward support law.

\paragraph{Proof of Theorem~\ref{th:barrier}.}
First let $G_H$ be the complete $17$-ary tree of height $H$, with qubits on the vertices, and any fixed ordered proper edge coloring. For $k\ge2$ and fixed $0<\eps<1$, all sufficiently large $H$ require
\[
 T_k(\eps)\ \ge\ \exp(c\sqrt H)
   =\exp\!\left(\Omega(\sqrt{\log n})\right)
\]
physical layers, although the diameter is $2H$ and the maximum degree is $18$.

\subsection{Activity returning through a parent edge}
Take $p=4/5$ in \eqref{eq:mark}, and write $d=17$ for the number of children. Consider a branch rooted at $v$ with a parent outside the branch. All sites of the branch start empty. The exterior has an arbitrary initial law independent of the future marks. Use a contiguous window of at most $\chi T$ layers starting at any phase of the coloring. Define
\begin{align*}
 Y_v&=\sum_{t:\,\text{parent edge of }v\text{ fires}}\Pr(v\text{ occupied just before }t),\\
 Z_v&=\sum_{t:\,\text{parent edge of }v\text{ fires}}\Pr(v\text{ occupied just after }t).
\end{align*}
Both sums concern this window. At a firing the two post-gate marginals are equal by \eqref{eq:mark}. Set
\[
 g=\frac56,\quad \vartheta=\frac1{20},\quad
 \frac{p}{1-p\vartheta}=g,\qquad
 g^{17}<\vartheta,\qquad \beta=17g^{18}<1 .
\]
Say a height $h$ suffices for $T$ if every initially empty full branch of height at least $h$ satisfies $Y_v\le\vartheta Z_v$ for every such window. Height counts edges from the branch root to a leaf. Height zero suffices for $T=1$, since the parent edge fires at most once and the branch is empty before it fires.

Order the children $c_1,\ldots,c_d$ cyclically by the incident colors following the parent edge at $v$. Put $Z_0=Z_v$, $Z_j=Z_{c_j}$. The summed pre-gate occupancy of $v$ at firings of child edge $j$ is at most $Z_{j-1}$. Pair each firing with the preceding incident firing at $v$. An unmatched first firing has zero input at $v$ by initial emptiness. Likewise $Y_v\le Z_d$.

If $Y_{c_j}\le\vartheta Z_j+e_j$, the union bound on the two input bits gives
\[
 Z_j\le p(Z_{j-1}+Y_{c_j})\le p(Z_{j-1}+\vartheta Z_j+e_j).
\]
Rearrangement and iteration yield
\begin{equation}
 Z_j\le g(Z_{j-1}+e_j),\qquad
 Y_v\le g^d Z_v+\sum_{j=1}^d g^{d-j+1}e_j .
 \label{eq:return}
\end{equation}
With zero errors this passes return control up one level with slack, and child rank $j$ receives at most $g^j Z_v$.

\subsection{Doubling the time window}
Suppose height $h$ suffices for $T$. Put $r$ more branching levels above branches of height at least $h$. Split a window of at most $2\chi T$ layers into two parts each of at most $\chi T$ layers. For a vertex $u$ at depth $r$ below $v$, let $j_1,\ldots,j_r$ be its successive child ranks. During the first part every bottom branch has return control. Applying \eqref{eq:return} upwards and then downwards gives
\[
 \Pr(\text{branch at }u\text{ touched in part one})
 \le Z_u^{(1)}\le g^{j_1+\cdots+j_r} Z_v^{(1)} .
\]
A branch is touched when one of its sites first becomes occupied. This requires $u$ to be occupied immediately after a firing of its parent edge.

Condition on the complete past at the split. An untouched branch is still empty and has return control in part two. For a touched branch bound its second-part pre-gate sum by $T$. Thus over the full window $Y_u\le\vartheta Z_u+e_u$ with $e_u=T\Pr(\text{branch at }u\text{ touched in part one})$. Propagate these additive errors up all $r$ levels using \eqref{eq:return}. At every ancestor the upward factor $g^{d-j+1}$ and downward factor $g^j$ multiply to $g^{d+1}$, independently of rank. Summing over the $d^r$ branches and using $Z_v^{(1)}\le Z_v$ gives
\[
 Y_v\le \big(g^d+T\beta^r\big) Z_v .
\]
For $T=2^j$ take $r=12+2j$. Indeed $g^{17}+\beta^{12}<0.04967$ and $2\beta^2<0.816$. Induction therefore gives the sufficient height for $2^\ell$ sweeps as
\begin{equation}
 h_\ell=\sum_{j=0}^{\ell-1}(12+2j)=\ell^2+11\ell .
 \label{eq:height}
\end{equation}

\subsection{A two-query witness}
Start a single nonidentity Pauli at the root of the ordinary complete tree. Take any target at depth $9\ell+1$. If
\[
 H\ge\ell^2+20\ell+1 ,
\]
all subtrees down to that depth have height at least $h_\ell$. By \eqref{eq:height} they have return control on every prefix of at most $2^\ell$ sweeps. No additional source vertex is needed. The first edge on the path has post-gate sum at most $2^\ell$. At each of the next $9\ell$ edges, child rank is at least one, so \eqref{eq:return} with zero errors yields
\begin{equation}
 \Pr(\text{target ever reached})
 \le 2^\ell g^{9\ell}=(2g^9)^\ell < (0.388)^\ell .
 \label{eq:target}
\end{equation}
For the quantum test, prepare the normalized vectorization of the root Pauli extended by identities, apply $U\otimes U^*$, and test the traceless subspace at the target. For a Pauli input the support description applies even before a complete sweep, since untouched sites keep their initial labels. The probability of acceptance is the final occupation probability in the auxiliary support chain. It is at most the hitting probability in \eqref{eq:target}. Under Haar the acceptance probability is
\[
 \frac{3\cdot 4^{n-1}}{4^n-1}>\frac34.
\]
Thus every prefix of at most $2^\ell$ sweeps, including a partial sweep, has bias at least $3/4-(0.388)^\ell$. To cover all fixed errors below one, choose $\ell$ distinct targets at depth $9\ell+1$ and test whether at least one of their local components is traceless. These projections commute. The circuit acceptance is at most $\ell(0.388)^\ell$ by the union bound. Under Haar the probability of missing them all is $(4^{n-\ell}-1)/(4^n-1)\le4^{-\ell}$. Hence the bias is at least $1-4^{-\ell}-\ell(0.388)^\ell$. The largest admissible integer is $\ell=\lfloor\sqrt{H+99}-10\rfloor$, so the bound tends to one.

\paragraph{Every fixed branching number $b\ge17$.}
Replace $d=17$ by $d=b$. Both $g^d$ and $\beta_d=dg^{d+1}$ decrease for $d\ge17$, since $\beta_{d+1}/\beta_d=(1+1/d)g\le15/17<1$. Thus the same heights \eqref{eq:height} and the same witness work. For fixed $b$, $n=(b^{H+1}-1)/(b-1)$ gives $\ell=\Theta(\sqrt{\log n})$. Every prefix of at most $\chi2^\ell$ layers fails for $\eps<1-4^{-\ell}-\ell(0.388)^\ell$. Meanwhile $D=2H$, so the lightcone estimate of Section~\ref{sec:main} gives $2H\le T_{\rm LC}\le2\chi H$. This proves Theorem~\ref{th:barrier}.\hfill$\square$

\paragraph{Other fixed dimensions.}
For any $q\ge2$, let $p=q^2/(q^2+1)$, choose $g\in(p,1)$ and set $\vartheta=1/p-1/g>0$. Choose a fixed number of children $d$ large enough for $g^d<\vartheta$ and $dg^{d+1}<1$. Taking the added height at each doubling to grow linearly in $j$ again gives $h_\ell=O(\ell^2)$. A target at depth $c'\ell+1$ for an integer $c'$ with $2g^{c'}<1$ proves the same type of obstruction for fixed $0<\eps<1$, again using $\ell$ targets.

\paragraph{Scope.}
The diameter upper bound for periodic sweeps includes qubit graphs of maximum degree five. The smallest counterexample proved here has maximum degree eighteen. These arguments leave the intervening degrees unresolved. The schedule of Theorem~\ref{th:other}(i) avoids the obstruction by allowing repeated local updates before proceeding to the next part of the graph.

\section{Random-edge strong 2-designs from the isoperimetric profile}\label{app:rand-profile}
To obtain the explicit constants in Theorem~\ref{th:rand-profile}, we refine the sign estimate in Theorem~\ref{th:two-run} and control the mixed words by a potential depending on the cut profile.

We work on $n \ge 2$ qudits of local dimension $q \ge 2$ ($d = q^n \ge 4$) on $[n] = \{1, \dots, n\}$, with an edge probability distribution $w$ on unordered (or ordered) distinct-site pairs of $[n]$.
Recall the isoperimetric profile $\phi(s) := \min_{|A|=s} w(\partial A)$ ($1 \le s \le n-1$), where $w(\partial A) := \Pr_{e\sim w}[|e\cap A|=1]$, the minimum cut weight $\phi_{\min} := \min_{1\le s\le n-1}\phi(s) > 0$, the profile sum $S := \sum_{s=1}^{n-1} 1/\phi(s)$, and the parameters $p := \frac{q^2}{q^2+1}$, $\rho := \frac{1-p}{p} = q^{-2}$, and $A_q := \frac{2(q^2+1)}{q^2-2}$.

\subsection{Relative-error mixing of the random-edge reduced sign chain}
To control same-type two-query experiments without losing a logarithmic factor from window decompositions, we first prove a sharp relative-error bound for the averaged reduced second-moment (sign) chain using a time-homogeneous $W$-tilted random-cluster chain.

\begin{lemma}[Random-edge relative-error bound for the reduced sign chain]\label{lem:app-red-rel}
Let $q \ge 2$, $n \ge 2$, $\mu(\zeta) := \frac{1+\zeta/q}{2}$ ($\zeta \in \{\pm 1\}$), $\pi(x) := \prod_{i=1}^n \mu(x_i)$, $\chi(x) := \prod_{i=1}^n x_i$, and $\pi_s(y) := \one[\chi(y)=s]\,\pi(y)/\pi(\{\chi=s\})$.
For each ordered distinct pair $e = (i,j) \in [n]^2$ ($i \ne j$), let $P_e$ be the row-stochastic matrix on $\{\pm 1\}^n$ fixing $x_k$ for $k \notin \{i,j\}$ and resampling $(y_i, y_j)$ from $\mu\otimes\mu$ conditioned on $y_i y_j = x_i x_j$.
Let $w$ be a probability distribution on ordered distinct pairs with minimum cut weight $w(\partial A) \ge c_G > 0$ for all $\varnothing \ne A \subsetneq [n]$, and draw $S = (e_1, \dots, e_M) \sim w^{\otimes M}$ with $P_S := P_{e_1}\cdots P_{e_M}$.
Put $B_q := \frac{2q^2(1+q^{-n})}{q^2-1}$.
For every $0 < \delta \le 1$ and every integer
\begin{equation}
 M \;\ge\; \frac{2}{c_G}\left(\frac{q+1}{q-1}\right)^2 \ln\frac{1.72\,B_q(q+1)n}{(q-1)\delta},
 \label{eq:app-red-rel}
\end{equation}
the averaged chain $\EE[P_S] = P_w^M$ satisfies $(1-\delta)\pi_{\chi(\sigma)}(\tau) \le (\EE[P_S])(\sigma, \tau) \le (1+\delta)\pi_{\chi(\sigma)}(\tau)$ for all $\sigma, \tau \in \{\pm 1\}^n$.
\end{lemma}
\begin{proof}
We first record the averaged transition kernel and its one-gate cluster identity.
Since $\sum_x \pi(x) = 1$ and $\sum_x \pi(x)\chi(x) = q^{-n}$, we have $\pi(\{\chi = s\}) = \frac{1 + s q^{-n}}{2} \ge \frac{3}{8} > 0$.
Set $\eta := \frac{2q}{q^2+1} \in (0, 1)$, $a := \frac{1+\eta}{2}$, and $b := \frac{1-\eta}{2}$.
On allowed transitions ($y_k = x_k$ off $e = (i,j)$ and $y_i y_j = x_i x_j$), $P_e(x, y)$ equals $a$ for $(+,+)$, $b$ for $(-,-)$, and $\frac{1}{2}$ for $(+,-)$ or $(-,+)$.
Each $P_e$ preserves $\chi$ and satisfies detailed balance $\pi(x) P_e(x, y) = \pi(y) P_e(y, x)$, hence $\pi P_e = \pi$.
With $P_w := \sum_{i\ne j} w(i,j) P_{(i,j)}$, independence gives $\EE[P_S] = P_w^M$.
If $\chi(\sigma) \ne \chi(\tau)$ both sides vanish, so fix $\sigma, \tau \in \{\pm 1\}^n$ with $\chi(\sigma) = \chi(\tau) =: s$.

Acting on functions on $\{\pm 1\}^n$, $(P_e x_i)(x) = (P_e x_j)(x) = \frac{\eta}{2}(1 + x_i x_j)$, so for $\chi_C(x) := \prod_{v\in C} x_v$ we have $P_e\chi_C = \chi_C$ if $|C \cap e| \in \{0, 2\}$ and $P_e\chi_C = \frac{\eta}{2}(\chi_{C\setminus\{i\}} + \chi_{C\cup\{j\}})$ if $C\cap e = \{i\}$.
Let $\mathcal C_n(s)$ be the finite set of tuples $X = ((B_1, t_1), \dots, (B_N, t_N))$ ($1 \le N \le n$) where $B_1, \dots, B_N \subseteq [n]$ are pairwise disjoint (possibly empty) sets with $\bigcup_{k=1}^N B_k = [n]$ and $t_1, \dots, t_N \in \{\pm 1\}$ obey $\prod_{k=1}^N t_k = s$.
Set
\[
 g_X(x) := \prod_{k=1}^N \big(1 + t_k \chi_{B_k}(x)\big) \ge 0, \qquad
 W(X) := \sum_{x\in\{\pm 1\}^n} \pi(x) g_X(x) = \prod_{k=1}^N \big(1 + t_k q^{-|B_k|}\big) \ge 0.
\]
For $X_0 := ((\{1\}, \tau_1), \dots, (\{n\}, \tau_n)) \in \mathcal C_n(s)$, we have $g_{X_0}(x) = 2^n \one[x = \tau]$ and $W(X_0) = 2^n \pi(\tau) > 0$.

For $X \in \mathcal C_n(s)$ and $e = (i,j)$ ($i \ne j$), let $i \in B_k$ and $j \in B_l$.
If $k = l$, then $P_e g_X = g_X$.
If $k \ne l$, form three distinct configurations in $\mathcal C_n(s)$: $X_e^\vee$ merges $(B_k, t_k)$ and $(B_l, t_l)$ into $(B_k\cup B_l, t_k t_l)$ (at the earlier index, deleting the later); $X_e^{i\to l}$ replaces them by $(B_k\setminus\{i\}, t_k), (B_l\cup\{i\}, t_l)$; $X_e^{j\to k}$ replaces them by $(B_k\cup\{j\}, t_k), (B_l\setminus\{j\}, t_l)$.
Direct expansion yields the one-gate identity
\begin{equation}
 P_e g_X = (1-\eta) g_{X_e^\vee} + \frac{\eta}{2} g_{X_e^{i\to l}} + \frac{\eta}{2} g_{X_e^{j\to k}}.
 \label{eq:app-onegate-red}
\end{equation}
Moreover, putting $u := t_k\chi_{B_k}(x)$ and $v := t_l\chi_{B_l}(x)$ gives $2(1+uv) - (1+ux_i)(1+vx_i) = (1-ux_i)(1-vx_i) \ge 0$ (and identically with $x_j$), whence $0 \le g_{X_e^{i\to l}} \le 2 g_{X_e^\vee}$ and $0 \le g_{X_e^{j\to k}} \le 2 g_{X_e^\vee}$ pointwise.
Summing \eqref{eq:app-onegate-red} and these inequalities against $\pi$ (using $\pi P_e = \pi$) gives
\[
 W(X) = (1-\eta) W(X_e^\vee) + \frac{\eta}{2} W(X_e^{i\to l}) + \frac{\eta}{2} W(X_e^{j\to k}), \qquad W(X_e^{i\to l}),\, W(X_e^{j\to k}) \le 2 W(X_e^\vee).
\]
Hence whenever $W(X) > 0$ and $k \ne l$, we have $W(X) \le (1+\eta) W(X_e^\vee)$, so $W(X_e^\vee) > 0$ and
\begin{equation}
 (1-\eta)\frac{W(X_e^\vee)}{W(X)} \;\ge\; \frac{1-\eta}{1+\eta} = \left(\frac{q-1}{q+1}\right)^2 =: 1 - \theta_q.
 \label{eq:app-merge-lb}
\end{equation}

To turn \eqref{eq:app-onegate-red} into an exact ratio identity, we introduce the $W$-tilted random-edge cluster chain.
Put $\mathcal C_n^+(s) := \{X \in \mathcal C_n(s) : W(X) > 0\}$.
For each $e = (i,j)$ ($i \ne j$), define a stochastic kernel $\widetilde K_e$ on $\mathcal C_n^+(s)$ by $\widetilde K_e(X, X) := 1$ if $i, j$ share a cluster, and otherwise $\widetilde K_e(X, X_e^\vee) := (1-\eta)W(X_e^\vee)/W(X)$, $\widetilde K_e(X, X_e^{i\to l}) := \frac{\eta}{2} W(X_e^{i\to l})/W(X)$, $\widetilde K_e(X, X_e^{j\to k}) := \frac{\eta}{2} W(X_e^{j\to k})/W(X)$ (restricted to destinations in $\mathcal C_n^+(s)$, since $W(Y) = 0 \implies g_Y \equiv 0$).
Dividing \eqref{eq:app-onegate-red} by $W(X)$ and averaging over $e \sim w$ yields $(P_w g_X)(x)/W(X) = \sum_{X'\in\mathcal C_n^+(s)} \widetilde K_w(X, X') g_{X'}(x)/W(X')$, where $\widetilde K_w := \sum_{i\ne j} w(i,j)\widetilde K_{(i,j)}$.
Iterating $M$ times and evaluating at $X = X_0$ and $x = \sigma$ (using $(P_w^M g_{X_0})(\sigma) = 2^n P_w^M(\sigma, \tau)$ and $W(X_0) = 2^n\pi(\tau)$) yields, for the Markov chain $(\widetilde X_t)_{t=0}^M$ on $\mathcal C_n^+(s)$ started at $X_0$ with kernel $\widetilde K_w$,
\begin{equation}
 \frac{(\EE[P_S])(\sigma, \tau)}{\pi_s(\tau)} = \widetilde{\EE}\big[\rho(\widetilde X_M)\big], \qquad \rho(X) := \frac{1 + s q^{-n}}{2}\,\frac{g_X(\sigma)}{W(X)}.
 \label{eq:app-ratio-rep}
\end{equation}

Next, we bound the deviation of $\rho(X)$ from $1$ pointwise in terms of the number of nonempty clusters.
Let $c(X) := |\{k : B_k \ne \varnothing\}| \in \{1, \dots, n\}$.
Since $W(X) > 0$, every empty cluster has $t_k = +1$ and cancels identically between $g_X(\sigma)$ and $W(X)$.
Set $z := \frac{2q}{q-1} > 2$ (so $z - 1 = \frac{q+1}{q-1} > 1$).
We verify that $|\rho(X) - 1| \le B_q(z^{c(X)-1} - 1)$ for every $X \in \mathcal C_n^+(s)$:
if $c(X) = 1$, the single nonempty cluster is $[n]$ with $t_{k_0} = s = \chi(\sigma)$, giving $\rho(X) = 1$;
if $c(X) = c \ge 2$, then each nonempty cluster has $1 + t_k\chi_{B_k}(\sigma) \le 2$ and $1 + t_k q^{-|B_k|} \ge 1 - q^{-1} = \frac{q-1}{q}$, so $0 \le \rho(X) \le \frac{1+q^{-n}}{2} z^c$.
Because $c \ge 2$ implies $z^c \le \frac{z^2}{z-1}(z^{c-1} - 1)$ and $\frac{1+q^{-n}}{2}\frac{z^2}{z-1} = \frac{2q^2(1+q^{-n})}{q^2-1} = B_q > 2$, we get $\rho(X) - 1 \le B_q(z^{c-1} - 1)$ and $1 - \rho(X) \le 1 < B_q(z^{c-1} - 1)$.
By \eqref{eq:app-ratio-rep},
\begin{equation}
 \left|\frac{(\EE[P_S])(\sigma, \tau)}{\pi_s(\tau)} - 1\right| \;\le\; B_q\,\Big(\widetilde{\EE}\big[z^{c(\widetilde X_M)-1}\big] - 1\Big).
 \label{eq:app-ratio-err}
\end{equation}

We now combine cut double-counting with an exponential-moment recursion for $c(\widetilde X_t) - 1$.
Put $Y_t := c(\widetilde X_t) - 1$ and $\mu_{\rm rate} := \frac{1-\theta_q}{2} c_G = \frac{c_G}{2}\big(\frac{q-1}{q+1}\big)^2$.
Given $\widetilde X_t = X$ with $c := c(X) \ge 2$ ($y := c-1 \ge 1$), we have $Y_{t+1} \in \{y-1, y\}$ almost surely, and \eqref{eq:app-merge-lb} gives $p(X) := \widetilde{\prob}(Y_{t+1} = y - 1 \mid \widetilde X_t = X) \ge (1-\theta_q) w(E_{\rm cut}(X))$, where $E_{\rm cut}(X)$ is the set of ordered pairs crossing between distinct nonempty clusters $B_{k_1}, \dots, B_{k_c}$ of $X$.
Each $B_{k_r}$ is nonempty and proper, so $w(\partial B_{k_r}) \ge c_G$; summing over $r = 1, \dots, c$ double-counts every pair in $E_{\rm cut}(X)$, whence $w(E_{\rm cut}(X)) \ge \frac{c}{2} c_G$ and $p(X) \ge \mu_{\rm rate}(y + 1) \ge \mu_{\rm rate}\,y$.

For any real $u \ge 1$, if $y \ge 1$ then $1 - x \le e^{-x}$ and convexity of $t \mapsto e^{-\mu_{\rm rate} t}$ on $[0, 1]$ (applied to $1 - u^{-1}$) give
\[
 \widetilde{\EE}\big[u^{Y_{t+1}} \mid \widetilde X_t = X\big]
 = u^y\big(1 - p(X)(1 - u^{-1})\big)
 \le \big(u\,e^{-\mu_{\rm rate}(1 - u^{-1})}\big)^y
 \le \big(1 + (u - 1)e^{-\mu_{\rm rate}}\big)^y,
\]
which holds identically at $y = 0$ as well.
Setting $z_r := 1 + (z-1)e^{-\mu_{\rm rate} r}$, induction on $r$ gives $\widetilde{\EE}[z^{Y_{t+r}} \mid \widetilde X_t] \le z_r^{Y_t}$, and at $t = 0, r = M$ (with $Y_0 = n - 1$),
\[
 \widetilde{\EE}\big[z^{Y_M}\big] \;\le\; \big(1 + (z - 1)e^{-\mu_{\rm rate} M}\big)^{n-1} \;\le\; \exp\!\big(n(z - 1)e^{-\mu_{\rm rate} M}\big).
\]
Under \eqref{eq:app-red-rel}, $\xi := n(z-1)e^{-\mu_{\rm rate} M} \le \frac{\delta}{1.72\,B_q} < 1$ (since $B_q > 2$ and $\delta \le 1$).
By convexity of $e^t$ on $[0, 1]$ and $e - 1 < 1.72$, we obtain $e^\xi - 1 \le 1.72\,\xi \le \delta/B_q$.
Substituting into \eqref{eq:app-ratio-err} yields $|(\EE[P_S])(\sigma, \tau)/\pi_s(\tau) - 1| \le \delta$.
\end{proof}

\subsection{Proof of Theorem~\ref{th:rand-profile} and graph-family instantiations}
We now combine an explicit product potential for the random-edge biased voter chain with Lemma~\ref{lem:app-red-rel} and a positive Choi realization of all same-type two-query experiments to prove Theorem~\ref{th:rand-profile}.

\begin{proof}[Proof of Theorem~\ref{th:rand-profile}]
We first note that ordered and unordered edge laws are equivalent.
If $w$ is supported on unordered pairs $\{i,j\}$, replacing it by $\tilde w(i,j) := \frac{1}{2} w(\{i,j\})$ on ordered distinct pairs leaves the two-qudit Haar gate law (by swap invariance of $\mathrm{Haar}(\U(q^2))$), all cut weights $w(\partial A)$, the biased voter kernel $Q_w$, and the reduced sign-chain kernel $P_w$ unchanged.
We therefore assume $w$ is supported on ordered distinct pairs $(i,j) \in [n]^2$ ($i \ne j$), noting $0 < \phi_{\min} \le \phi(1) \le w(\partial\{1\}) \le 1$.

To prove the biased voter survival bound~(1), we construct a product potential tailored to the profile $\phi(s)$.
Fix $\bar u \in (0, 1-\rho)$ and set $\kappa := \frac{1}{1-\bar u} > 1$, so $\kappa\rho = \frac{\rho}{1-\bar u} \in (0, 1)$, $1 - \kappa\rho = \frac{1-\bar u-\rho}{1-\bar u} \in (0, 1)$, and $\theta := p\phi_{\min}\bar u(1 - \kappa\rho) \in (0, 1)$.
Set $a_0 := 0$ and define $(u_s, a_s)$ recursively for $s = 1, \dots, n-1$ by
\[
 u_s := \rho\,a_{s-1} + \frac{\theta}{p\,\phi(s)}, \qquad a_s := \frac{u_s}{1 - u_s}.
\]
We verify inductively that $0 < u_s < \bar u < 1$ and $0 < a_s \le \frac{\kappa\theta}{p}\sum_{j=1}^s (\kappa\rho)^{s-j}/\phi(j)$:
at $s = 1$, $u_1 = \frac{\theta}{p\phi(1)} \le \frac{\theta}{p\phi_{\min}} = \bar u(1-\kappa\rho) < \bar u$ gives $a_1 \le \kappa u_1 = \frac{\kappa\theta}{p\phi(1)}$;
for $2 \le s \le n-1$, substituting the bound on $a_{s-1}$ and using $\phi(j) \ge \phi_{\min}$ gives
\[
 u_s \;\le\; \frac{\theta}{p}\sum_{j=1}^s \frac{(\kappa\rho)^{s-j}}{\phi(j)} \;\le\; \frac{\theta}{p\phi_{\min}}\sum_{r=0}^{s-1}(\kappa\rho)^r \;<\; \frac{\theta}{p\phi_{\min}(1-\kappa\rho)} = \bar u < 1,
\]
whence $1 - u_s > \kappa^{-1}$ and $a_s \le \kappa u_s$, closing the induction.

Define the potential $F(0) := F(n) := 0$ and $F(s) := \prod_{j=s}^{n-1}(1 + a_j) > 1$ for $1 \le s \le n-1$.
For any $D \subseteq [n]$ of size $s \in \{1, \dots, n-1\}$, $F(s+1) \le F(s)/(1+a_s) = (1-u_s)F(s)$ and $F(s-1) \le (1+a_{s-1})F(s)$ (including at the absorbing boundaries $s = n-1$ and $s = 1$), so
\[
 \frac{F(s) - p\,F(s+1) - (1-p)\,F(s-1)}{F(s)} \;\ge\; p u_s - (1-p) a_{s-1} = p(u_s - \rho a_{s-1}) = \frac{\theta}{\phi(s)}.
\]
Since $w(\partial D) \ge \phi(s)$, we obtain $\EE[F(|D_{t+1}|) \mid D_t = D] \le (1 - \theta)F(|D|)$ for every $D \subseteq [n]$.
Iterating from $D_0 = \{y\}$ ($|D_0| = 1$) and using $\one[D_T \notin \{\varnothing, [n]\}] \le F(|D_T|)$ yields $\bar\alpha_y(T) \le (1-\theta)^T F(1) \le e^{-\theta T} F(1)$.
Finally, $\ln(1+x) \le x$ and the inductive bound on $a_s$ give
\[
 \ln F(1) \le \sum_{s=1}^{n-1} a_s \le \frac{\kappa\theta}{p}\sum_{j=1}^{n-1}\frac{1}{\phi(j)}\sum_{r=0}^{n-1-j}(\kappa\rho)^r \le \frac{\kappa\theta S}{p(1-\kappa\rho)} = \frac{\theta S}{p(1-\bar u-\rho)},
\]
proving part~(1): $\bar\alpha_y(T) \le \exp\!\big(\theta\big(\frac{S}{p(1-\bar u-\rho)} - T\big)\big)$.

Next, we compare the two $q$-dependent prefactors and control the probability that some site is never touched.
For all $q \ge 2$, direct algebra gives
\[
 \frac{2(q+1)^2}{(q-1)^2} - A_q = \frac{2(4q^3 - 3q^2 - 2q - 3)}{(q-1)^2(q^2-2)} \ge \frac{26}{(q-1)^2(q^2-2)} > 0,
\]
so $\frac{2}{\phi_{\min}}\big(\frac{q+1}{q-1}\big)^2 > \frac{A_q}{\phi_{\min}}$.
Assume $0 < \eps \le 1$ and $T \ge A_q S + \frac{2}{\phi_{\min}}\big(\frac{q+1}{q-1}\big)^2\ln\frac{35n}{\eps}$.
Then $T \ge 3$, $\phi_{\min} T \ge 2\ln\frac{35n}{\eps}$, and $T \ge A_q\big(S + \frac{1}{\phi_{\min}}\ln\frac{35n}{\eps}\big)$.
Let $E_{\rm cov} := \{\mathbf e = (e_1, \dots, e_T) : \bigcup_{t=1}^T e_t = [n]\}$ be the site-covering event and $p_{\rm miss} := \Pr_{\mathbf e\sim w^{\otimes T}}[E_{\rm cov}^c]$.
Each site $i \in [n]$ is hit at step $t$ with probability $w(\partial\{i\}) \ge \phi(1) \ge \phi_{\min}$, so the union bound gives
\begin{equation}
 p_{\rm miss} \;\le\; n(1 - \phi_{\min})^T \;\le\; n\,e^{-\phi_{\min} T} \;\le\; n\left(\frac{\eps}{35n}\right)^2 = \frac{\eps^2}{1225 n} \;\le\; \frac{\eps}{2450}.
 \label{eq:app-pmiss}
\end{equation}

We now bound the mixed two-query error using the survival bound~(1) and the covering split.
Specializing part~(1) to $\bar u = \frac{1}{2} \in (0, 1-\rho)$ gives $p(1 - \bar u - \rho) = A_q^{-1}$ and $\theta = \phi_{\min}/A_q$, so every site $y \in [n]$ obeys
\[
 \bar\alpha_y(T) \;\le\; \exp\!\left(\frac{\phi_{\min}}{A_q}(A_q S - T)\right) \;\le\; \frac{\eps}{35n}.
\]
Fix any mixed two-query experiment with output $\sigma_U$, and put $\sigma_{\rm ens} := \EE_{\mathbf e\sim w^{\otimes T}}\EE_{U\mid\mathbf e}[\sigma_U]$ and $\sigma_{\mu_H} := \EE_{\mu_H}[\sigma_U]$.
By convexity of trace distance, $\frac{1}{2}\|\sigma_{\rm ens} - \sigma_{\mu_H}\|_1 \le \EE_{\mathbf e}[\frac{1}{2}\|\EE_{U\mid\mathbf e}[\sigma_U] - \sigma_{\mu_H}\|_1]$.
On $E_{\rm cov}^c$, the integrand is at most $1$ (contributing at most $p_{\rm miss}$).
On $E_{\rm cov}$, every site is touched by both $\mathbf e$ and $\mathbf e^{\rm rev}$, so the Pauli support-chain reduction and biased-voter duality of Section~\ref{sec:base} bound the per-schedule mixed error by $\max\{\tau(\mathbf e), \tau(\mathbf e^{\rm rev})\} \le \sum_{y\in[n]}(\alpha_y(\mathbf e) + \alpha_y(\mathbf e^{\rm rev}))$, where $\alpha_y(\mathbf e) := \Pr[D_T^{\mathbf e} \notin \{\varnothing, [n]\} \mid D_0^{\mathbf e} = \{y\}]$.
Since $\mathbf e \sim w^{\otimes T}$ has the same law as $\mathbf e^{\rm rev}$ and independence of $e_1, \dots, e_T$ yields $\EE_{\mathbf e}[Q_{e_1}\cdots Q_{e_T}] = Q_w^T$, we have $\EE_{\mathbf e}[\alpha_y(\mathbf e)] = \EE_{\mathbf e}[\alpha_y(\mathbf e^{\rm rev})] = \bar\alpha_y(T)$.
Combining with \eqref{eq:app-pmiss} yields
\[
 \frac{1}{2}\|\sigma_{\rm ens} - \sigma_{\mu_H}\|_1 \;\le\; p_{\rm miss} + 2\sum_{y\in[n]} \bar\alpha_y(T) \;\le\; \left(\frac{1}{2450} + \frac{2}{35}\right)\eps < \eps.
\]

Turning to same-type two-query experiments, we express the two-copy Choi matrix on covering schedules in the sign-projector basis.
Let $\mathbb F_i$ swap the two copies of site $i$ on $\reg^{\otimes 2}$, and define the mutually orthogonal real symmetric sign projectors $\Pi_x := \prod_{i=1}^n \frac{1}{2}(I + x_i\mathbb F_i)$ for $x \in \{\pm 1\}^n$.
Then $\Tr(\Pi_x) = d^2\pi(x) > 0$.
By Schur--Weyl duality on $\U(D)$, $\Phi_{\mu_H}^{(D)}(X) = \sum_{\zeta\in\{\pm 1\}} \frac{\Tr(Q_\zeta^{(D)} X)}{\Tr(Q_\zeta^{(D)})} Q_\zeta^{(D)}$ where $Q_\zeta^{(D)} = \frac{1}{2}(I_{D^2} + \zeta\mathbb F_D)$.
At $D = d$, $Q_\zeta^{(d)} = \sum_{\chi(x)=\zeta}\Pi_x$, yielding $\Phi_{\mu_H}(X) = \sum_{x,y} \Tr(\Pi_x X)\pi_{\chi(x)}(y)\frac{\Pi_y}{\Tr(\Pi_y)}$.
For any covering schedule $\mathbf e \in E_{\rm cov}$, absorbing an initial layer of independent single-qudit Haar gates into the first gate touching each site (by right-invariance of $\mathrm{Haar}(\U(q^2))$) inserts the local twirl $\mathcal T_{\rm loc}(X) = \sum_x \Tr(\Pi_x X)\frac{\Pi_x}{\Tr(\Pi_x)}$, while each edge twirl acts as $\Phi_e(\Pi_x/\Tr(\Pi_x)) = \sum_y P_e(x,y)\Pi_y/\Tr(\Pi_y)$.
Hence $\Phi_{\mathbf e}(X) = \sum_{x,y}\Tr(\Pi_x X) P_{\mathbf e}(x,y)\frac{\Pi_y}{\Tr(\Pi_y)}$.
With $|\Omega_U\rangle := \sum_{a,c=0}^{d-1}(U|a\rangle\otimes U|c\rangle)\otimes(|a\rangle\otimes|c\rangle)$, real symmetry of $\Pi_x$ gives the exact Choi matrices
\begin{equation}
 J_{\mathbf e} := \EE_{U\mid\mathbf e}[|\Omega_U\rangle\langle\Omega_U|] = \sum_{x,y\in\{\pm 1\}^n} P_{\mathbf e}(x,y)\,\frac{\Pi_y}{\Tr(\Pi_y)}\otimes\Pi_x,
 \qquad
 J_{\mu_H} = \sum_{x,y\in\{\pm 1\}^n} \pi_{\chi(x)}(y)\,\frac{\Pi_y}{\Tr(\Pi_y)}\otimes\Pi_x
 \label{eq:app-choi-cov}
\end{equation}
for every $\mathbf e \in E_{\rm cov}$.

Finally, we realize every same-type two-query experiment by a positive linear map on the Choi matrix and compare against Haar via Lemma~\ref{lem:app-red-rel}.
Fix any same-type two-query experiment with queries $(Q_1, Q_2)$ in $\{U, U^T\}^2$ or $\{U^\dagger, U^*\}^2$, initial state $\rho_{\rm in}$ on $\reg\otimes\reg_A$, and interleaving unitary $V = \sum_{k,l} |k\rangle\langle l|\otimes V_{kl}$.
Since $U^* \stackrel{d}{=} U$ under both the circuit law and Haar measure (as the computational basis is a product basis), replacing $U$ by $W = U^*$ maps $\{U^\dagger, U^*\}^2$ to $\{W^T, W\}^2$, so we may assume $(Q_1, Q_2) \in \{U, U^T\}^2$.

Define the index permutation $\iota(r,c,k,l)$ on $\{0,\dots,d-1\}^4$ to be $(r,l,k,c)$ for $(U,U)$, $(k,l,r,c)$ for $(U, U^T)$, $(r,c,k,l)$ for $(U^T, U)$, and $(k,c,r,l)$ for $(U^T, U^T)$.
Then $\langle\iota(r,c,k,l)|\Omega_U\rangle = (Q_2)_{rk}(Q_1)_{lc}$ in all four cases, so the linear map $K(|v\rangle) := \sum_{r,c}|r\rangle\langle c|\otimes\sum_{k,l}\langle\iota(r,c,k,l)|v\rangle V_{kl}$ satisfies $K(|\Omega_U\rangle) = (Q_2\otimes I_A)V(Q_1\otimes I_A) =: M_U$.
Expanding in the computational basis $\{|e_\alpha\rangle\}_{\alpha=1}^{d^4}$ of $\reg^{\otimes 4}$ and setting $K_\alpha := K(|e_\alpha\rangle)$, the linear map $\Lambda(Y) := \sum_{\alpha,\beta}\langle e_\alpha|Y|e_\beta\rangle K_\alpha \rho_{\rm in} K_\beta^\dagger$ is positive (mapping spectral rank-one terms $|v\rangle\langle v|$ to $K(|v\rangle)\rho_{\rm in}K(|v\rangle)^\dagger \ge 0$) and satisfies $\Lambda(|\Omega_U\rangle\langle\Omega_U|) = \sigma_U$, hence $\EE_{U\mid\mathbf e}[\sigma_U] = \Lambda(J_{\mathbf e})$ and $\sigma_{\mu_H} = \Lambda(J_{\mu_H})$.

With $B_q = \frac{2q^2(1+q^{-n})}{q^2-1}$, $q \ge 2$ and $n \ge 2$ give $B_q\frac{q+1}{q-1} = 2\big(\frac{q}{q-1}\big)^2(1+q^{-n}) \le 10$, so $\frac{1.72\,B_q(q+1)n}{(q-1)(\eps/2)} \le \frac{34.4 n}{\eps} < \frac{35n}{\eps}$.
Hence Lemma~\ref{lem:app-red-rel} at $c_G = \phi_{\min}$ and $\delta = \eps/2$ yields $(\EE_{\mathbf e} P_{\mathbf e})(x,y) \le (1 + \frac{\eps}{2})\pi_{\chi(x)}(y)$ for all $x, y$.
Splitting $\sigma_{\rm ens} = \sigma_{\rm cov} + \sigma_{\rm miss}$ with $J_{\rm cov} := \EE_{\mathbf e}[\one[E_{\rm cov}] J_{\mathbf e}]$, $\sigma_{\rm cov} := \Lambda(J_{\rm cov})$, and $\sigma_{\rm miss} := \EE_{\mathbf e}[\one[E_{\rm cov}^c]\EE_{U\mid\mathbf e}[\sigma_U]] \ge 0$, equation \eqref{eq:app-choi-cov} and nonnegativity of $P_{\mathbf e}$ imply $(1 + \frac{\eps}{2}) J_{\mu_H} - J_{\rm cov} \ge 0$.
Applying the positive map $\Lambda$ yields $\Delta := (1 + \frac{\eps}{2})\sigma_{\mu_H} - \sigma_{\rm cov} \ge 0$ with $\Tr(\Delta) = (1 + \frac{\eps}{2}) - (1 - p_{\rm miss}) = \frac{\eps}{2} + p_{\rm miss}$.
Writing $\sigma_{\rm ens} - \sigma_{\mu_H} = (\frac{\eps}{2}\sigma_{\mu_H} + \sigma_{\rm miss}) - \Delta$ as a difference of two positive semidefinite operators gives
\[
 \frac{1}{2}\|\sigma_{\rm ens} - \sigma_{\mu_H}\|_1 \;\le\; \frac{1}{2}\Big(\Tr\big(\tfrac{\eps}{2}\sigma_{\mu_H} + \sigma_{\rm miss}\big) + \Tr(\Delta)\Big) = \frac{\eps}{2} + p_{\rm miss} \;\le\; \left(\frac{1}{2} + \frac{1}{2450}\right)\eps < \eps.
\]
Combining the mixed and same-type bounds completes the proof of Theorem~\ref{th:rand-profile}.
\end{proof}

\section{Spreading on caterpillars and highly branching trees}\label{app:erosion-rand}
We prove the caterpillar bounds in Theorem~\ref{th:caterpillar} and give the branch estimates used in Theorem~\ref{th:dary-rand}. We first consider a single initially occupied vertex.

\subsection{Pair-test reachability and first-moment branching bounds}
We begin with a universal lower bound relating strong two-query error to biased-voter reachability that holds for arbitrary (fixed or random, covering or non-covering) gate schedules. This builds on the forward two-copy Pauli-support Markov chain~\cite[Secs.~II.A and III.A]{NVH},~\cite[Sec.~4.1, Eq.~(193)]{HM}, the Bell-basis mixed-query link~\cite[Appendix~A.3, Proposition~2]{SMLBH}, and the shared edge-mark representation~\cite[Proposition~1 and Appendix~A.2, Lemmas~6--7]{PM}, while removing site-coverage hypotheses and dualizing directly to the firing-order biased voter chain.

\begin{lemma}[Pair-test lower bound from biased-voter reachability]\label{lem:app-pair-test}
Let $n \ge 2$, $q \ge 2$, and let $\mu$ be any probability law over finite gate schedules $S = (e_1, \dots, e_T)$ of distinct-site pairs in $[n]$ (without assuming site coverage).
Conditioned on $S$, apply independent $\mathrm{Haar}(\U(q^2))$ gates $U_1, \dots, U_T$ on $e_1, \dots, e_T$ to form $U = U_T\cdots U_1$.
For any sites $x, y \in [n]$, let $D_T^{(y)}(S)$ be the biased voter chain started at $D_0 = \{y\}$ and run in firing order $e_1, \dots, e_T$ with expansion probability $p = \frac{q^2}{q^2+1}$ and erosion probability $1 - p = \frac{1}{q^2+1}$.
Then the strong and mixed two-query measurable errors satisfy
\begin{equation}
 \operatorname{Err}_2(\mu) \;\ge\; \operatorname{Err}_2^{\rm mix}(\mu) \;\ge\; \frac{1 - q^{-2}}{1 - q^{-2n}} - \EE_{S\sim\mu}\!\Big[\Pr\big[x \in D_T^{(y)}(S)\big]\Big] \;>\; 1 - q^{-2} - \EE_{S\sim\mu}\!\Big[\Pr\big[x \in D_T^{(y)}(S)\big]\Big].
 \label{eq:app-pair-test}
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathcal P_n$ be the $d^2$-element Weyl--Heisenberg basis on $\reg = (\mathbb C^q)^{\otimes n}$ ($d = q^n$, $\Tr(P^\dagger Q) = d\,\delta_{PQ}$), and choose a single-site non-identity Weyl operator $P_0 \in \mathcal P_n$ with $\operatorname{supp}(P_0) = \{x\}$.
Equip a reference register $\reg_A \cong \reg$ with the maximally entangled state $|\Phi^+\rangle := d^{-1/2}\sum_{j=0}^{d-1}|j\rangle|j\rangle$, and run the mixed two-query experiment with $Q_1(U) = U$, intermediate unitary $V = P_0 \otimes I_A$, and $Q_2(U) = U^\dagger$, producing $\sigma_U = ((U^\dagger P_0 U)\otimes I_A)|\Phi^+\rangle\langle\Phi^+|((U^\dagger P_0 U)^\dagger\otimes I_A)$.
In the orthonormal Bell basis $\{|\Phi_P\rangle := (P\otimes I_A)|\Phi^+\rangle\}_{P\in\mathcal P_n}$, let $\Pi_{{\rm non-}I}^{(y)} := \sum_{P : P_y \ne I_y} |\Phi_P\rangle\langle\Phi_P|$.
Then
\[
 \operatorname{Err}_2(\mu) \ge \operatorname{Err}_2^{\rm mix}(\mu) \ge \Tr\!\Big[\Pi_{{\rm non-}I}^{(y)}\big(\EE_{\mu_H}[\sigma_U] - \EE_{(S,U)}[\sigma_U]\big)\Big],
 \qquad
 \Tr\big[\Pi_{{\rm non-}I}^{(y)}\sigma_U\big] = \sum_{P : P_y \ne I_y}\left|\frac{1}{d}\Tr(P^\dagger U^\dagger P_0 U)\right|^2.
\]
Under $U\sim\mu_H$, Schur--Weyl duality gives
\[
 \EE_{\mu_H}[(U^\dagger P_0 U)\otimes(U^\dagger P_0 U)^\dagger]
 =\frac{1}{d^2-1}\sum_{P\ne I}P\otimes P^\dagger,\quad
 \Tr[\Pi_{{\rm non-}I}^{(y)}\EE_{\mu_H}[\sigma_U]]
 =\frac{1-q^{-2}}{1-q^{-2n}}>1-q^{-2}.
\]

For any fixed schedule $S = (e_1, \dots, e_T)$ (covering or not), averaging sequentially over $U_T, \dots, U_1$ using the two-qudit case of the same formula keeps the operator diagonal in the Weyl basis at every step: $\EE_{U\mid S}[(U^\dagger P_0 U)\otimes(U^\dagger P_0 U)^\dagger] = \sum_{P\in\mathcal P_n} K_S(P_0, P) P\otimes P^\dagger$, where $K_S = K_{e_T}\cdots K_{e_1}$ and $K_e$ fixes $R$ if $R|_e = I_e$ and otherwise replaces $R|_e$ uniformly over non-identity two-site Weyl operators.
Projecting onto supports gives $\Tr[\Pi_{{\rm non-}I}^{(y)}\EE_{U\mid S}[\sigma_U]] = \Pr[y \in X_T(\{x\}) \mid S]$, where $(X_t)$ is the support chain started at $\{x\}$ in reverse order $e_T, \dots, e_1$ (updating nonempty $A \cap e_t$ to $e_t$ with probability $a := \frac{q^2 - 1}{q^2 + 1}$ and to each endpoint singleton with probability $b := \frac{1}{q^2 + 1}$).

Assign each gate $t \in \{1,\dots,T\}$ ($e_t = \{i_t, j_t\}$) an independent random mark $m_t \in \{\text{or}, \text{keep-}i_t, \text{keep-}j_t\}$ with probabilities $(a, b, b)$.
Define deterministic updates $\phi_t, \psi_t : 2^{[n]} \to 2^{[n]}$ acting only on $e_t$: $\phi_t(A) = A$ if $A\cap e_t = \varnothing$, and otherwise $\phi_t(A)\cap e_t$ is $e_t, \{i_t\}, \{j_t\}$ for the three marks; $\psi_t(D) = D$ if $|D\cap e_t| \in \{0, 2\}$, and otherwise $\psi_t(D)\cap e_t$ is $e_t$, $e_t\one[i_t\in D]$, $e_t\one[j_t\in D]$.
Direct case inspection on all subsets of $e_t$ shows that $\psi_T\circ\cdots\circ\psi_1(\{y\}) \stackrel{d}{=} D_T^{(y)}(S)$, $\phi_1\circ\cdots\circ\phi_T(\{x\}) \stackrel{d}{=} X_T(\{x\})$, and $\phi_t(A)\cap D \ne \varnothing \iff A\cap\psi_t(D) \ne \varnothing$ for every $A, D$ and every mark $m_t$.
Iterating over $t = 1, \dots, T$ yields $\Pr[y \in X_T(\{x\}) \mid S] = \Pr[x \in D_T^{(y)}(S)]$.
Averaging over $S \sim \mu$ proves \eqref{eq:app-pair-test}.
\end{proof}

\begin{lemma}[First-moment branching bound for the random-edge biased voter chain]\label{lem:app-first-moment}
Let $G = ([n], \mathcal E)$ be a connected simple graph ($n \ge 2$, $q \ge 2$), let $w$ be a probability distribution on $\mathcal E$ with symmetric adjacency-weight matrix $W = (w_{uv})$ and site touch probabilities $W_u := \sum_v w_{uv}$ ($W_{\max} := \max_u W_u$, $W_{\min} := \min_u W_u$).
Set $p := \frac{q^2}{q^2+1}$ and $A := p\,W - (1-p)\operatorname{diag}(W_u)$.
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $I + A$ is entrywise nonnegative, and $\Pr[x \in D_T \mid D_0 = \{y\}] \le [(I + A)^T]_{yx}$ for all $x, y \in [n]$ and $T \ge 0$. In particular, if $f : [n] \to (0, \infty)$ satisfies $(I + A)f \le \mu f$ entrywise ($\mu > 0$), then $\Pr[x \in D_T \mid D_0 = \{y\}] \le \mu^T f(y)/f(x)$.
\item Writing $\operatorname{Err}_2^{\rm mix}(T)$ for the mixed two-query error of $T$ i.i.d.\ gates from $w$:
 $\operatorname{Err}_2^{\rm mix}(T) \ge 1 - q^{-2} - \frac{1}{n}\exp((2p-1)W_{\max}T)$,
 $\operatorname{Err}_2^{\rm mix}(T) \ge 1 - q^{-2} - \exp(e p W_{\max} T - \mathrm{diam}\,G)$, and
 $\operatorname{Err}_2^{\rm mix}(T) \ge (1 - W_{\min})^T - 2q^{-2n}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i)} Off-diagonal entries of $I + A$ are $p w_{uv} \ge 0$, and diagonal entries are $1 - (1-p)W_u > 0$.
For any $D \subseteq [n]$ and $u \in [n]$, writing $\sum_{v\notin D} w_{uv} = W_u - \sum_v w_{uv}\one_D(v)$ gives
\[
 \Pr[u \in D_1 \mid D_0 = D] = \big((I + A)\one_D\big)(u) - (2p - 1)\sum_v w_{uv}\one_D(u)\one_D(v) \le \big((I + A)\one_D\big)(u),
\]
since $2p - 1 = \frac{q^2 - 1}{q^2 + 1} > 0$.
Setting $a^{(t)}(u) := \Pr[u \in D_t \mid D_0 = \{y\}]$, taking expectations gives $a^{(t+1)} \le (I + A)a^{(t)}$ entrywise, so induction and symmetry of $I + A$ yield $a^{(T)}(x) \le [(I + A)^T]_{xy} = [(I + A)^T]_{yx}$.
If $(I + A)f \le \mu f$ with $f > 0$, then $f(x)[(I + A)^T]_{yx} \le ((I+A)^T f)(y) \le \mu^T f(y)$, giving the test-function bound.

\emph{(ii)} Taking $f \equiv 1$ gives $((I + A)f)(u) = 1 + (2p-1)W_u \le e^{(2p-1)W_{\max}}$, so some $x$ has $\Pr[x\in D_T \mid D_0=\{y\}] \le \frac{1}{n}e^{(2p-1)W_{\max} T}$.
Choosing $x, y$ at distance $\mathrm{diam}\,G$ and $f(u) := e^{\mathrm{dist}_G(y, u)}$ gives $((I + A)f)(u) \le (1 + e p W_u)f(u) \le e^{e p W_{\max}} f(u)$, yielding $\Pr[x\in D_T \mid D_0 = \{y\}] \le e^{e p W_{\max} T - \mathrm{diam}\,G}$.
Both lower bounds follow from Lemma~\ref{lem:app-pair-test}.
For the untouched-site bound, pick $y$ with $W_y = W_{\min}$ and test outcome $P_0 = X_y$ in the Bell experiment of Lemma~\ref{lem:app-pair-test}: if no gate touches $y$ (probability $(1 - W_{\min})^T$), $U^\dagger P_0 U = P_0$ deterministically, whereas Haar hits $P_0$ with probability $(q^{2n} - 1)^{-1} \le 2q^{-2n}$.
\end{proof}

\subsection{Proof of Theorem~\ref{th:caterpillar}: caterpillar separation}
We now apply Lemma~\ref{lem:app-first-moment} and Theorem~\ref{th:rand-profile} to the caterpillar tree $G_{L,d}$ ($L \ge 2$ backbone vertices $x_0, \dots, x_{L-1}$, each with $d \ge 1$ pendant leaves; $n = L(d+1)$ sites, $E = L(d+1)-1$ edges).

\begin{proof}[Proof of Theorem~\ref{th:caterpillar}]
To prove the lower bound~(1), we construct an exponential super-eigenfunction of $I + A$ along the caterpillar backbone.
Fix $\delta \in (0, 1]$ with $s := s_\delta = \ln d - \ln\frac{2q^4(1+\delta)}{\delta(q^2-1)} > 0$, and set $\theta := (q^2 - 1)(1+\delta)$, $a := \frac{p}{\theta + 1 - p}$, and $\mu := 1 + \frac{\theta}{E}$.
Define $f(x_i) := e^{si}$ on backbone vertices ($0 \le i \le L-1$) and $f(z) := a\,e^{si}$ on every pendant leaf $z$ attached to $x_i$.
At any leaf $z$ attached to $x_i$, $\deg(z) = 1$ gives
\[
 ((I + A)f)(z) = f(z)\left(1 + \frac{1}{E}\left(\frac{p}{a} - (1-p)\right)\right) = \left(1 + \frac{\theta}{E}\right)f(z) = \mu\,f(z).
\]
At any backbone vertex $x_i$ ($0 \le i \le L-1$), since $s > 0$ implies $e^s + e^{-s} \le 2e^s$ and the backbone degree is at least $1$,
\[
 ((I + A)f)(x_i) \;\le\; f(x_i)\left(1 + \frac{1}{E}\big[d(pa - (1-p)) + 2p e^s - (1-p)\big]\right).
\]
Using $2p - 1 = (1-p)(q^2 - 1)$ and $\theta + 1 - p = (q^2 - 1)(1+\delta) + (1-p) < q^2(1+\delta)$ gives
\[
 d(pa - (1-p)) = -\frac{d(1-p)\delta(q^2 - 1)}{\theta + 1 - p} < -\frac{d(1-p)\delta(q^2 - 1)}{q^2(1+\delta)} = -2p e^s,
\]
where the last equality uses the definition of $s_\delta$ and $p/(1-p) = q^2$.
Hence $d(pa - (1-p)) + 2p e^s < 0 < \theta + (1-p)$, so $((I + A)f)(x_i) \le \mu\,f(x_i)$ for every $i$.
Applying Lemma~\ref{lem:app-first-moment}(i) at $y = x_0, x = x_{L-1}$ with $\mu^T \le e^{\theta T/E}$ and Lemma~\ref{lem:app-pair-test} yields
\[
 \operatorname{Err}_2(T) \ge \operatorname{Err}_2^{\rm mix}(T) > 1 - q^{-2} - \exp\!\left(\frac{(q^2 - 1)(1+\delta)T}{E} - s_\delta(L - 1)\right).
\]

For the matching upper bound~(2), we evaluate the isoperimetric profile of $G_{L,d}$.
Partition $V(G_{L,d})$ into the $L$ disjoint stars $U_i := \{x_i\} \cup \{\text{leaves of } x_i\}$ of size $d+1$.
For any $B \subsetneq V(G_{L,d})$ of size $s \in \{1, \dots, n-1\}$, putting $c_i := |B \cap U_i|$ gives at least $\min(c_i, d+1-c_i)$ boundary edges inside $U_i$.
With $j := s \bmod (d+1)$, subadditivity of distance to $0 \bmod (d+1)$ yields $\sum_{i=0}^{L-1}\min(c_i, d+1-c_i) \ge \min(j, d+1-j)$, while connectedness gives $|\partial B| \ge 1$.
Thus $\phi(s) \ge \frac{\max(1, \min(j, d+1-j))}{E}$ and $\phi_{\min} = \frac{1}{E}$.
Summing $1/\phi(s)$ over the $L$ residue blocks of length $d+1$ gives
\[
 S = \sum_{s=1}^{n-1}\frac{1}{\phi(s)} \le E L\left(1 + 2\sum_{r=1}^{\ceil{d/2}}\frac{1}{r}\right) \le E L(3 + 2\ln d).
\]
Theorem~\ref{th:rand-profile} (Appendix~\ref{app:rand-profile}) immediately gives $\operatorname{Err}_2(T) \le \eps$ for $T \ge A_q E L(3 + 2\ln d) + 2E\big(\frac{q+1}{q-1}\big)^2\ln\frac{35n}{\eps}$.

Finally, we upper-bound the causal lightcone fill time~(3).
Split $T \ge T_1 + T_2$ into $T_1 := \ceil{2EL}$ and $T_2 := \ceil{E\ln(n/\eta)}$.
From any starting site $y$, the shortest paths to $x_0$ and $x_{L-1}$ have lengths $r_\pm \le L$.
Along each path, failing to reach the endpoint in $T_1$ gates requires strictly fewer than $L$ successes in $\mathrm{Bin}(T_1, 1/E)$ (mean $\mu \ge 2L$); the multiplicative Chernoff bound gives probability at most $e^{-\mu/8} \le e^{-L/4}$ for each endpoint, so by connectivity of $C_{T_1}(y)$ the entire backbone is covered with probability at least $1 - 2e^{-L/4}$.
Conditioned on backbone coverage, each leaf $z$ is missed during the remaining $T_2$ gates with probability $(1 - 1/E)^{T_2} \le \eta/n$; a union bound over at most $n$ leaves yields $\Pr[C_T(y) = V(G_{L,d})] \ge 1 - \eta - 2e^{-L/4}$.
\end{proof}

\subsection{Occupation times and crossings of quiet branches}
To go beyond first-moment bounds and capture the super-polynomial slowdown on deep $d$-ary trees, we quantify how long a branch stays quiet before returning activity to its attachment vertex.
On a connected simple graph $G = (V, \mathcal E)$ ($E = |\mathcal E| \ge 1$, $Q := q^2$, $p = \frac{Q}{Q+1}$), write $a_v(t) := \Pr[v \in D_t]$, and for discount rate $\theta \ge 0$ ($\mu := 1 + \theta/E$) and horizon $T \ge 1$ define the discounted occupation $Y_v^{\theta, T} := \sum_{t=0}^{T-1}\mu^{-t} a_v(t)$.
A \emph{branch} is a pair $(b, B)$ where $b \in V$ and $B \subseteq V\setminus\{b\}$ is a nonempty union of connected components of $G - b$, with boundary $\partial B := \{x \in B : x \sim b\}$, $m_B := |\partial B| \ge 1$, and entry time $\tau_B := \min\{t \ge 0 : D_t \cap B \ne \varnothing\}$.
Call $(b, B)$ \emph{$\vartheta$-quiet} (at discount $\theta$, for $T$ gates) if $\sum_{x\in\partial B} Y_x^{\theta, T'} \le \vartheta\, m_B Y_b^{\theta, T'}$ for every deterministic $D_0 \subseteq V \setminus B$ and every $1 \le T' \le T$.

\begin{lemma}[Crossing a quiet branch]\label{lem:app-quiet-branch}
Under the uniform random-edge biased voter chain $(D_t)_{t\ge 0}$ on $G = (V, \mathcal E)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Occupation and entry inequalities:} for every $D_0 \subseteq V$, $\theta \ge 0$, $T \ge 1$, and $v \in V$,
 \begin{equation}
  \big(\deg(v) + (Q+1)\theta\big) Y_v^{\theta, T} \;\le\; Q\sum_{u\sim v} Y_u^{\theta, T} + (Q+1)E\mu\,\one[v\in D_0],
  \label{eq:app-occ}
 \end{equation}
 and for any branch $(b, B)$ with $D_0 \cap B = \varnothing$, $\Pr[\tau_B \le T] \le \frac{p\,m_B}{E}\mu^{T-1} Y_b^{\theta, T}$.
\item \emph{Single-seed path crossing bound:} let $b_0, b_1, \dots, b_m$ ($m \ge 0$) be a simple path in $G$ with $D_0 = \{b_0\}$. For each $0 \le i \le m$, suppose the neighbors $N_i$ of $b_i$ outside $\{b_{i-1}, b_{i+1}\}$ are partitioned by the boundaries of pairwise disjoint $\vartheta$-quiet branches $(b_i, B_{i,1}), \dots, (b_i, B_{i,r_i})$ (at discount $\theta$, for $T$ gates). Define
 \begin{gather*}
  \kappa_0 := \frac{Q}{\deg(b_0) + (Q+1)\theta - Q\vartheta\deg(b_0)}, \\
  \kappa_i := \frac{Q}{\deg(b_i) + (Q+1)\theta - Q\vartheta(\deg(b_i)-1)} \quad (1 \le i \le m),
 \end{gather*}
 assuming positive denominators and $\kappa_i \le \vartheta$ for $1 \le i \le m$. Then every branch $(b_m, B)$ with $b_0 \notin B$ obeys $\Pr[\tau_B \le T] \le m_B \mu^T \kappa_0\kappa_1\cdots\kappa_m$, and every $x \in B$ obeys $\operatorname{Err}_2^{\rm mix}(T) > 1 - q^{-2} - m_B\mu^T\kappa_0\kappa_1\cdots\kappa_m$.
\item \emph{Four quiet-branch criteria for a branch $(b, B)$:}
First (\emph{not yet entered}, $\theta = 0$), $(b, B)$ is $\vartheta$-quiet for $T$ gates whenever $p T m_B \le \vartheta E$.
Second (\emph{first moment}, $\theta \ge 0$), if $M_\theta := (Q+1)\theta I + \mathrm{Deg}_B - Q\,\mathrm{Adj}_B$ on $\mathbb R^B$ is positive definite, then $(b, B)$ is $\vartheta$-quiet for every $T \ge 1$ with $\vartheta := \frac{Q}{m_B}\one_{\partial B}^{\mathsf T} M_\theta^{-1}\one_{\partial B} > 0$.
Third (\emph{inheritance}), if $\partial B = \{v\}$ and $B\setminus\{v\} = \bigsqcup_{j=1}^r B_j$ is a pairwise disjoint union of $\vartheta$-quiet branches $(v, B_j)$ (at discount $\theta$, for $T$ gates), and $\kappa_v := \frac{Q}{\deg(v)+(Q+1)\theta - Q\vartheta(\deg(v)-1)} > 0$, then $(b, B)$ is $\kappa_v$-quiet (at discount $\theta$, for $T$ gates).
Fourth (\emph{tree doubling}, $\theta = 0$), suppose $\partial B = \{v\}$, $C \subseteq B$ contains $v$ with $G[C]$ a tree rooted at $v$ (parent map $\pi$, $\pi(v) = b$), and $B\setminus C = \bigsqcup_{j\in J} B_j$ is a pairwise disjoint union of branches $(b_j, B_j)$ with $b_j \in C$, each $\vartheta$-quiet at discount $0$ for $T$ gates; set $\kappa_w := \frac{Q}{\deg(w) - Q\vartheta(\deg(w)-1)}$ for $w \in C$, assume positive denominators and $\kappa_w \le \vartheta$ for $w \in C\setminus\{v\}$, let $\Pi(w)$ be the product of $\kappa_{w'}$ over $w' \ne v$ on the $C$-path from $v$ to $w$ ($\Pi(v) = 1$), and set $S := \sum_{j\in J} m_{B_j}^2 \Pi(b_j)^2$. If $\kappa_v\frac{pT}{E}S < 1$, then $(b, B)$ is $\kappa'$-quiet at discount $0$ for $2T$ gates, with $\kappa' := \frac{\kappa_v}{1 - \kappa_v(pT/E)S}$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i)} Dropping the nonpositive saturation term $-(2p-1)\one_D(u)\one_D(v)$ in the one-step voter drift gives $a_v(t+1) - a_v(t) \le \frac{1}{E}\big(p\sum_{u\sim v} a_u(t) - (1-p)\deg(v)a_v(t)\big)$.
Multiplying by $\mu^{-t}$, summing $t = 0, \dots, T-1$ (using $\sum_{t=0}^{T-1}\mu^{-t}(a_v(t+1)-a_v(t)) \ge \frac{\theta}{E} Y_v^{\theta, T} - \mu a_v(0)$), and scaling by $(Q+1)E$ proves \eqref{eq:app-occ}.
For entry, $\{\tau_B = t+1\}$ requires $b \in D_t$, one of the $m_B$ edges $\{b, x\}$ ($x \in \partial B$) to fire, and expansion (probability $p$), so $\Pr[\tau_B \le T] \le \frac{p m_B}{E}\sum_{t=0}^{T-1} a_b(t) \le \frac{p m_B}{E}\mu^{T-1} Y_b^{\theta, T}$.

Notice that for any $v \notin D_0$ and any $N_q = \bigsqcup_{j=1}^r S_j \subseteq N_G(v)$ with $\sum_{x\in S_j} Y_x \le \vartheta |S_j| Y_v + e_j$, substituting into \eqref{eq:app-occ} gives the one-site helper
\begin{equation}
 \big(\deg(v) + (Q+1)\theta - Q\vartheta|N_q|\big) Y_v \;\le\; Q\sum_{u\sim v,\, u\notin N_q} Y_u + Q\sum_{j=1}^r e_j.
 \label{eq:app-onesite}
\end{equation}

\emph{(ii)} For $i \ge 1$, the path $b_0, \dots, b_{i-1}$ is connected in $G - b_i$, so $b_0 \in B_{i,j}$ would force $b_{i-1} \in \partial B_{i,j} \subseteq N_i$, impossible; hence $D_0 = \{b_0\} \subseteq V \setminus B_{i,j}$ for all $i, j$.
Downward induction from $i = m$ to $i = 1$ using \eqref{eq:app-onesite} (with $e_j = 0$, $N_q = N_G(b_i)\setminus\{b_{i-1}\}$, and $Y_{b_{i+1}} \le \kappa_{i+1} Y_{b_i} \le \vartheta Y_{b_i}$ for $i < m$) yields $Y_{b_i} \le \kappa_i Y_{b_{i-1}}$, hence $Y_{b_m} \le \kappa_1\cdots\kappa_m Y_{b_0}$.
At $b_0$, every neighbor lies either in $N_0$ or equals $b_1$ (with $Y_{b_1} \le \kappa_1 Y_{b_0} \le \vartheta Y_{b_0}$), so \eqref{eq:app-occ} gives $Y_{b_0} \le \frac{\kappa_0(Q+1)E\mu}{Q}$.
Substituting into part~(i) (using $p(Q+1) = Q$) yields $\Pr[\tau_B \le T] \le m_B \mu^T \kappa_0\cdots\kappa_m$, and Lemma~\ref{lem:app-pair-test} gives the bound on $\operatorname{Err}_2^{\rm mix}(T)$.

\emph{(iii)}
\emph{Not yet entered:} For $D_0 \subseteq V\setminus B$, $1 \le T' \le T$, and $x \in \partial B$, $a_x(0) = 0$ and for $1 \le t \le T'-1$ part~(i) gives $a_x(t) \le \Pr[\tau_B \le T'-1] \le \frac{p m_B}{E} Y_b^{0, T'}$; summing over $t < T'$ and $x \in \partial B$ gives $\sum_{x\in\partial B} Y_x^{0, T'} \le \frac{p T m_B}{E} m_B Y_b^{0, T'} \le \vartheta m_B Y_b^{0, T'}$.

\emph{First moment:} Writing \eqref{eq:app-occ} at every $x \in B$ (so $x \notin D_0$) gives $M_\theta Y_B \le Q Y_b \one_{\partial B}$.
Because $M_\theta$ is symmetric positive definite with nonpositive off-diagonal entries, $M_\theta^{-1}$ is entrywise nonnegative (if $u = u_+ - u_- = M_\theta^{-1} z$ for $z \ge 0$, then $0 \ge -u_-^{\mathsf T} z = u_-^{\mathsf T} M_\theta u_- - u_-^{\mathsf T} M_\theta u_+ \ge u_-^{\mathsf T} M_\theta u_-$ forces $u_- = 0$).
Multiplying by $\one_{\partial B}^{\mathsf T} M_\theta^{-1} \ge 0$ gives $\sum_{x\in\partial B} Y_x \le Q(\one_{\partial B}^{\mathsf T} M_\theta^{-1}\one_{\partial B}) Y_b = \vartheta m_B Y_b$.

\emph{Inheritance:} Since $D_0 \subseteq V\setminus B \subseteq V\setminus B_j$ and $N_G(v)\setminus\{b\} = \bigsqcup_{j=1}^r \partial B_j$, applying \eqref{eq:app-onesite} at $v$ with $e_j = 0$ yields $Y_v \le \kappa_v Y_b$.

\emph{Tree doubling:} For each $w \in C$, let $C_w$ be the subtree of $G[C]$ rooted at $w$ and $B_w := C_w \cup \bigcup_{b_j \in C_w} B_j$; then $(\pi(w), B_w)$ is a branch with $\partial B_w = \{w\}$ and $B_w\setminus\{w\} = (\bigsqcup_{c\in\mathrm{ch}_C(w)} B_c) \sqcup (\bigsqcup_{b_j=w} B_j)$.
Upward induction on $G[C]$ via Inheritance shows $(\pi(w), B_w)$ is $\kappa_w$-quiet at discount $0$ for $T$ gates; at $w = v$ this covers every horizon $1 \le T' \le T$ (as $\kappa_v \le \kappa'$).
Now fix $D_0 \subseteq V\setminus B$ and $T < T'' \le 2T$, and split $Y_u^{0, T''} = Y_u^{(1)} + Y_u^{(2)}$ across $[0, T)$ and $[T, T'')$.
On $[0, T)$, unrolling $Y_w^{(1)} \le \kappa_w Y_{\pi(w)}^{(1)}$ along $G[C]$ gives $Y_{b_j}^{(1)} \le \Pi(b_j) Y_v^{(1)}$, so part~(i) yields $\Pr[\tau_{B_j} \le T] \le \frac{p m_{B_j}}{E}\Pi(b_j) Y_v^{(1)}$.
On $[T, T'')$ (length $L = T'' - T \le T$), conditioning on $D_T$ and using $\vartheta$-quietness on $\{D_T \cap B_j = \varnothing\}$ versus the trivial bound $m_{B_j} T$ on $\{D_T \cap B_j \ne \varnothing\} \subseteq \{\tau_{B_j} \le T\}$ gives
\[
 \sum_{x\in\partial B_j} Y_x^{0, T''} \;\le\; \vartheta m_{B_j} Y_{b_j}^{0, T''} + e_j, \qquad e_j := m_{B_j} T \Pr[\tau_{B_j} \le T] \;\le\; \frac{pT}{E} m_{B_j}^2 \Pi(b_j) Y_v^{(1)}.
\]
Defining $\epsilon_w := \sum_{b_j=w} e_j + \sum_{c\in\mathrm{ch}_C(w)} \kappa_c \epsilon_c$ upward on $G[C]$, applying \eqref{eq:app-onesite} at each $w \in C$ (using $\kappa_c \le \vartheta$ for $c \in C\setminus\{v\}$) proves inductively $Y_w^{0, T''} \le \kappa_w(Y_{\pi(w)}^{0, T''} + \epsilon_w)$ and $\epsilon_v = \sum_{j\in J}\Pi(b_j) e_j \le \frac{pT}{E} S Y_v^{(1)} \le \frac{pT}{E} S Y_v^{0, T''}$.
Rearranging $Y_v^{0, T''} \le \kappa_v(Y_b^{0, T''} + \frac{pT}{E} S Y_v^{0, T''})$ gives $Y_v^{0, T''} \le \kappa' Y_b^{0, T''}$, completing the proof.
\end{proof}

For a regular tree the first interval can be estimated in terms of the occupation of the parent of the entire branch. Keeping this information in~\eqref{eq:tree-refined} improves the height needed for a doubling step.

\section{Hidden and revealed schedules on a clique with leaves}\label{app:star-quenched}

We prove the four assertions of Theorem~\ref{th:quenched-annealed}, keeping the initial one-site gates throughout.
Fix $q \ge 2$ and let $G_m = (V_m, \mathcal E_m)$ ($m \ge 4$, $n = 2m$) consist of the clique $K_m$ on core $C = \{1, \dots, m\}$ with one pendant leaf $\ell_i$ attached to each $i \in C$ ($L = \{\ell_1, \dots, \ell_m\}$, $E = \frac{m(m+1)}{2}$, $E_L/E = \frac{2}{m+1}$, $E_C/E = \frac{m-1}{m+1}$).
Set $p := \frac{q^2}{q^2+1} \in [\frac{4}{5}, 1)$, $\rho := q^{-2}$, $p_1 := 1 - q^{-2}$, $\eta := \frac{2q}{q^2+1}$, $\mu(\pm 1) := \frac{1\pm q^{-1}}{2}$, and $c_{\rm ann}^*(q) := \frac{1}{2p} = \frac{q^2+1}{2q^2}$.
Given $S = (e_1, \dots, e_T) \sim \nu_T := \mathrm{Unif}(\mathcal E_m)^{\otimes T}$, the circuit is $U = U_T\cdots U_1 U_0$ with a depth-$1$ initial layer $U_0 = \bigotimes_{v\in V_m} u_v$ of independent $\mathrm{Haar}(\U(q))$ gates.
Let $\overline K_w = \frac{1}{E}\sum_{e\in\mathcal E_m}\overline K_e$ be the averaged Pauli support-chain kernel on $\Omega := 2^{V_m}\setminus\{\varnothing\}$ with stationary law $\pi_{\rm supp}(B) = (q^2-1)^{|B|}/(q^{2n}-1)$, and $P_w = \frac{1}{E}\sum_{e\in\mathcal E_m} P_e$ the averaged sign-chain kernel on $\{\pm 1\}^{V_m}$ with conditional stationary laws $\pi_s$.
Asymptotic constants in $O(\cdot), o(\cdot)$ may depend on $(q, c)$ but never on $m$ or the initial state.

We record three elementary tools before proving Parts~1--4.

\emph{Tool~A (Symmetry-class histogram sufficiency).} For a two-element alphabet $\mathcal A$ ($\{0,1\}$ or $\{\pm 1\}$) and fixed initial configuration $z^{(0)} \in \mathcal A^{V_m}$, partition $[m]$ into $V_{ab} := \{i \in [m] : (z^{(0)}_i, z^{(0)}_{\ell_i}) = (a, b)\}$ of size $m_{ab}$. The automorphism group $G_{z^{(0)}} := \prod_{a,b} S_{V_{ab}}$ of $G_m$ fixes $z^{(0)}$, and its orbits on $\mathcal A^{V_m}$ are indexed precisely by the $16$-entry pair-count histogram $\mathbf N(z) := (N_{ab, cd}(z))$ where $N_{ab, cd}(z) := |\{i \in V_{ab} : (z_i, z_{\ell_i}) = (c, d)\}|$. For any two $G_{z^{(0)}}$-invariant probability laws $\lambda_1, \lambda_2$ on $\mathcal A^{V_m}$,
\begin{equation}
 d_{\rm TV}(\lambda_1, \lambda_2) = d_{\rm TV}\!\big(\mathrm{Law}_{\lambda_1}(\mathbf N),\, \mathrm{Law}_{\lambda_2}(\mathbf N)\big).
 \label{eq:app-toolA}
\end{equation}

\emph{Tool~B (Binomial shift bound).} For $B \sim \mathrm{Bin}(N, \alpha)$ ($N \ge 1$, $\alpha \in (0, 1)$), Fourier inversion and $|1 - \alpha + \alpha e^{\ii t}| \le \exp(-2\alpha(1-\alpha)t^2/\pi^2)$ on $[-\pi, \pi]$ give $\max_r \Pr[B = r] \le \sqrt{\frac{\pi}{8 N\alpha(1-\alpha)}}$. By unimodality of $r \mapsto \Pr[B = r]$, $d_{\rm TV}(B + 1, B) = \max_r \Pr[B = r]$, so for every integer $k$,
\begin{equation}
 d_{\rm TV}(B + k, B) \;\le\; |k|\sqrt{\frac{\pi}{8 N\alpha(1-\alpha)}}.
 \label{eq:app-toolB}
\end{equation}

\emph{Tool~C (Parity-conditioned Binomial shift).} Let $B_1, \dots, B_r$ be independent with $B_j \sim \mathrm{Bin}(n_j, \frac{1}{2})$ ($\sum_{j=1}^r n_j \ge 1$), and let $\mathbf u, \tilde{\mathbf u} \in \mathbb Z^r$ agree whenever $n_j = 0$. For any target parity $P \in \{0, 1\}$, letting $\lambda_{\mathbf u}, \lambda_{\tilde{\mathbf u}}$ be the laws of $\mathbf B + \mathbf u, \mathbf B + \tilde{\mathbf u}$ conditioned on $\{\sum_j k_j \equiv P \pmod 2\}$ (each event having probability $1/2$), subadditivity and \eqref{eq:app-toolB} at $\alpha = 1/2$ yield
\begin{equation}
 d_{\rm TV}(\lambda_{\mathbf u}, \lambda_{\tilde{\mathbf u}}) \;\le\; 2\,d_{\rm TV}(\mathbf B + \mathbf u, \mathbf B + \tilde{\mathbf u}) \;\le\; \sum_{j : n_j \ge 1} |u_j - \tilde u_j|\sqrt{\frac{2\pi}{n_j}}.
 \label{eq:app-toolC}
\end{equation}

We also isolate the biased-voter estimates on $G_m$ used in both the lower and upper annealed cutoff bounds.

\begin{lemma}[Biased-voter estimates on $G_m$]\label{lem:app-gm-bv}
Let $(D_t)_{t\ge 0}$ be the uniform random-edge biased voter chain on $G_m$.
Put $T_{\max} := \lfloor E\ln m\rfloor$, $M := \ceil{m/2}$, $\tilde\rho := \rho(1 + \frac{2}{m-1})$, $\tau_{\rm exit} := \inf\{t \ge 0 : |D_t \cap C| \in \{0\} \cup [M, m]\}$, $\tau_{\rm big} := \inf\{t \ge 0 : |D_t \cap C| \ge M\}$, and $\tau_{\rm drop} := \inf\{t > \tau_{\rm big} : |D_t \cap C| \le \lfloor m/4\rfloor\}$.
For all sufficiently large $m$ (depending only on $q$):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item \emph{Core exit:} There exists $C_{\rm end} = C_{\rm end}(q) > 0$ such that with $T_{\rm end} := 2\ceil{C_{\rm end} m\ln m}$, uniformly over all $D_0$ with $1 \le |D_0\cap C| < M$, $\Pr[\tau_{\rm exit} > T_{\rm end}/2 \mid D_0] \le m^{-10}$.
\item \emph{Core stability:} For every $D_0$ and $T_0 \le T_{\max}$, $\Pr[\tau_{\rm drop} \le T_0 \mid \tau_{\rm big} \le T_0, D_0] \le T_0(\frac{1+\rho}{2})^{m/4 - 2} = O(e^{-\Omega(m)})$. Both (i) and (ii) remain valid verbatim on $\mathrm{Unif}(\mathcal E_m \setminus F)$ for any deleted leaf-edge set $F \subseteq \mathcal E_L$.
\item \emph{Rate-$p$ potential for small core:} For any fixed $\delta \in (0, \frac{1-\rho}{4})$, $r := \rho + \delta$, and $\widetilde\Phi(D) := \one[D\ne\varnothing,\, |D\cap C| < M](|D\cap L| + 1)r^{|D\cap C|}$, for all sufficiently large $m$ (in $(q, \delta)$), every $D_0$, and every $t \ge 0$,
 \[
  \EE\big[\widetilde\Phi(D_t) \mid D_0\big] \;\le\; \widetilde\Phi(D_0)\left(1 - \frac{p(1 - 2\delta)}{E}\right)^t + O\!\big(t\,e^{-\Omega(m)}\big).
 \]
\item \emph{Linear missing-site system on $\{t < \tau_{\rm drop}\}$:} Put $L_t := |L\setminus D_t|$, $M_t := |C\setminus D_t|$, $\gamma_0 := \frac{2p-1}{5} > 0$, $I_t^{(t_1)} := \one[\tau_{\rm big} \le t_1,\, t < \tau_{\rm drop}]$ ($t \ge t_1$), $y_t(v) := \one[\ell_v \notin D_t]$, and $z_t(v) := \one[v \notin D_t]$ ($v \in C$). Then for all $t \ge t_1$:
 \begin{align*}
  \EE\big[L_t I_t^{(t_1)}\big] &\le 2m\left(1 - \frac{p - O(1/m)}{E}\right)^{t - t_1}, \\
  \EE\big[M_{t+1} I_{t+1}^{(t_1)} \mid \mathcal F_t\big] &\le \left(1 - \frac{2\gamma_0}{m+1}\right) M_t I_t^{(t_1)} + \frac{1-p}{E} L_t I_t^{(t_1)}, \\
  E\,\EE\big[(y_{t+1}(v) - y_t(v)) I_t^{(t_1)} \mid \mathcal F_t\big] &\le \big(-p y_t(v) + z_t(v)\big) I_t^{(t_1)}, \\
  E\,\EE\big[(z_{t+1}(v) - z_t(v)) I_t^{(t_1)} \mid \mathcal F_t\big] &\le \left(-\frac{pm}{5} z_t(v) + (1-p)(y_t(v) + M_t)\right) I_t^{(t_1)}.
 \end{align*}
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{(i)} While $1 \le s := |D_t \cap C| < M$, on $\mathcal E_m \setminus F$ ($F \subseteq \mathcal E_L$, $E' \le E$), discordant core edges number $s(m-s) \ge \frac{1}{2} s m$ and discordant leaf edges decreasing $s$ number at most $s$, so $p_{\rm up}(D) \ge \frac{ps}{m+1}$ and $p_{\rm down}(D) \le \tilde\rho\,p_{\rm up}(D)$.
Building the exact product potential $F_{\rm mid}(s) = \prod_{j=s}^{M-1}(1 + a_j)$ of Theorem~\ref{th:rand-profile} (Step~1) with $\bar u = \frac{1-\tilde\rho}{2}$ and $\theta_0 = \frac{p\bar u(1-\bar u-\tilde\rho)}{(1-\bar u)(m+1)} = \Theta_q(m^{-1})$ yields $\EE[F_{\rm mid}(|D_{t+1}\cap C|)\one[t+1<\tau_{\rm exit}] \mid \mathcal F_t] \le (1-\theta_0)F_{\rm mid}(|D_t\cap C|)$ and $\ln F_{\rm mid}(1) \le C_q \ln m$; choosing $C_{\rm end}$ so $\theta_0 T_{\rm end}/2 \ge (C_q + 10)\ln m$ yields $\Pr[\tau_{\rm exit} > T_{\rm end}/2 \mid D_0] \le m^{-10}$.

\emph{(ii)} On $(\lfloor m/4\rfloor, M)$, $p_{\rm down} \le \tilde\rho\,p_{\rm up}$ makes $\tilde\rho^{\,|D_t\cap C| - \lfloor m/4\rfloor}$ a supermartingale; optional stopping and a union bound over at most $T_0$ excursions from $M-1$ give $\Pr[\tau_{\rm drop} \le T_0 \mid \tau_{\rm big} \le T_0, D_0] \le T_0 \tilde\rho^{\,M - 1 - \lfloor m/4\rfloor} \le T_0(\frac{1+\rho}{2})^{m/4-2}$.

\emph{(iii)} Checking $E\,\EE[\widetilde\Phi(D_{t+1}) - \widetilde\Phi(D_t) \mid D_t = D]$: at $|D\cap C| = M$, stepping to $M-1$ contributes at most $(m+1)r^{M-1} = O(e^{-\Omega(m)})$; at $|D\cap C| = 0, |D\cap L| = \ell \ge 1$, using $pr = 1 - p + p\delta$ and $p \ge 4/5$ gives drift at most $-p(1-2\delta)\widetilde\Phi(D)$; at $1 \le s < M$, the $s(m-s) \ge \frac{1}{2}sm$ discordant core edges contribute at most $-\frac{sm}{2}p\delta(1-r)r^{s-1}(\ell+1)$, which dominates the at most $+s r^{s-1}(\ell+1)$ from leaf edges for large $m$, giving drift at most $-p(1-2\delta)\widetilde\Phi(D)$.
Iterating over $t$ steps proves~(iii).

\emph{(iv)} When $|D_t\cap C| \ge \lfloor m/4\rfloor$ (so $m - M_t \ge m/5$ for $m \ge 20$), letting $a_t := |\{i : i\in D_t, \ell_i\notin D_t\}| \in [L_t - M_t, L_t]$ and $b_t := |\{i : i\notin D_t, \ell_i\in D_t\}| \le M_t$ gives $E\,\EE[L_{t+1} - L_t \mid D_t] \le -p L_t + M_t$ and $E\,\EE[M_{t+1} - M_t \mid D_t] \le -\gamma_0 m M_t + (1-p)L_t$.
The latter yields the second bound; setting $Q_t := L_t + \frac{2}{\gamma_0 m} M_t$ gives $E\,\EE[Q_{t+1} - Q_t \mid D_t] \le -(p - O(1/m))Q_t$, whose iteration from $t_1$ yields the first bound.
The per-site bounds for $y_t(v)$ and $z_t(v)$ follow identically from counting the single edge $\{v, \ell_v\}$ and the at least $m/5$ active core edges incident to $v$.
\end{proof}

We now prove all four parts of Theorem~\ref{th:quenched-annealed}.

\begin{proof}[Proof of Theorem~\ref{th:quenched-annealed}]
We first establish the exact classical reduction~(1) without site coverage.
Write $U = U' U_0$ with $U' = U_T\cdots U_1$ and $U_0 = \bigotimes_{v\in V_m} u_v$ ($u_v \stackrel{\rm i.i.d.}{\sim} \mathrm{Haar}(\U(q))$).
For any fixed schedule $S \in \mathcal E_m^T$ (covering or not) and Weyl operators $P, Q \in \mathcal P_n$, averaging over $U'$ first gives $\EE_{U'}[(U'^\dagger P U')\otimes(U'^\dagger Q U')^\dagger] = \one[P|_{C(S)} = Q|_{C(S)}]\sum_R K_S(P, R) R \otimes [R, Q]_{C(S)}^\dagger$, where $R|_{C(S)^c} = P|_{C(S)^c}$.
Conjugating by $U_0^\dagger$ and integrating over the independent single-site Haar gates applies $\EE_{U_0}[(U_0^\dagger R U_0)\otimes(U_0^\dagger \widetilde R U_0)^\dagger] = \delta_{R, \widetilde R}\sum_{P'} M_{\rm loc}(R, P') P'\otimes P'^\dagger$, where $M_{\rm loc}(R, P') = \one[\operatorname{supp}(P') = \operatorname{supp}(R)](q^2-1)^{-|\operatorname{supp}(P')|}$.
This forces $R|_{C(S)^c} = Q|_{C(S)^c}$, collapsing the factor to $\delta_{P, Q}$ identically without site coverage:
\[
 \EE_{U\mid S}\big[(U^\dagger P U)\otimes(U^\dagger Q U)^\dagger\big] = \delta_{P, Q}\sum_{P'\in\mathcal P_n} (K_S M_{\rm loc})(P, P') P'\otimes P'^\dagger,
\]
and by $U_0^\dagger \stackrel{d}{=} U_0$, $U'^\dagger \stackrel{d}{=} U'_{S^{\rm rev}}$, and $M_{\rm loc} K_e = K_e M_{\rm loc}$, the reversed orientation $U P U^\dagger$ obeys the identical diagonal formula with $K_{S^{\rm rev}} M_{\rm loc}$.
Lumping by support reduces the mixed two-query trace distance for every fixed $S$ to $\operatorname{Err}_2^{\rm mix}(S; U_0) = \max\{\tau_{\rm supp}(S), \tau_{\rm supp}(S^{\rm rev})\}$, and averaging over $S \sim \nu_T$ (which is reversal-invariant with $\EE[\overline K_S] = \overline K_w^T$) gives $\eps_{\rm ann, mix}(\nu_T; U_0) = \max_{A\in\Omega} d_{\rm TV}(\overline K_w^T(A, \cdot), \pi_{\rm supp})$.

Similarly, in the same-type sector, $U_0$ inserts the single-site two-copy twirl $\mathcal T_{\rm loc}(X) = \sum_x \Tr(\Pi_x X)\frac{\Pi_x}{\Tr(\Pi_x)}$ directly without needing every site to lie in $S$, so $\Phi_{S, U_0}(X) = \sum_{x,y} \Tr(\Pi_x X) P_S(x,y)\frac{\Pi_y}{\Tr(\Pi_y)}$ holds for every $S \in \mathcal E_m^T$ (and with $P_{S^{\rm rev}}$ for $U^T, U^\dagger$, since $\mathcal T_{\rm loc}$ commutes with every $\Phi_e$).
Using the reversibility identity $P_S(x,y)\Tr(\Pi_x) = P_{S^{\rm rev}}(y,x)\Tr(\Pi_y)$ yields $\operatorname{Err}_2^{\rm same}(S; U_0) = \max\{\tau_{\rm sign}(S), \tau_{\rm sign}(S^{\rm rev})\}$ for every $S$, and averaging over $S \sim \nu_T$ gives $\eps_{\rm ann, same}(\nu_T; U_0) = \max_x d_{\rm TV}(P_w^T(x, \cdot), \pi_{\chi(x)})$.

To prove quenched failure~(2) below $c = 1$, fix $c \in (0, 1)$ and $T = \lfloor c E \ln m\rfloor$.
For $i \in [m]$, let $Z_i := \one[\{i, \ell_i\} \notin \{e_1, \dots, e_T\}]$ and $N_{\rm unt} := \sum_{i=1}^m Z_i$.
Whenever $N_{\rm unt} \ge 1$, some leaf $\ell_i$ is untouched by $S$, so $\overline K_S(\{\ell_i\}, \{\ell_i\}) = 1$ while $\pi_{\rm supp}(\{\ell_i\}) = \frac{q^2-1}{q^{4m}-1}$; by Part~1, $\operatorname{Err}_2(S; U_0) \ge \operatorname{Err}_2^{\rm mix}(S; U_0) \ge 1 - \frac{q^2-1}{q^{4m}-1}$.
Put $\delta_0 := \EE[Z_i] = (1 - 1/E)^T \ge m^{-c}\exp(-c\ln m / E)$.
For $i \ne j$, $\EE[Z_i Z_j] = (1 - 2/E)^T < (1 - 1/E)^{2T} = \delta_0^2$, so $\mathrm{Cov}(Z_i, Z_j) \le 0$ and $\mathrm{Var}(N_{\rm unt}) \le m\delta_0$.
Chebyshev's inequality yields $\Pr[N_{\rm unt} = 0] \le (m\delta_0)^{-1} \le m^{c-1}\exp(c\ln m / E) \to 0$, proving~(2).

Next, we prove annealed failure~(3) below $c_{\rm ann}^*(q) = \frac{1}{2p}$.
Fix $c \in (0, \frac{1}{2p})$ and $T = \lfloor c E \ln m\rfloor$, so $m^{1-pc} \gg \sqrt m$ and $m^{-2pc} \gg m^{-1}\ln^3 m$.

\emph{3a. Mixed-query witness.}
Start the support chain at $A_0 = C$ and let $W_L := |A_T^{(C)} \cap L| = \sum_{i=1}^m I_i$, where $I_i := \one[C \cap D_T^{(\ell_i)} \ne \varnothing]$ under pathwise duality.
Put $R := \ceil{4\log_{q^2} m}$, $\Delta_{\rm sep} := \ceil{m^{5/4}}$, $L_0 := \ceil{\frac{2R}{2p-1}}$, $M_{\rm exc} := L_0\ceil{4\log_2 m} = O(\ln^2 m)$, and $K_{\max} := \lfloor 10\ln m\rfloor$.
Let $N_1 \sim \mathrm{Bin}(T, 1/E)$ count fires $1 \le s_1 < \dots < s_{N_1} \le T$ of $e_1 = \{1, \ell_1\}$.
By Chernoff's bound, $\Pr[N_1 > K_{\max}] < m^{-14}$.
Conditioned on $N_1 = k \le K_{\max}$, the gaps $s_{r+1} - s_r - 1$ ($1 \le r < k$) and $T - s_k$ are all at least $\Delta_{\rm sep}$ on an event $\mathcal W_k$ with $\Pr[\mathcal W_k^c \mid N_1 = k] \le \frac{k^2\Delta_{\rm sep}}{T-k} = O(\frac{\ln m}{m^{3/4}})$.
On each firing $s_r$ given $\mathcal W_k$, starting from $\{\ell_1\}$, $e_1$ activates $1$ with probability $p$; thereafter on core sizes $1 \le s < R$, a pure biased random walk hits $0$ before $R$ with probability $q^{-2} - O(m^{-4})$, finishes within $M_{\rm exc}$ active steps except with probability $\le m^{-4}$, sees no other leaf edge except with probability $O(\frac{\ln^2 m}{m})$, and gets at least $M_{\rm exc}$ active steps within $\Delta_{\rm sep}$ global steps except with probability $O(e^{-\Omega(m^{1/4})})$.
Thus each fire returns cleanly to $\{\ell_1\}$ with probability $\ge 1 - p - O(\frac{\ln^2 m}{m})$, yielding
\[
 \Pr\big[D_T^{(\ell_1)} = \{\ell_1\}\big] \;\ge\; (1 - o(1))\sum_{k=0}^{K_{\max}}\Pr[N_1 = k](1-p)^k \;=\; (1 - o(1))\,m^{-pc}.
\]
Meanwhile, by Lemma~\ref{lem:app-gm-bv}(i)--(iii) at $\delta = \frac{1-\rho}{8}$, $\Pr[1 \le |D_t^{(\ell_1)}\cap C| < R] = O(\frac{\ln m}{m})$ uniformly for $t \in [0, T]$ (either staying in $[1, M-1]$ for $T_{\rm end}/2$ steps, entering from $s=0$ within $T_{\rm end}/2$ steps, or dropping from $M$).
Coupling $A_T^{(C)}$ with $A_T^{(B_0)} \sim \pi_{\rm supp}$ yields $m p_1 - \EE[W_L] \ge (1 - o(1)) p_1 m^{1-pc}$.

To bound $\mathrm{Cov}(I_1, I_2)$, stop $D_t^{(\ell_j)}$ at $\tau_j := \inf\{t \ge 0 : |D_t^{(\ell_j)}\cap C| \ge R \text{ or } D_t^{(\ell_j)}\cap(L\setminus\{\ell_j\}) \ne \varnothing\}$ ($j = 1, 2$).
By gambler's ruin, Lemma~\ref{lem:app-gm-bv}(ii), and the uniform bound $\Pr[1 \le |D_t^{(\ell_j)}\cap C| < R] = O(\frac{\ln m}{m})$, we have $\Pr[\tau_j \le T, I_j = 0] = O(\frac{\ln^3 m}{m})$.
Coupling the single edge $e_t \sim \mathrm{Unif}(\mathcal E_m)$ with two independent draws $(e_t^{(1)}, e_t^{(2)})$ on the discordant edge sets $\mathcal A_j(t)$ of stopped independent copies $(\widetilde D_{t-1}^{(1)}, \widetilde D_{t-1}^{(2)})$ fails at step $t$ with probability at most $\frac{2|\mathcal A_1\cap\mathcal A_2| + 2|\mathcal A_1||\mathcal A_2|/E}{E}$.
Since $|\mathcal A_j(t)| \le 1$ when $|\widetilde D_{t-1}^{(j)}\cap C| = 0$ and $\le 2Rm$ when $1 \le |\widetilde D_{t-1}^{(j)}\cap C| < R$, $S_{m-1}$-symmetry of $\widetilde D_{t-1}^{(j)}\cap C\setminus\{j\}$ bounds the cumulative coupling failure over $[1, T]$ by $O(\frac{\ln^6 m}{m^2})$.
Hence $|\mathrm{Cov}(I_1, I_2)| = O(\frac{\ln^3 m}{m})$, so $\mathrm{Var}(W_L) = O(m\ln^3 m) = o(m^{2-2pc})$.
Chebyshev's inequality on $\{W_L \le m p_1 - \frac{1}{2} p_1 m^{1-pc}\}$ gives $d_{\rm TV}(\overline K_w^T(C, \cdot), \pi_{\rm supp}) \to 1$.

\emph{3b. Same-type witness.}
Start the sign chain at $x_0 = (+1, \dots, +1)$ ($\chi(x_0) = +1$), let $Y \sim P_w^T(x_0, \cdot)$, and put $S_L(Y) := \sum_{i=1}^m Y_{\ell_i}$.
Because $P_e\chi_B = \chi_B$ if $|B\cap e| \in \{0, 2\}$ and $\frac{\eta}{2}(\chi_{B\setminus\{u\}} + \chi_{B\cup\{v\}})$ if $B\cap e = \{u\}$, we have $(P_w^T\chi_B)(x_0) = \Pr[B_T \ne \partial \mid B_0 = B]$ for the killed subset chain $(B_t)_{t=0}^T$ that dies to $\partial$ w.p.\ $1 - \eta$ and removes/adds w.p.\ $\frac{\eta}{2}$ each on discordant edges.
Starting from $B_0 = \{\ell_1\}$ and conditioning on $(N_1 = k \le K_{\max}, \mathcal W_k)$ (with $r_0 := \frac{q+1}{2q}$, $R := \ceil{4\log_{1/r_0} m}$, $M_{\rm exc} := \ceil{\frac{4\ln m}{\ln(1/\eta)}}$), at each fire $s_r$ of $e_1$, $B$ jumps directly to $\varnothing$ (absorbing, alive) w.p.\ $\frac{\eta}{2}$, or makes a clean return to $\{\ell_1\}$ w.p.\ $p_{\rm ret}(r) \in [1 - p - O(\frac{\ln m}{m}),\, 1 - p]$ (since the killed core walk hits $0$ before $R$ or $\partial$ w.p.\ $q^{-1} - O(m^{-4})$ and $\frac{\eta}{2} q^{-1} = 1 - p$).
Summing the disjoint events $A_{\rm clean}$ (all $k$ returns clean) and $A_\varnothing$ (first non-return jumps to $\varnothing$, using $\frac{\eta/2}{p} = \frac{1}{q}$) gives
\[
 \EE[Y_{\ell_1}] = \Pr[B_T^{\{\ell_1\}} \ne \partial] \;\ge\; \frac{1}{q} + (1 - o(1))\left(1 - \frac{1}{q}\right) m^{-pc}.
\]
To bound $\mathrm{Cov}(Y_{\ell_1}, Y_{\ell_2}) = \Pr[B_T^{\{\ell_1, \ell_2\}} \ne \partial] - \Pr[B_T^{\{\ell_1\}} \ne \partial]^2$, note that $H(B) := \one[B\ne\partial](r_0^{|B\cap C|} + r_0^{m - |B\cap C|})$ is a supermartingale while $1 \le |B\cap C| \le m-1$ (as $1 - \frac{\eta}{2}(r_0 + r_0^{-1}) > 0$), while staying alive in $[1, m-1]$ for $T_{\rm kill} := \ceil{\frac{10}{1-\eta} m\ln m}$ steps has probability $\le m^{-10}$.
Stopping at $\tau_j^{\rm sign} := \inf\{t : |B_t^{(\ell_j)}\cap C| \ge R \text{ or } B_t^{(\ell_j)}\cap(L\setminus\{\ell_j\}) \ne \varnothing\}$ and running the identical two-particle edge coupling (preserving $B_t^{\{\ell_1, \ell_2\}} = \widetilde B_t^{(1)} \sqcup \widetilde B_t^{(2)}$ while intact) yields $|\mathrm{Cov}(Y_{\ell_1}, Y_{\ell_2})| = O(\frac{\ln^3 m}{m})$, so $\mathrm{Var}(S_L(Y)) = O(m\ln^3 m) = o(m^{2-2pc})$.
Since $S_L$ has mean $\frac{m}{q} + O(m q^{-2m})$ and variance $O(m)$ under $\pi_+$, Chebyshev's inequality gives $d_{\rm TV}(P_w^T(x_0, \cdot), \pi_+) \to 1$.

Finally, we establish annealed strong $2$-design mixing~(4) above $c_{\rm ann}^*(q) = \frac{1}{2p}$.
By monotonicity of worst-case TV distance in $T$, fix any $c \in (\frac{1}{2p}, 1)$ and $T = \lfloor c E \ln m\rfloor$.

\emph{4a. Mixed-query half ($\eps_{\rm ann, mix} \to 0$).}
Set $\eta_0 := \frac{pc - 1/2}{8} > 0$, $\delta := \min(\frac{\eta_0}{2c}, \frac{1-\rho}{4})$, and $c' := c - \frac{\eta_0}{p}$, so $p(1-2\delta)c' \ge \frac{1}{2} + 6\eta_0 > \frac{1}{2}$.
If $A_0 \cap C = \varnothing$, the hitting time $\tau_0$ of $\{A_t \cap C \ne \varnothing\}$ is $\mathrm{Geom}(|A_0| p / E)$, so for $T_0 := \lfloor\frac{\eta_0}{p} E\ln m\rfloor$ and $T' := T - T_0 = c' E\ln m + O(1)$ we have $\Pr[\tau_0 > T_0] = O(m^{-\eta_0})$; by convexity and contraction it suffices to bound $d_{\rm TV}(\overline K_w^{T'}(A_0, \cdot), \pi_{\rm supp})$ uniformly over $A_0$ with some $v_0 \in A_0 \cap C$.

Put $T_2 := 2\ceil{\frac{25}{\min(\gamma_0, p)} m\ln m} + T_{\rm end}$.
Applying Lemma~\ref{lem:app-gm-bv}(i)--(iv) yields two survival estimates at time $T'$. For a leaf start $D_0 = \{\ell_i\}$, splitting on whether $D_{T' - T_2}^{(\ell_i)}$ has $|D\cap C| = 0$ (probability $O(m^{-p(1-2\delta)c'})$ by (iii)), $1 \le |D\cap C| < M$ (by (i)--(iii)), $\tau_{\rm drop} \le T'$ (by (ii)), or $\tau_{\rm big} \le T'-T_2, T' < \tau_{\rm drop}, v_0 \notin D_{T'}^{(\ell_i)}$ (probability $O(m^{-1})$ by iterating (iv) over $[T'-T_2, T']$) yields
\[
 \Pr\big[D_{T'}^{(\ell_i)} \ne \varnothing \text{ and }\big(v_0 \notin D_{T'}^{(\ell_i)} \text{ or } |D_{T'}^{(\ell_i)}\cap C| < \lfloor m/4\rfloor\big)\big] = O\!\big(m^{-p(1-2\delta)c'}\big).
\]
For a core start $D_0 = \{j\}$ ($j \in C$), stopping at $\sigma := \inf\{t : D_t = \varnothing \text{ or } |D_t\cap C| = s_0 \text{ or } |D_t\cap L| = 1\}$ ($s_0 := \ceil{5\log_{1/\tilde\rho} m}$), optional stopping gives $\Pr[|D_\sigma\cap L| = 1] = O(\frac{\ln m}{m})$ and $\Pr[\sigma > T_{\rm end}/2] \le m^{-10}$. On $\{|D_\sigma\cap C| = s_0, D_\sigma\cap L = \varnothing\}$, iterating Lemma~\ref{lem:app-gm-bv}(iv) with $q_t := y_t(v_0) + \frac{10}{pm} z_t(v_0)$ from $T_{\rm end}$ to $T'$ gives $\EE[z_{T'}(v_0) I_{T'}^{(T_{\rm end})}] = O(m^{-1-pc'})$; on $\{|D_\sigma\cap L| = 1\}$, applying the leaf-start bound from $\sigma$ adds $O(m^{-1-p(1-2\delta)c'}\ln m)$. Overall, for every $j \in C$,
\[
 \Pr\big[D_{T'}^{(j)} \ne \varnothing \text{ and }\big(v_0 \notin D_{T'}^{(j)} \text{ or } |D_{T'}^{(j)}\cap C| < \lfloor m/4\rfloor\big)\big] = O\!\big(m^{-1-p(1-2\delta)c'}\ln m\big).
\]
Under the grand coupling $(A_t^{(A_0)}, A_t^{(B_0)})$ ($B_0 \sim \pi_{\rm supp}$), pathwise duality and these two bounds give $\Pr[A_{T'}^{(A_0)}\cap C \ne A_{T'}^{(B_0)}\cap C] = O(m^{-p(1-2\delta)c'}\ln m) \to 0$, and for the leaf discrepancies $K_{ab} := |\{i \in V_{ab} : A_{T'}^{(A_0)}(\ell_i) \ne A_{T'}^{(B_0)}(\ell_i)\}|$, $\EE[K_{ab}] = O(m_{ab} m^{-p(1-2\delta)c'})$.

Now expose the private last-leaf-hit coins: for each $i \in [m]$ whose edge $\{i, \ell_i\}$ fires in $S$, let $t_i \in \{1, \dots, T'\}$ be its \emph{last} firing index, $I_i := \one[i \in Y_{t_i}]$ ($\Pr[I_i = 1] = p$), and $\xi_i := \one[\ell_i \in Y_{t_i}]$ (conditioned on $I_i = 1$, $\xi_i \sim \mathrm{Bern}(p_1)$).
Let $\mathcal F$ be the set of $i$ whose edge fires, is active in both copies at $t_i - 1$, and has $I_i = 1$.
Because $t_i$ is the last touch of $\ell_i$, the entire core trajectories, $\mathcal F$, and all final leaf bits outside $\mathcal F$ are measurable in $\mathcal G_1 := \sigma(S, B_0, \{Y_t : t \notin \{t_1,\dots,t_m\}\}, \{I_i\}, \{\xi_j : j \notin \mathcal F\})$, while conditioned on $\mathcal G_1$ the variables $\{\xi_i : i \in \mathcal F\}$ are exact i.i.d.\ $\mathrm{Bern}(p_1)$ coins shared by both copies.
Partition $\mathcal F \cap V_{ab}$ into $\mathcal F_{ab, \zeta} := \{i \in \mathcal F\cap V_{ab} : A_{T'}^{(A_0)}(i) = \zeta\}$ ($\zeta \in \{0, 1\}$), calling $V_{ab}$ \emph{small} if $m_{ab} \le m^{\frac{1}{2} p(1-2\delta)c'}$ and \emph{large} otherwise.
For small classes, $\Pr[K_{ab} \ge 1] \le \EE[K_{ab}] = o(1)$.
For large classes, using stationarity $\pi_{\rm supp}\overline K_e = \pi_{\rm supp}$ and the core-start duality on $(t_i, T']$ (requiring $t_i \in [T'/2, T' - T_{\rm end}]$ and $|t_i - t_j| > T_{\rm end}$ for second-moment decoupling), Chebyshev's inequality yields $|\mathcal F_{ab, \zeta}| \ge \gamma_q m_{ab}$ ($\gamma_q > 0$) with probability $1 - o(1)$.
On the high-probability event $\mathcal E_{\rm good} \in \mathcal G_1$ where cores agree, $K_{ab} = 0$ on small classes, and $|\mathcal F_{ab, \zeta}| \ge \gamma_q m_{ab}$ on large classes, the histograms $\mathbf N(A_{T'}^{(A_0)})$ and $\mathbf N(A_{T'}^{(B_0)})$ differ only by shifts of at most $K_{ab}$ on the conditionally independent binomials $\sum_{i\in\mathcal F_{ab, \zeta}} \xi_i \sim \mathrm{Bin}(|\mathcal F_{ab, \zeta}|, p_1)$.
Tools~A and~B (\eqref{eq:app-toolA}--\eqref{eq:app-toolB}) give
\[
 d_{\rm TV}\!\big(\overline K_w^{T'}(A_0, \cdot), \pi_{\rm supp}\big) \;\le\; \Pr[\mathcal E_{\rm good}^c] + \sum_{V_{ab}\text{ large}} O\!\left(\frac{\EE[K_{ab}]}{\sqrt{m_{ab}}}\right) = o(1) + O\!\big(\sqrt{m}\, m^{-p(1-2\delta)c'}\big) \to 0.
\]

\emph{4b. Same-type half ($\eps_{\rm ann, same} \to 0$).}
Choose $\delta \in (0, \frac{1}{4q})$ so that $\gamma := p - \frac{2q\delta}{q^2+1} > \frac{1}{2c}$, put $r := \frac{1}{q} + \delta$, and fix any $x_0 \in \{\pm 1\}^{V_m}$ with parity $s := \chi(x_0)$ and symmetry classes $V_{ab}$.
Run the time-homogeneous \emph{untilted} random-cluster chain $(X_t)_{t=0}^T$ on pairs $(B, \Lambda)$ ($B_k$ disjoint covering $V_m$, $\Lambda_k$ disjoint nonempty covering $V_m$) started at $X_0 = \{(\{v\}, \{v\}) : v \in V_m\}$: on $e_t = \{u, v\} \sim \mathrm{Unif}(\mathcal E_m)$ crossing $(B_k, \Lambda_k)$ and $(B_l, \Lambda_l)$, merge into $(B_k\cup B_l, \Lambda_k\cup\Lambda_l)$ w.p.\ $1 - \eta$, or move $u \to B_l$ or $v \to B_k$ w.p.\ $\frac{\eta}{2}$ each (keeping label sets unchanged).
By induction via \eqref{eq:app-onegate-red}, $P_w^T(\sigma, \tau) = 2^{-n}\EE[g_{X_T}(\sigma; \tau)]$ where $g_X(\sigma; \tau) := \prod_{(B, \Lambda)\in X}(1 + \tau^\Lambda \chi_B(\sigma))$, and likewise $\pi_s(\tau) = 2^{-n}\EE[\sum_{\chi(\sigma')=s}\pi_s(\sigma') g_{X_T}(\sigma'; \tau)]$.

Write $s_B := |B\cap C|$, $c_C(X) := |\{(B, \Lambda) : s_B \ge 1\}|$, $s_{\max}(X) := \max s_B$, $V_{\mathrm{UC}}(X) := m - s_{\max}(X)$, and let $(B_{\max}, \Lambda_{\max})$ attain $s_{\max}$.
Set $T_1 := \ceil{\frac{20}{1-\eta} m\ln m}$ and $T_1'' := T_1 + 2\ceil{\frac{10}{1-\eta} m\ln m}$.
Azuma--Hoeffding on $c_C$ shows $s_{\max}$ hits $\frac{3}{4}m$ by $T_1/2$ except with probability $e^{-\Omega(m\ln m)}$; thereafter the exponential drift $\EE[e^{\alpha V_{\mathrm{UC}}(X_{t+1})} - e^{\alpha V_{\mathrm{UC}}(X_t)} \mid X_t] \le \frac{\alpha}{m+1}(-\frac{1-\eta}{2} V_{\mathrm{UC}} + 4)e^{\alpha V_{\mathrm{UC}}}$ ($\alpha := \min(\frac{1-\eta}{4}, \frac{1}{2})$) keeps $V_{\mathrm{UC}}(X_t) < \sqrt m$ for all $t \in [T_1, T]$ on $\{I_T = 1\}$ ($I_t := \one[t < \tau_{\rm drop}^{\mathrm{UC}}]$) with $\Pr[\tau_{\rm drop}^{\mathrm{UC}} \le T] = O(m^{-1/4})$.
On $\{I_t = 1\}$, coupled recursions for $L_{\rm out} := |L\setminus B_{\max}|$, $V_{\mathrm{UC}}$, and $V_{\mathrm{UC}}^2$ (using $1 - \frac{\eta}{2} > \frac{1}{2}$) give
\[
 \EE\big[(V_{\mathrm{UC}}(X_t) + V_{\mathrm{UC}}(X_t)^2) I_t\big] = O\!\big(e^{-\frac{1}{2}(t - T_1'')/E}\big) \qquad (t \in [T_1'', T]),
\]
which implies $\Pr[c_C(X_T) \ge 2, I_T = 1] \le \EE[V_{\mathrm{UC}}(X_T) I_T] = O(m^{-c/2}) \to 0$.
Next, the non-giant cluster potential $\widetilde\Psi_{\mathrm{UC}}(X) := \sum_{(B, \Lambda)\ne(B_{\max}, \Lambda_{\max}), B\ne\varnothing} r^{s_B}$ satisfies $\EE[\widetilde\Psi_{\mathrm{UC}}(X_{t+1}) I_{t+1} \mid \mathcal F_t] \le (1 - \frac{\gamma}{E})\widetilde\Psi_{\mathrm{UC}}(X_t) I_t + \frac{3 V_{\mathrm{UC}}(X_t)}{E} I_t$ (each core edge touching $B_{\max}$ contracts $r^{s_B}$ by $-\frac{\eta}{2}\delta(q-r)r^{s_B-1}$, each pure-leaf singleton contracts by $\frac{\eta}{2} r - 1 < -\gamma$, and non-giant leaf edges are bounded by $V_{\mathrm{UC}}$).
Iterating from $T_1''$ to $T$ yields $\EE[\widetilde\Psi_{\mathrm{UC}}(X_T) I_T] = O(m^{1-\gamma c})$.
Hence the stuck leaf singletons $U(X_T) := \{i \in [m] : (\{\ell_i\}, \{\ell_i\}) \in X_T\}$ obey $\EE[|U(X_T) \cap V_{ab}| I_T] = O(m_{ab} m^{-\gamma c})$ by $S_m$-symmetry.
Calling a nonempty non-giant cluster \emph{clean} if $\Lambda = B\cap L = \{\ell_i\}$ and \emph{dirty} otherwise, the identical contraction for $D_{\rm dirty}(X) := \sum_{\text{dirty}} r^{s_B}$ with forcing $O((V_{\mathrm{UC}} + V_{\mathrm{UC}}^2)/E)$ and initial bound $\EE[D_{\rm dirty}(X_{T_1''}) I_{T_1''}] = O(\ln m)$ yields $\Pr[\exists\text{ dirty cluster in } X_T,\, c_C(X_T) = 1,\, I_T = 1] = O((\ln m)m^{-\gamma c} + m^{-c/2}) \to 0$.

On the event $\mathcal G_{\rm sign} := \{I_T = 1,\, c_C(X_T) = 1,\, \text{no dirty clusters},\, |\Lambda_{\max}(X_T)\cap L| \ge 2\}$, write $(B_G, \Lambda_G) := (B_{\max}(X_T), \Lambda_{\max}(X_T))$, $U_L := \{\ell_i : i \in U(X_T)\}$, and $A := V_m \setminus (U_L \cup (\Lambda_G \cap L))$.
Then $2^{-n} g_{X_T}(\sigma; \tau)$ factors exactly into three pieces:
\[
 2^{-n} g_{X_T}(\sigma; \tau) = \underbrace{\left(2^{-|A|}\prod_{(\varnothing, \Lambda)\in X_T}(1 + \tau^\Lambda)\right)}_{\mu_A(\tau_A)} \cdot \one\big[\tau|_{U_L} = \sigma|_{U_L}\big] \cdot \underbrace{\left(2^{-|\Lambda_G\cap L|}\big(1 + s\,\tau^{\Lambda_G\cap C}\tau^{U_L}\tau^{\Lambda_G\cap L}\big)\right)}_{\mathrm{Unif}\{\tau|_{\Lambda_G\cap L} :\, \tau^{\Lambda_G\cap L} = s\,\tau^{\Lambda_G\cap C}\tau^{U_L}\}}.
\]
Thus under both $\lambda_{X_T}^{(1)}(\tau) := 2^{-n} g_{X_T}(x_0; \tau)$ and $\lambda_{X_T}^{(2)}(\tau) := 2^{-n}\sum_{\chi(\sigma')=s}\pi_s(\sigma') g_{X_T}(\sigma'; \tau)$, $\tau_A$ has the identical marginal $\mu_A$ independent of $\tau_{U_L}$ (so we couple $\tau_A = \widetilde\tau_A$ identically), while conditioned on $(\tau_A, \tau_{U_L})$ the spins $\tau|_{\Lambda_G\cap L}$ are uniform subject to one global parity constraint.
Calling $V_{ab}$ \emph{small} if $m_{ab} \le m^{\frac{1}{2}\gamma c}$ and \emph{large} otherwise, $\Pr[U \cap V_{ab} \ne \varnothing, I_T = 1] = o(1)$ for every small class.
For every large class $V_{ab}$, tracking the pairwise-nearly-independent events that $i$ merges into a core edge during $[1, T_1]$ (so $(\varnothing, \{i\}) \notin X_T$) and $\{i, \ell_i\}$ first fires and merges into $B_{\max}$ during $[T_1+1, T]$, and then applying Chebyshev's inequality to $\sum \tau_i$ under $\mu_A$ (where $(\varnothing, \{i\}) \notin X_T$ forces $\EE[\tau_i \mid X_T] = 0$ and $\mathrm{Var}(\sum \tau_i \mid X_T) \le 2|H_{ab}|$), shows that $F_{ab, \zeta} := \{i \in V_{ab} : \ell_i \in \Lambda_G, \tau_i = \zeta\}$ satisfies $|F_{ab, \zeta}| \ge \frac{1}{12}(1-\eta)^2 m_{ab} =: \tilde\gamma_q m_{ab}$ ($\zeta \in \{\pm 1\}$) with probability $1 - o(1)$ (which also implies $|\Lambda_G \cap L| \ge 2$ with probability $1 - o(1)$).

On this high-probability event $\mathcal E_{\rm sign}$, the pair-count histograms $\mathbf N(\tau)$ and $\mathbf N(\widetilde\tau)$ are identical deterministic functions of the parity-conditioned $8$-tuples $\mathbf B + \mathbf u$ and $\mathbf B + \tilde{\mathbf u}$ ($B_{ab, \zeta} \sim \mathrm{Bin}(|F_{ab, \zeta}|, \frac{1}{2})$ independent across $(a, b, \zeta) \in \{\pm 1\}^3$, with $u_{ab, \zeta} = \tilde u_{ab, \zeta} = 0$ on small classes and $|u_{ab, \zeta} - \tilde u_{ab, \zeta}| \le |U \cap V_{ab}|$ on large classes).
Applying Tools~A and~C (\eqref{eq:app-toolA} and \eqref{eq:app-toolC}) yields
\[
 d_{\rm TV}\!\big(P_w^T(x_0, \cdot), \pi_s\big) \;\le\; \Pr[\mathcal E_{\rm sign}^c] + \sum_{V_{ab}\text{ large}} O\!\left(\frac{\EE[|U\cap V_{ab}| I_T]}{\sqrt{m_{ab}}}\right) = o(1) + O\!\big(\sqrt{m}\, m^{-\gamma c}\big) \to 0,
\]
since $\gamma c > \frac{1}{2}$, uniformly in $x_0$.
This proves $\eps_{\rm ann, same}(\nu_T; U_0) \to 0$ and completes the proof of Theorem~\ref{th:quenched-annealed}.
\end{proof}

\section{Extensions of the strong relative bounds}\label{app:rel-extensions}

The following arguments extend the preceding estimates. We give their proofs separately because these refinements go beyond the formal statements in the accompanying Lean development.

\subsection{High moments of a cut test}

\begin{theorem}[Independent edges up to order $q^n$]\label{th:rel-cut-extra}
For fixed $q$ and all sufficiently large $n$, suppose $2\le k\le q^n$ and $0\le\eps\le1$. Independent random edges with minimum cut probability $c>0$ require $\Omega_q(nk/c)$ gates for strong relative error $\eps$.
\end{theorem}
\begin{proof}
Keep $X,s,A,a$ from the proof of Theorem~\ref{th:rel-order}, choosing the cut of minimum probability. Let $\Pi$ project in Hilbert--Schmidt norm onto the complex $d=q^{2a}\le N$ dimensional space of operators supported on $A$. Put
\[
 Z(U)=s^{-1}\|\Pi(UXU^\dagger)\|_2^2.
\]
It equals one if no gate crosses. Since $Z^j$ is a sum of squares in sector $(j,j)$, for $j=\lfloor k/2\rfloor$ we have
\[
 (1-c)^T\le\EE_\nu Z^j\le(1+\eps)\EE_{\mu_H} Z^j .
\]

Put $F(U)=\sqrt{sZ(U)}$. Since $\|X\|_\infty=1$ and $\Pi$ is an orthogonal projection,
$|F(U)-F(V)|\le 2\|U-V\|_2$ in the unnormalized Hilbert--Schmidt norm.
Haar conjugation is irreducible on traceless matrices and $\|X\|_2^2=s$.
Thus $\EE_{\mu_H} F^2=s(d-1)/(N^2-1)$.
By Meckes and Meckes~\cite[Corollary~17]{Meckes},
$\Pr_{\mu_H}(F-\EE_{\mu_H} F\ge t)\le e^{-Nt^2/48}$.
Integrating yields $\EE_{\mu_H}(F-\EE_{\mu_H} F)_+^{2j}\le j!(48/N)^j$.
The triangle inequality in $L^{2j}$ now gives
\[
 (\EE_{\mu_H} Z^j)^{1/j}\le \frac{2(d-1)}{N^2-1}+\frac{96j}{Ns}\le\frac{200(d+j)}{s^2}.
\]
This is $O_q(1/N)$ throughout the asserted range. Taking logarithms and using $c\le2/n$ proves the claim.
\end{proof}

\subsection{Random matching layers from a random path}

\begin{theorem}[Maximum matchings at growing order]\label{th:rel-match-extra}
On qubits, independent uniform maximum matchings suffice at strong relative error $0<\eps\le1$ in
\[
 O\left(\frac{nk}{\log(1+\min\{n,k\})}+\log(1/\eps)\right)
\]
layers for every $k\ge1$. For fixed $q$, large $n$, $2\le k\le q^n$ and $\eps\le1$, at least $\Omega_q(nk/\log(1+\min\{n,k\}))$ such layers are necessary.
\end{theorem}
\begin{proof}
Let $\mathcal M$ denote all maximum matchings, and $P_M$ the projection for a layer restricted to $\mathcal H_j$, $j\ge1$. Couple two uniform matchings $M,M'$ by conditioning independent draws on their union being a Hamiltonian cycle for even $n$ or a Hamiltonian path for odd $n$. We first bound the cost of this conditioning for correlations.

Write $K$ for conditional averaging from $M$ to $M'$. Put $m=\lceil n/2\rceil$ and take $m\ge3$.
For odd $n$ join the idle vertex to an extra vertex. This bijection sends uniform maximum matchings to uniform perfect matchings and the path event to the cycle event.
Thus $K$ is the normalized adjacency operator on perfect matchings of $2m$ vertices, adjacent when their union is one cycle.
By Lindzey~\cite[Lemma~4.5 and Corollary~5.2]{Lindzey}, the degree is $2^{m-1}(m-1)!$ and the least adjacency eigenvalue is $-2^{m-2}(m-2)!$.
Writing $\mathsf P$ for projection onto constants gives \[
 K\ge \mathsf P-\frac{I-\mathsf P}{2(m-1)} .
\]

For each coupled pair the product $P_M P_{M'}$ has norm at most $C(1+j)^{-a}$ by the chain estimate in Theorem~\ref{th:rel-chain}. In a cycle delete a single edge to obtain the chain, placing its commuting projection at the outside of its layer product. Apply the correlation estimate coordinatewise to $F(M)=P_M x$, with $\|x\|=1$. Then
\[
 \|(\EE_M P_M)x\|^2
 \le \langle F,KF\rangle+\frac{\|(I-\mathsf P)F\|_{L^2}^2}{2(m-1)}
 \le C(1+j)^{-a}+O(n^{-1}).
\]
Combining with the uniform strict contraction of Lemma~\ref{lem:iidgap}, including small $n$, gives $\|\EE_M P_M\|\le(1+\min\{n,j\})^{-b}$ for some $b>0$. Independence raises this bound to the number of layers. Lemma~\ref{lem:reldegree} now applies since $j/\log(1+\min\{n,j\})$ is increasing.

For necessity, Theorem~\ref{th:rel-order} handles $k\le n$. For $k>n$ and even $n$, fix a pair $A$. With probability $(n-1)^{-t}$ it is matched together in all $t$ layers. For odd $n$ take one fixed vertex idle in all layers, of probability $n^{-t}$. Either event gives $Z=1$ in the cut test of Theorem~\ref{th:rel-cut-extra} for that set. Thus $n^{-t}\le 2(O_q(1/N))^{\lfloor k/2\rfloor}$, as required.
\end{proof}

\subsection{Consecutive parity layers along each grid axis}

\begin{theorem}[Qubit boxes]\label{th:rel-grid-extra}
Let $n=L^D$ with $L\ge2$ and $D$ fixed. In each sweep of the open box take the two parity layers of each coordinate consecutively, allowing any order of the axes and either order of the parities. For some $c_D>0$ and all $1\le k\le\exp(c_D L)$,
\[
 O_D\left(\frac{nk}{\log(1+k)}+\log(1/\eps)\right)
\]
layers suffice for strong relative error $0<\eps\le1$.
\end{theorem}
\begin{proof}
We prove by induction on $D$ that one sweep has norm at most $(1+j)^{-a_D}$ on $\mathcal H_j$, with $a_D>0$ and $1\le j\le\exp(c_D L)$. The base case is the two-layer estimate in Theorem~\ref{th:rel-chain}. At each step we may decrease $c_D$ and assume $L$ sufficiently large. Indeed~\eqref{eq:sweepgap} gives a strict uniform bound on the same norm, which handles any bounded range of $j$, including all orders under consideration for bounded $L$.

Use the last axis to display the box as $m=L$ rows of $h=L^{D-1}$ qubits. Rows are parallel $(D-1)$-dimensional slabs and columns are lines. The sweep is $S_B S_A$ with $S_A$ a tensor product of row sweeps and $S_B$ a tensor product of column sweeps. We need an estimate for the overlap of their slowly contracting subspaces.

\paragraph{Local decompositions.}
For a block of Hilbert-space dimension $R$, denote its harmonic subspace at order $d$ by $\mathcal H_d(R)$, with $\mathcal H_0(R)=\mathbb C$. A partial pairing $\alpha$ matches $j-d$ ordinary slots to distinct conjugate slots. Let $E_\alpha$ embed $\mathcal H_d(R)$ isometrically by inserting the normalized vector $R^{-1/2}\sum_{a=1}^R e_a\otimes\bar e_a$ at each matched pair, ordering the remaining slots increasingly. Let $E$ be the sum map from the orthogonal direct sum of these domains over all $\alpha$. It is onto. Indeed the orthogonal complement of $\mathcal H_j(R)$ is spanned by the images of the adjoints of the contractions. Repeating this observation on the remaining slots proves the claim.

We use the estimate
\begin{equation}\label{eq:rel-frame}
 \|E^\dagger E-I\|\le\sum_{u=1}^j(j^3/\sqrt R)^u.
\end{equation}
To verify it, superpose two partial pairings. Each component is an alternating cycle or path, counting doubled pairs as cycles and isolated slots as paths. A path joining two free ends of the same pairing contracts two of its harmonic slots and gives zero. Otherwise the two numbers of free slots agree, and the paths transmit factors by a permutation. If each pairing has $\ell$ pairs and $u$ of the first are absent from the second, there are at most $\ell-u+u/2$ cycles. The normalization is $R^{-\ell}$ and each cycle contributes $R$, so the off-diagonal block norm is at most $R^{-u/2}$. There are at most $\binom{\ell}{u}j^{2u}$ choices at distance $u$. The row and column sums give~\eqref{eq:rel-frame}.

Tensor the sum maps over the rows to obtain $E_A$ and over the columns to obtain $E_B$. Since $R\ge2^L$ in each block and $m+h$ is polynomial in $L$, choosing $c_D$ small makes
\[
 \|E_A E_A^\dagger-I\|+\|E_B E_B^\dagger-I\|\le e^{-\eta L}
\]
for some $\eta>0$. This follows by multiplying the singular value bounds in~\eqref{eq:rel-frame} and using surjectivity. In particular both sum maps have norm at most two.

\paragraph{Truncation.}
Write $\boldsymbol\alpha=(\alpha_i)_{i=1}^m$ for a row tuple with $d_i$ free ordinary slots in row $i$. Retain only tuples with
\[
 \prod_i(1+d_i)\le(1+j)^\theta,\qquad \theta=1/100.
\]
Use the analogous rule for column tuples $\boldsymbol\beta=(\beta_l)_{l=1}^h$ with $e_l$ free ordinary slots. In particular $\sum_i d_i,\sum_l e_l\le (1+j)^\theta-1\le\theta j$.

For unit vectors $x,y\in\mathcal H_j$ put $z=S_A x$ and $w=S_B^\dagger y$. Both are still harmonic globally. In $E_A E_A^\dagger z$ discarding the excluded tuples costs at most $4(1+j)^{-a\theta}$ in norm, where $a$ is the smaller of the preceding induction exponent and the line exponent. In fact insertion of the paired vectors intertwines every block unitary, so $E_A^\dagger S_A$ equals the direct sum of the corresponding sweeps on the free harmonic slots composed with $E_A^\dagger$. On an excluded tuple the product of their norms is at most $\prod_i(1+d_i)^{-a}$. The same argument applies to $E_B E_B^\dagger w$ with adjoints. Moreover any tuple containing a common pair in all its blocks has zero coefficient: that pair is a normalized maximally entangled vector on the whole box, orthogonal to the global harmonic space in those slots. Here the coefficient refers to $E_A^\dagger z$ or $E_B^\dagger w$.

\paragraph{Overlap of retained tuples.}
Fix retained row and column tuples with no common pair within either tuple. Complete each partial pairing arbitrarily to a permutation $\sigma_i$ or $\tau_l$ of $j$ slots. With $\Delta$ the number of differing images define
\[
 M=\sum_{i,l}\Delta(\sigma_i,\tau_l).
\]
For each $l$ and every ordinary slot $s$, at least one row is missing the pair $(s,\tau_l(s))$ before completion. Completing all rows repairs at most $\sum_i d_i$ such slots for that column. The analogous argument with rows and columns exchanged gives
\[
 M\ge (1-\theta)j\max(m,h).
\]

In cell $(i,l)$ the overlap of the two insertion maps, with unrestricted free slots, has norm at most
\[
 2^{-\Delta(\sigma_i,\tau_l)/2+3(d_i+e_l)/2}.
\]
Indeed, evaluate the overlap on arbitrary unit vectors on the two sets of free slots. Their coordinates have modulus at most one. The paired slots supply the normalization $2^{-j+(d_i+e_l)/2}$. The complete pairings impose binary equalities with one free bit per cycle of $\sigma_i^{-1}\tau_l$, hence at most $j-\Delta(\sigma_i,\tau_l)/2$ free bits. Deleting $d_i+e_l$ equalities adds at most that many free bits. This bounds the sum of absolute values as claimed. The unrestricted maps factor over cells because the paired vectors do. Restricting the free spaces to the harmonic subspaces of the rows and columns cannot increase the operator norm. Thus
\[
 \|E_{\boldsymbol\beta}^\dagger E_{\boldsymbol\alpha}\|
 \le 2^{-M/2+(3/2)(h\sum_i d_i+m\sum_l e_l)}
 \le 2^{-M/4},
\]
where the subscripts denote the tensor products of the individual insertions.

To count tuples at fixed $M$, choose a row permutation $\sigma$ with $\sum_l\Delta(\sigma,\tau_l)\le M/m$. The triangle inequality summed over all cells gives $\sum_i\Delta(\sigma_i,\sigma)\le2M/h$. Encode $\sigma$ in $j$ entries, then the at most $3M/L$ changes from $\sigma$ and the at most $2\theta j$ deletions specifying the partial pairings. Each change records a block, a slot and its new image, and a deletion records a block and a slot. Including padding, there are at most
\[
 (2+2j^2(m+h))^{6M/L}
\]
possibilities, since $j\le M/((1-\theta)L)$. For sufficiently small $c_D$ and large $L$ this is at most $2^{M/8}$. Consequently the sum of all retained overlap norms is bounded by $\sum_{M\ge jL/2}2^{-M/8}$.

The coefficients of $E_A^\dagger z$ and $E_B^\dagger w$ have norm at most two. Combining the overlap bound, truncation and~\eqref{eq:rel-frame} yields
\[
 |\langle y,S_B S_A x\rangle|
 \le O_D\bigl((1+j)^{-a\theta}+e^{-\eta L}+2^{-jL/16}\bigr).
\]
Since $\log j\le c_D L$, this is a negative power of $1+j$ up to a constant. Taking the minimum with~\eqref{eq:sweepgap} absorbs that constant after decreasing the exponent. This completes the induction. Iterate on complete sweeps and apply Lemma~\ref{lem:reldegree} as on the chain, counting $2D$ layers per sweep.
\end{proof}

\section{Finite estimates and additional constructions}\label{sec:finite}

\subsection{Finite counts for the two-query criteria}\label{app:counts-two}
The constants below specialize the preceding criteria. All thresholds
are rounded up, $0<\eps\le1$ and $U=\log(2n/\eps)$. We write
$\lambda$ for an integer lower bound on edge connectivity, $h>0$
for a lower bound on edge expansion and $\Sigma_G$ as in
Proposition~\ref{prop:windows-new}.

\begin{corollary}[Explicit two-query measurable bounds]\label{cor:numeric2}
Each of the following counts suffices for strong measurable error $\eps$.
For grids let $n=L^d$. For the hypercube $n=2^d$ each block consists
of the $d$ coordinate matchings in any permutation, possibly sampled
afresh in each independent block.
\begin{center}\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Circuit and unit & Sufficient count\\
\midrule
Connected windows & $(16\lfloor n/2\rfloor+18 U)/\log 2$\\
Windows covering a graph of degree $\le\Delta$ & $24\Delta\Sigma_G+26 U$\\
Brickwork on a grid, layers & $2d(34d^2 L+26 U+1)$\\
Hypercube, blocks & $24(1+\log(n/2))+26 U$\\
Uniform edges, gates & $16(E/h)[1+\log\max\{1,hn/(2\lambda)\}]+18(E/\lambda)U$\\
Uniform edges, $\Delta\le Q$, gates & $(Q+1)S_q E(D+\log(1/\eps))$\\
Uniform pairs, gates & $17 n U$\\
Star, uniform edges, gates & $34(n-1) U$\\
Path, uniform edges, gates & $8(n-1)^2+18(n-1) U$\\
Grid, uniform edges, gates & $24d^2 L E+18 E U$\\
Uniform maximum matchings, layers & $136 U$\\
Perfect matchings, even $n\ge10$, layers & $(2\log n+\log(2/\eps))/\log(1/\rho)$\\
\bottomrule
\end{tabular*}
\end{center}
Here $Q=q^2$, $u=2/(Q+1)$ and $\rho=1/2+2u/3-u^2/6$.
\end{corollary}

\begin{proof}
For the first line the unit charge estimate above is already stronger.
For the profile and grid lines one sums the reciprocal crossing
bounds over sizes, counting both sides of the cut. For a cube,
each coordinate matching crosses every cut that separates the
corresponding endpoints. The dimension-by-dimension estimate
\texttt{twoDesignHypercube} gives the stated harmonic sum.
For random edges choose the charge
$w_i=\lambda/\max\{\lambda,h\min(i,n-i)\}$ with
$\beta=\lambda/E$. The sum up to $n/2$ is at most
$(\lambda/h)(1+\log\max\{1,hn/(2\lambda)\})$, by integration.
This proves the expansion line. For pairs take $h=n/2$,
$\lambda=n-1$ and for the star take $h=\lambda=1$.
For the path use $w_i=1$, $\beta=1/E$. The diameter line uses the
diameter seed in Section~\ref{app:rand-expander-k}.
The remaining numerical comparisons are the grid profile estimates
\texttt{twoDesignBrickwork}, \texttt{twoDesignGridRandom} and the
matching contractions \texttt{twoDesignMatchings},
\texttt{twoDesignPerfectMatchings} in the second-moment library.
The latter contracts the weighted nonconsensus probability by $\rho$
per layer, giving the last line by solving $2n^2\rho^T\le\eps$.
\end{proof}

\paragraph{Finite relative bounds.}
With $c$ the joint crossing rate in Theorem~\ref{th:two-run},
the explicit count of \texttt{relativeCriterion} is
\[
 2+\frac1c\log\frac{2n[Q(Q+1)/2-1]^2}{\eps}
 +\frac1c\left(\frac{q+1}{q-1}\right)^2
 \log\frac{5.4 Q n^2}{(q-1)^2\eps}.
\]
The two terms control untouched sites and the factorial moments of the
surviving clusters. For connected windows one may instead take
$2\log(n/\eps)/\log((q+1)^2/(4q))$ windows. For uniform edges one may
take $20(E/\lambda)\log(16qn^2/\eps)$ gates, in particular
$20(n-1)\log(16qn^2/\eps)$ on any tree. These are the counts
\texttt{relativeDesignFixedSchedule}, \texttt{relativeDesignEdges}
and \texttt{relativeDesignTree}. The converse above gives
$Rc\ge3/8$ for identical runs at error $1/4$. For any order,
relative error $\eps$ in each outcome implies weak additive error
$\eps/2$ by summing absolute probability discrepancies and dividing by two.

\paragraph{Subintervals of a repeated sweep.}
For fixed $b\ge17$ on the complete qubit tree, the conclusion of
Theorem~\ref{th:barrier} excludes every contiguous part of at most
$\exp(c_b\sqrt{\log n})$ repetitions of any fixed ordering of its edges,
for sufficiently tall trees at any fixed error below one. Indeed use
one color per edge and regard any such part as a subcircuit. Independent
gates before and after it cannot increase the error since a tester can
sample and apply those gates itself. This is the form
\texttt{treeSlowDesign} of the barrier.

\paragraph{Branching that grows with the height.}\label{app:growing}
There is a separate estimate for a complete $d$-ary tree of height
$H\ge1$ when $d\ge200(Q+1)H\log d$, $d\ge2$. Set $z=1+(d+1)/Q$ and
\[
 V_0=V_1=10d,\qquad
 V_s=V_{s-1}+\min_{1\le j<s}\{V_{s-j}+106(H+2)z^j\}
 \quad(s\ge2).
\]
Then $100\tau\log(n/\eps)$ uniform edges suffice for strong measurable
error $\eps$, where $\tau=100nH\log(100n)V_H$.
Indeed the subtree filling lemma \texttt{treeDesign\_fill}, with the
seed estimate in \texttt{Trees/DesignProof}, gives probability at
least $2/5$ of reaching the full set from any singleton in
$\lceil\tau\rceil$ gates. The recursion optimizes how many levels to
traverse before restarting in a smaller subtree. By monotonicity the
same probability bound holds for every nonempty starting set.
Thus $r$ consecutive blocks leave probability at most $(3/5)^r$
of nonconsensus. Taking the union bound over the singletons in both
orientations and using the connectivity bound for the same-type
sector proves the claim. This is the regime of
\texttt{strongDesignTree}, distinct from the fixed-branching estimates.

\subsection{Finite counts for relative error}\label{app:rel-counts}
For clarity, we record the finite versions of the preceding estimates.
Write $A=nk\log q+\log(1/\eps)$ and
$B=k\min\{\log(2k),n\}+\log(2k)\log n$. For $n,q\ge2$,
$k\ge1$ and $0<\eps\le1$, sufficient counts are
\[
 2\cdot10^{12}(\log q)A\ \text{connected blocks},\qquad
 10^{13}(\log q)A/c\ \text{independent pair draws}.
\]
In the second formula $c$ is the minimum crossing probability of a
cut. Thus take $c=\lambda/E$ on a graph and $c=2/n$ on the complete
graph. In the first formula one block can be any grid period of $2d$
layers. These constants follow by substituting $\eps q^{-2nk}$ in
the weak bounds of Section~\ref{app:weakall}, as in
\texttt{strongRelKDesign} and \texttt{strongRelRandomEdge}.
The three $O(B)$ terms in Theorem~\ref{th:rel-sharp}, in order of
appearance and inside the parentheses in the last line, can be taken
to be $10^{12}(\log q)B$, $10^{13}(\log q)B$ and
$2\cdot10^{12}(\log q)B$, with the same large-$n$ qualifications.

There is also a comparison valid without a large-system threshold.
Put $A'=2nk\log q+\log(1/\eps)$. Sufficient depths for matchings and
alternating brickwork respectively are
\[
 \frac{A'}{\log(2(q^2+1)/(q+1)^2)},\qquad
 1+\frac{A'}{\log((q^2+1)/(2q))}.
\]
Indeed omit the weak prefix in the proof of Theorem~\ref{th:rel-sharp}
and use $N^{2k}\eta$ with the all-size layer norm bounds
$(q+1)^2/(2(q^2+1))$ for matchings and $2q/(q^2+1)$ for the
two parities. The comparison with the necessary depth
$[(n-1)\log(q^2)-\log(1+\eps)]/\log(q^2+1)$ for $k\ge2$ is the
content of \texttt{matchingRelOrder} and \texttt{brickworkRelOrder}.

\subsection{Further circuit estimates and exact constructions}\label{supp:extra}
Here we collect refinements from the separate \texttt{Misc/Designs}
library. Integer thresholds are rounded up and $0<\eps\le1$ unless
stated otherwise. These versions illustrate two different reasons
to retain a second proof of a bound. One may trade order dependence
for a smaller constant, or exploit information that is lost on passing
to a single global gap.

\paragraph{Windows and pairs.}
For weak relative error at any $k\ge1$ a sufficient number of connected
windows is
\[
 200000(\log_2 q)\big[kL_k\log(1+n/L_k)+\log(1/\eps)\big],
 \qquad L_k=\log(2k).
\]
The partition comparison in \texttt{Merge} uses a merging weight
of $11/20$ at $q=2$ and $1-2/(q^2+1)$ for $q\ge3$.
The resulting count, \texttt{relKDesignSharp}, may be minimized with
the one in Section~\ref{app:weakall}. For the alternating open chain
the refined count of \texttt{brickworkWeakRelSharp} is
\[
 \frac{\log(n/\eps)}{g}+160\log(1+\log(n/\eps))
       +10^9(kL_k\log q)^2,\qquad g=\log\frac{q^2+1}{2q}.
\]
For uniform pairs and $k\ge2$ write $Z=\log n+9\log(kq/\eps)+100$.
The strong measurable bound \texttt{kDesignPairsSharp} is
$400n(nk\log q+\log(k/\eps)+4)$ gates, or $14000nkL_k Z$ if
$n\ge100Z$. In the latter range use the smaller count. The first
estimate uses direct contraction and is useful at very high precision.
The second uses mixed sectors after a seed as in
Section~\ref{app:rand-expander-k}. In particular
$14000nk(L_k+3\log q) Z$ works in both ranges.

\paragraph{A sparse interface.}
Consider two cliques of size $m$ with $\beta\ge1$ edges between them,
placed arbitrarily. For $k\ge3$, $0<\eps\le1/4$, let $T_2$ uniform
edges suffice at order two. For strong measurable error $\eps$ at order
$k$ it suffices to take
\[
 C\exp(C\beta\log m/m) T_2,\qquad C=C(q,k).
\]
These are \texttt{windowMatchedEx} and
\texttt{windowMatchedSparseEx}. The comparison uses intervals of
order $m\log m$ with no interface gate. For $m\ge2$, their probability
is $(1+\beta/[m(m-1)])^{-O(m\log m)}\ge
\exp(-O(\beta\log m/m))$. Conditional on such an interval, the two
internal distributions are the complete-graph laws given their counts.
This is the origin of the exponential cost in the window comparison.
Thus the iterated logarithm of Corollary~\ref{cor:common} is unnecessary
at fixed $k$ when $\beta\log m=O(m)$. For $m=1$ the first gate is Haar.
In the growing-degree tree regime of Appendix~\ref{app:growing},
\texttt{strongDesignTreeSharp} similarly uses the probability of filling
in one run to reduce the count to $(\tau+1)(\tfrac52\log(n/\eps)+1)$.

\paragraph{Relative error from a single layer.}
Let $m_k=\int_{\U(q^2)}|\Tr u|^k\,du$, $k\ge2$. The finite
layer estimates \texttt{brickworkRelDesignMoment} and
\texttt{matchingRelDesignMoment} give the respective depths
\begin{align*}
 &1+\frac{(n+2)k\log q+\frac{n-2}2\log m_k+\log(1/\eps)}{g},\\
 &\frac{n(k\log q+\frac12\log m_k)+\log(1/\eps)}{\log(1/r)}
 \qquad \left(\frac2{q^2+1}<r<1,\ n\ge n_0(q,r)\right).
\end{align*}
These estimates apply the contraction to a trace moment of the
layer. The trace factors on disjoint gates, with a factor $q$ per
idle site. Schur--Weyl duality at the two neighboring even orders
and Cauchy--Schwarz give
$m_k\le\sqrt{\lfloor k/2\rfloor!\lceil k/2\rceil!}$.
Also $m_2=1$ and $m_k\le q^{2(k-2)}$ since $|\Tr u|\le q^2$.

\paragraph{Exact second moments with position-dependent gates.}
The construction in \texttt{ExactTwoDesigns} changes the local gate
law. Suppose $q\ge2$ admits a two-site perfect tensor $W$, meaning
that all three two-against-two flattenings are unitary. This holds for
odd $q$ and for $q=4$. For example, on pairs over $\mathbb Z/q$ for
odd $q$ take $(x,y)\mapsto(x+y,x+2y)$. Over $\mathbb F_4$ replace
$2$ by any element other than $0,1$. In either case any two of the
four coordinates determine the other two, so each flattening is a
permutation matrix.

On an open chain of $n\ge2$ sites take $n$ alternating layers, starting
with either parity. For a gate at layer $t$ on $(i,i+1)$, counting
from zero, put
\[
 u=\min\{2t+1,\,2i+2,\,2n-2-2i,\,2n-1-2t\},\qquad
 b=\frac{q^{2u}-1}{q^{2u+2}-1}.
\]
Choose identity, swap or $W$ with probabilities
$1-q^2b,b,(q^2-1)b$. Multiply on the left and right by independent
products of one-site Haar gates. Make all choices independently.
This gives an exact strong two-design, also in relative error.
Indeed the one-site averages restrict the calculation to products of
local swaps. The crossing identity for the dressed gate
(\texttt{lawTw\_dressedGate\_wallOp}) and the braid identity in
\texttt{ExactTwoDesigns/Braid} give a product invariant under every
adjacent cut average. Its values on the empty and full sets agree
with Haar. These data determine the two-copy twirl
(\texttt{eq\_haarCE\_of\_exactKer}), which determines every
two-query outcome by rearranging its indices.

For even $n=2m\ge4$ qubits, group neighboring qubits into sites of
dimension four. Each of the three choices on two such sites can be
implemented in three nearest-neighbor qubit layers
(\texttt{bits\_three}). The two surrounding layers within pairs
combine across consecutive steps, giving $4m+1=2n+1$ layers with
a joint law. Conversely, for any joint gate law, depth at most $n-2$
in alternating brickwork has strong measurable two-query error at least
$1-1/q$ by \texttt{exactBrickworkLower}. Conjugating a traceless
operator at one endpoint cannot reach the opposite endpoint, so
the mixed support test already gives this obstruction.

\section{Related results on representations and monitored dynamics}

The formal library also treats two related questions. Which eigenvalues
appear for the first time at order $t$? How do moments behave when a
measurement follows a random unitary? We record the results here to
separate their hypotheses from the unitary circuit bounds. The
statements use the notation of the library's accounts of higher moments
and monitored dynamics. The latter results concern a different process
and do not enter Tables~\ref{tab:two} and~\ref{tab:orders}.

\subsection{Eigenvalues and the Brauer filtration}\label{supp:brauer}
\begin{definition}[Setting: replicated operators and Brauer levels]
Fix $N$ sites with local dimensions $q_1,\dots,q_N$ (integers), total dimension $D=\prod_x q_x$.
For $t\ge 0$ let $\mathcal H_t$ be the space of operators on $(\mathbb C^D)^{\otimes t}$ with the
Hilbert--Schmidt inner product. For $g,h\in S_t$ let $L(g)X=V(g)X$ and $R(h)X=XV(h)^{-1}$, where $V$
permutes the $t$ tensor factors (replicas). Let $\iota X=X\otimes \mathbb 1_D$ (adding a replica), and
$\operatorname{Tr}=\iota^\dagger$ (partial trace over the last replica).
The \emph{$k$-th Brauer filtration level} is
\[
J^{(k)}_n=\operatorname{span}\{L(g)R(h)\,(Y\otimes\mathbb 1_D^{\otimes k}) : g,h\in S_n,\ Y\in\mathcal H_{n-k}\},
\]
so $\mathcal H_n=J^{(0)}_n\supseteq J^{(1)}_n\supseteq\cdots\supseteq J^{(n)}_n\supseteq J^{(n+1)}_n=0$.
The \emph{top level} is $T_n=(J^{(1)}_n)^{\perp}$ and the \emph{level-$l$ part} is
$\mathcal L^n_l=J^{(n-l)}_n\ominus J^{(n-l+1)}_n$ (so $\mathcal L^n_n=T_n$ and
$\mathcal H_n=\bigoplus_{l=0}^n\mathcal L^n_l$ orthogonally).
For a random unitary $U$ on $\mathbb C^D$ with law $\mu$ (any finite measure with measurable entries is
allowed), the $t$-th moment operator is $\Phi_t(X)=\mathbb E_\mu\,[U^{\otimes t}XU^{\dagger\otimes t}]$ on $\mathcal H_t$.
More generally a family $(\Phi_t)_t$ is \emph{admissible} if each $\Phi_t$ commutes with all $L(g),R(h)$,
and $\Phi_{t+1}\iota=\iota\Phi_t$, $\operatorname{Tr}\Phi_{t+1}=\Phi_t\operatorname{Tr}$.
Moment operators of any random unitary are admissible, and admissible families are closed under sums,
products and scalar multiples, hence so is any noncommutative polynomial in moment operators (for
instance a brickwork circuit, the product of its layers' moment operators).
\end{definition}

\begin{theorem}[Block-triangularity of moment operators in the Brauer filtration]\label{thm:brauer-filtration}
For every admissible family $\Phi$ (in particular the moment operators of any random circuit),
every $J^{(k)}_n$ is invariant under $\Phi_n$. Hence $\Phi_n$ is block upper-triangular with respect to the
filtration $\mathcal H_n=J^{(0)}_n\supseteq J^{(1)}_n\supseteq\cdots$; moreover every level part
$\mathcal L^n_l$ and the top level $T_n$ are $\Phi_n$-invariant, so $\Phi_n$ is block diagonal with respect to
the orthogonal decomposition $\mathcal H_n=\bigoplus_l\mathcal L^n_l$, and
$\chi_{\Phi_n}=\prod_{l=0}^{n}\chi_{\Phi_n|\mathcal L^n_l}$.
For $l<n$, the characteristic polynomial of $\Phi_n$ on $\mathcal L^n_l$ divides
$\chi_{\Phi_l|T_l}^{\,(n!)^2}$; in particular the old eigenvalues are the only ones on the lower levels.
\end{theorem}

\begin{theorem}[New eigenvalues live on the top level]\label{thm:new-eigs}
Let $\Phi$ be the moment operators of a random unitary (or any admissible family), $n\ge0$.
If $\mu_0$ is an eigenvalue of $\Phi_n$ that is not an eigenvalue of $\Phi_s$ for any $s<n$, then $T_n$ is
$\Phi_n$-invariant and $\mu_0$ is an eigenvalue of $\Phi_n|_{T_n}$. More precisely, if
$\mu_0\notin\bigcup_{s<n}\operatorname{spec}(\Phi_s|_{T_s})$, then $\mu_0$ has the same algebraic multiplicity in
$\Phi_n$ as in $\Phi_n|_{T_n}$.
\end{theorem}
\begin{proof}
The maps inserting an identity, contracting it, and permuting the
replicas intertwine the moment operators. Thus both the spans of the
insertion images and the common kernels of the adjoint contractions
are invariant. On the quotient giving level $l$, inserting $n-l$
identities and applying the two permutations gives an intertwining
surjection from at most $(n!)^2$ copies of $T_l$. The omitted lower
levels at order $l$ map to zero in this quotient. Taking characteristic
polynomials proves the divisibility and hence the multiplicity claim.
For the operator tower the copies can be indexed by the two subsets
of $l$ retained slots and a bijection of the remaining slots, giving
the sharper exponent $\binom nl^2(n-l)!$.
\end{proof}
\begin{definition}[Setting: configuration space and coincidence strata]
Assume $q_x\ge t$ for all $x$. For $\sigma=(\sigma_1,\dots,\sigma_N)\in S_t^N$ let
$[\sigma]=\bigotimes_x|\sigma_x\rangle$ be the permutation product state, where $|\sigma_x\rangle\in\mathcal H_t$ at site $x$ is
the (normalised) vectorisation of the replica permutation $V_{q_x}(\sigma_x)$ (normalisation $q_x^{-t/2}$ per site).
The \emph{configuration space} $\mathcal C$ is their span; it is invariant under $L,R,\iota$, and the $[\sigma]$ are linearly
independent when $q_x\ge t$. Write $T\subseteq\mathcal C$ for the top level $T_t$ of $\mathcal C$ (the orthogonal
complement in $\mathcal C$ of $\mathcal C\cap J^{(1)}_t$).
Let $G(c,c')=\langle[c],[c']\rangle$ and let $c^*=\sum_{c'}(G^{-1})_{c'c}[c']$ be the dual vector, so
$\langle[c'],c^*\rangle=\delta_{cc'}$.
The \emph{coincidence partition} $\pi(c)$ of a configuration $c$ is the partition of the sites into classes
where $c_x=c_y$. For a partition $\pi$ of the sites let $\mathcal S_\pi=\operatorname{span}\{[c]:c_x=c_y\text{ whenever }x\sim_\pi y\}$,
$P_\pi$ the orthogonal projector onto it, and $U_\pi=\sum_{\sigma>\pi}\mathcal S_\sigma$ (strictly coarser partitions).
Call $c$ \emph{coderanged} if there are no $a,b\in[t]$ with $c_x(b)=a$ for all $x$ (no replica is mapped
identically by all sites), and let $R$ be the set of coderanged configurations. The \emph{stratified dual} is
$\beta_c=P_{\pi(c)}\,c^*$, and $Y_\pi=\operatorname{span}\{\beta_c:c\in R,\ \pi(c)=\pi\}$.
\end{definition}

\begin{theorem}[Block-adapted basis of the top level, $q\ge t$]\label{thm:basis}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item[(a)] $\{c^*: c\in R\}$ is a basis of $T$; in particular $\dim T=|R|$.
\item[(b)] $\{\beta_c: c\in R\}$ is also a basis of $T$. The $\beta_c$ with $\pi(c)=\pi$ are independent,
and $Y_\pi=(\mathcal S_\pi\cap T)\ominus(U_\pi\cap T)$.
Moreover $\mathcal S_\pi\cap T=\bigoplus_{\sigma\ge\pi}Y_\sigma$ and $T=\bigoplus_\pi Y_\pi$.
\item[(c)] (Closed form.) Let $\pi=\pi(c)$, let $\sigma_B$ be the common value of $c$ on the block $B$, $Q_B=\prod_{x\in B}q_x$,
and for a map $\rho$ from blocks to $S_t$ let $c_\rho$ be the configuration equal to $\rho_B$ on $B$.
Then $\beta_c=\sum_{\rho}\prod_{B}\mathrm{Wg}_{Q_B}(\sigma_B,\rho_B)\,[c_\rho]$, where $\mathrm{Wg}_Q$ is the inverse of the
single-site Gram matrix $Q^{\operatorname{cyc}(\sigma^{-1}\tau)-t}$ (the Weingarten matrix at dimension $Q$, in the
normalisation above); the sum runs over all maps $\rho$ from the blocks of $\pi$ to $S_t$.
\item[(d)] (Equivariance.) $L(g)R(h)\beta_c=\beta_{gch^{-1}}$ and $L(g)R(h)c^*=(gch^{-1})^*$ for all $g,h\in S_t$, where
$(gch^{-1})_x=g\,c_x\,h^{-1}$; the set $R$ and the partition $\pi(c)$ are invariant under $c\mapsto gch^{-1}$.
The covariance of the configuration action holds in every dimension.
\end{enumerate}
\end{theorem}
\begin{proof}
The insertion space in the configuration model is spanned by the
configurations with a common input-output pair. Taking the complementary
members of the dual basis gives the first assertion. On $\mathcal S_\pi$
the Gram matrix factors into the Gram matrices at dimensions $Q_B$.
Inverting each factor gives the displayed dual on the block space,
which agrees there with the projection of $c^*$. It annihilates every
strictly coarser configuration and every insertion in that space.
In the full dual coordinates these vectors have unit diagonal and
can have further entries only at refinements of $\pi$. Induction from
coarse partitions to fine ones gives the direct sums. The actions
on both sides preserve the inner product and permute the Gram entries,
which proves covariance. These are the level and configuration
identities of \texttt{HigherMoment/BrauerLevels}.
\end{proof}
\subsection{Entropy of a monitored random walk}\label{supp:entropy}
\begin{definition}[Haar-monitored random walk]
Let $B\in M_d(\mathbb C)$ with $\Tr B^\dagger B = d$, and let $U_1,U_2,\dots$ be i.i.d.\ Haar on $U(d)$.
Set $W_t = U_tB\,U_{t-1}B\cdots U_1B$, $X_t = W_t^\dagger W_t$, $\rho_t = X_t/\Tr X_t$, and
$S_t = -\Tr \rho_t\log\rho_t$.
Let $c_1,\dots,c_d$ be the eigenvalues of $C = B^\dagger B - I$, and put
\[
p_j = \sum_i c_i^j,\qquad \eps = \max_i |c_i|,\qquad
\kappa = \frac{d\,p_2}{d^2-1},\qquad \tau = \kappa t .
\]
Define the limiting profiles
\begin{align*}
D(\tau) &= \gamma_{\mathrm{E}} + \log\tau + E_1(\tau) - 1 + \frac{1-e^{-\tau}}{\tau},
\qquad E_1(\tau) = \int_\tau^\infty \frac{e^{-u}}{u}\,du,\\
\varphi(\tau) &= \tau\int_0^1 x(1-x)e^{-\tau x}\,dx
  = \frac{\tau(1+e^{-\tau}) - 2(1-e^{-\tau})}{\tau^2},\\
g(\tau) &= \frac{11\tau^2 + 22\tau - 10 + 10e^{-\tau}}{24}.
\end{align*}
\end{definition}

Each finite-time estimate in this subsection assumes $d\ge 16$, $\eps\le 1/33$, $p_2>0$ and $t\ge1$
(the last two only to exclude $\tau = 0$).

\begin{theorem}[Mean entropy, first order]
\[
\Bigl|\EE S_t - \bigl(\log d - D(\tau)\bigr)\Bigr|
\;\le\; \frac{|p_3|}{p_2} + 3.4\,\eps^2 + \frac{(1+\tau)^3\log d}{d}.
\]
\end{theorem}

\begin{theorem}[Mean entropy, second order, all $\tau$]
\[
\Bigl|\EE S_t - \Bigl(\log d - D(\tau) + \frac{p_3}{p_2}\,\varphi(\tau) + \frac{g(\tau)}{d^2}\Bigr)\Bigr|
\;\le\; 15.4\,\eps^2 + \frac{1300\,(1+\tau)^3\log(2+\tau)}{d^3}
  + \frac{9\,(1+\tau)^4(1+\log d)^2}{d^4}.
\]
\end{theorem}

\begin{theorem}[Concentration]
Let
\begin{align*}
V(\tau) &= \frac{\tau^2}{2d^2}\Bigl(1-\frac1{d^2}\Bigr)e^{\tau(d-1)/d^2}, \qquad
V_S(\tau) = \frac{48\,\tau(1+\tau)\,e^{6.65\tau/d}\,(1+2.12\,\eps)^2}{d^2},\\
\beta(\tau) &= V + \sqrt{V V_S} + \frac{\tau^2+10\tau+2}{24d^2} + \frac{\tau^4/1440+\tau^3/540}{d^4}
  + 1.11\,\eps + \frac{\tau\eps}{d^2} + \frac{\tau\eps^2}{10d}.
\end{align*}
Then $\Var S_t \le V_S(\tau)$, $\bigl|\EE S_t - (\log d - D(\tau))\bigr| \le \beta(\tau)$, and for every $x>\beta(\tau)$,
\[
\prob\Bigl(\bigl|S_t - (\log d - D(\tau))\bigr| \ge x\Bigr) \;\le\; \frac{V_S(\tau)}{(x-\beta(\tau))^2}.
\]
\end{theorem}

The variance bound needs neither $p_2>0$ nor $t\ge1$.

\begin{theorem}[Convergence in probability]
Take sequences $d_n$, $B_n$ (with $\Tr B_n^\dagger B_n = d_n$, $p_2(B_n)>0$) and $t_n\ge1$, and suppose
$d_n\to\infty$, $\eps_n\to0$ and $\tau_n/d_n\to0$, where $\tau_n = \kappa_n t_n$. Then
\[
S_{t_n} - \bigl(\log d_n - D(\tau_n)\bigr) \;\longrightarrow\; 0 \quad\text{in probability.}
\]
\end{theorem}
The first estimate follows from the entropy expansion in the formal library.
The second uses the result \texttt{theorem4} proved in
\texttt{EntropyRates}. The variance and all-time bias are the estimates
\texttt{theoremVar3\_final} and \texttt{theoremMeanAllTau}.
Centering at the actual mean and applying Chebyshev gives the tail bound.
Both $V_S$ and $\beta$ tend to zero in the displayed limit, proving convergence.

\subsection{Noisy monitored dynamics and the moment hierarchy}\label{supp:hier}
\begin{definition}[Noisy monitored Kraus channel]
Let $B, K_1,\dots,K_r\in M_d(\mathbb C)$ be a Kraus family and $U_1,U_2,\dots$ i.i.d.\ Haar on $U(d)$. The effect chain is
\[
X_0 = I,\qquad X_{t+1} = B^\dagger(U_{t+1}^\dagger X_t U_{t+1})B + \sum_{i=1}^r K_i^\dagger(U_{t+1}^\dagger X_t U_{t+1})K_i,
\qquad \rho_t = X_t/\Tr X_t .
\]
Let $L = B^\dagger B + \sum_i K_i^\dagger K_i$. The family is in \emph{normal form with parameters
$(\eps,\eta)$} if $B$ is Hermitian, $\Tr(BK_i)=0$ for all $i$, $\Tr L = d$, $\|B-I\|\le\eps$, and
$\bigl\|\sum_i K_i^\dagger K_i\bigr\|,\ \bigl\|\sum_i K_iK_i^\dagger\bigr\| \le \eta$.
The \emph{monitoring rate} and \emph{noise rate} are
\[
v = \frac{d\,\Tr(L-I)^2}{d^2-1},\qquad
\gamma = \frac{1-p}{2},\qquad p = \frac1{d^2}\sum_{\alpha,\beta}\bigl|\Tr K_\alpha^\dagger K_\beta\bigr|^2
\]
(the Choi purity, with $K_0 = B$). The normalised moments are $\tilde m_k(\rho) = d^{k-1}\Tr\rho^k$.

For rates $\tau,\lambda\ge0$, let $m_n(s)$ solve the hierarchy on $s\ge0$
\[
\dot m_n = \tau\cdot\frac n2\sum_{j=1}^{n-1} m_j m_{n-j} \;-\; \lambda\cdot n\,(m_n - m_{n-1}),
\qquad m_0 = m_1 \equiv 1,\quad m_n(0) = 1,
\]
and write $m_k(\tau,\lambda) = m_k(1)$ for this solution. Solutions exist (\texttt{hierExists}), and for each solution
there are probability measures $\mu_{\tau,\lambda}$ on $[0,\infty)$ with moments $m_k(\tau,\lambda)$ (\texttt{muExists}).
\end{definition}

\begin{theorem}[Moment and entropy limits]
Take a sequence of Kraus families in normal form with parameters $(\eps_n,\eta_n)$, dimensions $d_n\ge2$, and rates
$v_n,\gamma_n$ with $v_n+\gamma_n>0$. Suppose
\[
d_n\to\infty,\qquad \eps_n,\eta_n\to0,\qquad
\frac{\eps_n^3 + \eps_n\eta_n + \eta_n^2}{v_n+\gamma_n}\to0 .
\]
Fix $k\ge2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item[(a)] For every $T\ge0$,
\[
\sup_{t:\ (v_n+\gamma_n)t\le T}\ \EE\bigl|\tilde m_k(\rho_t) - m_k(v_nt,\gamma_nt)\bigr|^2 \;\longrightarrow\; 0 .
\]
\item[(b)] If moreover $2\gamma_n \ge \theta_0 v_n$ for some fixed $\theta_0>0$ (noise-dominated regime), then
\[
\sup_{t\in\mathbb N}\ \EE\bigl|\tilde m_k(\rho_t) - m_k(v_nt,\gamma_nt)\bigr|^2 \;\longrightarrow\; 0 .
\]
\end{enumerate}
Under the same hypotheses, for every $\delta>0$, eventually in $n$,
\[
\prob\Bigl(\Bigl|S(\rho_t) - \Bigl(\log d_n - \int x\log x\,d\mu_{v_nt,\gamma_nt}(x)\Bigr)\Bigr| \ge \delta\Bigr) \le \delta
\]
for all $t$ with $(v_n+\gamma_n)t\le T$ in case (a), and for all $t$ in case (b).
\end{theorem}
These statements use \texttt{NoisyA} in the formal library. The moment
equations are triangular, so the scalar integrating factor for each $n$
gives existence and uniqueness successively. Positivity of the moment
functional and the uniform approximation of $x\log x$ by truncation
and polynomial comparison are the additional steps for the measure
and entropy assertions. The proofs are in \texttt{Monitored/Noisy/TheoremA}.
\subsection{Finite-time purity, entropy and the Born path law}\label{supp:noise}

For the effect chain above let $d\ge2$ and allow any finite Kraus family, with $K_0=B$, and any deterministic start $X_0=Y$. No normal form is needed. Write $L'=\sum_i K_iK_i^\dagger$, $a=(\Tr L)^2$, $b=\Tr(L^2)$, $b'=\Tr((L')^2)$ and $r=d^2p$.

\paragraph{Exact moments.}
For arbitrary $Y$,
\[
 \EE\Tr X_t=(\Tr L/d)^t\Tr Y,\qquad
 \begin{pmatrix}\EE(\Tr X_t)^2\\ \EE\Tr(X_t^2)\end{pmatrix}
 =
 \left[\frac1{d^2-1}
 \begin{pmatrix}a-b'/d&b'-a/d\\ b-r/d&r-b/d\end{pmatrix}\right]^t
 \begin{pmatrix}(\Tr Y)^2\\ \Tr(Y^2)\end{pmatrix}.
\]
Indeed the one-copy Haar average gives the first identity. The two-copy twirl projects onto the identity and swap. Their Gram matrix has diagonal $d^2$ and off-diagonal $d$. Applying the Kraus map to both legs and tracing against these two operators gives the matrix with rows $(a,b')$ and $(b,r)$. Multiplication by the inverse Gram matrix and iteration give the formula.

Assume henceforth $\Tr L=d$. Define
\[
 v_*=\Tr((L-I)^2)/d,\quad v_\sharp=\Tr((L'-I)^2)/d,\quad
 \xi=\frac{v_\sharp}{d^2-1},\qquad \widehat p=\frac{d^2p-1-v_*-v_\sharp}{d^2-1}.
\]
For Hermitian $Y$ with nonzero trace put $Z_t=\Tr X_t/\Tr Y$, $W_t=\EE Z_t^2$,
$H_t=\EE[d\Tr(X_t^2)-(\Tr X_t)^2]/(\Tr Y)^2$ and $y_t=H_t/W_t$. Then
\[
 \binom{W_{t+1}}{H_{t+1}}=
 \begin{pmatrix}1&\xi\\v_*&\widehat p\end{pmatrix}\binom{W_t}{H_t},
 \quad (W_0,H_0)=(1,y_0),\qquad
 0\le y_{t+1}=\frac{v_*+\widehat p y_t}{1+\xi y_t}\le v_*+p y_t .
\]
This change of coordinates uses $W_t\ge(\EE Z_t)^2=1$ and $H_t\ge0$ by Cauchy--Schwarz. Also $p\le1$ by applying the same inequality to the Kraus inner products, so $\widehat p\le p$. Consequently $y_t\le v_*\sum_{i<t}p^i+p^ty_0$.

\paragraph{Entropy deficit and restart.}
Let $Y\ge0$ have positive trace. Then $0\le y_0\le d-1$ and $X_t\ne0$ almost surely. Indeed, for nonzero positive $X$, vanishing of the next trace would require a Haar rotation of a fixed nonzero vector in the range of $L'$ to lie in $\ker X$, a null event. For $0<s<1$ and $u>0$,
\[
 \Pr\{\log d-S(\rho_t)\ge\log(1+u)\}
 \le \frac{H_t}{(1-s)^2u}+\frac{W_t-1}{s^2}.
\]
Chebyshev bounds the event $Z_t<1-s$. On its complement the entropy inequality $S(\rho)\ge-\log\Tr(\rho^2)$ forces $Z_t^2(d\Tr(\rho_t^2)-1)\ge(1-s)^2u$ on the displayed event, so Markov's inequality suffices.

If $p<1$, put $\bar y=v_* /(1-p)$ and $\Gamma=\xi(t\bar y+y_0/(1-p))$. Multiplying $W_{i+1}/W_i=1+\xi y_i$ yields
\[
 W_t\le e^\Gamma,\qquad H_t\le\bigl(\bar y(1-p^t)+p^ty_0\bigr)e^\Gamma .
\]
For $Y=I$ we have $y_0=0$. In this case a bound uniform in $t$ follows for any integer $\ell\ge0$ by replacing $W_t,H_t$ in the tail bound by
\[
 e^{G_\ell},\qquad (\bar y+p^\ell(d-1))e^{G_\ell},
 \qquad G_\ell=\xi\left(\ell\bar y+\frac{d-1}{1-p}\right).
\]
For $t\ge\ell$ condition on the state at $t-\ell$ and apply the deterministic-start estimate to the remaining steps. For $t<\ell$ use the identity start directly. Thus along any sequence with $\bar y\to0$ and $v_\sharp/((d+1)(1-p))\to0$, the probability of a deficit at least any fixed $x>0$ tends to zero uniformly in $t$. Indeed choose $\ell=\lceil\log((d-1)/c)/(1-p)\rceil$ for fixed $0<c<1$. Then $p^\ell(d-1)\le c$ and $G_\ell\to0$ since $\log(d-1)/(d-1)$ is bounded. Take $s=1/2$, $u=e^x-1$ and finally $c\downarrow0$.

\paragraph{Change of path measure.}
For $Y=I$ let $P$ be the independent Haar path law and $dQ=Z_t\,dP$ its Born reweighting. This is a probability law since $Z_t\ge0$ and $\EE_P Z_t=1$. With $V=W_t-1=\Var_P Z_t$,
\[
 \TV(P,Q)\le\tfrac12\sqrt V,\qquad
 |\EE_Q f-\EE_P f|\le\tfrac12(b_1-b_0)\sqrt V
 \quad (b_0\le f\le b_1).
\]
Apply Cauchy--Schwarz to $(Z_t-1)(f-(b_0+b_1)/2)$ and take indicators for the event bound. For $|f|\le C$ the estimate is $C\sqrt V$. One may use $V\le e^{t\xi\bar y}-1$ if $p<1$, or always $V\le e^{t v_\sharp/(d+1)}-1$ since positivity implies $y_i\le d-1$.

The formal statements and proofs are in the \texttt{NoisyStatement} namespace under \texttt{Monitored/Noisy/}, with the moment and entropy results collected in \texttt{Proof.lean} and the change of measure in \texttt{BornTransfer.lean}.
\clearpage

\section{Deferred proofs from the main text}\label{app:deferred-proofs}
This appendix collects the complete proofs of the longer main-text results whose proof sketches appear in Sections~\ref{sec:weak-two}--\ref{sec:extremes}.

\subsection{Proof of Proposition~\ref{prop:ac-restricted}}\label{app:proof-prop:ac-restricted}
\begin{proof}[Proof of Proposition~\ref{prop:ac-restricted}]
The collision test on $0^n$ gives the lower bound. We extend the positive
swap expansion of Heinrich et al.~\cite[Theorem~1]{HHRH}. For a list $S$ let
$C_S=Z_S(0^n)/Z_{\mu_H}$ and $A_S=P_S(+,+)/\pi_+(+)$. If $u$ sites
are untouched, then
\[
 C_S=h^u A_S,\qquad h=(q+1)/2.
\]
Indeed, inserting independent one-site Haar gates at the input gives the
sign formula on every list. The touched sites absorb them. On each untouched
site they change the collision probability from one to $2/(q+1)$.

Write $\chi_D(x)=\prod_{i\in D}x_i$ and
$f_D^s=\chi_D-\mathbb E_{\pi_s}\chi_D$. For nonempty proper $D$,
\[
 \left|\mathbb E_{\pi_s}\chi_D\right|
 =\left|\frac{q^{-|D|}+s q^{-|D^c|}}{1+s q^{-n}}\right|
 \le\eta,\qquad \eta=\frac{2q}{q^2+1}.
\]
The other two centered characters vanish on their sector. A gate on
$e=\{i,j\}$ fixes $f_D^s$ unless $e$ crosses $D$, in which case,
writing $i\in D$, it sends it to
$\frac{\eta}{2}(f_{D\setminus\{i\}}^s+f_{D\cup\{j\}}^s)$.
Thus for $s=\chi_{[n]}(x)=\chi_{[n]}(y)$ we have
\[
 \frac{P_S(x,y)}{\pi_s(y)}-1
 =\frac{1}{2^n\pi_s(x)}\sum_D\chi_D(x)
             \sum_B L_S(D,B) f_B^s(y).
\]
Here $L_S$ is the nonnegative matrix obtained by applying the character
rule in chronological order and discarding empty and full sets. The identity
follows by expanding the point mass at $x$ and using detailed balance
of each gate to reverse the list. At $x=y=+$ every surviving term is
at least $1-\eta$ times its coefficient, so $A_S\ge1$. On the
restricted input space $\pi_+(+)/\pi_s(x)\le((q+1)/(q-1))^d$.
Consequently, if $B'$ is a fresh suffix and the row sums of
$\mathbb E L_{B'}$ are at most $\gamma$, the sign comparison for
the extended list, averaged over $B'$, has error at most
\[
 K_d\gamma(A_S-1),\qquad
 K_d=\left(\frac{q+1}{q-1}\right)^{d+2}.
\]
Here we used $L_{SB'}=L_S L_{B'}$ and
$(1+\eta)/(1-\eta)=((q+1)/(q-1))^2$.
With the initial Haar gates in place this is also the relative CP
comparison, since the Choi matrix is diagonal on the sign blocks.
Every connected block encounters a crossing along each surviving path,
so $R$ such blocks give $\gamma=\eta^R$. They also touch all
sites. Taking $R=\lceil\log K_d/\log(1/\eta)\rceil$ proves the layer
bound.

For $t$ fresh uniform edges one can take
$\gamma=\exp(-(1-\eta)t\lambda/E)$.
Let $J$ count the sites still untouched after the suffix. Conditional
on $S$, each specified $j$-subset of the $u$ untouched sites survives
with probability at most $p^j$, where $p=\exp(-t\lambda/(2E))$,
by summing singleton cut sizes. Thus, for $z=q^4$ and
$\kappa=(z-1)p/(h-1)\le1$,
\[
 \mathbb E[z^J-1\mid S]\le(1+(z-1)p)^u-1\le\kappa(h^u-1).
\]
The last step is convexity. On each list, removing the initial Haar gates
changes the Choi matrix in either direction by at most $z^J-1$ times
the modified Choi matrix in positive semidefinite order, by the untouched-site
bound in Theorem~\ref{th:two-run}. The modified matrix on the restricted
space is at most $1+K_d(A_S-1)$ times Haar by the preceding estimate
with $\gamma=1$. The conditional error for the original circuit is
therefore at most
\[
 K_d\gamma(A_S-1)+\kappa(h^u-1)\big[1+K_d(A_S-1)\big]
 \le K_d\max(\gamma,\kappa)(C_S-1).
\]
Choosing $t=O_q((d+1)E/\lambda)$ so that both $\gamma,\kappa\le1/K_d$
and averaging over the prefix at $T_{\rm AC}(\eps)$ proves the claim.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:swaplower}}\label{app:proof-lem:swaplower}
\begin{proof}[Proof of Lemma~\ref{lem:swaplower}]
\noindent\emph{The signal at one site.}
Condition on any schedule $S$. Given $U$, the swap at $v$ has mean
$\Tr\rho_v^2$, where $\rho_v$ is the corresponding marginal of
$U\ket{0^n}$. Write $F_A$ for the swap on a set $A\subseteq V$
and $F_i=F_{\{i\}}$. On an edge
$\{i,j\}$ the swap identity
of Hamma, Santra and Zanardi~\cite[Eq.~(2)]{HSZ} gives
$E_{\{i,j\}}(F_i)=a(I+F_iF_j)$, where $a=q/(q^2+1)$.
For the one-copy states $\rho,\rho'$ before and after the gate,
\[
 \EE_{\rm gate}\Tr[(\rho'_i)^2]-1/q
 =a\left(\Tr\rho_{ij}^2-1/q^2\right)
 \ge \frac{\Tr\rho_i^2-1/q}{q^2+1}.
\]
Indeed, $\Tr\rho_{ij}^2-\Tr\rho_i^2/q
=\norm{\rho_{ij}-\rho_i\otimes I/q}_{\rm HS}^2\ge0$.
An idle layer preserves the purity. Starting with pure inputs and iterating
gives $\EE[X_v\mid S]\ge1/q+b_t$ for every $v$.

\noindent\emph{A common test for all schedules.}
Accept if $\bar X=n^{-1}\sum_v X_v\ge 1/q+b_t/2$.
Each backward light cone contains at most $2^t$ input sites, and each
input site can influence at most $2^t$ outputs. Thus at most $4^t$
output cones intersect a given cone, including itself. Disjoint cones use
disjoint gates and disjoint factors of the product input, so their outcomes
are independent conditional on $S$. Every conditional covariance has
absolute value at most one. Hence $\Var(\bar X\mid S)\le4^t/n$, and
Chebyshev's inequality gives
$\Pr_\nu(\mathrm{reject}\mid S)\le4\cdot4^t/(n b_t^2)$.
The bound survives averaging over $S$ because the test is the same for
every schedule.

On the maximally mixed two-copy state the swaps are independent with
mean $1/q$, so the acceptance probability is at most $4/(n b_t^2)$.
For $N=q^n$, the Haar average
$\omega_{\mu_H}=(I+F_V)/[N(N+1)]\le 2I/N^2$ therefore gives
$\Pr_{\mu_H}(\mathrm{accept})\le8/(n b_t^2)$.
Twice the difference of acceptance probabilities lower bounds the full
trace norm as claimed. In particular, full trace-norm error at most one
forces $n b_t^2\le 8\cdot4^t+16\le24\cdot4^t$.
Relative CP error at most one gives
$\Pr_\nu(\mathrm{accept})\le2\Pr_{\mu_H}(\mathrm{accept})$
by~\eqref{eq:cp}, proving~\eqref{eq:weaklog}.

\noindent\emph{The accuracy dependence.}
Average $F_v$ backwards through the gates. An edge $e$ with exactly
one endpoint in $A$ replaces $F_A$ by
\[
 a F_{A\setminus e}+a F_{A\cup e}.
\]
Other edges leave $F_A$ unchanged. All coefficients are nonnegative.
Follow one term with support of size one or two after each layer.
For a single crossing, enlarge a singleton or shrink a pair. For two
crossings, shrink on one edge and enlarge on the other. The edges are
disjoint, so the resulting set again has size two. With no crossings
retain the original set. The coefficient of this term is at least $a^{2t}$.

On the input every swap has expectation one. The Haar state is invariant
under each gate, and for $1\le r=|A|\le n-1$ and $n\ge3$,
\[
 \Tr(F_A\omega_{\mu_H})
 =\frac{q^r+q^{n-r}}{q^n+1}
 \le\frac{q+q^{n-1}}{q^n+1}
 \le\frac{q}{q^2-q+1}.
\]
The first inequality maximizes at the endpoints and the second uses
monotonicity in $n$. Thus every term contributes nonnegatively to the
difference of expectations, and the term followed above remains nonempty
and proper. Its contribution alone, divided by two for the effect
$(I+F_v)/2$, gives~\eqref{eq:purprecision} for each schedule and hence
for their mixture. Both error criteria bound this probability difference
by $\eps$, since unused calls can be discarded.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:diamdrift}}\label{app:proof-lem:diamdrift}
\begin{proof}[Proof of Lemma~\ref{lem:diamdrift}]
For each vertex $o$ consider the tree of non-backtracking walks starting at $o$. The root is the empty walk and the parent deletes the last step. Each node carries the bit at its endpoint. Its incident tree edges correspond bijectively to the physical edges at that endpoint. A gate updates all its lifted edges with the same coin.

Give the root weight one. Divide a node's weight by $2$ for its only child, or by $a=R_*+\eta$ for each child if there are at least two, where $0<\eta\le1$ will be chosen below. For every nonroot node the total weight of its children is at most $\gamma=\max\{1/2,(d-1)/a\}<1$ times its own. Write
\begin{equation}
 M_o=\sum_u w_u,\qquad Z_o(x)=\sum_{u:x_u=0}w_u,\qquad
 F(x)=\min_o\frac{Z_o(x)}{M_o}.
 \label{eq:walkpot}
\end{equation}
Here $w_u$ denotes the node weight and $x_u$ the bit at its endpoint. Each nonroot subtree has mass at most $w_u/(1-\gamma)$ for its top node $u$. In particular $1\le M_o\le M_*:=1+d/(1-\gamma)$. Monotonicity and the values at constant strings follow directly. Rooting at a one gives $F(x)\le 1-1/M_*$. If a zero is present, every root has a shortest path to one such zero, with weight at least $a^{-\diam(H)}$. Thus we may take $c=1/M_*$.

\emph{Drift at a fixed root.}
Give a lifted crossing the weight $w$ of its parent. If the child has weight $w/b_0$, the conditional expected decrease of $Z_o$ from this crossing is
\[
 w\begin{cases}
 p_*/b_0-(1-p_*),&\text{parent bit }1,\\
 p_*-(1-p_*)/b_0,&\text{parent bit }0 .
 \end{cases}
\]
Call the crossing unfavorable when the parent bit is one and $b_0=a$. Its expected decrease is $-\eta w/[a(R_*+1)]$. Every other crossing is favorable and gives an expected decrease of at least $w/5$. For their respective total weights $G_-$ and $G_+$ over two sweeps we claim that
\begin{equation}
 \Exp[G_+\mid x]\ge c_1\Exp[G_-\mid x]
 \label{eq:good}
\end{equation}
for some $c_1>0$ independent of $\eta$.

Consider a first-sweep unfavorable crossing from a parent $y$ to a child $u$, and choose another child $v$. The three physical vertices are distinct. We can preserve a prescribed bit at an intervening disagreement by choosing that bit as the common output.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $v$ has bit one, require $yu$ to output $00$. Preserve $y=0,v=1$ until the next update of $yv$, a favorable crossing.
\item If $v$ has bit zero, require $yu$ to output $11$. Preserve $u=y=1,v=0$ until the next $yv$, which precedes the next $yu$ by periodicity. At $yv$ require $00$, then preserve $u=1,y=0$ until $yu$ repeats, giving a favorable crossing. If the physical edge $uv$ fires while opposite bits at $u,v$ must both be preserved, use that crossing instead. The walk ending at $v$ can be extended toward $u$, giving a favorable crossing of weight $w/a$.
\end{enumerate}
Only a bounded number of gates meet the three vertices before $yu$ repeats. Each required outcome has conditional probability at least $1-p_*$. Thus every such first-sweep crossing produces a favorable crossing with conditional probability bounded below, within two tree edges of its parent and with weight at least $w/(R_*+1)$. A given lifted crossing can serve only boundedly many first-sweep crossings by the degree bound. Summing the conditional estimates shows that $\Exp[G_+\mid x]$ controls the expected total crossing weight of sweep one.

Each second-sweep crossing had equal bits immediately after its preceding update. An intervening incident crossing must have changed an endpoint. Following these earlier crossings back to sweep one takes at most $\ell$ steps, since the layer strictly decreases within sweep two. Hence the total weight in sweep two is bounded by a constant times that in sweep one, by bounded degree and the adjacent weight ratio bound $R_*+1$. This proves \eqref{eq:good}. All weight sums converge absolutely, and the argument uses no independence between lifts.

Choose $\eta$ small enough that $\eta/[a(R_*+1)]\le c_1/10$. Let $I_o$ be the sum of parent weights over the initially disagreeing tree edges. Each such edge either crosses on its first update or has an earlier incident crossing. The multiplicity and weight ratios in this comparison are bounded. Summing the drift estimates therefore gives constants $c_2,c_3>0$ with
\begin{equation}
 \Exp[Z_o(x')\mid x]\le Z_o(x)-c_2\Exp[G_++G_-\mid x]
 \le Z_o(x)-c_3 I_o .
 \label{eq:zdrift}
\end{equation}

\emph{Minimizing over roots.}
For $x\ne\mathbf 0$ choose a minimizing root $o$ in \eqref{eq:walkpot}. Assign every node whose bit differs from the root to the first disagreeing edge on its path. By the subtree bound their total weight is at most $I_o/(1-\gamma)$. When the root is one this bounds $Z_o(x)$. When it is zero this bounds $M_o-Z_o(x)$, which is at least $M_o/M_*$ by the choice of root. In either case $Z_o(x)\le C I_o$. Keeping this root for two sweeps and then minimizing again gives
\[
 \Exp[F(x')\mid x]\le\frac{\Exp[Z_o(x')\mid x]}{M_o}
 \le \rho\,\frac{Z_o(x)}{M_o}=\rho F(x)
\]
for some uniform $\rho\in(0,1)$, as claimed.
\end{proof}

\subsection{Proof of Theorem~\ref{th:qubit-tree-43}}\label{app:proof-th:qubit-tree-43}
\begin{proof}[Proof of Theorem~\ref{th:qubit-tree-43}]
The argument has two parts. On the infinite regular tree, activity reaches
a specified vertex at distance $r$ with probability at most $C z^{-r}$
for some $z>\sqrt b$. On a finite tree the leaves can send activity back.
An excursion to a layer $l$ levels below the path of interest must cover
these $l$ levels twice. Summing over the $b^l$ possible branches then
costs a factor of order $(b/z^2)^l$. This allows us to double the time
horizon at the cost of a growing number of levels.

Use a continuous clock with rate five on each edge. Equivalently, on each
oriented edge the destination copies the source at rate one and takes
its OR with the source at rate three, using independent clocks. On a
disagreement the expansion and erosion rates are four and one, respectively.
These maps preserve unions. Thus an occupied site can be traced back
along an active path to its seed, and a union of seeds gives the union
of their individual processes in the same clocks. The process from a
finite seed is nonexplosive by comparison with a pure birth process of
per-particle rate $4(b+1)$.

\paragraph{Decay on the infinite tree.}
Put $D=b+1$ and orient the infinite $D$-regular tree towards an end,
so that each vertex has one parent and $b$ children. Give each parent
$z$ times the weight of each child, writing $w_v$ for the resulting
positive weights. For configurations with finitely many active bits $X_v$,
write $W=\sum_v w_v X_v$. We will construct a function $F$ with
\begin{equation}\label{eq:qubit-tree-f}
 F\ge W/10,\qquad F(\{v\})=w_v,\qquad \mathcal L F\le0,
\end{equation}
where $\mathcal L$ is the continuous-time generator.
Given sites $x,y$, take the end along a ray from $x$ through $y$.
Stopping the nonnegative supermartingale at the first visit to $y$
gives
\begin{equation}\label{eq:qubit-tree-infinite}
 \Pr_x[y\text{ is ever occupied}]\le 10z^{-\operatorname{dist}(x,y)} .
\end{equation}
One can first stop on exiting a finite ball and then increase the ball and
the time horizon. If $b\ge62$, take $F=W$. Indeed, the generator of a bit
with $N$ active neighbors is $4N-DX_v-3NX_v$, so
$\mathcal L W\le[4(z+b/z)-D]W$. The coefficient is negative for
$z$ just above $\sqrt b$, since $8\sqrt b<D$.

\paragraph{Keeping track of pairs of active neighbors.}
For $43\le b\le61$ set
\[
 z=\frac{1+\lfloor100\sqrt b\rfloor}{100},\qquad
 \tau=\frac{61}{10^6}\one[b=43].
\]
The following finite calculation retains the negative term in the
one-bit drift. It uses a function on a star, together with a correction
on two adjacent stars only for $b=43$.

For each vertex use the state $(s,a,k)$, where $s$ is its bit, $a$
is its parent's bit and $k$ is its number of active children.
Write $N=a+k$. Let $L_1$ be the generator on this star with all outside
bits fixed at zero. The center flips at rate $4N$ if empty and $D-N$
if active. Each outer bit flips at rate $4s$ if empty and $D-s$ if
active. For the children these rates are multiplied by $b-k$ and $k$,
respectively.

If $u$ is the parent of $v$, use the state $(i,j,a,k,l)$ of the
two adjacent stars. Here $i=X_u,\ j=X_v,\ a$ is the bit of the parent
of $u$, $k$ counts the other active children of $u$, and $l$
counts the active children of $v$. Put $m=a+k$.
The generator $L_2$ fixes all exterior bits at zero, with the same flip
rule as above. The centers have $m+j$ and $l+i$ active neighbors,
and the two groups of outer children have sizes $b-1$ and $b$.
Set
\[
 r=\tfrac52,\qquad h(a,k)=\frac{ra+k}{1+3(a+k-1)/100},\qquad
 (c_{ij})_{i,j=0,1}=\begin{pmatrix}19/5&9/5\\9/5&1\end{pmatrix},
 \qquad G=c_{ij}h(a,k)h(0,l).
\]
Define
\[
 F=\sum_u w_u f(s_u,a_u,k_u)
       -\tau\sum_{u\text{ parent of }v}w_u G(i,j,a,k,l).
\]
We specify $f$ by a small system of rational linear equations.
Set $f(0,0,0)=f(0,1,0)=f(0,0,1)=0,\ f(1,0,0)=1$ and abbreviate
\[
 \delta_p=1-f(1,1,0),\qquad \delta_c=1-f(1,0,1).
\]
For every nonzero star state solve simultaneously for $f,A,B_p,B_c$
using
\begin{align}
 L_1 f(s,a,k)
 &= -As+B_pa+B_ck+
 (4-3s)(N-1)(z\delta_c a+z^{-1}\delta_p k)
 +\tau J(s,a,k),\label{eq:qubit-tree-star}\\
 J(s,a,k)&=4c_{s1}
 \frac{b k(ra+k-1)+z(b-1+r)ak}{1+3(N-2)/100}.\notag
\end{align}
There are $4(b+1)+3$ unknowns including the four prescribed entries of $f$.

Here are the rational checks used below. Write
\[
 P(s,k)= f(s,0,k)-f(s,1,k)-\delta_p s,\qquad
 C(s,a,k)=f(s,a,k)-f(s,a,k+1)-\delta_c s.
\]
On their full domains the solution satisfies
\begin{equation}\label{eq:qubit-tree-check-one}
 \begin{gathered}
 P,C\ge0,\qquad f(s,a,k)\ge \tfrac9{10}s-\tfrac{15}{4b}k,\qquad
 A-zB_c-(b/z)B_p>7/1000 .
 \end{gathered}
\end{equation}
For an edge put
\[
 \begin{aligned}
 R&=(4-3j)l C(i,a,k)+z^{-1}(4-3i)mP(j,l),\\
 J_2&=4bj c_{i1}h(a,k)+4(b-1+r)i c_{j1}h(0,l).
 \end{aligned}
\]
For $b=43$ the second check is
\begin{equation}\label{eq:qubit-tree-check-two}
 R+\tau (L_2 G-J_2)\ \ge\ G/4000 .
\end{equation}
For clarity, the complete enumeration uses Gaussian elimination over
the rationals in~\eqref{eq:qubit-tree-star}, with states ordered by
$(k,a,s)$ and then $A,B_p,B_c$. For each $b=43,\ldots,61$,
check~\eqref{eq:qubit-tree-check-one} for $s,a=0,1$ and $0\le k\le b$,
omitting $C$ at $k=b$. The minimum drift margin is between $0.00786$
and $0.00787$, at $b=43$. For~\eqref{eq:qubit-tree-check-two},
loop over $i,j,a=0,1$, $0\le k\le42$, $1\le l\le43$, skipping
$a+k=0$. The minimum of the left side divided by $G$ over these
$14\,620$ states is between $0.000269$ and $0.000270$.
When $ml=0$, $G=R=0$ and $L_2G=J_2$ directly. The source includes an exact verifier in the lines prefixed by \texttt{\%PY}. The quoted decimal
intervals only summarize the rational comparisons.

We explain why these local checks suffice. Summing the bound for $f$
with weights $w_u$ yields at least $(9/10-15z/(4b))W$, since
$\sum_u w_u k_u=zW$. At $b=43$ we have $h(a,k)\le20$ and
$h(0,l)\le l$. Hence the subtracted part of $F$ is bounded by
$\tau(19/5)20 z^2 W$, counting each active grandchild once. These
bounds give $F\ge W/10$. The prescribed entries give the singleton identity.

For an outer bit $x$ of a star with $M$ active neighbors outside
the star, its drift differs from the frozen one by $(4-3x)M$.
In $\mathcal L f$ multiply this difference by the increment in $f$
when the bit changes from zero to one. For a child this increment is
$-\delta_c s-C$, and for a parent it is $-\delta_p s-P$.
On summing over stars, the terms with $\delta_c,\delta_p$ cancel
the term with $N-1$ in~\eqref{eq:qubit-tree-star}. Indeed, an active
parent of the outer bit contributes weight $z$ times its weight
and sees $N-1$ other active neighbors of that bit. Each active child
contributes with weight factor $1/z$. The remaining increments on
the edge $uv$ sum to $-w_u R$. Also
$\sum_u w_u J(s_u,a_u,k_u)=\sum_{u\text{ parent of }v}w_u J_2$
by summing over the active children and the active parent of each center.
Finally $G$ is increasing in every outer bit, so $\mathcal L G\ge L_2G$.
Together with $\sum_u w_u a_u=(b/z)W$ this gives
\[
 \mathcal L F
 \le -(A-zB_c-(b/z)B_p)W-
 \sum_{u\text{ parent of }v}w_u\big[R+\tau(L_2G-J_2)\big]\le0 .
\]
This proves~\eqref{eq:qubit-tree-f}.

\paragraph{Returning from a finite branch.}
Give the infinite regular tree integer heights, increasing by one toward
the chosen end, and delete all vertices of negative height. The remaining
tree has leaves at height zero and no top vertex. Run the same clocks on
the remaining edges. Let $p_t(x,y)$ be the probability of reaching
$y$ from a singleton $x$ by time $t$, and write $d(x,y)$ for
tree distance. Choose $z_*=(\sqrt b+z)/2$ and
$\alpha_j=z_*+(z-z_*)2^{-j}$. We claim that for a constant $K$
and integers $h_j=O_b((j+1)^2)$,
\begin{equation}\label{eq:qubit-tree-doubling}
 p_{2^j}(x,y)\le K\alpha_j^{-d(x,y)}
 \quad\text{if both endpoints have height at least }h_j .
\end{equation}
We may take $h_0=0,\ K\ge\max\{20,e^{4z}\}$.
To travel distance $d$ in unit time requires an ordered sequence
of $d$ arrows along the geodesic, whose expected count is $4^d/d!$.

For the induction put $T=2^j,\ h=h_j,\ \alpha=\alpha_j$.
Suppose $x,y$ have height at least $h+L$, $L\ge1$.
A path avoiding the cut at height $h$ is a path on the full tree,
so~\eqref{eq:qubit-tree-infinite} bounds its contribution.
To estimate paths that do visit the cut, write $B$ for the vertices
at height $h$ and $U$ for the vertices at height at least $h$.

For $a,w,c\in U$, the probability of a path from $a$ to $c$
via $w$ in one interval of length $T$ is at most
\[
 (1+4DT)p_T(a,w)p_T(w,c).
\]
Indeed, count the first arrival at $w$ and every later arrival by
an incoming arrow along an active path from $a$. Conditional on a
first arrival, the expected number of candidates is at most $1+4DT$.
At each such stopping time the chance of a continuation is at most
$p_T(w,c)$. This count allows the path to leave $w$ and return.

For a path still in $U$ at time $T$, split it there at $v\in U$.
Use the preceding bound in the half containing a visit to $w\in B$
and the induction hypothesis in the other half. If the path has
already ended by $T$, use the one-interval bound directly.
If the path is below the cut at time $T$, let $w$ be its ancestor
at height $h$. It must reach $w$ by $T$, then pass through $w$
again in the second interval. Each incoming arrow at $w$ in that
interval is a candidate for this return. The second half therefore
costs at most $4DT p_T(w,y)$, independently of the first half.
These cases bound the contribution of paths visiting the cut by
\[
 C_b(T+1)K^3\sum_{w\in B}\left(
   \alpha^{-d(x,w)-d(w,y)}
   +\sum_{v\in U}
    \left[\alpha^{-d(x,w)-d(w,v)-d(v,y)}
          +\alpha^{-d(x,v)-d(v,w)-d(w,y)}\right]\right).
\]
To sum over $v$, project it onto the geodesic between its two
neighbors in the displayed sequence. At distance $s$ from any
point of that geodesic there are at most $C_b b^s$ choices, and
the extra length is $2s$. Thus the sum costs at most
$C_b(1+d(w,y))$ or $C_b(1+d(x,w))$, since $b/z_*^2<1$.
Now project $w$ onto the geodesic from $x$ to $y$.
Every point of this geodesic has height at least $h+L$, so the
distance of $w$ from it is at least $L$. Writing $d=d(x,y)$
and choosing any $\eta\in(b/z_*^2,1)$, we obtain the bound
\[
 C_b(T+1)K^3(1+d)^2\eta^L\alpha^{-d}.
\]
Here the geometric sum over $s\ge L$ absorbs the extra factor $1+s$.
Since
$\sup_{d\ge0}(1+d)^2(\alpha_{j+1}/\alpha_j)^d\le C_b4^j$,
choosing $L=\lceil C'_b(j+1)\rceil$ makes the last bound at most
$(K/2)\alpha_{j+1}^{-d}$. The paths avoiding the cut contribute
at most the same amount. Taking $h_{j+1}=h_j+L$
proves~\eqref{eq:qubit-tree-doubling}.

\paragraph{The test.}
Embed the finite tree as the descendants of a vertex at height $H$.
Until that root is first occupied, the process started strictly below it
agrees with the one just analyzed. Fix a site $x$ at depth
$\lfloor H/3\rfloor$ and choose a set $S$ of $H$ descendants at
depth $\lfloor2H/3\rfloor$ for large $H$.
Taking $j=\lfloor c\sqrt H\rfloor$ with $c>0$ small ensures
$h_j\le H/3$. For each $y\in S$, apply~\eqref{eq:qubit-tree-doubling}
from $y$ to $x$ and from $y$ to the root. The chance of reaching
$x$ by time $2^j$ on the finite tree is at most the sum of these
bounds, hence at most $\exp(-\Omega_b(H))$.
The rate-five edge process is the discrete chain after a Poisson
number of steps of mean $5(n-1)2^j$, independent of the embedded
sequence. With probability at least $1/2$ this count exceeds
$(n-1)2^j$. Monotonicity of the event of ever hitting a site
therefore gives the same exponential estimate for every gate count
up to $(n-1)2^j$, after a factor of two. This includes
$n\exp(c_b\sqrt H)$ for a sufficiently small $c_b>0$.

Finally use the mixed support test of Theorem~\ref{th:dary-rand}.
Start the support at $x$ and accept if it meets $S$. By support--voter
duality and reversal invariance the probability of acceptance is at
most $\sum_{y\in S}\Pr[x\in D_T^{(y)}]$ at gate count $T$, for
either query order. Haar misses $S$ with probability at most
$4^{-H}$. This proves the claimed bias.
\end{proof}

\subsection{Proof of Theorem~\ref{th:moderate}}\label{app:proof-th:moderate}
\begin{proof}[Proof of Theorem~\ref{th:moderate}]
For $b\le Q$ use Theorem~\ref{th:randdiam}. Assume henceforth $b>Q$. Give each edge a rate-one Poisson clock. Equivalently, on each directed edge put independent arrows of rates $p$ and $1-p$, respectively replacing the destination bit by its OR and AND with the source bit. These have the same generator on configurations, because a crossing changes just one bit. This construction is increasing in the initial set. On deleting vertices, with all exterior bits fixed to zero, the remaining process is a lower bound. In particular restricted processes on disjoint subtrees are independent since they use disjoint incoming arrows, including at the boundary.

\paragraph{Transmission to a specified neighbor.}
At a vertex $v$ with target neighbor $w$ retain only the other $b$ neighbors, each with $b$ further neighbors frozen at zero. Stop at the first successful transmission from $v$ to $w$. Before success keep $w$ zero. The state is $(x,k)$, the center bit and number of other active neighbors. Write $G_x(k)=\mathbb E[e^{-\mu\tau}]$ for the discounted success probability ($e^{-\mu\infty}=0$). First-step conditioning, with $s=1-p$, gives
\begin{align*}
 \mu G_1(k)&=p(1-G_1(k))+(b-k+1)s(G_0(k)-G_1(k))\\
 &\quad +(b-k)p(G_1(k+1)-G_1(k))+kbs(G_1(k-1)-G_1(k)),\\
 \mu G_0(k)&=kp(G_1(k)-G_0(k))+k(b+1)s(G_0(k-1)-G_0(k)).
\end{align*}
Omit zero multiples. Missing neighbors or smaller degrees only improve the comparison. At success both endpoints are active. Thus, except on the first step of a simple path, the preceding active vertex supplies the start $(1,1)$ for the next step.

First suppose $b\le22$ for qubits or the strict polynomial condition holds. For some $\mu>0$, $g=G_1(1)$ satisfies $bg^2>1$. Under the strict polynomial condition even $G_1(0)\ge Q/(Q+1+b+(Q+1)\mu)$ suffices, by racing the success arrow against all possible deaths and discounting. For $Q=4$ take $\mu=1/10000$. Here is a reproducible integer check for $b\le22$. Form the matrix $A$ of the displayed system with unknowns ordered first by $x$, then by $k$, multiplied throughout by $50000$ after bringing variable terms to the left. Form $B$ by replacing column $(1,1)$ by the right side. For the ranges $2$--$10$, $11$--$16$, $17$--$21$, $22$, respectively,
\[
 100b(\det B)^2>m(\det A)^2,\qquad m=136,\ 138,\ 106,\ 101 .
\]
For clarity, the following recurrence verifies the inequalities without a linear solver. For each of $A,B$ start with $d=1$. At successive pivots $i$ replace the trailing entries simultaneously by
$(M_{ii}M_{jk}-M_{ji}M_{ik})/d$ for $j,k>i$, then set $d=M_{ii}$. If a pivot vanishes interchange with the first lower row having nonzero entry there. The square of the last entry is the squared determinant, by the minor identity for elimination. The system for $A$ is strictly diagonally dominant.

\paragraph{A recursive transmission estimate for qubits.}
We now replace the one-star estimate when $23\le b\le31$. Rescale time so that
the two arrow rates are $4$ and $1$, and put $D=b+1$ and
$\rho=4/(D+4)$. Give the source a target neighbor fixed to zero
until the first transmission, and $b$ other neighbors called helpers.
Each helper is the root of a finite descendant tree. Freeze every
exterior vertex at zero. Let $F_i$ be a lower bound for transmission
from an active source with $i$ helpers active and all other bits zero.
We use nondecreasing bounds valid for some common finite height. Each iteration below uses a larger finite tree. Its lower bound is obtained by restarting from states in which some active vertices are deliberately discarded.
Initially take $F_i=\rho$, by racing the transmission arrow against
all incoming AND arrows.

Keep the source active until the first of those arrows or a successful
transmission. The waiting time $\tau$ has rate $D+4$. During this wait
use independent stars at the helpers, retaining their $b$ children
and freezing all further descendants to zero. At a helper write
$(Y,m)$ for its bit and number of active children. Starting from
$(i,0)$, $i=0,1$, its rates are
\[
 0\to1:4(1+m),\quad 1\to0:b-m,\qquad
 m\to m+1:4Y(b-m),\quad m\to m-1:m(D-Y).
\]
Conditional on the wait, start $k$ stars with $i=1$ and $b-k$
with $i=0$. Write $j=\sum Y$ and
\[
 Z(Y,m)=Y F_m+(1-Y)F_1[1-(1-F_0)^m].
\]
This bounds from below the probability of a helper sending an OR arrow
while active to an inactive source held at zero. Indeed if the helper
is inactive, first use disjoint descendant trees to activate it. The
first success leaves it with at least one active child. Restart there
by the strong Markov property. Enlarging the common finite height by
two levels accommodates these uses of the preceding bounds.

Given an incoming AND arrow, with probability $j/D$ its tail is active
and the transmission bound is $F_j$. Otherwise the source dies.
Evolve the helper branches independently up to the first successful
return. Its probability is at least $1-\prod(1-Z)$. For a lower
bound on the number of active helpers then, also run a process in
which the $j$ initially active helpers only die, at their first incoming
AND arrows. Each sends to the source at rate $4$ until death. If this
simpler process succeeds, the actual first return is no later, with at
least as many helpers active as at the simpler return. The expected
continuation bound for the simpler return, counting failure as zero, is
$S_0=0$, $S_j=\rho F_j+(1-\rho)S_{j-1}$. On an actual return the
continuation bound is at least $F_1$. Applying the preceding domination
to the excess over $F_1$ gives the update
\[
 U_j=\frac jD F_j+\left(1-\frac jD\right)
      \bigl[S_j+F_1(1-\rho)^j\bigr],\qquad
 F'_k=\rho+(1-\rho)\mathbb E\left[
 U_j-\left(1-\frac jD\right)F_1\prod_{\rm helpers}(1-Z)\right].
\]
The continuation estimate is applied at the actual first return.
The simpler process only bounds its distribution, so this argument
does not condition a restarted experiment on future arrows.

\paragraph{Finite verification.}
The verifier in the source lines prefixed by \texttt{\%FAST} uses integers to evaluate the
update for $0\le k\le11$. After each update retain all earlier bounds
and extend by monotonicity to larger $k$. At $b=30$ six updates give $bF_1^2>1.0105$. At $b=31$ eleven updates give $bF_1^2>1.0016$. To evaluate the expectation,
conditional on $\tau$ let $a_i=\mathbb E_iY$,
$u_i=\mathbb E_i(1-Z)$, $y_i=\mathbb E_i[Y(1-Z)]$ in one star.
Then $j$ is a sum of independent binomials with parameters
$(b-k,a_0),(k,a_1)$, and
\[
 \mathbb E\left[\left(1-\frac jD\right)\prod(1-Z)\,\middle|\,\tau\right]
 =u_0^{b-k}u_1^k-
 \frac{(b-k)y_0u_0^{b-k-1}u_1^k+
 k y_1u_0^{b-k}u_1^{k-1}}D ,
\]
where a zero multiple is omitted.

Here are error bounds for reproducing the computation. In scaled
time $s=(D+4)\tau$, integrate over $[0,12]$, dropping a nonnegative
tail. On panels of width $1/110$ use closed Newton--Cotes quadrature with eight
equally spaced nodes and symmetric weights
$(751,3577,1323,2989,\ldots)/17280$ times the panel width.
For the integrand including $e^{-s}$ the eighth derivative has
absolute value at most $165^8e^{-s}$. Indeed the bracket in the update
is in $[0,1]$ since $Z\ge\rho$ for active helpers. Apply the eighth
power of the joint star generator in scaled time minus the identity
to the \emph{initial} row. In at most seven jumps there are at most
$11+7$ active bits, and the total rate before rescaling is at most
$4b+5b(11+7)$. The absolute row sum is thus at most $165$ at
each application. The remaining semigroup contracts the row norm.
The interpolation remainder has a product of eight distances at most
$7!/770^8$ (bound the distances on each side by consecutive multiples
of the spacing). Summing the panel errors costs at most
$e^{1/110}(165/770)^8/8<1\cdot10^{-6}$.

For completeness the script uses scale $10^{24}$ and rounds integer
quotients down. On each mesh step a single star generator times the
step has maximum absolute row sum below $0.4$, since its unscaled
exit rates are at most $(b+1)(b+4)$. The degree-$13$ Taylor step has
row error at most $e^{0.4}0.4^{14}/14!$ before rounding.
Each divided Taylor term incurs at most $70\cdot10^{-24}$ in row norm,
propagated by factors at most $0.4$. Thus even after $9240$ steps,
by contraction of the exact transition matrix, the error is below
$10^{-11}$ per distribution, also for the scalar exponential.
Replacing the $b$ independent rows in the bounded integrand costs
less than $10^{-9}$ pointwise. In forming each binomial law from
rounded powers, the sum of errors is at most
$2^b(2b+1)10^{-24}<2\cdot10^{-8}$ since the coefficients sum to
$2^b$. All remaining products are of numbers of modulus at most
$1+10^{-8}$ before the small integer factors. Even allowing
$10^6$ units of the last place per node and output for powers,
sums and products, the combined arithmetic error in the integral is
below $10^{-6}$. For $b=23,\ldots,31$ the required iteration counts are $2,3,3,3,4,4,5,6,11$. The script subtracts $5\cdot10^{-6}$ per update.

For this range put $g$ equal to the discounted transmission probability from the state with one active helper. Consequently $bF_1^2>1$ holds on a fixed finite helper tree.
By continuity it still holds with a small positive discount. Along
a long path in the return argument use this estimate except within
a fixed number of steps of the two ends, where the direct bound
suffices. Indeed a helper tree of fixed height is available at every
interior step that far from both the frozen parent and the leaves.
The finitely many direct factors only change $c_0$ below.

\paragraph{Return at a fixed time.}
Work in a descendant subtree with the parent frozen at zero. Write $P_t(v,w)$ for the probability of activity at $w$ starting from $v$. For a path of length $r$ from its root $z$ to a descendant $u$ or in reverse, the strong Markov property gives a discounted hitting probability at least $c g^r$ for some $c>0$, using the direct race near the two ends. Extra activations can be ignored by monotonicity. After arrival require no incoming arrow for one unit of time and then sample at an independent exponential time of parameter $\mu$, requiring no incoming arrow during this extra time as well. Equivalently, integrating over the sampling time after the hit gives
\[
 \int_0^\infty \mu e^{-\mu t}P_{1+t}(v,w)\,dt\ge c_0g^r .
\]
Indeed on hitting at time $h$ the part of the integral with $t\ge h$ contributes at least $e^{-\mu h-(b+1)}\mu/(\mu+b+1)$. Choose $r$ fixed so $c_0^2(bg^2)^r>3$. Integrating the outbound and inbound kernels separately and truncating the two integrals at a sufficiently large constant yields fixed $t_1,t_2\ge1$ with
\[
 \sum_{u:\,\dis(z,u)=r}P_{t_1}(z,u)P_{t_2}(u,z)\ge2.
\]
Use the subtree of height exactly $r$ for these choices.

Put $t_*=t_1+t_2$. There is $\delta>0$ such that a root of remaining height at least $r\lfloor t/t_*\rfloor$ started active is active at time $t$ with probability at least $\delta$. For $t<t_*$ require no incoming arrow. Otherwise run for $t_1$, retain the active depth-$r$ vertices, and apply induction in their disjoint subtrees over $t-t_*$. Thin each success independently to probability $\delta$. For the last $t_2$ retain only outcomes with exactly one success and attempt its return. The resulting lower bound is $2\delta(1-\delta)^{b^r}\ge\delta$ for small enough $\delta$.

\paragraph{Moving between collections of subtrees.}
At a vertex on the route choose a child branch away from the adjacent route edges. Use the $m=b^i$ descendants at distance $i+1$ through that child as a collection of separate roots. Call a collection ready if at least $\delta m/8$ roots are active. Consider two neighboring route positions (possibly the same vertex with different branches), with disjoint collections and parameters $i,i'$ differing by at most one. Suppose their roots have remaining heights at least $r\lceil t/t_*\rceil$. For a deterministic transfer time $t\le A^{i+1}$, with $A$ a sufficiently large constant, we can pass from a ready collection to a ready collection with failure probability at most $C e^{-c_1m}$.

To verify this, use successive time slots of length $2\max(i,i')+4$ and assign $J$ slots to each target root, in order. At a slot boundary take any active source root, using only the restricted processes started from the initially active source roots. The probability that none is available is at most $(1-\delta)^{\delta m/8}$ at each specified boundary. Given availability, follow the path to the specified target. Each step in one time unit has probability bounded below by a constant if we require a transmitting OR arrow and no other incoming arrows at the two sites. Keep the final bit active to the slot end by forbidding incoming arrows for the unused time. Conditional success is at least $\kappa^{i+1}$ for some $\kappa>0$. Choose $J=\lceil 2\kappa^{-i-1}\rceil$, and let $t$ equal the total slot time. This has the required exponential upper bound.

Stop attempts at a target after the first success. Evolve that target in its own restricted subtree until the terminal time. Its success probability there is at least $\delta$. None of these future incoming arrows is needed in later path tests, since no other path enters that subtree. Equivalently one can expose each such continuation immediately. If a source is absent, count the target as an artificial success and charge the exceptional event separately. In this experiment the conditional probability of terminal success at each successive target is at least $\delta(1-e^{-2})$. Binomial domination gives failure $e^{-\Omega(b^{i'})}$, and the union bound on all missing-source events adds at most $Jb^{i'}(1-\delta)^{\delta m/8}$. This proves the transfer estimate. Unused slots may be left idle in the construction.

\paragraph{Choice of heights and times.}
For a source and target take the paths from their ancestors of remaining height at least $h_0$ up to the tree root and back, choosing the closest such ancestor at either end. Pad the middle by repetitions of the root to obtain positions $j=0,\ldots,2H$. There is room to choose the required child branches, avoiding adjacent route edges and using distinct branches for consecutive copies of the root. Let $k=\min(j,2H-j)$ and take
\[
 i_j=i_0+\lceil\log_b\log(k+3)\rceil .
\]
The transfer times and collection sizes now depend only on $j,H$. The sum of failure bounds is at most $1/2$ for a large fixed $i_0$, since $b^{i_j}\ge b^{i_0}\log(k+3)$. Each route vertex has remaining height at least $\min(H,h_0+k)$. For all sufficiently large $H$, choosing $h_0$ sufficiently large ensures that after descent by $i_j+1$ the remaining height suffices for both adjacent transfer times, since $A^{i_j+2}$ is bounded by a fixed power of $\log(k+3)$ times a constant. The finitely many smaller heights follow from Theorem~\ref{th:rand-profile} by enlarging constants.

Both endpoint collections have bounded size and lie a bounded distance from the prescribed sites. In fixed initial and final time intervals, finitely many prescribed OR arrows and suppression of competing incoming arrows suffice to fill the first collection and, respectively, reach the target from any active root of the last. Each event has uniformly positive probability. Thus at one deterministic time $t=O(H(\log(H+2))^a)$ every off-diagonal transmission probability is bounded below by a constant.

The corresponding random list has Poisson length of mean $Et$. Applying the preceding amplification argument to independent such lists gives voter nonconsensus probability $\le\eps/(4n)$ per singleton after a Poisson number of gates of mean $M=O(Et\log(n/\eps))$. The fixed-length nonconsensus probability is nonincreasing. Since a Poisson variable of mean $M$ is at most $\lceil2M\rceil$ with probability at least $1/2$, the fixed length $\lceil2M\rceil$ suffices for the mixed sector. For the same-type sector apply Theorem~\ref{th:two-run}.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:middle-new}}\label{app:proof-lem:middle-new}
\begin{proof}[Proof of Lemma~\ref{lem:middle-new}]
We use the estimates in
\texttt{PolynomialInK} and \texttt{LogLogPolynomialInK} under
\texttt{RandomEdges}. We explain how they
combine. First, a distribution of spanning trees exists with edge
marginals at most $2/c$. Indeed for any nonnegative edge costs, at
threshold $t$ let $r(t)$ be the number of components on edges costing
at most $t$. If $r(t)>1$, at least $c r(t)/2$ edges cost more than $t$.
Integrating the bound for $r(t)-1$ bounds the minimum spanning tree cost
by $2/c$ times the sum of costs. Separation of the convex hull of tree
incidence vectors from the coordinatewise upper bounds proves the claim.

On each tree take a depth-first traversal, recording a vertex on entry
at even depth and on exit at odd depth. Successive recorded vertices
are at distance at most three and each tree edge is used at most twice.
Take overlapping intervals of this order, enlarging them by the short
connecting paths. For an integer $M=O_q(\log(2k))$ they can be taken
of size between $2M$ and $9M+1$ when the system is large enough.
The local cost of a region $B$ is at most
$C(q) k|B|$ times the sum of gate defects on its connecting edges
(\texttt{Drel\_regionCE\_le\_edgeDE}, using $\delta_q\ge1/5$).
Each edge is charged boundedly often on a tree. Averaging over the
packing and using~\eqref{eq:app-edge-drop} now costs
$O_q((E/c)kM)$ times the one-step entropy drop. In ordinary sectors
gluing gives contraction immediately.

For mixed sectors one must also compare with the independent twirl.
On the harmonic component start with the simultaneous Bell bounds of
Lemma~\ref{l:seed}. The scaled pairing weight on a set of size $a$
is $q^a$ times its Bell probability. A proper nonempty set is crossed
with probability at least $c/E$. The crossing recursion of
Lemma~\ref{l:move} averaged over the edge contracts the transient
part of its barrier by at least $9c/(25kE)$ per step. Thus the
initial prefactor $D_0$ in the Bell bound can be absorbed on all
sets of size at most $L$ after
$\lceil(25kE/(9c))(\log D_0+2L\log q)\rceil$ steps.
Use $v=b^2/16$. The cutoff $L$ is chosen so the discarded term in
the transported defect is at most $v/2$; it is
$O_q(\log(2nk/b))$. The weighted block bound
\texttt{sum\_latIndepCE\_blocks\_le} adds the local Bell defects
to the ordinary-sector inequality. Unrolling their one-step
recursion with the same coins as in Lemma~\ref{l:walk} charges
the sources to edge defects. With the cap in force, the resulting
estimate \texttt{Drel\_mixed\_le\_of\_cap} gives entropy at most $v$
after another
\[
 \left\lceil\tfrac{41}{5}\,a_0(E/c)\log(2Z/v)\right\rceil,\qquad
 a_0=3C_{\rm loc}(q,\delta_q)k(9M+1),\quad
 Z=12n^4 a_0 k\log q
\]
gates. Here $C_{\rm loc}$ denotes the path comparison constant
\texttt{locC}. The final contraction reduces squared off-diagonal
error by $b^2/k$ before reassembling the sectors. When $n<L$ the
direct Hilbert--Schmidt estimate takes the place of this decomposition.
The formal bounds \texttt{aFwdLe\_of\_seed\_polyK} and
\texttt{two\_mul\_pkCount\_le} give respectively the error and the
stated numerical majorant for the sum of these integer counts.

For the alternative estimate form the classes at $\kappa_j=2^jc$.
Use them in decreasing order of $j$, writing $\rho_j=\log r_{\kappa_j}$.
A class need not induce a connected subgraph. Instead, use the tree
packing with congestion $O(1/\kappa_j)$ on edges internal to a class.
Stop a transported label on leaving its class or filling it.
The two inputs \texttt{level\_step} and \texttt{level\_change}
are as follows. The entropy plus a positive weighted sum of transported
defects contracts by $1-\gamma\kappa_j/E$ down to a floor proportional
to $r_{\kappa_j}$, where $\gamma^{-1}=O_q(k L_k)$.
Changing the family of blocks costs a factor two and an additive
multiple of the finer class count. The floor accounts for blocks
meeting a crossing or filling a class. Consequently the logarithmic
costs from changing scale are bounded, after division by $\gamma^{-1}$, by
\[
 \sum_j\frac{E}{2^jc}(\rho_{j+1}-\rho_j)
 \le 4X[1+\log(1+\log n)]+E/c .
\]
Indeed up to $j_0=\lceil\log_2(1+\log n)\rceil$ each summand is
at most $2X$. Thereafter bound its prefactor by
$E/[c(1+\log n)]$ and telescope. The constant cost per scale sums
geometrically. At the final scale the cutoff and precision cost
$O_q((E/c)(1+\log L+\log(1/v)))$ in the same units.
This proves the alternative via \texttt{engine\_decay\_explicit}
and \texttt{aFwdLe\_of\_seed\_logLog}. If the required cutoff exceeds
$n/4$, then $\log n=O_q(\log(2k/\eps))$ and the first estimate suffices.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:countnew}}\label{app:proof-prop:countnew}
\begin{proof}[Proof of Proposition~\ref{prop:countnew}]
Use the swap signs of Lemma~\ref{lem:swaplower}, and write $a=q/(q^2+1)$.
To obtain the accuracy bound we use a minorant for the excess
of the product of swap signs on $A$ over its Haar mean.
For $1\le r<n$ set
$h_r=(q^r+q^{n-r})/(q^n+1)$ and let
$u_r=(q^{n-r}-q^{r-n})/(q^{n-1}-q^{1-n})$.
Then $u_1=1$, $u_n=0$ and $a(u_{r-1}+u_{r+1})=u_r$.
On a set containing $v$ start with the minorant $u_r/3$ for $1-h_r$,
and on a set omitting $v$ use $u_{n-r}/3$. A crossing away from $v$ preserves this
minorant by the recurrence. At $v$ only the enlarged set contributes,
and $a u_{r+1}/u_r\ge a^2$ for $r\le n-2$.
For $r=n-1$ shrinking gives $a u_2/3$ at the exceptional crossing. Complementation handles sets omitting $v$.
Here $u_2/u_{n-1}\ge1$ for $n\ge3$. The empty and full sets have
minorant zero. Induction therefore gives the sign excess at least
$a^{2t_v}/3$. Average over schedules, divide by two, and apply Jensen.
Averaging the gate and precision bounds gives the joint estimates.

For the size bound, condition on the schedule and set $X=\sum_v X_v$.
All sign products on $A$ have means at least $\prod_{i\in A} b_i$.
Initially $b_i=1$. At an edge $ij$ replace both entries by
$a(1+b_i b_j)$. This follows from the swap recursion, since
$a(1+z)\le\sqrt z$ on $[q^{-2},1]$ and $b_i\in[1/q,1]$.
Each new excess above $1/q$ is at least the sum of the two old
excesses divided by $q^2+1$. The product of all excesses decreases by
at most a factor $((q^2+1)/2)^2$ per gate. Hence
\[
 \EE X\ge n/q+g,\qquad g=n(1-1/q)(2/(q^2+1))^{2M/n}.
\]
Pull the statistic back through one gate. It is a nonnegative linear
combination of sign products with load at each site at most one.
If the split terms have total weight $\kappa\le2$, conditioning on
the preceding signs gives two possible values at distance at most
$2\kappa$ (only the two endpoint signs can flip together). Hoeffding's
lemma costs at most $\lambda^2\kappa$ in the log moment generating
function. The conditional mean has the same load bound, since the
new endpoint loads are at most the common load plus $a$ times the
two split loads. Total weight drops by $(1-2a)\kappa$.
It starts at $n$ and ends at $\EE X\ge n/q$, since the initial signs
are all positive. Telescoping gives $\log\EE e^{\lambda(X-\EE X)}\le\lambda^2 V$
with $V=(n-n/q)/(1-2a)=n(q^2+1)/(q(q-1))$.
Under Haar the signs have the independent law of mean $1/q$
conditioned on positive product, an event of probability at least $1/2$.
Testing $X\ge n/q+g/2$ gives total error at most $3e^{-g^2/(16V)}$
uniformly in the schedule. Thus
\[
 \frac{n(q-1)^3}{16q(q^2+1)}
 (2/(q^2+1))^{4M/n}\le\log\frac3{1-\eps}.
\]
The coefficient of $n$ is at least $1/160$. This proves the claimed
size bounds using $M\le nt/2$ for a depth-$t$ circuit. Substituting
that inequality directly also gives the fixed-schedule bound for
$t\ge1$, since $4^t(q-1)(q+1)^2 q\ge8(q^2+1)$ for $q\ge2$.
At $t=0$ use the event $X=n$ and Hoeffding's inequality under Haar
to get $1-\eps\le2\exp[-n(1-1/q)^2/2]$.
\end{proof}

\subsection{Proof of Theorem~\ref{th:ext-sharp}}\label{app:proof-th:ext-sharp}
\begin{proof}[Proof of Theorem~\ref{th:ext-sharp}]
\emph{The weak relative minimum.}
The upper bounds for the minima are the uniform-pair estimates of Sec.~\ref{supp:constants}. To prove the weak relative lower bound let $P$ be the one-step sign kernel in positive parity, with stationary law $\pi_+$. It is an average of orthogonal projections. Write $h=1/q$, $\chi_A(x)=\prod_{i\in A}x_i$, $f_A=\chi_A-\mathbb E_{\pi_+}\chi_A$, and $F=\sum_i f_{\{i\}}$. Conditioning independent signs of mean $h$ on their product gives
\[
 m_j=\mathbb E_{\pi_+}\chi_A=(h^j+h^{n-j})/(1+h^n),\qquad j=|A|.
\]
Thus $\|F\|_2^2=n(1-h^2)+O_q(n^2h^{n-2})$. The Dirichlet form $\langle F,(I-P)F\rangle$ is the same on every graph by permutation symmetry of $F,\pi_+$. On one edge the sum of its signs is projected to $\eta(1+x_ix_j)$. Its squared residual under independent signs is $2(1+h^2)-2\eta^2(1+h^2)=2v(1-h^2)$, with correction $O_q(h^{n-2})$ under conditioning. Hence for $t=O_q(n\log n)$, Jensen's inequality for the spectral measure gives
\[
 \langle F,P^t F\rangle\ge \|F\|_2^2
 (1-2v/n+O_q(h^{n-2}))^t.
\]
To turn this into a return probability, use the nonnegative expansion of $P^t F$ in the $f_A$ from Proposition~\ref{prop:two-cuts}. For $0<j<n$, $f_A(+)\ge1-\eta$, while
\[
 |\langle F,f_A\rangle|=
 |j m_{j-1}+(n-j)m_{j+1}-n m_1m_j|
 \le C_q
\]
by substitution, since $j h^{j-1}+(n-j)h^{n-j-1}$ is bounded. Consequently $P^tF(+)\ge c_q\langle F,P^tF\rangle$. Reversibility and Cauchy--Schwarz give
\[
 \frac{P^{2t}(+,+)}{\pi_+(+)}-1
 \ge \frac{(P^tF(+))^2}{\|F\|_2^2}
 \ge c'_q n\exp(-4vt/n-o(1)).
\]
The all-positive outcome is available even on lists missing sites, since the two copies of a pure product input already have those signs and the swap test measures only the signs. Rounding the design time up to an even integer proves the lower bound.

\paragraph{A common lower bound for additive error.}
The same calculation of the mean also yields a sharp additive obstruction
on every connected graph. Start the sign process from the positive
string, as in the two-copy swap test, and use $F$ from the weak
relative lower bound. For fixed $\xi>0$ and
$T\le(1-\xi)n\log n/(4v)$, that calculation gives
\[
 \mathbb E_+F(X_T)=P^TF(+)
 \ \ge\ c_q n\exp(-2vT/n-o(1))
 \ \ge\ c'_q n^{(1+\xi)/2}.
\]
The variance estimate must account for the randomness of the edge list.
Expose each edge and its sign update together, using the Doob martingale
of $F(X_T)$. For any remaining time $l$, changing at most two signs
changes $P^lF$ by at most four. Indeed, as in
Proposition~\ref{prop:two-cuts}, propagate the singleton characters
backward through the remaining list using shared, uniform choices
of which endpoint supplies membership of both endpoints at each edge.
The resulting sets stay disjoint and the weights never exceed one.
At most two characters change, each by at most two. This holds after
averaging over the choices and over the remaining list as well.
Hence conditional on the past, every possible next martingale value
lies within four of the value of $P^lF$ on the current signs.
The bounded-difference inequality therefore shows that
$F(X_T)$ exceeds half its displayed lower bound with probability
$1-o(1)$, because $n^{1+\xi}\gg T$.
Under Haar its mean is zero and its variance is $O_q(n)$.
The test distinguishes with bias $1-o(1)$, even with just two
forward calls and without any assumption of site coverage.

\paragraph{The strong relative minimum.} Test whether the support of a uniformly chosen one-site traceless operator still has size one. The restriction of one support update to singletons, killing on exit, is a symmetric positive semidefinite matrix. It is the identity off the chosen pair and has both rows equal to $(1,1)/(q^2+1)$ on that pair. The average matrix has Rayleigh quotient $1-2v/n$ on the constant vector. Jensen's inequality now bounds the probability of never leaving size one in $T$ gates from below by $(1-2v/n)^T$. The Haar probability of ending there is $n(q^2-1)/(q^{2n}-1)$, giving the second minimum.

\paragraph{The strong relative maximum.}
For a connected graph with $E$ edges the averaged two-copy projection off Haar has norm at most $1-(1-\eta)/E$. Indeed, on the span of the local swap products, pass to the quotient by the identity and full swap. Each proper nonempty product encounters at least one crossing edge, whose two coefficients sum to $\eta$. The column-sum bound controls the eigenvalues, and the averaged operator is positive and self-adjoint. For the orthogonal complement decompose each site's operator space into the span of its identity and swap and its orthogonal complement. Every summand with a nonempty set of complementary factors is killed by any edge meeting that set, and preserved as a subspace by all other edges. Its norm bound is $1-1/E$. The same latter estimate holds at order one. As in Theorem~\ref{th:rel-sharp}, after $O_q(E\log n)$ gates giving weak relative error one, the remaining relative error is at most $2q^{2n}(1-(1-\eta)/E)^t$ after $t$ more gates. Use $E\le n(n-1)/2$.

For the reverse inequality number the path from its free end and start the support there. For nonempty support $S$ put $g_i(S)=q^{-i}\one\{S\subseteq[ i ]\}$, including $g_0=0$. Only edge $(i,i+1)$ can change this event. If the pair is nonempty it is resampled on the inner site alone with probability $1/(q^2+1)$. Thus the support kernel $K$ obeys
\[
 Kg_i=(1-1/E)g_i+\frac{\eta}{2E}(g_{i-1}+g_{i+1}),\qquad 1\le i<r.
\]
For $G=\sum_{i=1}^{r-1}\sin(\pi i/r)g_i$, dropping the nonnegative term at $r$ gives $KG\ge\mu G$, with $\mu=1-(1-\eta\cos(\pi/r))/E$. Since $G(\{1\})\ge c_q/r$ and $0\le G\le\one\{S\subseteq[r]\}$, the probability to end inside the path is at least $c_q\mu^T/r$. Haar gives $(q^{2r}-1)/(q^{2n}-1)$. Taking $r\to\infty$ with $r=o(n)$ proves the claimed maximum.

\paragraph{Why the strong measurable maximum is smaller.}
In the voter process each crossing changes the total number of ones by an independent sign of mean $v$. Simply allowing a mean wait of $E$ gates at every crossing gives $En/v$. We show that at least $(\sqrt{2E}-o(n))/v$ of these crossings can be omitted from this time estimate on paths to full occupancy. They take place while a dense region changes from nearly empty to nearly full.

Fix $0<\delta<1/10$. Partition the vertices into parts as follows. Begin with a single part. At stage $j$ split any part admitting a cut with both sides of size at least $\delta n$ and fewer than $a_j n^2$ internal edges across the cut. Stop if none exists. Choose the positive constants $a_j$ in advance, with $a_{j-1}/a_j=\delta^4$ and $a_{\lceil1/\delta\rceil}=\delta^2$, starting at $j=1$. There are at most $1/\delta$ parts. At the stopping stage write $a=a_j$. The total number of edges between parts is at most $2\delta^4 a n^2$. If the parts of size at least $\sqrt\delta\, n$ have total size $M$, then
\[
 E\le M^2/2+\sqrt\delta\,n^2+2\delta^4 a n^2,\qquad
 M\ge \sqrt{2E}-O(\delta^{1/4}n).
\]

Expose the embedded chain of crossings until consensus, starting at any singleton. Conditional on the current state the crossing edge is uniform on the cut, the sign is independent of it, and the waiting time is geometric with parameter $|\partial D|/E$. Call a crossing fast if $|\partial D|\ge a n^2$ immediately before it. With failure probability $o(n^{-3})$ the following estimates hold simultaneously. There are at most $2n/v$ crossings up to rounding. On any interval of these crossings the sum of signs differs from $v$ times the interval length by at most $n^{2/3}$. This also holds if we count only crossings internal to any one specified part. Finally at most $4\delta^4 n/v+O(n^{2/3})$ fast crossings run between parts. For the first two estimates extend the independent signs after stopping and apply Hoeffding's inequality, or the bounded-increment martingale inequality for the internal counts, and take a union bound over intervals and parts. The last estimate follows from the same martingale inequality since the conditional probability of a fast crossing between parts is at most $2\delta^4$.

On extinction the number of crossings is $O_q(n^{2/3})$. On full occupancy the total is $n/v+O_q(n^{2/3})$. In each large part of size $m$ take the interval from the last visit to $\lceil\delta n\rceil$ ones before its first visit to $\lfloor m-\delta n\rfloor$ ones, skipping a part if the latter level is no larger. All crossings in that interval are fast by the stopping rule. The net increase is at least $m-2\delta n-2$. There are at most $1/\sqrt\delta$ such parts. Summing over them counts each internal crossing at most once and each crossing between parts at most twice. If $N_f$ counts all fast crossings, the estimates just proved give
\[
 M-O(\sqrt\delta\,n)\le vN_f+O_q(\delta^4 n)+O_{q,\delta}(n^{2/3}).
\]
Thus on either outcome the number of other crossings is at most
$(n-\sqrt{2E}+O_q(\delta^{1/4}n)+O_{q,\delta}(n^{2/3}))/v$.

Conditional on the embedded path, the waiting times are independent. The fast ones have mean at most $1/(2a)$ and the others have mean at most $E$. Their sum exceeds its mean by at most $O_q(E n^{2/3})$ except with probability $o(n^{-3})$, by the exponential moment bound for geometric variables (after division by $E$ they have uniformly exponential tails). This proves the uniform time bound
\[
 \frac{E}{v}(n-\sqrt{2E})+O_q(\delta^{1/4}n^3)+o_{q,\delta}(n^3).
\]
The mixed-query comparison in Theorem~\ref{th:influence} applies since the nonconsensus probability from each singleton is $o(n^{-3})$ and its eventual fixation probability is $I_{\rm H}$. Same-type tests need only $O_q(E\log n)$ gates by Theorem~\ref{th:two-run}. First let $n$ tend to infinity and then let $\delta$ decrease to zero. Maximizing $x^2(1-x)/2$ at $x=2/3$, where $x=\sqrt{2E}/n$, gives the claimed coefficient.

For strong measurable error start the voter at the free endpoint. Until extinction or first entry to the clique the occupied set is a prefix. At each gate it grows or shrinks by one with probabilities $p/E$ and $(1-p)/E$, where $p=q^2/(q^2+1)$. Continue the independent increments after stopping. Their mean is $v/E$ and their variance is at most $1/E$. For any fixed $0<\delta<1$, in $\lfloor(1-\delta)Er/v\rfloor$ steps the probability of reaching the clique is $O_q(1/(\delta^2 r))$ by Kolmogorov's maximal inequality for the centered sums. Reaching it with constant probability therefore requires $(1-o(1))Er/v$ gates. With $r\sim n/3$ this gives a lower bound of $(2/(27v)-o(1))n^3$, or about $0.123n^3$ gates for qubits.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:weak-uniform-upper}}\label{app:proof-prop:weak-uniform-upper}
\begin{proof}[Proof of Proposition~\ref{prop:weak-uniform-upper}]
In the tilted process of Theorem~\ref{th:two-run}, assign a part of size
$i$ and sign $s$ the weight
\[
 f(i,s)=\frac{g_i}{1+s u^i},\qquad
 g_i=1+u^i(b i-1),\qquad u=1/q.
\]
Empty parts have weight zero. Each nonempty weight is between $1/3$
and $3$, since $1/2\le g_i\le3/2$. Write $Y$ for the sum of the
weights and $a=1-\eta$.

Suppose the chosen edge joins parts $(i,s)$ and $(j,t)$. We claim
that the expected decrease of $Y$, conditional on this edge, is at least
\[
 a(1-\delta_q)f(i,s).
\]
Either part may be listed first. To check the claim put $x=u^i$,
$y=u^j$, and $F(i,j)=g_i(1+t y)+g_j(1+s x)$, with $s,t$
fixed when the sizes change. The tilt multiplies each transition
probability by the ratio of the new and old products of $1+s u^i$.
Hence the expected decrease times $(1+s x)(1+t y)$ is
\[
 D=F(i,j)-a g_{i+j}
       -\tfrac{\eta}{2}\big(F(i-1,j+1)+F(i+1,j-1)\big).
\]
An empty negative part has zero transition probability and the
corresponding $F$ vanishes. Substitution gives
\[
 D/a-g_i(1+t y)
 = x(2-b i(1+y))+y(1-t)+xy(s-1)(b j-1).
\]
The desired inequality $D/a\ge(1-\delta_q)g_i(1+t y)$ is hardest
at $t=+1$, since $\delta_q g_i\le1$. Also
$(1+u)(b j-1)_+\le j-1\le q^{j-1}-1$, so
\[
 \frac{D}{a(1+y)}-g_i
 \ge x\left(\frac{2-2y(bj-1)_+}{1+y}-bi\right)
 \ge x\left(\frac2{1+u}-bi\right)
 \ge-\delta_q g_i.
\]
For $q=2$ the maximum defining $\delta_q$ is that of
$(i-4)_+/(3\cdot2^i+i-3)$, attained at $i=6$.
For $q\ge3$ the positive numerator divided by $q^i$ is an upper
bound, decreasing for $i\ge4$. At $i=4$ this is $1/162$
for $q=3$ and at most $2/4^4$ otherwise. At $i=3$ it vanishes
for $q=3$, equals $1/320$ for $q=4$, and is at most $1/125$
for larger $q$.

Contract each part, root a spanning tree of the contracted graph and
charge each tree edge to its child. All remaining edges have nonnegative
expected decrease. For $0<\theta\le1$ a crossing changes $Y$ by at
most six, so Taylor's inequality adds at most $C\theta^2$ to the
linear bound on $\mathbb E[\exp(\theta(Y'-Y))]$ on each crossing.
Since each child weighs at least $1/3$, for $\theta\le\theta_0=1/\log n$
and large $n$, the same tree argument gives
\[
 \widetilde{\mathbb E}\big[e^{\theta Y'}\mid X\big]
 \le \exp\big(\theta(1-\alpha/E)Y+3\theta\alpha/E\big),
 \qquad \alpha=a(1-\delta_q)-3C\theta_0>0 .
\]
Iterating at geometrically decreasing arguments and using $Y_0\le3n$
gives, for $L=\lceil E\log n/\alpha\rceil$,
\[
 \widetilde{\mathbb E}e^{\theta_0Y_L}
 \le \exp\big(3\theta_0+3n\theta_0 e^{-L\alpha/E}\big)
 \le e^{6\theta_0}.
\]

To pass from this small exponential moment to the required one, let
$r$ be the number of nonempty parts minus one. At every step $r$
decreases by one with probability at least $b^2r/E$ by the merge bound
in Theorem~\ref{th:two-run}. Thus the conditional expectation of
$\binom{r'}j$ is at most $(1-jb^2/E)\binom rj$ for $1\le j\le r$.
With $z=16q^8$, after $M=O_q(E\log\log n)$ further steps we get
\[
 \widetilde{\mathbb E}\big[z^{r_{L+M}}\mid X_L\big]
 \le \big(1+(z-1)e^{-Mb^2/E}\big)^{r_L}
 \le e^{\theta_0Y_L},
\]
where $M$ is chosen so that $3(z-1)e^{-Mb^2/E}\le\theta_0$.
The upper and lower Choi comparisons in Theorem~\ref{th:two-run}
therefore give relative error at most $e^{6\theta_0}-1=o(1)$,
including schedules with untouched sites. This proves the claimed count.
\end{proof}

\subsection{Proof of Theorem~\ref{th:split}}\label{app:proof-th:split}
\begin{proof}[Proof of Theorem~\ref{th:split}]
The proof of Theorem~\ref{th:ext-sharp} gives the lower bound. We construct a graph on which the central clique rapidly seeds the other cliques. Local relaxation then takes almost all the time. We compare the counts of signs and occupied sites within groups of interchangeable vertices. Finally, we average over the sites the list has missed, since a typical list can still miss many sites at this time.

\paragraph{A central clique and smaller peripheral cliques.}
Write $L=\log n$. Use a central clique of $k=\lfloor nL^{-4/5}\rfloor$
vertices and partition it into $\lceil L\rceil$ blocks as evenly as
possible. Partition the remaining vertices into $\lceil L^{6/5}\rceil$
cliques, again as evenly as possible. Assign these peripheral cliques
evenly to the central blocks, joining each peripheral clique to its
assigned block by all possible edges. There are no other edges.
Write $d=nL^{-9/5}$ and $r=nL^{-6/5}$. Block sizes are
$(1+o(1))d$, peripheral clique sizes are $(1+o(1))r$, and
\[
 E=(1+o(1))nr/2,\qquad
 \Delta=(1+o(1))k,\qquad \min_x\deg(x)=(1+o(1))r.
\]
Indeed the central clique contributes $O(k^2)=o(nr)$ edges and the
joins contribute $O(nd)=o(nr)$. A central site has $O(n/L)=o(k)$
neighbors outside its clique. The construction lets activity multiply
quickly in the center while almost all gates act on the periphery.

Fix $\xi>0$ small. We will use a total of $(1+2\xi)nL/(4v)+o(nL)$ gates. The first step is to treat the missing sites carefully. At this time their expected number can still diverge. Giving their locations to the tester would change the problem.

\paragraph{Conditioning on the untouched sites.}
Let $J$ be the set of sites never used. For some $\nu>0$ and every fixed set $B$,
\[
 \Pr(B\subseteq J)\le n^{-(1/2+2\nu)|B|}
 \quad\text{if } |B|\le n^{1/2}.
\]
Indeed at least $|B|(\min_x\deg(x)-|B|)$ edges touch $B$, and $(1+2\xi)/(2v)>1/2$. Thus $|J|\le n^{1/2-\nu}$ with high probability. Fix any such $J$ of positive probability. The remaining graph $H$ has the same asymptotic degree and size estimates, with edge count $E'\sim E$. The list is uniform on $H$ conditioned to cover every vertex. We prove that the sign and nonempty support kernels of this conditional list converge in maximum row variation to their respective Haar laws. All estimates are uniform in $J$.

At each step propose a fresh uniform edge of $H$, independently. It can be retained or replaced by an exceptional draw as follows. Given the prefix and $l$ positions left including this one, let $B$ be the sites still required. Draw the other $l-1$ positions provisionally with probability proportional to the fraction of edges which would complete coverage of $B$ together with them. If all of $B$ is covered in those positions, keep the independent proposal. Otherwise draw uniformly among edges covering the missing one or two sites. Discard the provisional list. This generates exactly the conditional next-edge law. The decision to replace is independent of the proposal. We need two estimates.
\begin{enumerate}[label=(\roman*)]
\item During the first $o(nL)$ steps, each edge has conditional probability $(1+o(1))/E'$, uniformly in the prefix.
\item Over the whole list, the expected number of replaced positions involving any given vertex, counting both discarded and substituted edges, is $O(n^{-1/2-\nu})$.
\end{enumerate}
For (i), consider a uniform list of length $l-1$ required to cover a specified set. If $x$ is an additional vertex, each list missing it has at least $l-1-n$ positions outside a fixed set of coverage witnesses. Change one such position to an incident edge. The new list has just one occurrence of $x$, hence at most $E'$ preimages counting the choices. The probability of missing $x$ is at most $E'/((l-1-n)\deg_H(x))=O(1/L)$. Adding back at most two requirements proves (i) by comparing the numbers of completions.

For (ii), the chance of an exceptional draw is precisely the conditional chance that this position is the only occurrence of at least one of its endpoints in the completed list. Write $T$ for the total length. Among covering lists with exactly one occurrence of $x$, change $j-1$ positions outside a fixed witness set containing that occurrence to incident edges. Each resulting list has at most $j(E')^{j-1}$ preimages. Thus the probability that $x$ occurs just once is at most
\[
 \left(\sum_{j=1}^{T-n+1}\binom{T-n}{j-1}
       \frac{(\deg_H(x)/E')^{j-1}}{j}\right)^{-1}
 =O(n^{-1/2-2\nu})
\]
by integrating the binomial expansion, decreasing $\nu$ if necessary. The expected number of exceptional draws is at most $O(n^{1/2-2\nu})$. When one endpoint is required, the other is uniform among its neighbors. This and the independent proposal bound give (ii), since the minimum degree is of order $n/L^{6/5}$.

\paragraph{Growing the support.}
Set $Q=q^2,\ p=Q/(Q+1),\ s=1-1/Q$. We first work with the support process. In this initial stage all the counting estimates below for uniform edges hold with factors $1+o(1)$ by (i). We absorb such factors in the strict drift bounds, and use $E'$ in place of $E$.

We claim that from every nonempty support, after $4u$ gates, with
$u=\lceil nL^{4/5}\rceil$, every central block and every peripheral
clique has at least $n/L^2$ occupied vertices with probability $1-o(1)$.
Let $\beta=L^{-1/20}$, and let $X$ be the number of occupied central
sites. While $X=0$ the support is nonempty on the periphery, so each
gate has probability at least $pd/(3E')$ of producing a central site.
Thus the center is reached by time $u$ with high probability.

While $1\le X=x<K=\lceil\beta k\rceil$, write $p_+,p_-$ for the
conditional probabilities of increasing and decreasing $X$. Then
\[
 p_+\ge \frac{vx(k-x)}{2E'},\qquad
 p_-\le \bigl(x(x-1)+O(xn/L)\bigr)/E',
 \qquad p_-/p_+\le \rho_n=o(1).
\]
The lower bound counts internal pairs with one occupied endpoint.
Internal pairs can decrease $X$ only when both endpoints are occupied.
The stopped supermartingale $\rho_n^X$ bounds the probability of
hitting zero first by $\rho_n$. Moreover $1/X$, set to zero when
either boundary is reached, contracts in conditional expectation by
a factor at most $1-c_q k/E'$. For $x\ge2$ the gain from a decrease
is at most $p_-/[x(x-1)]$, while the loss from an increase is at least
$p_+/[x(x+1)]$. At $x=1$ the killing rule gives the same estimate.
The probability of still being inside after $u$ more gates is at most
$K e^{-c_q uk/E'}=o(1)$. Hence $X$ reaches or exceeds $K$
by time $2u$ with high probability.

For any of the counts considered in this growth argument, the actual
change over every interval of the first $4u$ steps differs from its
accumulated conditional drift by at most $n^{2/3}$, simultaneously
with high probability. This follows by the bounded-increment martingale
inequality and a union bound over the intervals and the
$O(L^{6/5})$ counts. In particular $X$ stays above $K/2$ once
it has reached $K$, by applying the estimate to a putative downcrossing
in the region of positive drift.

Take $c=1/100$. While a central block contains $y\le 2c\beta d$
occupied sites, its count has drift at least
\[
 \bigl[p(X-y)(d/3-y)-2ky\bigr]/E'
 \ \ge\ c'\beta kd/E'
\]
for a fixed $c'>0$, once $X\ge K/2$. The positive term counts
edges from an occupied central site outside the block to a vacant
site inside it, and the loss is bounded by the probability of touching
an occupied site inside it. Thus each block reaches $2c\beta d$
by time $3u$ and stays above $c\beta d$ thereafter, up to $4u$.
Likewise, while a peripheral clique has $y\le 2c^2\beta d$ occupied
sites, its drift after $3u$ is at least
\[
 \bigl[pc\beta d(r/3-y)-2ry\bigr]/E'\ge c''\beta dr/E' .
\]
The same interval estimate proves the claim, since $ur/E'\to\infty$
and $c^2\beta d\gg n/L^2\gg n^{2/3}$.

\paragraph{Approach to equilibrium in each clique.}
We give a joint argument for supports and signs. At a site use the variable $X_i$ equal to the support bit or the sign. On a chosen edge whose values are $x,y$, the mean output at either endpoint is
\[
 f(x,y)=p(x+y-xy)\quad\text{or}\quad
 f(x,y)=\frac{q}{q^2+1}(1+xy),
\]
respectively. The equilibrium means are $s$ and $1/q$. For any small fixed $\delta>0$, after a further $\lceil n(\log L)^2\rceil$ draws, with high probability all clique averages stay above $s-\delta$ for supports or below $1/q+\delta$ for signs throughout the remaining list. For clarity, in a clique of size $N$ and mean $z$, the internal drift of the sum for an ordinary proposal is
\[
 [N(N-1)/E']\,[f(z,z)-z+O_q(1/N)].
\]
For supports $f(z,z)-z=pz(s-z)$, and possible external losses are at most $Nz\,d_{\rm out}/E'$, where $d_{\rm out}=o(N)$ bounds the external degrees. Until $s-\delta/2$ is reached the drift is at least $c_{q,\delta}N^2z/E'$, for $Nz\ge n/(2L^2)$. The count doubles or reaches this level within $O_{q,\delta}(E'/N)$ steps. For signs $f(z,z)-z=q(z-1/q)(z-q)/(q^2+1)$, bounded strictly below zero for $z\ge 1/q+\delta/2$, and the external error is $o(N^2/E')$. In both estimates the ordinary proposal drifts predict all interval changes up to $O(n^{2/3})$ with high probability, by bounded increments and (ii), since replacing one proposal changes the increment by at most eight. These errors are $o(n/L^2)$. Summing the doubling times and applying the interval bounds to possible downcrossings or upcrossings proves the assertion.

\paragraph{A coupling of the counts.}
Split each peripheral clique and each central block by its two possible initial values. Within each nonempty class permutations preserve the two distributions being compared, so only the vector of counts matters. Index classes by $i$, with sizes $m_i$, and put $i\sim j$ if every pair between them is an edge, including $i\sim i$ with loops omitted. Let $d_i=\sum_{j\sim i}m_j-1$ and $d_*=\min_i d_i\sim r$.

After these preliminary stages, start a comparison chain $Y$ in its stationary law, independent of the past. This is product Bernoulli-$s$ conditioned to be nonempty, or independent signs of mean $1/q$ conditioned on total parity. At every step align its labels within each class to minimize disagreements with $X$. Update both chains on the independent proposal with common randomness, using equal outputs for equal inputs. For $X$ alone substitute the exceptional edge when required. Realignment preserves the count transition law of $Y$, since the proposal is uniform independently of the past. Its counts remain stationary. On every class with $m_i\ge n^\kappa$ the mean of $Y$ stays within $\delta$ of its equilibrium value with high probability by concentration and a union bound, for any fixed small $\kappa>0$.

Write $D_i=\sum_{x\text{ in }i}(X_x-Y_x)$, $w_i=\max(m_i,n^\kappa)$, and $V=\sum_i D_i^2/w_i$. We justify the contraction estimate for one common proposal, before any substitution, whenever the preceding bounds on clique averages and stationary means hold. Put $c=p$ for supports and $c=q/(q^2+1)$ for signs. Denote the class averages of $1-X$ and $1-Y$ for supports, or of $X,Y$ for signs, by $u_i,z_i$. Then
\[
 E'\,\mathbb E[\Delta D_i\mid X,Y]
 =-d_iD_i+c\sum_{j\sim i}(D_i m_j u_j+m_i z_iD_j)+O_q(|D_i|).
\]
This follows by subtracting the two bilinear formulas, with the last term removing self-pairs. The neighborhood average of $u$ is at most $u_*+2\delta$, where $u_*=1/Q$ or $1/q$, since the external degree is negligible. Also $|z_i|\le u_*+\delta$ on the large classes. The inequality
\[
 \sum_i\sum_{j\sim i} |D_iD_j|
 \le\sum_i \frac{D_i^2}{w_i}\sum_{j\sim i} w_j
 \le (1+o(1))\sum_i d_i D_i^2/w_i
\]
is the arithmetic--geometric mean inequality. Terms with $i$ small in the double sum alone are $o(\sum_i d_iD_i^2/w_i)$ by Cauchy--Schwarz, since the total of their $w_i$'s is $o(d_*)$. As $1-2cu_*=v$, the linear contribution to $E'\mathbb E\Delta V$ is at most $-2(v-O_q(\delta))\sum_i d_i D_i^2/w_i$.

A squared increment can contribute only if the proposal hits a disagreement. Its total contribution to $E'\mathbb E\Delta V$ is therefore at most
\[
 C\sum_i \frac{d_i|D_i|+m_i\sum_{j\sim i}|D_j|}{w_i}
 \le \delta\sum_i d_i D_i^2/w_i
        +O_\delta(d_* L^{10} n^{-\kappa}).
\]
Indeed there are $O(L^{6/5})$ classes, the degree ratio is $O(L^{2/5})$, and $2ab\le\delta a^2+b^2/\delta$ applies to each term, using $w_i\ge n^\kappa$ and $w_i\le n$.

For $R=(V+n^{-\kappa/2})^{1/2}$ concavity gives the one-step upper bound
\[
 \mathbb E R'\le
 \big(1-(v-O_q(\delta))d_*/E'\big)R
 +O_q(n^{-\kappa/4}d_*/E')
\]
for the proposal. A substitution adds at most a constant times the sum of $1/\sqrt{w_i}$ over its four endpoints, by the triangle inequality. By (ii) the expected total cost is $O(n^{-1/2-\nu}\sum_i m_i/\sqrt{w_i})$.
This is $O(n^{-\nu}L^2)$. Kill the estimate at the first failure of the stated concentration bounds, giving zero contribution thereafter. This only decreases expectations, and the discarded probability is $o(1)$. Starting with $R=O(\sqrt n)$ and taking $\delta$ sufficiently small compared with $\xi$, after $\lceil(1+\xi)nL/(4v)\rceil$ draws the expectation on surviving paths is $O(n^{-\gamma})$ for some $\gamma>0$. The same estimate holds at all later times during the coupling.

\paragraph{Small classes.}
Allow another $\lceil\xi nL/(4v)\rceil$ proposals. For a class with $m_i<n^\kappa$ let $B_i$ be the number of discrepancies after alignment, equal to $|D_i|$ or $|D_i|/2$. For supports a single mismatched endpoint, paired with an agreeing endpoint, remains mismatched there with probability at most $p$. For signs the two resamplings can be coupled to leave exactly one mismatch, with probability at most $(1+\eta)/2$ at either endpoint, where $\eta=2q/(q^2+1)$. Indeed the odd pair is uniform and the even pair gives equal positive signs with probability $(1+\eta)/2$. Use independent resamplings in this case. Consequently, with $c_q=\min(1-p,(1-\eta)/2)>0$, for the proposed update
\[
 \mathbb E B_i'\le(1-c_q d_i/E') B_i+
          (2m_i/E')\sum_j |D_j|.
\]
The extra term pays for all partners that disagree. On surviving paths $\sum_j |D_j|\le R\sqrt{\sum_jw_j}=O(R\sqrt n)$. Substitutions cost $O(m_i n^{-1/2-\nu})$ in total expectation at this class. Iterating and taking $0<\kappa<\min(1/8,c_q\xi/(4v))$ shows that the probability of any discrepancy in any small class is $o(1)$. The geometric decay beats the initial $n^\kappa$, and the cumulative partner term is $O(n^{\kappa-1/2}L^3)$ per class. For each larger class of size $j$ the expected discrepancy count on surviving paths is $O(\sqrt j\,n^{-\gamma})$.

\paragraph{Smoothing with the last draws.}
Align once more, then keep labels fixed during $M=\lfloor n/L\rfloor$ final draws. A common proposal can create a discrepancy at a site only by meeting a previous one. Thus on the surviving histories the expected total count remains $O(\sqrt n\,n^{-\gamma'})$ for some $\gamma'>0$, since $(1+2\Delta/E')^M=1+o(1)$ and (ii) applies. In a class of size $j$, the additional inflow from other sites is at most $O((Mj/E')\sqrt n\,n^{-\gamma'})$, and substitution costs $O(j n^{-1/2-\nu})$. Thus the preceding bounds persist with a possibly smaller exponent, and small classes still agree with high probability. The aligned comparison chain has stationary final counts since its proposals are fresh and its count transitions depend only on counts.

Call a proposal isolated if both its endpoints are unused by all other proposals in this interval. A designated edge has probability $(M/E')(1+o(1))$ of being isolated because $M\Delta/E'=o(1)$. Intersecting edges cannot both be isolated. For disjoint edges the joint probability is at most $1+O(\Delta/E'+M/E')$ times the product, since at most four edges meet both. Hence a collection with expected isolated count $\mu$ has variance at most $\mu+O(L^{2/5}/n)\mu^2$.

In each block or peripheral clique designate the larger class as primary. Use internal pairs for each primary class and pairs to its primary class for each other large class. For signs also choose a spanning tree among the primary classes along complete joins, including pairs between central blocks. Each class of size $j\ge n^\kappa$ has $\Omega(jd)$ candidate pairs, and each tree edge has $\Omega(d^2)$. One can restrict to pairs on which the two aligned chains agree at both endpoints, with the pair active for supports or of a prescribed parity for signs. Indeed the primary classes have positive fractions of both bits by stationarity and concentration, with $o(j)$ discrepancies, and the same discrepancy fraction holds in all large classes with high probability. Fix these candidates before sampling the proposals. With high probability there are simultaneously $\Omega(j/L^2)$ isolated pairs for each class and $\Omega(d/L^2)$ for each tree edge, by the variance bound.

These estimates persist if the proposal must actually be used and isolated in both lists. Here are details accounting for the dependence due to coverage. Conditional on the entire history up to a position, the probability of a substitution at that position can depend on the history but is independent of the current proposal. Hence, for a given class-pair collection with $B$ possible edges, the expected loss due to substitution at the same position is at most $O((B/E') n^{1/2-2\nu})$. An earlier substituted edge can spoil a later proposal only through a shared endpoint. By (ii) and independence of later proposals, this costs $O((MB/E')n^{-1/2-\nu})$ in expectation. Finally, endpoints of an already retained proposal are covered. A subsequent substitution can meet one of them only through the uniform partner of a single required site. Restrict to at most $n^{2/3}$ substitutions, losing probability $o(1)$ by (ii). At each substitution the expected fraction hit among the earlier retained candidates, counting endpoints with multiplicity, is at most $2/d_*$. More explicitly the expected loss summed over these substitutions is at most $2n^{2/3}(MB/E')/d_*$, by bounding the expected number of earlier candidates at any such stopping time by the expected total. All three losses are smaller by a power of $n$ than $MB/E'$. Markov's inequality and a union bound justify retaining the indicated numbers.

Conditional on the aligned sets, both final lists and the marks on the other pairs, these isolated pairs give a common independent contribution to both count vectors. The remaining contributions differ by a translation bounded in each coordinate by the discrepancies just estimated. For supports the binomial argument in Theorem~\ref{th:optimal-strong-add} costs $O_q(L/\sqrt j)$ in variation per unit shift of a large class. For signs count negative bits. An internal even pair permits shifts by two, and an odd pair between classes permits a shift by one from one class to the other, at the same inverse square root cost by binomial unimodality. First transfer the shifts of secondary classes to their primary classes. The sizes of secondary classes are at most those of their primaries. Then correct odd residual shifts along the chosen tree using at most one unit per edge, working inward from its leaves. The total shift is even since the total parities coincide. Correct the remaining even shifts internally. Summing the translation costs over the polynomial in $L$ many classes gives $o(1)$, since $d$ grows as $n/L^{9/5}$ and the large-class discrepancies have a power saving over $\sqrt j$. This proves both conditional row estimates.

\paragraph{Hiding the untouched sites.}
Let $J$ be the random set of vertices missed by the entire schedule.
The row estimates conditional on $J$, applied as in Theorems~\ref{th:two-run} and~\ref{th:influence} in both time orientations, reduce the remaining comparison
to the ensemble $I_J\otimes U_{J^c}$, where $U_{J^c}$ is Haar
on the complement. Indeed, the tester can implement the identity on
$J$ itself, using the untouched sites as part of its memory. It is
important that the tester is not told $J$ in the final comparison
with global Haar.

Use the inclusion bound above and condition on $|J|\le n^{1/2-\nu}$, at cost $o(1)$. For independent copies $J,J'$ of this conditional set and every
fixed positive integer $a$,
\begin{equation}\label{eq:hidden-overlap}
 \mathbb E Q^{a|J\cap J'|}-1
 =\sum_{B\ne\varnothing}(Q^a-1)^{|B|}\Pr(B\subseteq J)^2
 \le 4\big[(1+(Q^a-1)n^{-1-4\nu})^n-1\big]=o(1).
\end{equation}
The factor four pays for conditioning twice.

Let $W_1,\ldots,W_a$ be independent uniform tensor-product Weyl
operators, with fixed choices of phases. If instead they are uniform
on $J^c$ and the identity on $J$, independently given $J$, their
joint density relative to the original law is
\[
 g_a(W_1,\ldots,W_a)=
 \mathbb E_J Q^{a|J|}\one\{W_1|_J=\cdots=W_a|_J=I_J\}.
\]
Its mean-square deviation from one is exactly~\eqref{eq:hidden-overlap}.
In particular for $a=2$ it is
$\mathbb E Q^{2|J\cap J'|}-1=o(1)$.
Consequently replacing such a fixed number of restricted Weyls by full
ones costs $o(1)$ in the expectation of any trace-class-valued
function of trace norm at most one, uniformly in that function.

We apply this observation to a purified tester for any fixed query word.
Work in the Choi coordinates of Theorem~\ref{th:influence}, before
exchanging indices for any transposed letter. The tester gives a linear
map from the vectorization $\lvert A\otimes B\rangle$ of two
operators to a final amplitude. The amplitude has norm one on each such vector
when $A,B$ are unitary, since either operator remains unitary after
the required index exchange. Thus every outer product of two such
vectors maps to a matrix of trace norm one. The Weyl comparison
applies term by term to any expansion with bounded sum of absolute
coefficients.

Put $C=J^c$, $M=q^{|C|}$, and use unnormalized vectorization.
Define
\[
 D_J=\lvert I_J\otimes I_J\rangle\langle I_J\otimes I_J\rvert
       \otimes I_{C,\mathrm{out},\mathrm{in}}/M^2 .
\]
This is the Choi matrix of two independent uniform Weyls on $C$
extended by identities on $J$, by orthogonality of the Weyl basis.
For two letters of the same type let $S$ simultaneously exchange
the two natural inputs and the two natural outputs.
Up to multiplicative factors $1+O(1/M)$ in positive order, the
two-copy Choi matrix of our conditional ensemble is
\[
 \tfrac12(I+S)D_J(I+S).
\]
Indeed the symmetric and antisymmetric sectors on $C$ have dimensions
$M(M\pm1)/2$, and the simultaneous exchange on $J$ fixes its
identity vector. The order comparison costs $O(1/M)$ in trace norm
after applying the tester, since its true output has trace one.
The displayed expression only exchanges the two Weyls in either
amplitude. The comparison with $a=2$ therefore replaces it by the
same expression for $J=\varnothing$, within $o(1)$.

For mixed letters, let $\Phi_C$ project onto the normalized identity
vector on the two natural $C$ wires, and put
\[
 P_C=(I-\Phi_{C,\mathrm{out}})(I-\Phi_{C,\mathrm{in}}),
 \qquad
 b_J=\mathbb E_{W|_J=I_J}\lvert W\otimes\bar W\rangle .
\]
The projectors act trivially on the $J$ wires. The trivial and
traceless decomposition gives the exact conditional Choi matrix
\[
 b_J b_J^\dagger + \frac{M^2}{M^2-1}\,P_C D_J P_C .
\]
The first term uses two independent restricted Weyls, one in each
amplitude. The coefficient on the second term may be replaced by one
at cost $O(M^{-2})$ by positivity and trace normalization.
For the remaining projections use
$\Phi_C=\mathbb E_{W|_J=I_J} W\otimes\bar W$
on the corresponding pair of wires, with the identities on $J$
understood. Expanding $P_C D_J P_C$ gives at most sixteen terms,
each involving at most six independent restricted Weyls. Each
multiplier acts on a pair of unitary amplitudes by left or right
multiplication by unitaries, possibly transposed. The comparison
above thus replaces the projected term by
$P_V D_\varnothing P_V$ within $o(1)$, retaining the global
traceless projections. Restoring the Haar coefficients on the full
register completes the comparison for both query types.
Letting $\xi$ decrease to zero completes the proof.
\end{proof}

\section{Selected results in the companion Lean development}\label{sec:lean-map}

We use the \texttt{rqc-lean} source tree with Lean and Mathlib v4.34.1. The files under \texttt{Results} define propositions. The proofs are under \texttt{Designs}, and \texttt{HeadlineAudit.lean} pairs the declarations with their statements. The separate \texttt{Misc} library contains several estimates with sharper constants. The following names identify the results used in this paper. They can be searched directly in the source.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Application & Proof declarations\\
\midrule
\parbox[t]{0.365\linewidth}{\raggedright Weak relative error in Sec.~\ref{sec:consequences}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{relativeDesignFixedSchedule}, \texttt{relativeDesignEdges}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Influence and amplification in Sec.~\ref{sec:amplify}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{influenceLowerSet}, \texttt{influenceTime}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Complete trees in Sec.~\ref{sec:architectures}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{treeVoterLower}, \texttt{treeDesignLower}, \texttt{strongDesignTreeModerate}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Repeated and changing periods in Sec.~\ref{app:windows}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{sweepSharpDesign}, \texttt{middleSweepOverlap}, \texttt{strongAddRepeatedBlock}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Weak fixed schedules in Sec.~\ref{app:weakall}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{oneWindowBound}, \texttt{stepPays\_of\_oneWindowBound}, \texttt{relKDesignLinear}, \texttt{relFixedCircuitMatched}, \texttt{relBrickworkMatchedLower}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Weak random-edge comparison in Corollary~\ref{cor:weakmatched}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{relRandomEdgeMatchedSum}, \texttt{relRandomEdgeMatchedAdd}, \texttt{relPathRandomEdgeOrder}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Strong random-edge comparison in Corollary~\ref{cor:common}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{matchedLogLogSum\_of\_aFwdLe}, \texttt{sErrLe\_of\_seed\_logLog}, \texttt{matchedLog\_of\_le\_inv}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Grid estimates in Sec.~\ref{supp:constants}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{gridDBrickworkDepthLower}, \texttt{gridSpeedTwoDesign}, \texttt{gridSpeedKDesign}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Forward tests in Corollary~\ref{cor:additive-half}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{relativeDesignBrickwork1D}, \texttt{brickworkWeakDepthLower}, \texttt{relativeDesignMatchingsSharp}, \texttt{gateCountLower}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Strong measurable estimates in Sec.~\ref{supp:constants}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{twoDesignPerfectMatchingsLarge}, \texttt{twoDesignPerfectMatchingsLower}, \texttt{twoDesignPairsSharp}, \texttt{twoDesignPairsLower}, \texttt{MatchingsHoles}, \texttt{PairsStrong}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Weak block, edge \& matching constants in Sec.~\ref{app:weakall}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{LayerNorm.lean}, \texttt{relKDesign}, \texttt{relRandomEdge}, \texttt{relMatching}, \texttt{weakRelSweep}, \texttt{relMatchingRate}, \texttt{relRandomEdgeMatched}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Cascade \& window lifts in Secs.~\ref{sec:cascade}, \ref{app:rand-expander-k}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{StrongKDesign.cascadeLift}, \texttt{windowsKDesign}, \texttt{Designs/KCopies}, \texttt{arbNordR}, \texttt{arbNcon}, \texttt{randomEdgeExpansionConstCasc}, \texttt{Results/Constants.lean} (\texttt{mcS}), \texttt{matchedLogPoly\_of\_aFwdLe}, \texttt{randomEdgeMatchedLogLog}}\\[4pt]
\parbox[t]{0.365\linewidth}{\raggedright Line, grid \& pair sharpenings in Sec.~\ref{supp:constants}} &
\parbox[t]{0.60\linewidth}{\raggedright \texttt{BrickworkSpeed}, \texttt{GridWeak}, \texttt{Sharp1D}, \texttt{Misc/Designs/BlockEquilibration/BrickworkLower}, \texttt{PairsRelative}}\\[4pt]
\bottomrule
\end{tabular*}
\end{center}

\paragraph{Query model.}
The definitions \texttt{IsWeakDesign} and \texttt{IsStrongDesign} use success probability at most $1/2+\eps/2$ in the binary discrimination game. The latter allows adaptive operations between prescribed query types. In \texttt{Designs/Model/ErrorStatement.lean}, \texttt{AFwdLe} tests all parallel sectors through the given order and \texttt{SErrLe} tests all prescribed words. The coherent conclusions use \texttt{IsCoherentDesign}, which implies \texttt{IsStrongDesign} at the same error.

\paragraph{Reading the sharper estimates.}
For~\eqref{eq:fixed-strong-two}, \texttt{strongAddRepeatedBlock} allows $c=1/10000$. In the random-edge proof, \texttt{matchedLogLogSum\_of\_aFwdLe} precedes the final bound \texttt{randomEdgeMatchedLogLog}. It retains the sum $J+L_k$ and takes only a parallel two-copy hypothesis. The finite upper bounds for grids and matchings use \texttt{GridSpeed} and \texttt{MatchingsRelative} under \texttt{Misc/Designs/Sharpenings}. Their audit commands are in \texttt{MiscAudit.lean}.

\paragraph{Consequences in the paper.}
The choices of $m,\ell$ in Corollary~\ref{th:forestlower}, the corner test in~\eqref{eq:grid-limits}, and the return-probability argument~\eqref{eq:sign-return-tv} are given explicitly here. In particular Corollary~\ref{cor:weak-opt} combines a lower bound for arbitrary schedules with an upper bound for independent perfect matchings. The strong measurable lower bound for those matchings uses their distribution.

\paragraph{Additional tree estimates.} The formal moderate-branching result for qubits ends at $22$, and the large-branching theorem starts at $128$. The interval improvements to $31$ and $43$ use the separate arguments of Sec.~\ref{sec:architectures}. Two Python verifiers accompany the source. Their code is also included in the \texttt{\%FAST} and \texttt{\%PY} comment lines. Both use integer or rational arithmetic. The first uses explicit error bounds for numerical integration. Neither verifier checks the probabilistic reductions.

\end{document}